\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=159mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{ink}{RGB}{12,68,80}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,
 pdftitle={The central order of an elliptic curve over a number field},
 pdfauthor={Wenxuan Chen},
 pdfsubject={Version 1. A proposed proof of the Birch and Swinnerton-Dyer rank equality over number fields},
 pdfkeywords={elliptic curves, number fields, Birch and Swinnerton-Dyer conjecture, order of vanishing}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\l@section}{\@tocline{1}{3pt}{0pt}{}{\bfseries}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{1.6em}{3.6em}{}}
\makeatother
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\OO}{\mathcal O}
\newcommand{\T}{\mathbb T}
\newcommand{\HH}{\mathbb H}
\newcommand{\one}{\mathbf 1}
\newcommand{\Qbar}{\overline{\mathbb Q}}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Aut}{Aut}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\upstream}{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints}
\newcommand{\decemberrelease}{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints}
\newcommand{\newsha}{\decemberrelease/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026}
\newcommand{\sourceI}{\upstream/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026}
\newcommand{\sourceII}{\upstream/On-the-Birch-and-Swinnerton-Dyer-Conjecture-for-elliptic-curves-over-Q-December-19-2026}
\newcommand{\sourceSha}{\upstream/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026}
\newcommand{\sourceRH}{\upstream/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026}
\title[Central orders over number fields]{The central order of an elliptic curve\\over a number field}
\author{Wenxuan Chen}
\date{Version 1, 27 December 2026}
\begin{document}
\begin{abstract}
Let \(E\) be an elliptic curve defined over a number field \(F\).
We propose a proof that \(L(E/F,s)\) extends holomorphically to
a neighbourhood of \(1\) and vanishes there to order \(\rank E(F)\).
We use a common family of arithmetic restrictions for the
conjugates of \(E\). At a place of residue
degree \(f\), one follows a cycle of \(f\) embeddings before taking
a trace. The resulting prime sums determine a mass at the centre.
A volume identity forces this mass to be an integer. Common
sections give one rank inequality, and the simultaneous return of
two coordinates of a fixed algebraic point gives the other.
We also give a separate criterion for the central order in terms of
finite sums of point counts, assuming holomorphic continuation
without zeros on \(\Re s>1\).
\end{abstract}
\maketitle
\vspace*{-14pt}
\pdfbookmark[1]{Contents}{front.toc}
\begingroup
\fontsize{9.5}{10.65}\selectfont
\tableofcontents
\endgroup
\clearpage
\section{The rank question}\label{sec:intro}

Let $E$ be an elliptic curve over a number field $F$ and put
$r_E=\rank E(F)$. At a finite place $v$ of good reduction write
$q_v=Nv$ and $a_v=q_v+1-\#E_v(\kappa(v))$. We use the arithmetic
variable, so the local polynomial evaluated at $q_v^{-s}$ is
\[
                  1-a_vq_v^{-s}+q_v^{1-2s}.
\]
At the bad places we use the usual multiplicative or additive
factors. The product defining $L(E/F,s)$ converges absolutely
for $\Re s>3/2$. The rank question of Birch and Swinnerton-Dyer
\cite{BSD,Tate,Wiles} asks whether the first nonzero term at $s=1$
has degree $r_E$. To pose this question in terms of a Taylor
expansion one needs a holomorphic germ at the centre.

A reason to distinguish this last step is that the arithmetic
comparison naturally measures a limit
\begin{equation}\label{intro:right}
              \lim_{x\downarrow0}
              x\,\frac{L'(E/F,1+x)}{L(E/F,1+x)} .
\end{equation}
Even a nonnegative integral value of such a limit does not imply a
Taylor expansion. For example, on the right half-plane the function
$z^m\exp(z\log z)$ has the corresponding limit $m$ at zero for
$m\in\Z_{\ge0}$. After division by $z^m$ its derivative is unbounded
on the positive axis near zero. We therefore study the regular part
of the logarithmic derivative before using information about points.

The rank theorem of OpenAI \cite[Theorems~1.1--1.3]{II} concerns
elliptic curves over $\Q$. The argument for multiquadratic base
change there starts with a curve over $\Q$ and decomposes it by
quadratic characters.

Here the coefficients of the equation can generate $F$. Even
over a cubic field with a complex place the $j$-invariant may
generate the field, as in Example~\ref{loc:example}. Restriction
of scalars gives an abelian variety of dimension $[F:\Q]$. A
rank theorem for elliptic curves over $\Q$ cannot be applied to
this variety directly. We use the intersection theory of
\cite{I,II} and the common family for conjugate curves of
\cite{Joint}. We keep every embedding of $F$, including distinct
embeddings that induce the same equation.

\subsection{The rank comparison and its arithmetic inputs}

We separate the construction of the central germ from the two
inequalities comparing its order with the rank.
An arithmetic system below means the system of bundles, reductions
on intervals, degree and tensor operations of \cite[Chapters~4--6]{I}.
In particular we use specialization on the enlarged systems
and the slope convolution formula for tensor products with
finite flag tilts, in the form specified in
\cite[source lines 31593--31599 and 45807]{I}.
Sections~\ref{sec:phases} and~\ref{sec:sections} specify the normalized
restriction families and their joint evaluations. For the passage
from the central mass to points we use the actual construction of
\cite[\S\S\,3--5]{Joint}, including coordinates, separating flags,
permutations and the designated rational places. All data required
to commute must occur in a common system or be transported through
the indicated strong extensions. For the opposite comparison,
starting with points of $E(F)$, we use the restriction and
optimization construction of \cite[Part~I]{II} over a varying
auxiliary field. The transfer of this construction occupies
Section~\ref{sec:from-points}.

The proof uses three comparisons. For integrality,
Proposition~\ref{int:comparisons} gives the volume comparisons on
the coordinated families. For the inequality from points to the
central mass, Proposition~\ref{fp:arithmetic} specifies which choices
must be made simultaneously. Its proof in Section~\ref{fp:one-choice}
uses the same section cuts on the different embeddings. In
\eqref{fp:insertion-input} the competing flag may vary with the
inserted point. For the converse inequality, Lemma~\ref{mk:input}
identifies the marked restrictions and extensions.
Proposition~\ref{mk:graded-pencil} proves exactness on their grades
by pulling back the column on the full slots before taking
saturated quotients.

The projected construction starting from points may have its own
spaces of sections. It shares the field of labels, the prime
estimates and the Euler traces with the phase construction.
Within each comparison the indicated choices must be compatible.

\newpage
\begin{theorem}[Central order and rank under the arithmetic hypotheses]\label{thm:rank}
Let $F$ be a number field and $E/F$ an elliptic curve.
Assume that the simultaneous families of
Proposition~\ref{ph:realization} and the section and degree rules
of Proposition~\ref{sec:transport} hold in the arithmetic system
specified above, with the indicated strong extensions.

The Euler product continues holomorphically without zeros to
$\Re s>1$. The limit $A$ in \eqref{intro:right} exists and is
nonnegative. On the right half of a disc about $z=0$, the
logarithmic derivative at $1+z$ is $A/z$ plus a function
holomorphic on the whole disc. The following comparisons hold.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Under the volume comparisons of
 Proposition~\ref{int:comparisons}, $A$ is an integer and
 $L(E/F,s)$ extends holomorphically to a neighbourhood of $1$
 with order $A$ there.
 \item If $r_E>0$, assume the projected restriction system
 of Proposition~\ref{fp:restriction-transfer} with the common
 choices of Proposition~\ref{fp:arithmetic}. Then $r_E\le A$.
 This inequality is automatic for $r_E=0$.
 \item Assume \textup{(i)}. For $A>0$, use the marked restrictions
 of Lemma~\ref{mk:input} with the families, translations,
 recurrence and alignment of Propositions~\ref{mk:families},
 \ref{mk:bands}, \ref{mk:return} and~\ref{mk:alignment}.
 Then $A\le r_E$.
\end{enumerate}
Together these hypotheses give, without any restriction on the
signature or normal closure of $F$,
\begin{equation}\label{intro:rank}
 \boxed{\quad
 \ord_{s=1}L(E/F,s)=
 \lim_{x\downarrow0}x\,\frac{L'(E/F,1+x)}{L(E/F,1+x)}
 =\rank E(F).\quad}
\end{equation}
\end{theorem}

\subsection{The proof and the role of the field}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
For each retained prime $p$, Frobenius acts on the embeddings
with a cycle of length $f_v$ for each $v\mid p$. A power $j$
acts on one position by an endomorphism only when $f_v\mid j$.
In that case each of the $f_v$ positions contributes.
Proposition~\ref{loc:returns} therefore identifies the logarithmic
derivative of the incomplete product with the prime powers of an
induced representation $V$ of the compact group $K$.

Propositions~\ref{bd:exist} and~\ref{bd:cauchy} give a signed
measure $Z_V$ on the boundary and identify its mass at zero with
\eqref{intro:right}. To remove the other singularities near zero
we use the two convolution estimates of Proposition~\ref{cv:bounds}
in different ways. Iteration makes the mass at every nonzero point
of an auxiliary singular support at least one, so these points
cannot accumulate in a bounded interval. A second use of the
estimates gives translates of small energy that preserve a specified
pairing with the absolutely continuous part. Comparing them with a
fixed profile of either sign in the angular variable bounds that
pairing by the scalar gamma contribution and finitely many deleted
Euler factors. This gives exponential decay in the translation
parameter. Fourier inversion and deformation of a Cauchy integral
now give Theorem~\ref{den:germ}. The deleted factors add a regular
logarithmic derivative at the centre. For this part of the argument,
Appendix~\ref{la:sub} gives a second proof of the required estimates
using averages over pairs of widths with fixed product.

For \textup{(i)}, the volume identity \eqref{int:det} holds before
taking an integral number of copies of a marker. On an all-ones
matrix it gives the nonnegativity of every falling factorial of
a certain real exponent. This forces integrality. The exponent is
$A$ or $A/2$ according to the stabilizer representation.
Theorem~\ref{int:order} gives the extension.

For \textup{(ii)}, Proposition~\ref{fp:register-to-pool} and
Lemma~\ref{fp:table} give translated flags from the points.
Propositions~\ref{fp:insert-local} and~\ref{fp:motion-transfer}
compare their heights and displacements.
Lemma~\ref{fp:sweep-transfer} and Proposition~\ref{fp:motion-update}
give the inequalities used to bound the score in
Proposition~\ref{fp:score-bound}. A common Gaussian projection
in Lemma~\ref{fp:projection} removes the clipping after summation.
The resulting triangular prime sum in Theorem~\ref{fp:upper}
has local multiplicities $f_v$ and tends to the same atom of
$Z_V$. For \textup{(iii)},
Section~\ref{sec:markers} gives simultaneous translation directions
and a family of aligned subbundles. Theorem~\ref{ds:lower} extracts
independent points. The decisive field calculation is that, for
each extracted point $P$, the proportion of places where its two
coordinates return together gives
\[
                 \frac{1}{[F(P):\Q]}\ \ge\ \frac{0.995}{[F:\Q]}.
\]
The point is fixed before this density is taken. Since $[F(P):F]$
is a positive integer strictly below two, $P$ is defined over $F$.
Combining the two inequalities with \textup{(i)} proves
\eqref{intro:rank}.
\end{proof}

The last section gives a separate formulation involving only
point counts in the residue fields. Theorem~\ref{ct:criterion}
can be read directly after the definition of the Euler product.
Its proof requires the continuation without zeros on $\Re s>1$
for the implication from the central germ to exponential convergence.
It uses no comparisons of marked restrictions. A second finite
sum, taken up to the same bound on the norms of the places,
recovers the analytic leading coefficient without a prescribed
rank in Corollary~\ref{ct:finite-criterion}. The arithmetic formula
for this coefficient in terms of periods, the regulator, local
factors, torsion and the Tate--Shafarevich group lies outside the
scope of this argument.

\subsection{Conventions for the sources}

Unless otherwise indicated, source lines in the argument refer to
\href{https://github.com/openai/math/commit/25d68c071b4859f800ddbe07a3d51f37830104d2}{\texttt{openai/math}, commit \texttt{25d68c071b48}}.
We use the corresponding \texttt{build/main.tex} files, with the
correction specified in Section~\ref{fp:restriction}.
We distinguish internal source labels from the
numbers printed in a paper. For instance, the source label
\texttt{st:10.2} in \cite{I} identifies the theorem printed as
Theorem~10.19. Equations from an external source are cited together
with the bibliography key of that source. Measure and Fourier
normalizations are given in
\eqref{sec:normal}, \eqref{bd:prime} and \eqref{bd:measure}.

We are extending a \href{https://github.com/mengxing2514/bsd-number-fields-lean/tree/5340c534e9e7912573f1e866969a83880287603c}{partial Lean~4 formalization}
of the argument~\cite{Lean} and
exploring a different approach to the rank comparison.

\section{A common phase for the conjugate curves}\label{sec:phases}

Fix a number field \(F\), an elliptic curve \(E/F\) and a finite
Galois extension \(L/\Q\) containing the normal closure of \(F\).
Write
\[
 d=[F:\Q],\qquad J=\Hom_{\Q}(F,L),\qquad
 \Sigma=\Gal(L/\Q),\qquad E_i={}^{i}E\quad (i\in J).
\]
Choose \(o\in J\) to identify \(F\) with a subfield of \(L\).
Use conjugate equations with their rigidified origin lines, keeping
distinct indices even for equal equations. We may enlarge \(L\) to
contain the fields of definition of all the geometric homomorphisms
between the \(E_i\), their CM fields when present, and any fixed
finite auxiliary extension. This requires only finitely many
generators, as is seen by embedding the homomorphism groups in the
group of integral matrices on the period lattices. Exclude a finite
set \(S\) of rational primes containing \(2,3\), the primes ramified
in \(L\), the primes of bad reduction and the exceptions in the
section models below.

A place over \(p\notin S\) picks a Frobenius \(f\in\Sigma\). If
\(fi\ne i\), relative Frobenius has different source and target
labels. The geometric comparison must follow an arrow
\(\bar E_i\to\bar E_{fi}\), and must follow the next arrow at the
\emph{same} place. We recall what makes this possible in the
construction of \cite[\S\S 3--5]{Joint}. We then check an additional
point needed when we use the phase to recover points of \(E(F)\).
A change of the measured phase has to be made on the section
actions as well.

\subsection{The arithmetic data}

Here and below we use the arithmetic systems of
\cite[Chapters~4--6]{I}, with the conventions of \cite[\S 2]{Joint}.
A cut is a subobject on the generic fibre. Its rank is its length
there. A rational cut has a saturated representative, whose degree
we use. The cost of a dual cut with primal annihilator \(Y\) in
\(B\) is \(\deg B-\deg Y\). On a fixed object we use the distance
\(\abs X+\abs Y-2\abs{X\cap Y}\) between cuts, where bars denote
rank. In a rank ultraproduct the lengths are bounded and objects
of limiting length zero are killed.

For clarity we specify the part of a full restriction family used
here. Its multiplier is \(\rho>0\). At scalar width \(w\ge0\)
a neutral source \(T(w)\) of rank \(\rho w\) maps to slots
\(S_B(w)\), where \(B=(I,b)\) consists of a short interval of log
frequencies and a thickness \(b>0\). A slot has rank
\(\rho b|I|\). The increasing depth parameter \(0\le u\le b\)
is called age. Intervals in age are taken as successive quotients
of prefixes. Evaluation on disjoint bands has generic rank
\(\rho\min(w,\sum_B b|I|)\). On each fixed box the sum of the
degrees of the slot and of the kernel of evaluation tends to zero
as \(w\to\infty\). These are the interpolation and fullness
conditions of \cite[Definition~6.25 and Lemma~6.55]{I}.
A local interval at \(p\) has a duration \(D\), in units such that
the interval of the tensor unit has length \(D\). An evaluation
\(\omega\) is a length function on the local category as in
\cite[Theorem~6.66]{I}. We write \(\E_p\) for expectation over the
compact space \(\Omega_p\) of evaluations. In particular the place
\(w'\mid p\) of \(L\) selected by \(\omega\) has probability
\([L_{w'}:\Q_p]/[L:\Q]\). The selected places are compatible in
towers.

Identify \(\Sp(1)\) with the unit quaternions in \(\HH\), acting on
\(\C^2\). Let \(\mathcal W\) be the group of pairs \((M,a)\) with
\(a\in\Sigma\) and \(M\) a monomial matrix having its unit
quaternion in column \(i\) at row \(ai\). Multiply the matrices and
the finite labels in the indicated order. This keeps the finite
label even if the action on \(J\) has a kernel. Use \(a(k)\) for
the label of \(k\), and \(k_{ji}\) for its blocks.

\begin{proposition}\label{ph:realization}
The full families of \cite[Proposition~5.1]{Joint} can be used in
one strong extension with the following data. We divide lengths,
ranks and degrees by the multiplier unless it is displayed.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For \(p\notin S\) there is a common continuous rotation
\(k_p=k_p(\omega)\in\mathcal W\), with \(a(k_p)=f\) the arithmetic
Frobenius at the selected place. Put
\[
 K=\overline{\left\langle\bigcup_{p\notin S}
                 \supp\operatorname{law}(k_p)\right\rangle}.
\]
The group \(K\) maps onto \(\Sigma\). For \(f^j i=i\) one has
\begin{equation}\label{ph:return}
 2\Re (k_p^j)_{ii}
   =p^{-j/2}\big(1+p^j-\#\bar E_i(\F_{p^j})\big).
\end{equation}
The reduction is at the selected place, using the field of
definition given by the return.

\item There are commuting Borel projections on slots with coordinates
\((t,k)\in\R\times K\), compatible with subbands, age prefixes,
width changes, and specialization of their graphs. On the interval
of a crossing from lower to upper band they are transported by
\begin{equation}\label{ph:transport}
             (t,k)\longmapsto(t+j\log p,kk_p^j).
\end{equation}
For a Borel part and its translate, the dual packets \(J_-,J_+\)
of thickness \(b'\) on duration \(D\) satisfy, in a common
enlargement,
\begin{equation}\label{ph:packets}
 J_\pm(b',D)\ \subseteq\
 J_\mp\left(b'+\frac{D}{R_-\log p},D\right),
 \qquad R_-=\inf_{t\in I_{\rm low}}e^t.
\end{equation}
These inclusions respect cuts of the interval. Slot ranks on
age grades have measure \(dt\,dk\,du\), with \(dk\) Haar probability.
At every evaluation their specialized lengths have this measure
times \(D\). For any bounded nonnegative Borel profile \(P\) of
compact support, the generic kernel \(K_w(P)\) of vanishing on
\(0\le u<P(t,k)\) has rank \((w-\int P\,dt\,dk)_+\). Moreover
\begin{equation}\label{ph:haar}
 \lim_{Y\to\infty}\sum_{p\notin S}\frac{\log p}{p}
   \E_p\varphi(\log p-Y,k_p)=\int\varphi(t,k)\,dt\,dk
 \qquad(\varphi\in C_c(\R\times K)).
\end{equation}

\item The layer estimate \eqref{ph:layer} and the separation estimate of
\cite[Proposition~5.1(iii) and Lemma~5.2]{Joint} hold on \(K\).
In particular for \(A_0\subset O\subseteq K\), with \(A_0\) compact
and \(O\) open, on a fixed sufficiently short band \(I\) there
is a lower semicontinuous profile between
\(b\one_{I\times A_0}\) and \(b\one_{I\times O}\) with rational
slot kernel and cost \(O_{A_0,O,|I|}(e^{\inf I}b^2)\) at \(w=b|I|\).

\item Set \(U=\{k\in K:a(k)o=o\}\) and \(h(k)=k_{oo}\) on \(U\).
Keep any finite set of vertical axes of type \(E_o\) active. Over
\(U\) the horizontal curve for each is \(E_o\). On such a pair
let \(y,z_0\) be respectively the divided vertical and horizontal
markers, of widths \(a,c>0\). Write \(R=e^t\). Match equal
dyadic torsion labels and take the join of the rectangles of
depths \(b_1,b_2\) on subboxes of a cell (a subband and an age
interval) satisfying
\[
   Rb_1+b_2\le e(t)-\lambda(t)u,\qquad
   D_0=(e(t)-\lambda(t)u)_+/R .
\]
Here \(e,\lambda\) are continuous, \(\lambda\ge R\) and
\(D_0(1/a+R/c)<1\) on the closed cell. If \(B'\) is the part of
the cell cut out by a phase projection over \(U\), write \(X\)
for the resulting paired quotient. Its rank and the value of its
Hermitian form for length at \(x=\alpha y+\beta z_0\), with
\(\alpha,\beta\in\HH\), are
\begin{align}
 \abs X&=\rho_0\int_{B'}D_0(c+Ra)\,dt\,dk\,du, \label{ph:rank}\\
 H_X(x,x)&=\rho_0\int_{B'}D_0\abs{\alpha\sqrt R\,h(k)+\beta}^{\,2}
                    \,dt\,dk\,du. \label{ph:form}
\end{align}
Here \(\rho_0\) is the ambient multiplier with the two widths set
to one. The marker actions giving \eqref{ph:form} preserve the
original packet cuts. The full family still uses all of \(K\).
\end{enumerate}
\end{proposition}

The proof uses the construction of the marked family in \cite{Joint}
and the restrictions of its forms to phase projections. We give the
details of the changes of coordinates and their compatibility.

\subsection{One set of coefficient rows}\label{ph:rows}

We use the original phase in the ambient group \(\mathcal W\) in
\cite[Proposition~5.1]{Joint}. In that reference the normal field
is denoted by \(F\), here by \(L\). We recall the choices which
allow several kinds of horizontal curve at one vertical axis.

For a finite list of vertical axes take rational symmetric matrix
widths in blocks \(A_i\) by type \(E_i\). At positive definite
widths the unnormalized multiplier is \(\prod_i\det A_i\).
There is one scalar width and one age for the entire list. By
\cite[\S\S 5.1--5.4]{Joint}, the generic dual slot is the direct sum
of the cuts \(C_g\), \(g\in\Sigma\), each of relative rank
\(1/|\Sigma|\). These are the colours of the coefficient embeddings.
For a vertical axis of type \(i\), a horizontal point \(P\) on
colour \(g\) belongs to \(E_{gi}\). In a larger finite Galois
coefficient field containing the points in a finite test, use on
the finer colour \(\sigma\) extending \(g\) the row at
\[
                    Q_\sigma=\sigma^{-1}P\in E_i .
\]
The wall equations and vertical section actions are those of \(E_i\)
throughout. On replacing the finer colour and the point by
\(f^{-j}\sigma,f^{-j}P\), the row is unchanged. For a comparison
at \(p\) this formula is used on the field of the labels unramified
at \(p\). Dyadic torsion suffices in the measurements, so the labels
remain distinct on reduction. The construction uses a single
evaluation of all the tensor factors.

Two uniformity issues enter this description.

\smallskip
\noindent\emph{Coordinates.}
The ordinary sections and model jets are those of
\cite[Lemma~3.1]{Joint}. To see why the exceptional primes can
be fixed while the number of axes varies, let \(\mathcal L\)
be the lattice over \(\OO_L\) cut out by the finite unit balls.
Use the direct sum of the archimedean norms and take successive
shortest vectors in the projections by saturated \(L\)-lines.
If \(v\) is such a vector of length \(l\) and \(I_vv\) is its
saturated line lattice, Minkowski's theorem in this line gives
\[
 l^{[L:\Q]}[I_v:\OO_L]\ll_L
 \prod_{w'\mid\infty}\norm{v}_{w'}^{[L_{w'}:\R]}
 \le l^{[L:\Q]}.
\]
The projected quotients are lattices since the lines are defined
over \(L\). The bound is in fixed dimension \([L:\Q]\).
There are only finitely many possible \(I_v\), since
\(\OO_L\subseteq I_v\subseteq m^{-1}\OO_L\) for the bounded
index \(m\). One may discard the primes of these ideals. Equivalently,
if \(h_L\) is the class group exponent and \(I^{h_L}=(a_I)\),
adjoin all \(a_I^{1/h_L}\) from this finite list in one normal
coefficient field. The extended ideals are generated by these
elements since the group of fractional ideals is torsion free.
Splitting the successive projective quotients now gives an actual
basis after scalar extension. The archimedean triangular reduction
in the proof of the lemma uses a bounded fundamental domain for
rounding simultaneously at all embeddings. The finite list of
scalars changes the logarithmic estimates by a bounded amount.
The original field \(L\) still indexes the colours.

In the common Gaussian construction the auxiliary field
\(L_1\supseteq L\) can exhaust the fixed fields slowly. Indeed for
a power \(k\) of two the extension obtained by adjoining all
\(E_i[k]\) to \(L_1\) has relative degree at most \(k^{4|J|}\).
For fixed Galois \(L_1\) its ramification is supported on a fixed
finite set, and the local different estimate of
\cite[lines 36355--36357]{I} bounds its logarithmic root
discriminant by \(O_{L_1,E}(1+\log k)\). Repeated axes cost no
additional division fields. With \(k\) of polynomial growth in
the outer parameter \(N\) for fixed axis count, a diagonal choice
therefore gives \([L_1:\Q]\le\log N\) and logarithmic root
discriminant at most \(N\). The choices of test colours and the
common cut are then those of \cite[\S 5.2]{Joint}. In particular
a displacement prescribed on a fixed subfield only specifies
Frobenius there. Summing over the extensions of each fine colour
keeps its original weight.

\smallskip
\noindent\emph{Omitting marked axes.}
At split widths, adjoining the blocks other than \(i\) multiplies
the rank of every matrix of paths in the spectator equations for
\(i\) by \(\prod_{j\ne i}\det A_j\). The comparison of copies at
rational widths uses walls of those other blocks and commutes with
the paths. Thus the same multiplier applies to kernels, projections
of solutions and their subquotients. An earlier pencil stays exact on
a kernel because it is left exact there and the lengths add by affinity
of the determinant along a square. Taking quotients gives exactness on
the remaining subquotients. This is the argument of
\cite[\S 5.4]{Joint} using \cite[Proposition~8.18]{I}.

In particular, complete the packets on an omitted axis to a
partition in each colour and combine the partitions in the whole
slot. Any endpoint \(X\) of the spectator filtration is preserved
by these projections. For a part \(Y_0\) of the partition one has
\[
   \operatorname{sp}(X\cap Y_0)
          \subseteq \operatorname{sp}X\cap\operatorname{sp}Y_0.
\]
Summing over the partition gives \(D\abs X\) on both sides, so
each inclusion is an equality modulo length zero. This proves the
assertion on adjacent grades by subtraction. The argument giving
the products of the fractions on different coordinate axes uses
the same exhaustion at each step. For the transfer from auxiliary
to active axes the primal annihilator of a packet of rational
depth \(b_1\) in column \(v\) shifts the width by \(-b_1vv^t\).
Since this shift avoids the auxiliary axes, the correcting wall
maps of \cite[lines 43103--43126]{I} apply to both diagrams.
They are isomorphisms in the rank limit and preserve the images
of the annihilators. Real depths follow by continuity. In particular
the grid bound on each colour of \cite[\S 5.3]{Joint} survives,
since the costs of the grades sum to at most the original cost.
Only the generic and the good local splittings by \(g\) have been
used here.

\subsection{Calibration on a joint projection}\label{ph:calibration}

We first compute the mixed entry on events that see only one
phase. We then use positivity of the length form to identify the
entry on events that see \emph{all} the phases. Fix a colour \(g\),
initially with no restriction on \(go\). Write \(d\lambda_*\)
for the rank measure of the original phases, frequency and age,
including the masses of the colours. In the calculation on one
box and colour, normalize the measures there to probability and
restore the common mass at the end.

For each type \(i\), the measurement pairs a vertical axis of
type \(E_i\) with a horizontal axis of type \(E_{gi}\) using the
same point of \(E_{gi}[2^\infty]\) as label. The test factors
joining the types are those of \cite[Proposition~3.2]{Joint}.
Use one enumeration of the trials, with infinitely many spare
axes for each choice of colour, type and pair of positive rational
square widths. All auxiliary factors are adjoined on the full
family. A trial is read on its specified colour. The isomorphisms
of copies from pencils on separate axes commute, so any prescribed
finite list of trials can be omitted and restored. See
\cite[\S 5.5]{Joint} and \cite[lines 44966--44982]{I}.

We record the normalization in the paired construction of
\cite[Proposition~3.2]{Joint}. Write \(s_\alpha\) for the product
of the internal length factors in the elliptic section action,
with \(\alpha\) indexing its representatives. These factors
include the dilation and the reciprocal cardinality of the
averaging box in \cite[lines 42708 and 42720]{I}. Tensor the
representative on the left with a neutral object of length
\(s_\alpha\) as in \cite[line 43548]{I}. A previously fixed
spectator on the right keeps its original length. For \(n\) axes,
the subsequent transfer across a diagonal of thickness
\(\epsilon\) and the identification of the two blocks at width
\(T\) give the total length factor
\[
                 s_\alpha\,\epsilon^{-n}T^{-n}.
\]
First take the limit of the section action at fixed \(T,\epsilon\),
then let \(\epsilon\downarrow0\) at fixed \(T\), and finally let
\(T\) tend to infinity. Thus the diagonal comparison is used on a
finite list of widths at each fixed \(T\). In the last step the
change of variables \(x=y+T^{-1/2}v\) gives
\[
 T^{-n}\det\begin{pmatrix}A+TI&-TI\\-TI&B+TI\end{pmatrix}
                    \longrightarrow\det(A+B)
\]
for \(A+B\) positive definite. The same representatives serve
the whole finite list before the next limit is taken.

For disjoint pairs of axes of respective widths \(a_l,c_l\) the
normal depths in the calculation of ranks are conditionally
independent uniform variables on
\([0,Ra_lc_l/(Ra_l+c_l)]\) given \(t,u\). The proof of
\cite[Proposition~9.6]{I} applies to pairs of different types here.
For a fixed pair its reflections, interpolation and diagonal test
are all on \(E_{gi}\). Here are details of the use of different
types in the approximation of \cite[lines 44301--44311]{I}.
Write \(A_l=R a_l\), \(H_l=A_lc_l/(A_l+c_l)\). Choose \(n\)
distinct torsion labels in the horizontal curve of each pair.
For large \(n\) use vertical depth \(b_l=(A_l+c_l)/(nR)\) at
each label, with horizontal depth up to \(H_l-Rb_l\). Round
both depths down to their infima on each fine subband. The
rectangles for tuples of labels form a direct sum by grouping
them successively by their first, second and remaining labels
and applying \cite[(9.7)]{I} to one pair at a time. The ranks
are products of the packet fractions. As the mesh tends to zero
and then \(n\) tends to infinity, the vertical depths at a single
label tend to zero and
\[
          n b_l H_l=(a_l+c_l/R)H_l=a_lc_l .
\]
Thus the limiting fraction for the prescribed inequalities is the
volume fraction in the product of the intervals \([0,H_l]\).

For the reverse bound fix finitely many generating rectangles.
Hold all but one pair fixed and impose the remaining depth allowance
on that pair. The single pair formula fills its diagonal within
arbitrarily small rank error using the chosen labels. The packet
projections on the other axes preserve the subboxes and the packets
of that pair, so imposing the other conditions increases no error.
Take finite sums and repeat for each remaining pair, using a common
subdivision. The errors add, proving the product rule. The same
proof works on specialization. This independence concerns the
normal depths before taking angular readings.

Here is the corresponding check for the pencil measurements in
\cite[Lemma~9.25]{I}. In a fixed direct summand, use the two
filtrations by initial events and by pencil outcomes. The signed
width increments are supported on distinct pairs and each uses at
most \(2/100\) of its positive diagonal block. On adjoining a single
atom of an increasing set in the product of the two finite orders,
the new principal rectangle already meets the old set in the
two strips obtained by deleting either distinguished atom.
The increment in length is at most the length of the initial
grade on the indicated twisted line. Summing over a linear
extension gives equality because the two successive filtrations
exhaust the whole length. This proves the common finite law.
For the specialization on one colour present the twisted line
as a kernel between high diagonal values by
\cite[Theorem~8.7]{I}. If \(M:S_1\to S_2\) presents the kernel
on the full values and \(K_1,K_2\) define the event quotients,
the length for the quotient is
\[
                   \abs{M^{-1}K_2}-\abs{K_1}.
\]
The first term can only increase on specialization, after division
by duration, and the second is fixed. The difference of local and
generic lengths is thus nonnegative and vanishes at interior
diagonal widths. Average at the vertices of a small box about
such a width with edges in a basis of square directions within
the types. Separate affinity forces equality at every vertex,
and varying the box gives the polynomial identity. Subtraction
on the initial grades and the preceding exhaustion give the same
law at each evaluation. This uses the matrix on the full slot
throughout.

On a box of maximum age \(H\), use constant trial parameters
\(\lambda_l\ge\sup R\) and \(0<e_l<\inf H_l/4\), with
\(H_l=Ra_lc_l/(Ra_l+c_l)\) as above. For a reference trial
choose \(e_l>\lambda_l H\) first and then enlarge both widths
until the strict bound on \(e_l\) holds. Put
\(\beta_l=(1/100)^2/(64\sqrt{a_lc_l})\) and
\(D_l=(e_l-\lambda_lu)_+/R\). With \(I_{l,q}^\pm\) the indicators
of success with respective labels \(\pm q\) in the doubling
construction of \cite[\S 5.5]{Joint}, define \(V_l\in\HH\) by
\[
 -2\beta_l\Re(qV_l)=\tfrac12(I_{l,q}^+-I_{l,q}^-),
 \qquad q\in\{1,\mathbf i,\mathbf j,\mathbf i\mathbf j\}.
\]
For distinct trials of the same type the contraction in
\cite[\S 5.6]{Joint} gives
\[
      \E[V_l\cdot V_m\mid t,u,g]=R D_lD_m .
\]
Here the dot is the Euclidean scalar product. Both signed sums
of vertical coordinates are taken in type \(i\), both horizontal
sums in type \(gi\). This is the place where the cancellation of
the two diagonal derivatives in \cite[Lemma~9.13]{I} is used.
For repeated trials with \(D_l\) bounded below by a positive
constant the empirical means of \(V_l/(\sqrt R D_l)\) are Cauchy
in \(L^2\). Indeed, disjoint batches of sizes \(n_1,n_2\) give a squared
distance \(O(1/n_1+1/n_2)\) by the displayed identity and the
bounded diagonal second moments. Comparing with a fresh batch
gives a single limit \(\gamma_i\) independent of the batch and
its admissible parameters. With one further trial omitted from
the means we get
\begin{equation}\label{ph:moments}
 \E[|\gamma_i|^2\mid t,u,g]=1,\qquad
 \E[V_l\cdot\gamma_i\mid t,u,g]=\sqrt R D_l .
\end{equation}
The omitted trial may have \(D_l=0\).

As in \cite[\S 5.6]{Joint}, take the thresholds and the two widths
to infinity in fixed admissible proportions. The limiting success
rates of the two signs are affine functions of the corresponding
real component of \(\gamma_i\), with opposite nonzero slopes and
coefficients depending continuously on \(t\). The dependence on
age and on bounded displacements of the thresholds disappears.
Take thresholds with null boundaries for the finite sum of the
laws being compared. Increasing tests then approximate a phase
event and its complement, using the two signs and subdividing
in \(t\). For finitely many types, construct each such pair of
approximations off the axes used by the other tests. The error
of an intersection in rank distance is bounded by the sum of the
individual errors. The same estimates hold after specialization.
The resulting projections commute, since each preserves the two
complementary cuts defining the others. To compare two sequences
of approximations it suffices at every finite stage to choose a
third batch outside both finite lists. The squared distance
estimate preceding \eqref{ph:moments} then gives the same limit.
This procedure also gives commutation with a prescribed arrow or
packet partition by avoiding its axes.

On a fixed box the masses of products of phase events give a
finite measure. Indeed each member of a decreasing sequence of
finite unions of rectangles can be approximated from within by
a compact subset with error controlled by the marginal errors.
Choose the errors with arbitrarily small sum. If the intersection
of the sequence is empty, some finite intersection of the compact
subsets is empty as well. This proves continuity at the empty set.
Take differences of prefixes for the age coordinate and complete
in the distance given by measure of symmetric difference, as in
\cite[\S 5.6]{Joint}. At any active diagonal width the projected
rank is affine in the width by pencil exactness and is between
zero and a constant times that width. Letting the width tend to
zero kills the constant term. Applying this observation in each
variable gives a normalized measure independent of the active
widths.

\smallskip
\noindent\emph{The mixed entry on joint events.}
Put \(\mathcal G=\sigma(t,u,g,(\gamma_j)_{j\in J})\) and
\(\mathcal F_i=\sigma(t,u,g,\gamma_i)\), taking completions. Fix
one of the reserved trials \(l\) of type \(i\), omitted from the
averages defining \(\gamma_i\). Let \(\nu_i\) be the law used
in \eqref{ph:moments}, including the reading \(V_l\). The laws
\(\lambda_*\) and \(\nu_i\) have the same marginal on
\(\mathcal F_i\), by the construction with the trial omitted.
We will compare integrals on that marginal.

For a rectangle \(S\) in frequency, age and the joint phases let
\(H_S\) be the length form on the paired quotient, divided by
the multiplier \(\rho_0\) and the mass of the fixed box and colour.
We take the form to be left linear in its first variable and use
\(\langle a,b\rangle_{\R}=\Re(a\overline b)\) in \(\HH\).
The two diagonal entries, in the order \(y,z_0\), are
\[
 H_S(y,y)=\int_S RD_l\,d\lambda_*,
 \qquad H_S(z_0,z_0)=\int_S D_l\,d\lambda_* .
\]
Indeed the projected part preserves the packet partitions on the
omitted axes, so \cite[Lemma~9.10, lines 44426--44438]{I} applies
with the mass of this part. Write \(b(S)=H_S(y,z_0)\). Direct sums
of the phase parts and subtraction on consecutive age grades
give additivity of these entries. Positivity gives
\[
 |b(S)|^2\le
 \left(\int_S RD_l\,d\lambda_*\right)
 \left(\int_S D_l\,d\lambda_*\right).
\]
In particular \(|b(S)|\le C\lambda_*(S)\) on the fixed box.
The entries extend by approximation in measure from the rectangle
algebra to \(\mathcal G\), preserving positivity. This extends the
forms by additivity without requiring a splitting in age.

Taking Radon--Nikodym derivatives in the four real coordinates
gives \(b(S)=\int_S B_l\,d\lambda_*\). Apply positivity to
\(y-qz_0\) on all events, first for quaternions \(q\) with rational
coordinates and then by continuity for all \(q\). Outside a
single null set we obtain
\[
 2\langle q,B_l\rangle_{\R}\le RD_l+|q|^2D_l,
 \qquad |B_l|\le d_l,\qquad d_l:=\sqrt R\,D_l .
\]
The last bound follows by minimizing the quadratic when \(D_l>0\).
When \(D_l=0\) the first inequality forces \(B_l=0\).

For rectangles \(S\) in \(\mathcal F_i\) the phase projector acts
externally to the omitted trial. Taking the difference of its
signed readings on two age prefixes gives, as in \cite[\S 5.6]{Joint},
\[
                \int_S B_l\,d\lambda_*=\int_S V_l\,d\nu_i .
\]
Each integral uses the inverse image of the same marginal event.
Finite additivity and approximation in the common marginal extend
the identity to all \(S\in\mathcal F_i\).
Test this identity against \(d_l\gamma_i\), first by simple
functions and then by \(L^1\) approximation. Both \(B_l\) and
\(V_l\) are bounded at fixed trial parameters.
The two moments in \eqref{ph:moments} now give
\begin{align*}
 \int \langle B_l,d_l\gamma_i\rangle_{\R}\,d\lambda_*
 &=\int d_l\langle V_l,\gamma_i\rangle_{\R}\,d\nu_i\\
 &=\int d_l^2\,d\lambda_*
  =\int |d_l\gamma_i|^2\,d\lambda_* .
\end{align*}
Consequently
\[
 \int\left(d_l^2-|B_l|^2+|B_l-d_l\gamma_i|^2\right)
                                   d\lambda_*=0 .
\]
Both terms \(d_l^2-|B_l|^2\) and \(|B_l-d_l\gamma_i|^2\) are
nonnegative. Thus \(B_l=d_l\gamma_i\) on the joint space almost
everywhere. A reference trial with \(D_l>0\) throughout the box
shows that \(|\gamma_i|=1\) almost everywhere. For any other
trial, even where its depth vanishes, the mixed entry on every
joint event is the integral of \(\sqrt R D_l\gamma_i\).
As in \cite[lines 45135--45137]{I}, a
diagonal derivative followed by a mixed derivative with a common
endpoint vanishes. This extends the mixed entry from large trial
widths to the open pencil range. Approximate continuous \(e,\lambda\)
on subbands from below and above, respectively. Positivity bounds
the error in the mixed entry by the geometric mean of the errors
in the diagonal entries. Restoring the mass of each box and
colour and the multiplier \(\rho_0\) gives
\eqref{ph:rank}--\eqref{ph:form} for the original variables with
\(\gamma_i\) and \(d\lambda_*\) in place of \(h(k)\) and
\(dt\,dk\,du\).

\subsection{Transport at a fixed evaluation}\label{ph:crossing}

Let \(m=(M,g^{-1})\) on \(C_g\), with \(M_{i,gi}=\gamma_i\).
Fix \(p,\omega\) and consider the displacement \(j\log p\).
For \(b_0\in J\) use the graph of relative Frobenius
\[
 s:\bar E_{b_0}\longrightarrow \bar E_{f^j b_0},
                 \qquad P\longmapsto P^{(p^j)}.
\]
For the graph \((sZ,Z)\) write \(x,y\) for the two markers and
\(b_\omega(s)\) for the mixed entry of the length form divided by
graph thickness. The graph calculation in
\cite[Lemma~3.3 and Proposition~3.4]{Joint} gives
\begin{align*}
 -2\Re\big(b_\omega(s)\overline{b'_\omega(s)}\big)
       &=\deg(s-s)-2\deg s=-2p^j,\\
 2\Re b_\omega(s)&=1+p^j-\deg(1-s)
                          &&\text{if }f^j b_0=b_0.
\end{align*}
In the first line the prime denotes a second copy of the graph,
possibly with other widths and thickness. Equal parameters first
give \(\abs{b_\omega(s)}^2=p^j\), and polarization then gives
equality of the two readings. The diagonal entries divided by
thickness are \(p^j,1\), so \(x-b_\omega(s)y\) is a null row.
In the second line \(1-s\) has identity differential and its
kernel is \(\bar E_{b_0}(\F_{p^j})\). Define \(k_{p,j}\) with
finite label \(f^j\) and block \(p^{-j/2}b_\omega(s)\) in column
\(b_0\).

The lower colour \(g\) corresponds to the upper \(g'=f^{-j}g\).
With vertical marker \(y\) and temporary horizontal markers
\(z,z'\) on \(E_{gi},E_{g'i}\), the three rows used in
\cite[Proposition~3.6]{Joint} are
\[
 y-\sqrt R\,\gamma_i z,\qquad
 y-p^{j/2}\sqrt R\,\gamma_i' z',\qquad
 z-p^{j/2}(k_{p,j})_{gi,g'i}z'.
\]
For the first two rows one uses only the separate calibrations
on the respective ends. The last row comes from the graph above.
Indeed, on transporting one system of projections across and
back, the label changes cancel. Omit the finitely many axes
being tested at the other end. The round trip then acts externally
on their horizontal factors, and a paired cone is preserved up to
the bounded displacement of its threshold allowed in the preceding
construction. In the residue category the required thickness gap
tends to zero. This gives commuting projections on the two ends.
Suppose a compact product cell of joint fraction \(\eta>0\)
misses the graph of \(\gamma_i'=\gamma_i(k_{p,j})_{gi,g'i}\).
Fix horizontal widths \(c,c'\) in the common open tail and a
lower vertical width \(A_0\) in that tail. Choose an integer
\(A_1>A_0cc'/\eta\). Use \(A_1\) distinct vertical packets of
depth one, each paired with both its horizontal quotients of
depth one. On the cell let \(r(A)\) be the image length of the map
to this fixed list. The fraction \(\eta\) is independent of \(A\)
by the same affinity argument as above. If the ambient vertical
slot has length \(C A\), then
\[
         r(A_0)\le C A_0cc'<C A_1\eta=r(A_1)
\]
by exhaustion at \(A_1\) and surjectivity onto the horizontal
quotients. The map factors through each of the two paired cones
at large threshold and through the graph quotient at thickness
greater than two, with all initial maps surjective on the tail.

Subdivide the joint cell to mesh \(\epsilon\). For representatives
in each part the three rows above, denoted \(u_1,u_2,u_3\), satisfy
\[
 u_1+\sqrt R\,\gamma_i u_3-u_2
      =p^{j/2}\sqrt R\big(\gamma_i'-\gamma_i(k_{p,j})_{gi,g'i}\big)z'.
\]
Hence \(y\) is a sum of their left multiples with uniformly
bounded coefficients. Apply \cite[Lemma~9.16]{I} to the three
factorizations. For the first row sum first over the upper
parts and use positivity to bound by the form on the full
lower marginal, with the unused factor \(c'\). Its integrand
is \(O(\epsilon^2)\) by the lower calibration. For the second
row reverse these two roles. The third row contributes zero.
The total variation bound is
\(r(A_1)-r(A_0)\ll (A_1-A_0)\epsilon^2\), contradicting strict
growth as \(\epsilon\downarrow0\). A countable cover by such
cells proves the assertion off a null set. Passage from the residue category
to a positive duration is the idempotent argument at the end of
\cite[Proposition~3.6]{Joint}. The unmatched image on each dyadic
grade injects into the image of a second application, of length
\(o(2^{-n})\) on duration \(2^{-n}\). Summing gives zero. This
proves transport by \(m\mapsto m k_{p,j}\) on the full interval.

Here is a way to verify the order of the factors without using
composition of three graphs. At the \(l\)-th band
\(I+l\log p\), \(0\le l\le j\), take thickness
\(b+(j-l)\delta\) for \(b,\delta>0\). Work at one duration
\(0<D<\delta(\log p)\inf_{t\in I}e^t\). The direct crossing and
the \(j\) consecutive ones are the same local surjection by
\cite[Lemma~6.55(1)]{I}. The target has positive length
\(Db|I|\). Their actions on labels are \(m k_{p,j}\) and
\(m k_{p,1}^j\). If the two rotations had positive distance
\(\epsilon\) in a bi-invariant metric on \(\mathcal W\), partition
the group into Borel sets of diameter less than \(\epsilon/4\).
For each initial set its two translates could meet no common
terminal set. Every component of the surjection would vanish.
Hence \(k_{p,j}=k_p^j\) with \(k_p=k_{p,1}\). This proves
\eqref{ph:return} and the original phase version of
\eqref{ph:transport}--\eqref{ph:packets}.

For later use the rotations belong to \(K\) at every evaluation.
Indeed fix a crossing \(X\) of positive duration by one step.
For two Borel cells \(A_1,A_2\) consider the evaluated length of
\(\operatorname{im}(\Pi^+_{A_2}X\Pi^-_{A_1})\), where \(\Pi^\pm\)
are the specialized projections. The length is continuous in
\(\omega\) because the image is a fixed local object and the topology
is pointwise
convergence on objects \cite[lines 36073--36077]{I}. Equivalently,
finite approximations to the two projections give a uniform
error bounded by the duration times the sum of the rank errors.
For a partition of mesh less than \(\epsilon\), some component has
positive length at the given evaluation and therefore on a
neighbourhood. On that neighbourhood \(k_p\in A_1^{-1}A_2\),
a set of diameter at most \(2\epsilon\). This proves continuity.
The probability on \(\Omega_p\) has full support by
\cite[Theorem~6.66]{I}. Thus the image is precisely the support
of the law.

\subsection{Choosing the group and the phase}\label{ph:group}

The image of \(K\) in \(\Sigma\) meets every conjugacy class by
Chebotarev. If it were a proper subgroup, each element would
have a fixed point in the transitive action on its cosets, and
the identity would have at least two. This contradicts the average
of one fixed point. It follows that each coset \(q=mK\) has a
representative \(s(q)\) with trivial finite label. Choose these
representatives measurably, for instance by successive refinement
of finite closed covers of \(\Sp(1)^J\) of mesh tending to zero,
choosing at each stage the first subpiece still meeting the
coset. The tests are Borel because the image of a closed piece
in the quotient is compact. Set
\begin{equation}\label{ph:relabel}
 k=s(q)^{-1}m,\qquad c_i(q)=(s(q)^{-1})_{ii},
                     \qquad k_{i,gi}=c_i(q)\gamma_i .
\end{equation}
Since \(q\) is unchanged in a crossing, the new coordinates have
the stated transport. The finite label is still \(g^{-1}\).

We spell out the integrality used in this change. The layer
estimate of \cite[Proposition~5.1(iii)]{Joint} on \(\mathcal W\)
is proved before the choice of subgroup. On the box \((I,b)\)
write \(c_B\) for the cost per unit slot rank at width \(b|I|\).
For any real linear combination \(v\) of the real matrix coordinates
and finite label indicators, any \(\delta>0\) and bounded interval
\(J_0\) it gives
\begin{equation}\label{ph:layer}
  \int_{J_0}c_B\{v(m)-\delta u/b>s\}\,ds
         \ll_{v,\delta,J_0,|I|} e^{\inf I}b .
\end{equation}
The associated separation estimate on \(\mathcal W\) is
\cite[Lemma~5.2]{Joint}. Form the measure
\[
 \mathcal M=\sum_{p\notin S}\frac{\log p}{p}
                \delta_{\log p}\otimes\operatorname{law}(k_p).
\]
Its translates \(\mathcal M_Y\) by \(-Y\) in the real coordinate
have uniformly bounded mass on strips of unit length. Any vague
limit as \(Y\to+\infty\) has first marginal \(dt\), by the prime
number theorem, and is supported on \(\R\times K\).

Apply \cite[Lemma~11.2]{Joint} in \(\R\times\mathcal W\) with
closed subgroup \(\R\times K\). It gives integral idempotents of
the full restriction family for all Borel sets of the coset \(q\).
In particular it applies before one knows the joint distribution
on \(K\). In that lemma one transports the slot splitting to the
source by evaluation on disjoint bands of total area \(w\).
Independence of this choice follows by imposing additional
conditions on distant bands over complementary compact
neighbourhoods. The loss of rank tends to zero by
\cite[Lemma~11.1]{Joint}. Using a single such frame tending to
minus infinity and the separation estimate makes the costs of
both source summands tend to zero. Their saturated representatives
thus split the source integrally. Commutation of these idempotents
with an active section follows by testing it on a common frame,
where the two slot projections intertwine the section by the
omission argument. Faithfulness on generic fibres gives equality
of the integral maps.

The cost of a coset indicator per unit slot rank is
\(O_{|I|}(e^{\inf I}b)\), since both integral summands have
nonnegative costs adding to the entire slot cost at that width.
Thus the layer estimate allows bounded Borel coefficients on
the coset space, by the level set argument in
\cite[\S\S 5.7--5.8]{Joint}. In detail, the covector of the
original matrix coordinates giving \(v(s(q)^{-1}m)\) belongs to
a fixed cube. Write it as a convex combination of the vertices
by multilinear interpolation. The coefficients are nonnegative
bounded Borel functions of \(q\). The multiplication and addition
rules for the integrated cost apply to these coefficients and
the vertex tests with the common age term \(-\delta u/b\).
Their sum preserves this age term exactly. This gives
\eqref{ph:layer} for \(k\), and separation follows by finite
minima and maxima of affine tests as in \cite[Lemma~5.2]{Joint}.
The Borel projections for \(k\) are pullbacks under
\eqref{ph:relabel}. At no point does this argument require an
integral splitting of the source by every individual phase.

\subsection{The limiting law for the actual group}\label{ph:law}

We include the group argument because identifying the group
attached to the geometric isogeny classes in \cite[\S 10]{Joint}
can be avoided here. Let \(\mu\) be any vague limit of
\(\mathcal M_Y\), and let \(D_1\) be the closed subgroup generated
by its support in \(Z=\R\times K\). By \cite[Lemma~11.2]{Joint},
the projections for \(Z/D_1\) are integral endomorphisms. At a fixed
prime use a crossing by \(\log p\) on a positive duration, with a
thicker initial slot. For \(a=(\log p,k_p)\) the distance between
\(zD_1\) and \(zaD_1\) equals the distance between \(D_1\) and
\(aD_1\), using the quotient of a bi-invariant product metric.
If this distance were positive, take a finite Borel partition of
the compact quotient of smaller mesh. Compactness follows since
the projection of \(D_1\) to \(\R\) is onto, by the first marginal
and compactness of \(K\). Transport takes every cell outside
itself, while commutation with the integral idempotent of that
cell maps its image into the same cell. This would annihilate
the crossing. One can use a fixed sequence of partitions of
mesh tending to zero, and then use closedness to obtain
\begin{equation}\label{ph:fixed}
   (\log p,k)\in D_1\qquad
   \big(k\in\supp\operatorname{law}(k_p),\ p\notin S\big).
\end{equation}

Put \(D_2=\{k:(0,k)\in D_1\}\). The second projection of \(D_1\)
is dense by \eqref{ph:fixed}, so \(D_2\) is normal in \(K\).
Each fibre over \(t\) gives a coset in \(K/D_2\). This defines
a continuous homomorphism \(\R\to K/D_2\) with dense image.
Indeed, compactness of \(K\) gives convergent subsequences of
representatives and closedness of \(D_1\) identifies each
limiting coset. A nontrivial quotient would be a positive
dimensional compact connected abelian Lie group. Pulling back
a nontrivial character would give a character \(\chi\) of \(K\)
and a real \(\tau\ne0\) such that
\[
                    \chi(k_p)=p^{i\tau}.
\]
Choose three distinct retained primes split completely in \(L\).
At each of them \(k_p\) lies in \(\Sp(1)^J\) and all its
eigenvalues are algebraic by \eqref{ph:return}. On the closure
of its powers, after unitary diagonalization, the restriction
of \(\chi\) is a monomial in the diagonal coordinates. Indeed the
monomials span a dense algebra by Stone--Weierstrass, and a
character different from all of them would be orthogonal to it.
Thus \(p^{i\tau}\) is algebraic at all three primes. Apply the
six exponentials theorem \cite[Theorem~10, p.~146]{Waldschmidt}
to \(1,i\tau\) and the logarithms of the three primes. Both
lists are linearly independent over \(\Q\), contradicting the
algebraicity of all six exponentials. Hence \(D_1=Z\).

This is exactly the support assertion used in
\cite[Theorem~11.4]{Joint}. Its proof applies to the present \(K\)
because we have the projections, transport, separation, and full box
interpolation used in \cite[\S 11.1]{Joint}. To indicate where
the support assertion enters, write
\[
 D_P(Y,k)=\int P(Y-t,kx^{-1})\,d\mathcal M(t,x).
\]
If for a continuous nonnegative profile \(P\) one has
\(\limsup_Y D_P(Y,k)>w>0\), take an increasing sequence of these
excesses whose gaps tend to infinity. A subsequence has a common
limit of the measures translated by all its positive pairwise
gaps, uniformly over pairs in a tail. This follows by successive
finite colourings of pairs using a compact metric space of
translates. The positive words in the support of this limit
are dense in \(Z\). Indeed each letter \(a\) admits a letter
\(a'\) of opposite real coordinate, and \((aa')^{-1}\) lies in
the closure of the positive powers of \(aa'\) by compactness.
Thus \(a^{-1}=a'(aa')^{-1}\) is in the closure as well.

The propagation argument of \cite[\S 11.4]{Joint} now gives
\(K_w(P)=0\). Each step adjoins \(O(1/b)\) disjoint bumps of
height \(b\) on distant bands to propagate strict excess to a
neighbourhood of the next letter. The sum of the rank losses
is \(O(b)\) plus the arbitrarily small sum of the exponential
errors from \cite[Lemma~11.1]{Joint}. Finitely many words suffice
by compactness of \(\{0\}\times K\). The resulting excess on all
of \(K\) allows the same operation with full bands of total area
at least \(w\), which annihilate the kernel by interpolation.

All left translates in \(K\) of \(P\) then have subgraph mass
at least \(w\). Averaging with Haar probability and using the
\((t,u)\) marginal gives \(\int P\,dt\,dk\ge w\). The resulting
upper bound on \(\limsup D_P\), applied also to
\(\max_x P(t,x)-P(t,k)\), gives \eqref{ph:haar}. Conversely every
continuous profile of mass greater than \(w\) now has zero kernel.
Approximating \(b\one_O\) from below for relatively compact open
\(O\subset Z\) shows that the rank measure on \(0\le u<b\)
dominates \(b\,dt\,dk\). It has the same mass on each bounded
full strip by its marginal, giving equality. This proves the
claimed joint measure. The change of kernel rank is bounded by
the mass of the symmetric difference of the subgraphs. Density
and comparison with zero and with an enlargement to mass \(w\)
give the rank formula for all the profiles in the proposition.

\subsection{Changing the vertical markers}\label{ph:physical}

For the last part of Proposition~\ref{ph:realization} we must
realize the factor \(c_o(q)\) of \eqref{ph:relabel} in the
Hermitian form. In \cite[\S 5.8]{Joint} the change of variables
was needed only for projections and costs. Here we use
\cite[Proposition~9.19 and lines 45410--45416]{I} on a specified
subdiagram. We verify the restriction on the types of markers in
that proposition.

Fix finitely many vertical axes of type \(E_o\). Keep every other
type at its reference widths and retain all the joint projections.
In any test on the active axes these projections may be constructed
off those axes, as shown in Section~\ref{ph:calibration}. Thus they
commute with the active sections, shortenings and packet partitions.
For \(go=o\) the temporary horizontal factor is \(E_o\) on every
one of these colours. It is appended externally and left fixed.
The divided markers on which we perform the change are all of
one type. The comparison uses translates of sections on that
type, with all other factors passive.

First take a constant unit quaternion \(c\) with rational
coordinates. Proposition~9.19 of \cite{I} supplies the four labels
\(y,\mathbf i y,\mathbf j y,\mathbf i\mathbf j y\) for each
active variable in a rank ultraproduct, with a common semistable
factor of length one. Substitute the rational row with label
\(cy\) for every such \(y\). The effective squares of all real
rational rows on the active block are unchanged since
\((cx)^*(cx)=x^*x\). Translation by a relation between effective
widths preserves the section actions. Hence the same substitution
works on each arrow and its translates. Left linearity in the
first variable sends the mixed entry with \(z_0\) to \(c\)
times the old one.

We need this equality on the quotient carrying the paired
rectangles. On the source the actions are integral in the neutral
category. Naturality on generic slots and evaluation kernels
intertwines the original projections and the restrictions.
The morphism criterion of \cite[Lemma~6.55(3)]{I} gives the
integral arrows of the full family. For a packet of depth \(b_1\)
apply the same functor to its quotient module on the open range
of widths above \(b_1\). Below or at that depth the primal kernel
vanishes. Consequently the packet cut is preserved everywhere.
On age grades use the restriction exact sequence. On the paired
quotient use the map to the quotient after adjoining the fixed
horizontal factor. The construction commutes with external
products and with these maps, so the mixed entry just computed
belongs to the quotient on the original cuts. These are the
naturality checks of \cite[lines 45410--45414]{I}. They use the
packet rule on each selected colour and the full family in the
morphism criterion.

For a simple \(c(q)\) with rational unit values combine the
constant substitutions on the integral coset summands of
Section~\ref{ph:group}. The actions on each summand are compatible
with its projection by naturality, and the forms add. Approximate
\(c_o(q)\) uniformly by such simple functions, using finite nets
from rational stereographic coordinates on the unit sphere.
Pass to a further trimmed ultrapower. For each finite diagram
the section identities, pencil exactness and preservation of
the fixed cuts pass to the limit on generic fibres. Hermitian
entries pass to the limit by interpolation of the length
polynomials at finitely many widths
\cite[lines 44814--44816]{I}. For instance the change of the
mixed entry on a fixed original phase part between two such
approximants is bounded by their uniform distance times
\(\rho_0\int D_0\sqrt R\,d\lambda_*\) there. Thus the limiting
mixed entry on the preimage of \(B'\) is
\[
 \rho_0\int_{\{(t,m,u):(t,k,u)\in B'\}}
     D_0\sqrt R\,c_o(mK)\gamma_o\,d\lambda_*
       =\rho_0\int_{B'}D_0\sqrt R\,h(k)\,dt\,dk\,du .
\]
Here \(a(k)=g^{-1}\), and \(go=o\) is equivalent to \(k\in U\).
The two diagonal entries and the length are unchanged. This
proves \eqref{ph:rank} and \eqref{ph:form}. The strong extensions
preserve the old laws by \cite[Theorem~6.66]{I}. Every finite set
of active axes is handled by the same construction, with the
remaining axes available for repeated trials. This completes the
proof of Proposition~\ref{ph:realization}.\hfill\(\square\)

In particular \([K:U]=d\) by surjectivity on the finite labels.
The part of an unmarked box of thickness \(b\) and length \(\ell\)
over \(U\) has normalized mass \(b\ell/d\). The indicator of this
part is a finite union of colour conditions with finite cost by
the empty packet estimate of \cite[\S 5.3]{Joint}. In taking an
average on a positive rank grade of this part, division by the
rank of that grade already accounts for the factor \(1/d\).

\section{Return times and local factors}\label{sec:local}

We keep the normal field $L$, the embeddings $J=\Hom(F,L)$, the
distinguished embedding $o$, the group $K$ and the random rotations
$k_p$ of Section~\ref{sec:phases}. Write $\Sigma=\Gal(L/\Q)$.
The degree $d=|J|$ is $[F:\Q]$, even when the stabilizer of $o$
in $\Sigma$ is nontrivial. Let $U$ be its inverse image in $K$.
Then $[K:U]=d$ and $U$ is open and closed. On $U$ the block $h(k)$
in position $(o,o)$ is a homomorphism to the unit quaternions.
Let $H_o$ be its standard two-dimensional complex representation.
We use
\[
 V=\Ind_U^K H_o=\bigoplus_{\pi\in\mathcal I}n_\pi\pi,\qquad
 d_\pi=\dim_{\C}\pi .
\]
Here $\mathcal I$ consists of the distinct irreducible constituents
and $n_\pi>0$. A choice of representatives for $K/U$ transports
the copy at $o$ to the other positions. In these coordinates $V$
is the monomial representation on $\bigoplus_{i\in J}\C^2_i$.
The direct sum of the standard alternating forms is preserved.
In particular $V\simeq\overline V$ and $n_{\bar\pi}=n_\pi$.

\begin{lemma}\label{loc:types}
The image of $h$ contains a circle. Up to conjugacy in $\Sp(1)$
it is a circle, its normalizer, or $\Sp(1)$. In the first case $H_o$
is the sum of two distinct inverse characters. In the other two cases
$H_o$ is irreducible. In all cases $V^K=0$.
\end{lemma}

\begin{proof}
Choose a prime $p>4$ outside $S$ splitting completely in a finite
normal field containing $L$ and all $E_i[3]$.
Such primes exist by Chebotarev. At each position the two
eigenvalues of the return are $\alpha,\alpha^{-1}$ of absolute
value one, with $\alpha+\alpha^{-1}=a/\sqrt p$, where
$a\equiv2\bmod 3$ by the action on the three-torsion.
If $\alpha$ were a root of unity, $a^2/p$ would be a rational
algebraic integer. Then $p\mid a$, and $|a|\le2\sqrt p<p$
would give $a=0$. The powers of this block are therefore dense
in a circle. The whole rotation at $p$ has trivial finite label.

Two different circle Lie algebras in the imaginary quaternions
generate the three-dimensional Lie algebra by taking a bracket.
Hence a proper closed subgroup containing a circle must normalize
it. Its normalizer modulo the circle has order two, and the
nontrivial coset interchanges the two weight lines. This proves the
classification and the irreducibility assertions. The circle has
no fixed vector in $H_o$. Frobenius reciprocity gives $V^K=0$.
\end{proof}

For $v\mid p$ put $f_v=[\kappa(v):\F_p]$ and $q_v=p^{f_v}$.
Write $E_v$ for the reduction and $a_v=q_v+1-\#E_v(\kappa(v))$.

\begin{proposition}\label{loc:returns}
For every retained $p$, the following identities hold at each
evaluation satisfying the return law of Section~\ref{sec:phases}.
\begin{equation}\label{loc:euler}
\begin{aligned}
 a(p^j):=\Tr V(k_p^j)
 &=\sum_{\substack{v\mid p\\ f_v\mid j}}
       f_v\frac{1+p^j-\#E_v(\F_{p^j})}{p^{j/2}},\\
 \det(1-uV(k_p))
 &=\prod_{v\mid p}
    \big(1-a_v p^{-f_v/2}u^{f_v}+u^{2f_v}\big).
\end{aligned}
\end{equation}
In particular both expressions are independent of the evaluation.
\end{proposition}

\begin{proof}
An evaluation chooses a place of $L$ above $p$. Its decomposition
group acts on $J$ with one orbit above each $v$ of $F$.
Indeed, two embeddings inducing the same place of $F$ differ by
an automorphism of the local normal extension. At our primes the
decomposition group is cyclic, generated by Frobenius. Its orbit
over $v$ has length $f_v$. Traversing it once applies the
normalized $q_v$-power Frobenius on the return block. Changing the
initial vertex conjugates that block. A power $j$ contributes only
if $f_v\mid j$, in which case it traverses the cycle $j/f_v$
times from each of $f_v$ possible initial vertices. The return
trace gives the first identity.

On a cycle choose bases successively to make all but the last
arrow identities. If the product around the cycle is $B$, elimination
in $1-uV(k_p)$ leaves the block $1-u^{f_v}B$. The determinant of
$B$ is one and its trace is $a_v/\sqrt{q_v}$. Multiplication over
the cycles gives the second identity.
\end{proof}

In particular, for $\Re w>1$ the unitary Euler product satisfies
\[
 L_V(w):=\prod_{p\notin S}\det(1-p^{-w}V(k_p))^{-1}
          =L^S(E/F,w+1/2).
\]
The superscript means that all places above the rational primes
in $S$ have been omitted. In the
logarithmic derivative the multiplicity $f_v$ supplies precisely
$f_v\log p=\log q_v$. The Haar measure $1/d$ of $U$ has no place
in this identity. For an individual constituent we use
$\E_p\Tr\pi(k_p^j)$, taking the power before averaging.
The determinant identity makes no assertion that these individual
traces are independent of the evaluation.

\begin{example}\label{loc:example}
Let $\theta^3=2$, $F=\Q(\theta)$ and
$E:y^2=x^3+x+\theta$. Its $j$-invariant is
$6912/(4+27\theta^2)\notin\Q$, so it does not descend to $\Q$.
The field has one real embedding and a conjugate pair of complex
embeddings. For a retained prime of splitting type $(1,2)$ there is
one fixed position and one pair exchanged by Frobenius. If the
places are $v_1,v_2$ in increasing order of residue degree,
\[
 a(p)=\frac{a_{v_1}}{\sqrt p},\qquad
 a(p^2)=\frac{a_{v_1}^2-2p+2a_{v_2}}{p}.
\]
The quadratic place enters at the second power, twice. Losing
either the delay or this factor changes the prime sum used to
measure the rank.

For instance, before any auxiliary deletions, take $p=5$.
The polynomial $X^3-2$ has roots $3,1\pm u$, where $u^2=2$
in $\F_{25}$. The discriminant of the displayed Weierstrass
equation is a unit at both places. The first reduction has four
points over $\F_5$. For the second reduction put $x=a+bu$ and
$w=x^3+x+1+u$. The quadratic character of $w$ equals the
quadratic character of its norm in $\F_5$, with the value zero
at zero. Summing this character over $a$ gives, for
$b=0,1,2,3,4$, respectively, $3,1,2,-1,1$. This gives $32$ points
over $\F_{25}$. Thus $a(5)=2/\sqrt5$ and $a(5^2)=-18/5$ for
the complete local factors.
\end{example}

\section{Arithmetic degrees of profiles}\label{sec:sections}

Two operations on the restriction families will be used. One imposes a
second set of vanishing conditions at the same width. The other forms
sections of the first kernel in another factor. The degree loss for the
first operation sees individual prime powers. The symmetry of the second
operation will give estimates for many successive convolutions.

\subsection{Kernels and their two widths}

We divide ranks, degrees and local lengths by the relevant multipliers.
Set $Z=\R\times K$, $R(t,k)=e^t$, $d\kappa=dt\,dk$, with $dk$ Haar
probability. Use a bi-invariant metric on $K$ and the maximum metric
on $Z$. Fix a positive allowed band length $\ell<\log 2$, decreasing
it if necessary. Endpoints of consecutive bands can be discarded in
all rank and integral computations.

\begin{definition}\label{sec:profiles}
A profile is a bounded nonnegative Borel function $P$ of compact
support on $Z$. Write
\begin{equation}\label{sec:normal}
 \begin{gathered}
 F_P=e^{t/2}P,\qquad
 \mu P=\int_Z P\,d\kappa,\qquad \nu P=\int_Z RP\,d\kappa,\\
 P_y(x)=P(xy^{-1}),\qquad \check P(x^{-1})=R(x)P(x),\\
 (P\star Q)(x)=\int_Z R(y)P(yx)Q(y)\,d\kappa(y).
 \end{gathered}
\end{equation}
The kernel $K_w(P)$ on $T(w)$ imposes the vanishing conditions
$0\le u<P(t,k)$ in the slots, where $u$ denotes age.
The actual width is $w$, and the remaining width is $v=w-\mu P$.
For $v>0$ define
\begin{equation}\label{sec:energy}
 \begin{aligned}
 h_w(P)&=-\deg K_w(P),&
 E(P,v)&=h_{\mu P+v}(P)-v\nu P,\\
 E_0(P)&=\lim_{v\downarrow0}E(P,v),&
 H(P)&=\lim_{v\to\infty}E(P,v).
 \end{aligned}
\end{equation}
For the section operations use lower semicontinuous representatives.
Such a profile is regular if $h_w(P)<\infty$ at some $w>\mu P$.
\end{definition}

The limits are justified below. In particular $E_0$ is a right
limit at the interpolation threshold. Substitution of the threshold
itself would give the degree of the zero kernel. Normalization in
\eqref{sec:normal} gives
\[
 F_{P\star Q}(x)=\int_Z F_P(yx)F_Q(y)\,d\kappa(y),\qquad
 F_{\check P}(x^{-1})=F_P(x).
\]
In these formulas the relative position is $yx$ in the integrand.
Multiplication need not commute.

We recall three facts from \cite[\S11.1 and Theorem~11.4]{Joint}.
The strict subgraph defines a slot quotient by simple approximation.
For two profiles the distance of their slot kernels in a common box is
the $L^1$ distance of the profiles. Pullback by evaluation contracts
this distance, carries maxima to intersections and gives
\[
 |K_w(P)|=(w-\mu P)_+ .
\]
For now take a profile in one box whose slot kernel is rational.
Its inverse image under the integral evaluation has finite cost,
so a lower semicontinuous such profile is regular. The slot quotient
has degree
\begin{equation}\label{sec:slot}
 w\nu P+\xi(P),\qquad
 \xi(P)=\lim_{w\to\infty}\{h_w(P)-w\nu P\}.
\end{equation}
Indeed the width slope follows by subdivision. At large width the
loss of the evaluation onto this quotient is bounded by the loss
onto the full slot, which tends to zero by fullness. This also proves
independence of the enclosing box. On one box $\xi$ is lower
semicontinuous and submodular by the degree inequality for saturated
cuts \cite[(9.33)]{I}. For profiles supported on several bands we
use $\xi$ on the individual pieces. No additivity across bands
is implicit in \eqref{sec:slot}.

\subsection{Matching at a large prime}

Here are details of the passage from the group in
Section~\ref{sec:phases} to the hypotheses of
\cite[Chapter~10, equations (10.5)--(10.7)]{I}.
For $p\notin S$ put
\[
 L_p=\log p,\quad \delta_p=L_p/p,\quad
 \alpha_p=(L_p,k_p),\quad \tau_n=(-n,1),\quad
 \theta_n=\alpha_p\tau_n,\quad
 \beta=\sum_{p\notin S}\delta_p\,\Pr_p .
\]
The measure $\beta$ lives on the disjoint union of the evaluation
spaces. On a compact time window its image by $\theta_n$ converges
vaguely to $\kappa$. A germ is an ultrafilter along which
$n\to\infty$ and $\theta_n\to\theta$, ignoring sets whose sections
have $\beta$-measure tending to zero along that ultrafilter on $n$.
At scaled duration $b$ one takes the last interval of length
$b\delta_p$, divides lengths by $\delta_p$ and passes to the metric
ultralimit. A bar will denote this reduction.

A cut is visible if rational cuts approximate it in rank distance.
A sequence is cheap if it is approximable with errors tending to zero
by rational cuts whose degrees tend to zero. The separation estimate
of Section~\ref{sec:phases} gives both properties needed here.
In an interval $I$ and between a compact angular set and an open
neighbourhood, it gives a regular separator of height at most $b$,
equal to $b$ over the compact set, with
$\xi\ll e^{\inf I}b^2$ for these fixed separation data.
Shrinking the neighbourhoods of any point, first choose compact
cores of positive measure and then take $b$ small enough in each
neighbourhood. This gives profiles $B$ with support and height
shrinking to that point and
\[
 0<\mu B,\qquad h_w(B)\le w\nu B+o(\mu B).
\]
The inequality follows by evaluation onto the regular quotient
when $\mu B<w$. We call such a sequence a focus at width $w$.

For a lower semicontinuous $P$, a countable cover of its strict
subgraph by the strict subgraphs of these regular separators below
$P$ gives an increasing approximation by finite maxima. For general
profiles, approximate by simple functions on time bands and angular
cells, then by disjoint compact cores inside disjoint open sets in
each band. This proves visibility. For the shifted profile
$P_{\tau_n}$ construct the separators anew on the translated
intervals. At fixed accuracy their costs at fixed width are
$O(e^{-n})$. If $\mu P<w$, keep the approximating masses below $w$
and improve the accuracy sufficiently slowly. This proves cheapness.
For $\mu P\ge w$ the kernel is zero.

The kernel of the specialized conditions can be larger than the
specialization of $K_w(P)$. We need a uniform control because the
translate of a cell can depend on the evaluation. For clarity, let
the profiles range over a compact $L^1$ family with bounded height
and common bounded support. Include all bounded translates needed
below. On $|L_p-n|\le C$ and durations at most $D_0\delta_p$, the
excess of the first kernel over the second admits a common
measurable majorant $e_{n,p}$ with
\begin{equation}\label{sec:excess}
 \sum_{|L_p-n|\le C}\E_p e_{n,p}=o(1).
\end{equation}
The assertion holds also for the family shifted by $\tau_n$.

Indeed one can reduce masses above $w$ by proportional truncation
to $w$. This increases the actual kernel and the generic kernel
stays zero. For $w>0$ first leave a strict margin below $w$ in
each member of a finite net, at an arbitrarily small cost in
$L^1$. Then approximate by the regular separators on disjoint
compact cores used above, keeping the total mass below $w$.
This order of choices avoids using a scaling law for regularity.
At $w=0$ there is no source. For each member of the resulting
$\epsilon$-net evaluation is generically onto. On a local interval the
excess is the cokernel length, bounded by that on the longest
interval. The sum of its expectations over all primes is finite by
the degree loss inequality of \cite[Lemma~5.24]{I}. For each fixed
net the tail tends to zero. For the shifted net the bound over all
primes is $O_\epsilon(e^{-n})$ by the preceding separator construction.
Bound the maximum over the net by the sum. Both kernel maps are
Lipschitz with constant at most the duration, so passing from the
net to the family costs at most $2D_0\epsilon\delta_p$ per prime.
The sum of $\delta_p$ in the window is bounded. Letting the net
improve slowly proves \eqref{sec:excess}.

Let $B$ be a Borel cell on a short band with $l\le R\le L_1$ and
put $B'=B\theta^{-1}\tau_n$. For $a,c\ge0$ and
$0<\eta<a+c$, projection $\varpi$ from scaled duration
$L_1(a+c)$ onto the last $l\eta$ units gives, for $D=B,B'$,
\begin{equation}\label{sec:two}
 \varpi\left(\overline{K_w(a\one_B)}
        \cap\overline{K_w(c\one_{B'})}\right)
       \ \subseteq\ \overline{K_w((a+c-\eta)\one_D)} .
\end{equation}
To see this, first pair $B$ with $B\alpha_p^{-1}$ at the actual
evaluation. In a common thicker slot the two dual packets contain
in their sum a prefix on either side of depth
$(a+c-l\eta/\inf_B R)_+$ on the shorter interval.
This is the interpolation of two packets in \cite[Lemma~6.55,
source lines 34786--34792]{I}, applied to the full band before
restricting to the cell. It uses the full restriction family.
The rates in that comparison are the late frequencies times
$\delta_p$. With one depth zero it follows from restriction and
crossing alone.

Here is the passage to a cell on the primal side. Write $f,g$
for the two input maps on the common slot and $h$ for the
output, including projection to the last subinterval. On the
full slot the inclusion just used reads
$\ker f\cap\ker g\subseteq\ker h$. The transported cell
projections $e,e_f,e_g,e_h$ satisfy
\[
                 fe=e_f f,\qquad ge=e_g g,\qquad he=e_h h .
\]
If an arrow $u$ into this slot satisfies $e_f f u=e_g g u=0$,
then $eu$ factors through both full kernels. Hence $e_h h u=h e u=0$.
Taking $u$ through evaluation from $T(w)$ gives the desired
inclusion for the actual kernels. This argument requires a
projection on the slot only. The intersection is formed on the
long interval before projection. The specialization of each
input kernel is
already contained in its actual kernel. On the output use
\eqref{sec:excess} and
$\beta\{e_{n,p}/\delta_p>\epsilon\}\le
\epsilon^{-1}\sum_p\E_p e_{n,p}$ on the window. Finally
$B\alpha_p^{-1}=B\theta_n^{-1}\tau_n$ and translations are continuous
in $L^1$. This proves \eqref{sec:two} in the germ.

\subsection{Transposition on the group of rotations}

Recall the terminology of \cite[\S\S10.1--10.2]{I}. In a neutral
bundle a core family is a continuous family of visible cuts $A_z$
such that $A_{u\tau_n}$ is cheap for every fixed $u$ and
\[
 \operatorname{dist}\big(\overline{A_z},
       \overline{A_{z\theta^{-1}\tau_n}}\big)=o(b)
       \quad\text{as } b/R(z)\to0
\]
uniformly in $z$ and the germ at scaled duration $b$. A core cut is
its value at the identity, a code a rational core cut, and a clear
cut one of degree zero. On a tensor product we write each cut for
its cylinder, and $|X:Y|=|X|-|X\cap Y|$. For a cut $B$ put
\[
 \mathcal H(B,w)=\max_{X\subseteq B}\{\deg X+w|X|\}.
\]
This two-variable capacity is distinct from the total energy $H(P)$.
A section space $\Gamma_w(B)$ is the largest cut $Y$ in the product
of $T(w)$ with the coefficient bundle satisfying
$|Y:K_w(P_y)+B_y|=o(\mu P)$ uniformly in $y$ as both height and
support radius of $P$ at the identity tend to zero.

In particular $A_z=K_w(P_z)$ has the matching property of a
core family. More explicitly, at scaled duration $b>0$,
\[
 \frac{\operatorname{dist}\big(\overline{A_z},
       \overline{A_{z\theta^{-1}\tau_n}}\big)}{b}
 \le 2\int_Z\min\left(P(x),\frac{b}{R(z)R(x)}\right)d\kappa(x).
\]
For a simple profile use \eqref{sec:two} with one depth zero
on each disjoint cell $V$ of constancy. Passing to the other
side loses at most $b/\inf_{Vz}R$ in depth. When this exceeds
the height the output condition is empty. Project the single
input kernel onto its final interval and restore the lost
depths on the output side. The loss in length is bounded by
$b$ times the lost mass in each direction. Refining the time
partition gives the displayed integral, and $L^1$ approximation
gives the general case. Its right side is at most
$2bR(z)^{-1}\int_{\{P>0\}}R(x)^{-1}\,d\kappa(x)$, uniformly
in the germ. The addition of two positive depths used below
requires the full interpolation in \eqref{sec:two}.

\begin{proposition}[Transposition]\label{sec:transport}
For restriction families with the common data of
Proposition~\ref{ph:realization} in the arithmetic system of
\cite[\S10.1]{I}, the conclusions of \cite[Theorem~10.19]{I}
hold with $Z=\R\times K$. In particular sections of a core cut
are clear, of rank $\mathcal H(B,w)$. They commute with
intersections and cylinders. For lower semicontinuous profiles
one has, with $i,j$ specifying factors and actual widths,
\begin{equation}\label{sec:swap}
  D_{ij}(P):=\Gamma_i(K_j(P))=\Gamma_j(K_i(\check P)),\qquad
  \mathcal H(K_w(P),v)=\mathcal H(K_v(\check P),w).
\end{equation}
The cost $h_w(P)$ is independent of the chosen family. Translation
on either side multiplies it by the frequency of the translating
element, and $h_{cw}(cP)=c^2h_w(P)$ for $c>0$. The energy $E(P,v)$
is nonnegative, nondecreasing and concave in $v>0$.

For finitely many factors with $P_{ji}=\check P_{ij}$, the intersection
of the $D_{ij}(P_{ij})$ has volume bounded by
$\prod_i(w_i-\sum_{j\ne i}\mu P_{ji})_+$. Imposing a separate kernel
at a vertex subtracts the mass of its profile from that width.
The finite test, slope and comparison formulas
\cite[(10.11)--(10.12), (10.16)--(10.19)]{I} hold in the same
normalization.
\end{proposition}

\begin{proof}
The group in the statement of the cited theorem is a subgroup of
the unit quaternions. We give the changes in its proof, using its
arithmetic category, extended specialization, and tensor formula
for tilted slope laws throughout. In particular we do not infer
transposition from the law of the prime angles alone.

\emph{Local matching and tests.}
The generic assumptions preceding \cite[(10.7)]{I} were verified
above and \eqref{sec:two} is the local inclusion there. For the
arguments in \cite[\S\S10.3--10.6]{I}, compact time strips are
compact and every open neighbourhood has positive Haar measure.
A point of the support of a joint limiting law on such a strip,
including finitely many bounded real observations, gives a germ.
Each of its neighbourhoods has limiting lower mass bounded away
from zero along the chosen subnet. Finite intersections give the
ultrafilter property even after discarding sets of vanishing mass.
A change of arithmetic system by strong extension pulls the
rotations back by a probability preserving map.

Matching at low frequency uses $z\theta^{-1}\tau_n$.
The family based at $u$ is $z\mapsto A_{uz}$, so its low frequency
partner is $A_{uz\theta^{-1}\tau_n}$. In the original family, to
compare $A_z$ with $A_{u\tau_n}$ take $\theta=u^{-1}z$,
since $z\theta^{-1}=u$. These identities give the matching used
in the isometry and optimization arguments. Compactness of $K$
allows any sequence of angular parameters to be fixed in the
ultralimit. To impose a condition on $B\tau_n$ start with the
high cell $B\theta$ and apply \eqref{sec:two}. For $u\in B$
the substitution $\theta\mapsto u\theta$ preserves measure,
and $B\theta$ lies within $\operatorname{diam} B$ of $u\theta$.
The ratio of its frequencies is at most $\exp(\operatorname{diam} B)$.
These are the two estimates used to integrate the local increments
in \cite[(10.25)--(10.27)]{I}. For a focus at $z$ the local duration
function $R(z)P(z\theta^{-1})$ has integral $R(z)\mu P$.
Open superlevel sets admit inner approximation by finite unions
of balls with null boundaries, since at each centre there are at
most countably many radii with positive boundary mass. This
verifies the approximation in the comparison of slopes.

For \cite[\S\S10.7--10.9]{I} use
$\operatorname{dist}(y\theta,z)=\operatorname{dist}(y,z\theta^{-1})$.
In the finite tests the local penalties are separated in the
real coordinate. The support of a test near the identity can be
made arbitrarily small with positive mass. Splitting a fixed
mass $b$ over $N$ such tests reduces the corresponding sum of
squared masses to $b^2/N$, as required in (10.11).
The extremal cuts of the penalized capacity
\[
 \max_{X\subseteq B}
 \left(\deg X+w|X|-\sum_i b_i|X:B_i|\right)
\]
are then compared by the same rank inequalities. The construction
of the largest section and the addition of a vanishing profile
use \eqref{sec:two} with $\theta=1$ for coincident cells. This gives
(10.9)--(10.12), with the stated uniformity before taking the
limit in the test width.

\emph{Rectangles.}
The rectangles defining $D_{ij}(P)$ are sums $K_i(F_i)+K_j(F_j)$
with
\[
 R(x)F_i(x)+R(y)F_j(y)\le R(y)P(yx^{-1})
          \quad (F_i(x)F_j(y)>0).
\]
Common right translation preserves $yx^{-1}$. Interchanging the
two factors uses $R(x)\check P(xy^{-1})=R(y)P(yx^{-1})$.
For the degree comparison (10.17), write $Q\Subset P$ if the
closure of the strict subgraph of $Q$ in $Z\times[0,\infty)$
lies in the strict subgraph of $P$. Then there are a neighbourhood
$B$ of $1$ and $\epsilon>0$ such that
$P(ab)\ge Q(a)+\epsilon$ for $Q(a)>0,\ b\in B$.
On a strict rectangle for $Q$ with positive heights $t,s$ at
$u,v$, a thin test meeting $u\theta$ has $u\theta\in B$ and hence
\[
 P(v\theta)=P((vu^{-1})(u\theta))
    \ge Q(vu^{-1})+\epsilon>s+t/R(vu^{-1})+\epsilon .
\]
The margin in scaled duration is uniform since $R$ is bounded
above and away from zero on the compact support. Each subcell
$B_0\theta$ pairs with $B_0\tau_n$ in \eqref{sec:two}.
This is the local step in the comparison of degrees in
\cite[\S10.10, source lines 46638--46650]{I}.
The argument there with two extremal capacities and approximation
from below by compactly contained profiles now identifies the
intersection of the rectangles with the sections in either order.
This gives \eqref{sec:swap}.

\emph{Degrees and volumes.}
We spell out the scaling as it affects the order of multiplication.
For $a\in Z$, $b=R(a)$, set $P'(az)=P(z)/b$.
Then $\check P'=(\check P)_{a^{-1}}$ and transposition gives
\[
 \mathcal H(K_{w/b}(P'),v)
       = b^{-1}\mathcal H(K_w(P),v).
\]
Use the degree recovery formula
\[
 h_w(P)=\lim_{v\to\infty}
   \big\{v(w-\mu P)_+-\mathcal H(K_v(\check P),w)\big\}.
\]
It follows by maximizing first inside $K_w(P)$ and using upper
semicontinuity of degree as the rank deficit goes to zero.
Thus $h_{w/b}(P')=h_w(P)/b$. First take $a$ on the central real
axis, where the same translate is a right translate. This gives
quadratic scaling, then the formula for arbitrary left translates.
For $v>\nu P$ the function $\mathcal H(K_v(\check P),\cdot)$
vanishes at $\mu P$ by the slope bound \cite[(10.28)]{I}.
It is convex with Lipschitz constant $v-\nu P$. The recovery
formula now gives the assertions about $E$.

The remaining operations in \cite[\S10.11]{I} take sections of
intersections, integrate kernel costs against slope laws and move
all auxiliary vanishing conditions by the common central translate
$\tau_n$. Simultaneous right translation preserves the relative
coordinate. It permutes the defining rectangles and therefore
fixes their intersection $D_{ij}(P)$. The rank of its intersection
with the simultaneously translated auxiliary kernels is unchanged,
and the costs of those kernels are multiplied by $e^{-n}$
\cite[source lines 46604--46616 and 46762]{I}.
The comparison at a fixed focus
\cite[source lines 46798--46902]{I} adds a small cell in one flag
and translates the other profile to its centre. Removing their
common right translate reduces the local containment to the
rectangle inequality above. Reversing the flags uses
\eqref{sec:swap}. The optimizations and the limits in the real
mesh in that argument use the same capacities, so the fixed focus
and volume assertions (10.16)--(10.19) follow as well.
\end{proof}

The same finite-test comparison as in \cite[Corollary~10.20]{I}
transports the section spaces through a strong extension. In
particular, for a fixed regular profile the quantities in
\eqref{sec:energy} agree for any two of the families on that
extension.

We can now complete the equivalence of the two regularity tests
used in \cite[\S\S9.8, 10.2]{I}. If $E(P,v_0)$ is finite at one
$v_0>0$, monotonicity gives finiteness for $0<v\le v_0$.
For $v>v_0$, write $v_0$ as a strict convex combination of
$v_0/2$ and $v$ and apply concavity. Thus the kernel has finite
cost at all widths above its mass. Choose a width large enough
for evaluation onto the whole enclosing box to be generically
surjective. Rationality of a slot kernel can be checked on its
inverse image under this map \cite[source lines 45246--45248]{I}.
This proves the converse. The focus and approximation arguments
above used only profiles constructed with rational slot kernels.

Existence of the limit at infinity with finite value
for a profile on finitely many regular bands will also follow
from the degree bound below. The symmetry of the total energy
can be seen directly. For $w>\mu P$, $v>\nu P$, put
\[
 \mathcal D(w,v)=(w-\mu P)(v-\nu P)-\mathcal H(K_w(P),v).
\]
It is nondecreasing in $v$ by the Lipschitz bound and in $w$ by
\eqref{sec:swap}. Its limit in $v$ is $E(P,w-\mu P)$.
Taking the supremum in both orders gives $H(P)=H(\check P)$.
Also $H(cP)=c^2H(P)$, and translating $F_P$ in time leaves $H$
unchanged. In fact a translation by $s$ in normalized coordinates
translates the profile and multiplies its height by $e^{-s/2}$.

\subsection{One degree loss for all primes}

For profiles $P,Q$ write
\begin{equation}\label{sec:contacts}
 C_p(P,Q)=L_p\sum_{j\ge1}
    \int_Z R(x)P(x)\,\E_p Q(x\alpha_p^j)\,d\kappa(x),
 \qquad \mathcal R(P)=\sum_{p\notin S}C_p(P,P).
\end{equation}
Only finitely many shifts can occur for fixed supports. The choice
of the earlier frequency in this definition matters.

\begin{proposition}[Additional conditions]\label{sec:loss}
Let $P$ be regular and let $Q=\sum_i Q_i$ consist of regular pieces
on disjoint short bands. Suppose $PQ=0$ almost everywhere and
$w>\mu(P+Q)$. Put $D_P=\operatorname{diam}_t\supp P$ for $P\ne0$.
Then
\begin{equation}\label{sec:degree}
 \begin{aligned}
 h_w(P+Q)-h_w(P)-w\nu Q
   &\le \sum_i\xi(Q_i)-\mathcal R(Q)\\
   &\quad-\sum_{\substack{p\notin S\\ L_p>D_P}}
        \big(C_p(P,Q)+C_p(Q,P)\big).
 \end{aligned}
\end{equation}
For $P=0$ omit the last sum. For a single new band, at each prime
one can instead retain the mixed contacts with any one old band
of length less than $\log 2$ that is disjoint in time from the new
one and is a regular restriction of $P$.
\end{proposition}

\begin{proof}
Use the map from $K_w(P)$ to the direct sum of the new slot
quotients. Its kernel is $K_w(P+Q)$ and the rank difference is
$\mu Q$, so it is generically onto. Its degree loss is
\[
 \sum_i(w\nu Q_i+\xi(Q_i))+h_w(P)-h_w(P+Q).
\]
This one number bounds the sum over the primes of the expected
cokernel lengths on any choice of one local interval per prime,
by \cite[Lemma~5.24]{I} applied to the saturated source and targets.
We recall the argument of \cite[(9.41)--(9.43)]{I} in order to
specify where a selection of old conditions is permissible.

Fix $p$ and an evaluation. Round depths down and align the bands
modulo $L_p$. Pull the cells back to one strip by the powers of
$\alpha_p$ at this evaluation. Refine the partition there and
translate its parts back to their positions. Corresponding cells
in one row have equal measure $m_0$ by Haar invariance. In order
of increasing time let $a_i$ be the depths and
$\eta_i=L_p\inf_{I_i}R$ the rates, where $I_i$ is the time interval
of the cell. In the dual of a common thicker slot write $J_i(a,D)$
for the packet on a prefix of duration $D$ at depth $a$.
Its length is $m_0 aD$, with strict restrictions upon cutting.
For $i<j$ we have both inclusions
\[
 J_i(a,D)\subset J_j(a+D/\eta_i,D),\qquad
 J_j(a,D)\subset J_i(a+D/\eta_i,D).
\]
Indeed crossing acts by the same right rotations in all cells
of the row. Projection of the crossing inclusions to these cells
is legitimate on every subinterval by Section~\ref{sec:phases}.
These are the hypotheses of the planar area inequality
\cite[(9.43), source lines 45601--45677]{I}, also verified for
the present group in \cite[\S12.1]{Joint}. Consequently, for
$D\ge\sum_i\eta_i a_i$,
\begin{equation}\label{sec:area}
 \sum_i |J_i(a_i,D)|-\left|\sum_i J_i(a_i,D)\right|
          \ \ge\ m_0\sum_{i<j}\eta_i a_i a_j .
\end{equation}

First use all new conditions and, when $L_p>D_P$, also the old
ones. Each row has at most one old cell. Its packet maps to zero
in the dual of the specialization of $K_w(P)$. The image of the
new packets there has length at most the length of the sum of all
packets less the length of this old packet. Thus the left side of
\eqref{sec:area} is charged entirely to the new map. The kernels
from distinct rows add in direct sum because their source summands
in the dual new target are disjoint. Alternatively, when $Q$ is
one band and only one old band is retained at this prime, the same
proof applies to these two bands at any $p$. The omitted old
conditions still vanish on the original source.

For each fixed $p$ a single duration suffices for all subdivisions
and evaluations since the depths, frequencies and number of cells
in a row are bounded. Let the mesh and the depth error go to zero.
The sum on the right counts every retained pair with the earlier
weight $L_p R(x)$ exactly once. The limiting expression is measurable
in $k_p$, so its expectation bounds the expected cokernel from below
without a measurable choice of partitions. The global degree bound
now gives \eqref{sec:degree} and the variant.
\end{proof}

In particular $P=0$ in \eqref{sec:degree} bounds $H(Q)$ by
$\mu Q\,\nu Q+\sum_i\xi(Q_i)-\mathcal R(Q)$. In a single
short band we have $H(Q)=\xi(Q)+\mu Q\,\nu Q$ by
\eqref{sec:slot}. At fixed width the degree inequality is unchanged
if one translates all profiles on the right by $(0,k)$ and then
averages over $k$. This procedure conjugates each $k_p^j$ inside
the contact integral. The unaveraged contacts need not be invariant.

\subsection{Uniform cost on short intervals}

Here is the regularity assertion needed for both smooth functions
and sums of rectangular waves. Fix $0<h_*<\ell/10$, with
$\ell e^\ell<1$. For a bounded nonnegative lower semicontinuous function
$B$ supported on a short band write
\[
 \mathcal A(B)=\xi(\sqrt B)+\int_Z RB\,d\kappa .
\]
We allow infinite values.

\begin{lemma}\label{sec:cost}
Let $W$ be a fixed finite dimensional real space of continuous
matrix coefficients on $K$ containing the constants. Enlarge $W$
to be stable under translations and inversion.
For a uniform mesh of open intervals $I$ of length $h_*$ the
following profiles are regular and satisfy the indicated estimates.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $F_P$ is smooth in time with compact support, takes
values in $W$ and satisfies
\[
 m(t)=\int_K F_P(t,k)\,dk\ge0,\qquad
 \|F_P(t,\cdot)-m(t)\|_\infty\le m(t)/2 .
\]
Then
\[
 \sum_I\mathcal A(\one_I P^2)
        \ll_{W,h_*}\|F_P\|_{H^1(\R;L^2(K))}^2 .
\]
\item If
$F_P=\sum_j L_j^{-1}\one_{I_j}(b_j+u_j)$, with
$|I_j|=L_j\ge1$, $u_j\in W$ and
$\|u_j\|_\infty\le b_j/2$, then
\[
 \sum_I\mathcal A(\one_I P^2)
      \ll_{W,h_*}\left(\sum_j b_j/\sqrt{L_j}\right)^2 .
\]
The intervals $I_j$ are allowed to overlap.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof of \cite[(11.5)--(11.6)]{I} uses polynomials in four
coordinates. We give the finite dimensional replacement and the
extra estimate required at zeros of $m$. By
Proposition~\ref{sec:transport}, $\xi(P)\ge-\mu P\,\nu P$.
On a band of length $\ell$, Cauchy--Schwarz gives
$\mu P\,\nu P\le\ell e^\ell\int RP^2$. Thus $\mathcal A$ is
nonnegative. It is homogeneous of degree one, lower semicontinuous
and submodular. For $B,C$ supported on a common short band,
sort the $2N$ functions
$B/j,C/j$, $1\le j\le N$, by pointwise maxima and minima.
Each comparison can only decrease the total cost. For $k\le N$
the $k$th largest function $D_k$ does not depend on $N$ and
\[
 (B+C)/(k+1)\le D_k\le(B+C)/k,\qquad
 \sum_{k=1}^N \mathcal A(D_k)
       \le \big(\mathcal A(B)+\mathcal A(C)\big)\sum_{k=1}^N k^{-1}.
\]
The pointwise bounds follow by counting entries above a threshold.
Since $kD_k\to B+C$ in $L^1$, lower semicontinuity and division by
the harmonic sum give subadditivity.

For $G$ in any fixed finite dimensional left invariant space on $K$
with $0<c\le G\le C$, we claim
\begin{equation}\label{sec:smallbox}
   \mathcal A(\one_J R^{-1}G)\ll_{c,C,W,h_*}1
           \quad (|J|\le h_*) .
\end{equation}
Here $W$ in the implicit constant denotes the chosen space for $G$.
Choose the square $B$ of a nonzero regular focus near the identity
with $|t|<h_*$ and set $M=\int RB$. The operator
\[
 Tf(k)=M^{-1}\int_Z R(a)B(a)f(k_a^{-1}k)\,d\kappa(a),
      \qquad a=(t_a,k_a),
\]
preserves the space. Since the space is finite dimensional the
translations tend to the identity in operator norm. We can therefore
arrange $\|T^{-1}-1\|<c/(2C)$ for the supremum norm. With this
fixed $B$, $f=M^{-1}T^{-1}G$ is positive and uniformly bounded.
Translate $J$ into $[0,h_*]$. The factor $R^{-1}$ cancels the
translation of the cost. For $x=(t,k)$ in this strip,
\[
 R(x)^{-1}G(k)=
 \int_{|t_y|\le2h_*} B(xy^{-1})R(y)^{-1} f(k_y)\,d\kappa(y).
\]
Indeed $a=xy^{-1}$ gives $y=a^{-1}x$ and eliminates the restriction
on the integral wherever $B(a)>0$. On the whole group the right
side is lower semicontinuous by Fatou's lemma, with support in
$|t|\le3h_*$. Approximate it in $L^1$ by finite positive sums
of translates of $B$ with bounded total weight. The cost is
bounded by subadditivity, translation and lower semicontinuity.
Take the minimum with a sufficiently large multiple of $\one_J$.
The latter indicator is the minimum of two translates of an
interval indicator of length $h_*$. The full slot bound
\cite[(6.2)]{I}, submodularity and nonnegativity give a uniform
bound for both minima. This proves \eqref{sec:smallbox}.

For (i) the set of mean-one $G\in W$ with
$\|G-1\|_\infty\le1/2$ is a compact subset of the open cone of
strictly positive functions in the mean-one affine space.
Cover it by finitely many small boxes contained in this cone and
triangulate the convex hull of the vertices. The continuous
piecewise affine barycentric functions $\lambda_a$, associated to
its vertices $G_a$, give
\[
 F_P(t,k)=\sum_a c_a(t)G_a(k),\qquad
 c_a(t)=m(t)\lambda_a(F_P(t,\cdot)/m(t)).
\]
Set $c_a=0$ at $m=0$. The functions of $F_P$ so defined are
Lipschitz on the cone. Indeed, for $u\ge v>0$,
\[
 v\|G-G'\|_\infty\le\|uG-vG'\|_\infty+\tfrac32|u-v|,
 \qquad |u-v|\le\|uG-vG'\|_\infty .
\]
Each nonnegative coefficient on $I$ is an $L^1$ limit of positive
sums of interval indicators with total weight at most its supremum
plus its variation. Indeed approximate by step functions and start
a new interval only for the initial height and positive increments,
ending the required portions at each negative increment.
The sum of the weights over $a$ is bounded by
\[
 C_W\left(\sup_I\|F_P(t,\cdot)\|_\infty+
          \int_I\|\partial_t F_P(t,\cdot)\|_\infty\,dt\right).
\]
Square the approximations. For each pair the intersection of
intervals is an interval and $G_aG_b$ is uniformly positive in a
fixed finite dimensional space. Apply \eqref{sec:smallbox} to the
products, then lower semicontinuity. This bounds the cost on $I$
by a constant times the square of the last display. The Sobolev
inequality on each fixed length interval and equivalence of norms
on $W$ give (i) after summation.

For (ii) expand $P^2$ on $I$, omitting zero $b_j$.
The factors $(1+u_i/b_i)(1+u_j/b_j)$ have values in $[1/4,9/4]$
and lie in a fixed finite dimensional space. Thus the cost on $I$
is bounded by a constant times
$(\sum_{j:I_j\cap I\ne\varnothing} b_j/L_j)^2$.
Each $I_j$ meets $O_{h_*}(L_j)$ mesh intervals. Taking the
$\ell^2$ norm in $I$ and using the triangle inequality proves (ii).
In both cases regularity follows from the finite costs on each
piece and \eqref{sec:degree} with empty old profile.
\end{proof}

\section{Prime powers as a measure on the boundary}\label{sec:boundary}

We extract a measure from the one-sided inequality used in the proof
of \cite[Theorem~12.1]{Joint}. Its singular part is positive even
for an individual constituent whose Euler traces are defined by
averaging. This is useful because a bound for the sum of the
singular parts will then control each of them.

\subsection{The nontrivial representations}

Our Fourier transform is
$\widehat b(\gamma)=\int_{\R}b(t)e^{-i\gamma t}\,dt$.
For a nontrivial irreducible unitary representation $\pi$ of $K$ set
\begin{equation}\label{bd:prime}
 \begin{gathered}
 l=j\log p,\qquad
 c_{\pi,l}=(\log p)p^{-j/2}\E_p\Tr\pi(k_p^j)
       \qquad(p\notin S,\ j\ge1),\\
 M_\pi=\sum_l(c_{\pi,l}\delta_l+\overline{c_{\pi,l}}\delta_{-l}).
 \end{gathered}
\end{equation}
At first $M_\pi$ acts on compactly supported tests only.
The measure on the time axis can have exponentially growing
variation. All claims about its Fourier transform below refer to
its extension as a distribution.

\begin{proposition}\label{bd:exist}
The distribution $M_\pi$ has a unique tempered extension and
$Z_\pi=-\widehat M_\pi/(2\pi)$ is a real signed Radon measure. It
satisfies
\begin{equation}\label{bd:measure}
 \begin{gathered}
 dZ_\pi=d\Sigma_\pi+g_\pi(\gamma)\,d\gamma,\qquad
 \Sigma_\pi\perp d\gamma,\quad \Sigma_\pi\ge0,\\
 g_\pi(\gamma)\ge-C_\pi\log(2+|\gamma|)\quad\text{a.e.},\qquad
 |Z_\pi|([T-1,T+1])\ll_\pi\log(2+|T|).
 \end{gathered}
\end{equation}
The measure of $\bar\pi$ is the reflection of that of $\pi$.
These rules extend additively to finite direct sums.
\end{proposition}

\begin{proof}
For $X\ge1$ use the real trigonometric sum
\[
 T_X(\gamma)=2\Re\sum_{0<l<X}(1-l/X)c_{\pi,l}e^{-il\gamma}.
\]
The modulation estimate in \cite[\S12.3, (12.6)]{Joint}
gives
\begin{equation}\label{bd:mod}
 T_X(\gamma)\le C_\pi\log(2+|\gamma|).
\end{equation}
Here the representation in that estimate is the representation of
the actual compact group $K$, with the prime power taken at a
single evaluation. For precision, we give the argument from the
degree inequality. Take $W$ to contain the real and imaginary
parts of the entries of $\pi$. Write $u$ for any such entry, so
$|u|\le1$. For a time interval $J$ of length $\delta\le h_*$ and
a fixed strictly positive angular function $G$ in a fixed finite
coefficient space, the estimate \eqref{sec:smallbox} improves to
\[
 \mathcal A(\one_J R^{-1}G)\ll_G\delta\log(2/\delta).
\]
To see this, juxtapose $N=\lfloor h_*/\delta\rfloor$ equal intervals
$J_i$ with union up to endpoints $B$. Put
$P=\one_B R^{-1/2}\sqrt G$ and $Q=C e^{-\inf B/2}\one_B\ge P$.
Submodularity, filling in the pieces up to $Q$ one at a time, gives
\[
 \sum_i\xi(\one_{J_i}P)-\xi(P)
    \le\sum_i\xi(\one_{J_i}Q)-\xi(Q).
\]
Indeed taking the join with $\one_{J_i}Q$ fills the $i$th piece,
and the meet is its original restriction. The summands on the
left are equal by translation and scaling. Use
\eqref{sec:smallbox} for $P$, $\xi(Q)\ge-\mu Q\,\nu Q$ and
\cite[(6.2)]{I} for the constant pieces of $Q$. Dividing by $N$
proves the improvement.

Let $f$ be a real or imaginary part of an entry of
$e^{-i\gamma t}\pi(k)$. Test \eqref{sec:degree} with empty old
profile and normalized new profile
$\one_{(0,X)}(8+f)$. On cells of length at most
$\delta=h_* /(1+|\gamma|)$ the sum of the slot constants is
$O_\pi(X\log(2+|\gamma|))$. In fact write
$f=c(t)u(k)+d(t)v(k)$ with $c,d$ signed sines or cosines and
$u,v$ the respective real and imaginary parts. Then $8+f$ is the
nonnegative combination of $1,1\pm u/4,1\pm v/4$ with coefficients
$8-4(|c|+|d|),4c_\pm,4d_\pm$. Each coefficient has bounded variation
and bounded supremum on a cell, uniformly in $\gamma$. As in
Lemma~\ref{sec:cost}, decompose into interval indicators, square,
and use the improved estimate on the finitely many angular products.
There are $O(X/\delta)$ cells and the last can be shorter.

Since $E$ is nonnegative, the forward contact less the mass times
the moment is bounded above by this cost. The terms linear in $f$
integrate to zero. The constant term is $O_S(X)$ by the scalar
rectangle bound \cite[(11.8)]{I}, since deleting a prime costs at
most $O_p(X)$. Sum over the two parts of each entry and all entries.
The angular contraction at lag $l$ is
\[
 \Re\Tr\big((e^{-i\gamma t}\pi(k))^*
       e^{-i\gamma(t+l)}\pi(kk_p^j)\big)
       =\Re\big(e^{-il\gamma}\Tr\pi(k_p^j)\big).
\]
The time integral gives $X-l$. This proves \eqref{bd:mod}.

Choose a nonnegative Schwartz function $b\ge1$ on $[-1,1]$
with $\supp\widehat b\subset(-\log2,\log2)$, for instance by
squaring the modulus of the inverse transform of a sufficiently
narrow smooth bump and rescaling. The integral of $T_X$ against
$b(\cdot-T)$ vanishes. Thus its positive and negative parts have
equal integrals with this weight, and \eqref{bd:mod} bounds both
by $O_\pi(\log(2+|T|))$. The measures
$-T_X(\gamma)d\gamma/(2\pi)$ are therefore bounded in variation
on compacta, with a common logarithmic bound on unit intervals.
Any vaguely convergent subsequence also converges on Schwartz
tests, by summing their tails. If $Z$ is its limit, Fourier
inversion gives for $f\in C_c^\infty(\R)$
\[
 -\int\widehat f(-\gamma)\,dZ(\gamma)
     =\lim_{X\to\infty}\sum_{l<X}(1-l/X)
          \big(c_{\pi,l}f(l)+\overline{c_{\pi,l}}f(-l)\big)
     =M_\pi(f).
\]
This determines the extension uniquely, hence also the vague
limit. Passing \eqref{bd:mod} to the limit on nonnegative tests
gives the lower bound as measures. Lebesgue decomposition yields
\eqref{bd:measure}. Reflection follows by conjugating the traces.
\end{proof}

\subsection{The scalar term}

For the trivial representation set
\[
 M_{\one}=\sum_{\substack{p\notin S\\ j\ge1}}(\log p)p^{-j/2}
        (\delta_{j\log p}+\delta_{-j\log p})-2\cosh(t/2)\,dt.
\]
Use the scalar zero theorem \cite[Theorem~1.1, $K=\Q$]{RH}.
With $\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$ the scalar explicit
formula gives
\begin{equation}\label{bd:scalar}
 \begin{aligned}
 Z_{\one}&=-\widehat M_{\one}/(2\pi)
       =\sum_{\zeta(1/2+i\gamma)=0}\delta_\gamma
                +g_{\one}(t)\,dt,\\
 g_{\one}(t)&=-\frac1\pi\Re\frac{\Gamma_{\R}'}{\Gamma_{\R}}
                         (1/2+it)
       +\frac1\pi\sum_{p\in S}\sum_{j\ge1}
         (\log p)p^{-j/2}\cos(jt\log p).
 \end{aligned}
\end{equation}
Zeros are counted with multiplicity. In the notation of
\cite[\S11.3, (11.7)]{I}, $M_{\one}$ before deletion is $-2K_0$.
The two scalar poles give the hyperbolic cosine. Equivalently,
apply the logarithmic derivative of $\Gamma_{\R}(s)\zeta(s)$
to a smooth compactly supported time test by Fourier inversion on
a line $\Re s>1$, shift the line to $\Re s<0$ and use reflection.
The residues of the zeros give the counting measure, those of
the poles at $0,1$ give the two exponentials, and the two reflected
gamma integrals combine into the real part displayed above.
The finite deletion series converges uniformly on closed substrips
$|\Im t|<1/2$. Stirling's formula and the usual unit interval
zero count give \eqref{bd:measure} for this term too. The alternating
series for $(1-2^{1-s})\zeta(s)$ is strictly positive at $s=1/2$.
Thus there is no scalar atom at zero, and on a neighbourhood of
zero the scalar measure has bounded density.

\subsection{The transform and the matrix pairing}

For the representation $V$ in \eqref{loc:euler} set
$Z_V=\sum_{\pi\in\mathcal I}n_\pi Z_\pi$ and similarly for
$M_V,\Sigma_V,g_V$. In particular $Z_V$ is even.
Choose $\chi\in C^\infty(\R)$ equal to zero on $(-\infty,0]$
and to one on $[\log2,\infty)$. Put
$\Psi(u)=\int\chi'(t)e^{-ut}\,dt$.
Then $\Psi(0)=1$ and $\Psi$ decreases faster than every inverse
power of $|\Im u|$ on vertical strips of bounded real part.

\begin{proposition}\label{bd:cauchy}
The Euler product of $E/F$ extends to a holomorphic function without
zeros on $\Re s>1$. For $\Re z>0$,
\begin{equation}\label{bd:transform}
 \begin{aligned}
 \frac{(L^S)'(E/F,1+z)}{L^S(E/F,1+z)}
   &= \int_\R\frac{\Psi(z-i\gamma)}{z-i\gamma}\,dZ_V(\gamma),\\
 A:= Z_V(\{0\})
   &=\lim_{x\downarrow0}x\frac{(L^S)'(E/F,1+x)}{L^S(E/F,1+x)} .
 \end{aligned}
\end{equation}
The same limit holds for $L(E/F,s)$. It is independent of the
auxiliary choices in the construction of the phase.
\end{proposition}

\begin{proof}
The function $b_z(t)=\chi(t)e^{-zt}$ is Schwartz for $\Re z>0$.
Integration by parts gives
$\widehat b_z(-\gamma)=\Psi(z-i\gamma)/(z-i\gamma)$.
In the region $\Re z>1/2$ of absolute convergence, the logarithm
of the determinant expansion in \eqref{loc:euler} gives
\[
 -\frac{(L^S)'(E/F,1+z)}{L^S(E/F,1+z)}
   =\sum_{p\notin S,\,j\ge1}(\log p)\,p^{-j(1/2+z)}a(p^j)
   =M_V(b_z).
\]
The sign follows by differentiating $p^{-js}$. By the definition
of $Z_V$, the last quantity is
$-\int\widehat b_z(-\gamma)dZ_V(\gamma)$. This integral converges
locally uniformly for $\Re z>0$ by \eqref{bd:measure}. Integrate
its negative on this simply connected half-plane, fixing the
constant from the Euler product, and exponentiate. This agrees
with the extension in \cite[Theorem~12.1]{Joint}.
For $z=x>0$ use $|x/(x-i\gamma)|\le1$ on bounded intervals and
the rapid decay on their complement. Dominated convergence leaves
exactly the mass at zero.

For an omitted place the inverse Euler factor is nonzero on
$\Re s\ge1$. At a good place its reciprocal roots have modulus
$\sqrt{q_v}$, and at a bad place the inverse factor is $1$ or
$1\pm q_v^{-s}$. Hence a finite change has a logarithmic derivative
regular at the centre. Any two choices of the auxiliary field,
local evaluations or deleted primes recover the same full function
in the initial half-plane, hence the same limit.
\end{proof}

We also need the quadratic form for profiles with noncentral
angular coefficients. Define
\[
 Q_{\pi,\gamma}(P)=
      \int_Z F_P(t,k)e^{-i\gamma t}\pi(k)\,dt\,dk,\qquad
 \mathcal B_{\rm av}(P)=
    (\mu P)(\nu P)-\int_K\mathcal R(P_{(0,y)})\,dy .
\]
For real $F_P$ in a finite sum of matrix coefficient spaces, compactly
supported and of bounded variation in time, we have
\begin{equation}\label{bd:pair}
 \mathcal B_{\rm av}(P)=\frac12
       \sum_{\pi\in\widehat K}\int_\R
               \|Q_{\pi,\gamma}(P)\|_{\rm HS}^2\,dZ_\pi(\gamma).
\end{equation}
Only finitely many summands occur. To check the formula, put
$B_\pi(t)=\int_K F_P(t,k)\pi(k)^*\,dk$ and expand
$F_P(t,k)=\sum_\pi d_\pi\Tr(B_\pi(t)\pi(k))$.
A right displacement by $k_p^j$ acts on $B_\pi$ by left
multiplication by $\pi(k_p^j)$. Upon simultaneously translating
both profiles and averaging, this matrix is replaced by
$\E_p\Tr\pi(k_p^j)\,\id/d_\pi$ by Schur's lemma.
The remaining factor $d_\pi$ from orthogonality cancels the
denominator. Thus the forward term for this constituent and lag
$l$ is
\[
 c_{\pi,l}\,C_\pi(l),\qquad
 C_\pi(u)=\int_\R\Tr\big(B_\pi(t)^*B_\pi(t+u)\big)\,dt .
\]
Since $C_\pi(-u)=\overline{C_\pi(u)}$, taking the real part
amounts to adding the reflected term and dividing by two.
For the trivial constituent, integration of $C_{\one}$ against
$\cosh(u/2)\,du$ gives $\mu P\,\nu P$. Finally $\widehat B_\pi(-\gamma)=Q_{\pi,\gamma}(P)^*$ because
$F_P$ is real. Hence
$\widehat C_\pi(-\gamma)=\|\widehat B_\pi(-\gamma)\|_{\rm HS}^2
=\|Q_{\pi,\gamma}(P)\|_{\rm HS}^2$.
These identities prove \eqref{bd:pair} first for smooth time tests.
Time mollification with a positive smooth kernel preserves bounded
variation. The transforms of the correlations are bounded by a
common multiple of $(1+|\gamma|)^{-2}$ and the correlations converge
uniformly. Use \eqref{bd:measure} and the finite number of relevant
lags to pass to the limit.

\section{Energy bounds for convolution}\label{sec:convolution}

We work in the arithmetic system of Section~\ref{sec:sections}.  The
inputs are the kernel and section rules of Proposition~\ref{sec:transport},
the local comparison \cite[(10.7)]{I}, and the bounds in
Lemma~\ref{sec:cost}.  All the restriction factors in a product use this
same system.  Rank, degree and local length are divided by the product
of the multipliers of those factors.  Slopes and durations keep their
original units.  Throughout this section the kernel formulas of
\cite[Chapter~10]{I} are used in the generality of
Proposition~\ref{sec:transport}.

Put \(Z=\R\times K\), \(R(t,k)=e^t\), and use the product of Lebesgue
measure and Haar probability on \(Z\).  As in Definition~\ref{sec:profiles}, write
\(P_z(x)=P(xz^{-1})\) and \(\check P(x^{-1})=R(x)P(x)\).
In the notation of \eqref{sec:normal} the convolution satisfies
\begin{equation}\label{cv:star}
 C(x)=(P\star Q)(x)=\int_Z R(y)P(yx)Q(y)\,dy,\qquad
 F_C(x)=\int_Z F_P(yx)F_Q(y)\,dy.
\end{equation}
We use the abbreviations
\[
 m=\mu P,\quad p=\nu P,\quad M=\mu Q,\quad q=\nu Q,\qquad
 \mu C=mq,\quad \nu C=Mp.
\]
Here \(p\) denotes a moment of \(P\).  We use a different letter for
a rational prime in the local calculation.

\begin{proposition}\label{cv:bounds}
Suppose \(F_P,F_Q,F_{P_i}\) are smooth with compact support in time
and take values in a finite dimensional real space of matrix
coefficients on \(K\) containing constants and stable under both
translations and inversion.
For each such function \(f\), suppose its angular average \(\bar f\)
is nonnegative and \(|f-\bar f|\le\bar f/2\).
For finitely many \(c_i\ge0\) of sum one and \(v>0\) we have
\begin{equation}\label{cv:ineq}
 \begin{aligned}
 E_0\Big(\sum_i c_iP_i\Big)&\le\sum_i c_iE_0(P_i),\\
 E_0(P\star Q)&\le E_0(P)H(Q),\\
 H(P\star Q)&\le M(q+v)E_0(\check P)
                   +H(P)\big[H(Q)-E(\check Q,v)\big].
 \end{aligned}
\end{equation}
\end{proposition}

The class in the proposition is closed under reversal, nonnegative
linear combinations and \eqref{cv:star}.  For the last assertion,
average the second expression in \eqref{cv:star} over the angular
coordinate of \(x\), and use \(F_Q\ge0\).  All the energies in
\eqref{cv:ineq} are finite by Lemma~\ref{sec:cost} and
Proposition~\ref{sec:loss}, applied at a common actual width to the
finitely many short bands and then with that width tending to infinity.
The zero profile has energy zero.  In the proofs involving \(C\)
we take \(P,Q\ne0\).

For the second inequality we vary one edge of a triangle, keeping
the actual widths fixed during the variation.  For the last inequality
we project a section on a product of many copies of a single quotient.
Local vanishing gives an upper bound for the degree of the projection.
The slopes of the source give a lower bound.  We compare these two
bounds before rescaling \(P\) and \(Q\).

\subsection{Widths and projection onto one layer}\label{cv:widths}

Denote normalized rank by \(|\cdot|\), and write \(|A:B|\) for
\(|A|-|A\cap B|\).  A cut is a subobject of a generic fibre.
For a rational cut we use its saturated representative when taking
degrees, unless an actual integral image is specified.  A clear cut
in a neutral bundle has degree zero.  We use cylinders implicitly
when cuts on different factors occur in the same expression.
Write
\[
 \begin{aligned}
 \mathcal H(B,u)&=\sup_{L\subseteq B}\{\deg L+u|L|\}
       =\int(\theta+u)_+\,d\sigma_B(\theta),\\
 \mathcal N(B,u)&=\int(-\theta-u)_+\,d\sigma_B(\theta)
       =\mathcal H(B,u)-\deg B-u|B|
 \end{aligned}
\]
for the two slope integrals of a bundle \(B\).
The measure \(\sigma_B\) has mass \(|B|\) and first moment \(\deg B\).
We use the slope convolution rule, the product grid for saturated
flags and the degree rule for integral maps
\cite[\S\S 5.1--5.3 and (10.40)]{I}.
In particular the capacity of a source cut is bounded by the sum of
the capacities of its kernel and any saturated target containing its
image.  This follows by mapping a maximizing subcut and saturating
its image.  The strict and weak slope prefixes \(B_{>a}, B_{\ge a}\)
are the least and greatest maximizers at \(-a\).

For the edge \(D\) directed from the first vertex to the second, let
\(\mathcal V(D,x,y)\) be its volume at \emph{effective} widths \(x,y\).
The actual widths are \(x+\nu D,y+\mu D\).  Set the volume equal to
zero if either effective width is nonpositive.  For \(x\ge0\) put
\(\ell_D(x,y)=xy-\mathcal V(D,x,y)\), using this signed expression
also for \(y<0\).  By \cite[(10.13)--(10.19), (10.44)--(10.45)]{I},
for \(y>0\) and regular \(D\) we have
\begin{equation}\label{cv:loss}
 \begin{aligned}
 \mathcal V(D,x,y)
   &=\mathcal H(K_{y+\mu D}(D),x+\nu D)
     =\int(x-z)_+\,d\eta_{D,y}(z),\\
 \ell_D(x,y)&=\int\min(x,z)\,d\eta_{D,y}(z),\\
 \ell_D(\infty,y)&=E(D,y),\qquad
 \ell_D(x,\infty)=E(\check D,x)\quad(x>0).
 \end{aligned}
\end{equation}
Here \(\eta_{D,y}\) is the image of the kernel's slope measure by
\(z=-\theta-\nu D\).  It is supported on \([0,\infty)\) since the
capacity at \(\nu D\) is zero.  Its mass is \(y\).  Reversal exchanges
the widths.  Thus \(\ell_D\) is nondecreasing and separately concave
on the positive quadrant, \(H(\check D)=H(D)\), and
\(y\mapsto\ell_D(x,y)\) is \(x\)-Lipschitz on \(\R\).
Scaling the widths and the thickness together gives
\begin{equation}\label{cv:hom}
 \mathcal V(aD,ax,ay)=a^2\mathcal V(D,x,y),\qquad
 E(aD,ay)=a^2 E(D,y)\quad(a>0).
\end{equation}
Indeed, scaling the actual width of one vertex by \(a\) translates
its outgoing profile by \((\log a,1)\) and multiplies the volume
by \(a\), by the last equality in \cite[(10.19)]{I}.  In the
opposite orientation this change replaces \(D(t,k)\) by
\(aD(t+\log a,k)\).  Applying the rule at both ends proves
\eqref{cv:hom}.

Write \(D_{ij}(D)\) for a diagonal cut and \(K_i,\Gamma_i\)
for kernels and sections at the indicated actual width.
Compact containment \(B\Subset D\) means that the closure of the
strict hypograph \(0\le r<B(z)\) lies in \(0\le r<D(z)\).
Continuous profiles admit increasing regular inner approximations
by applying \cite[Theorem~10.19(iii)]{I} to \((D-\epsilon)_+\)
and taking finite maxima.  For a lower semicontinuous profile use
continuous inner approximations first.

Two ordered regular profiles can be joined by a finite increasing
chain of regular profiles whose increments have arbitrarily small
supremum and support diameter.  Cover the support of the larger
profile by open sets where translates of regular focus profiles of
small diameter, suitably scaled, exceed its supremum.  Take a finite
subcover.  Raise each profile from zero in small steps, taking the
maximum with the current member and the minimum with the prescribed
endpoint.  The endpoints at each step are regular.  The increments
need only be Borel.  This is the subdivision used in
\cite[\S 11.2, line 47109]{I}.

\begin{lemma}\label{cv:layer}
Take three vertices \(i,j,z\) of fixed positive actual widths, with
profiles \(D:i\to j\), \(P_i:i\to z\), \(P_j:j\to z\).
Increase \(P_i\) to \(P_i+h\), where \(h\ge0\) and both endpoints
are regular.  Let \(B\ge0\) satisfy
\begin{equation}\label{cv:rect}
 R(a)B(a)+R(v)h(v)\le R(v)P_j(va^{-1})
           \qquad\text{if } B(a)h(v)>0.
\end{equation}
Assume \(D+B\) is regular.  Remove \(z\), replace \(D\) by \(D+B\)
and add \(\theta\) to the actual width at \(i\), obtaining volume
\(V_*(\theta)\).  Then
\[
 V_{\rm old}-V_{\rm new}\le\int V_*(\theta)\,d\sigma(\theta),
 \qquad
 \sigma=\sigma_{K_z(P_i)/K_z(P_i+h)}.
\]
\end{lemma}

\begin{proof}
This is the ordinary case of \cite[(8.24)]{II}.
Integrate at \(i\) by \cite[(10.19)]{I}.  The opposite cut is
\((K_j(D)\otimes K_z(P_i))\cap D_{jz}(P_j)\).
Project its second factor onto the layer in the statement.  The
kernel is the new opposite cut.  By the increment rule following
\cite[(10.14)]{I}, \eqref{cv:rect} places the image in \(K_j(D+B)\)
tensored with the layer.  The capacity bound for an integral map and
slope convolution give the assertion.  The integrand is bounded by
\((w_i+\theta)_+ w_j\) at actual widths \(w_i,w_j\), so a finite
first absolute moment suffices.
\end{proof}

\subsection{Convexity at a fixed positive width}\label{cv:convex}

We justify the specialization of \cite[(8.27)]{II} to the compact
group used here.  For profiles \(D,B\) in the proposition and
\(k,t>0\) it gives
\begin{equation}\label{cv:compare}
 \frac{E(D+B,k+t)}{k+t}
      \le \frac{E(D,k)}{k}+\frac{E(B,t)}{t}.
\end{equation}
The comparison allows \(D\) and \(B\) to overlap.

Take two edges \(D:X\to Y,\ B:X\to Z'\) and effective widths
\(x,k,t\), respectively, at \(X,Y,Z'\).  Their joint volume \(V\)
satisfies
\[
 V\ge t\,\mathcal V(D,x-E(B,t)/t,k)
\]
by slope convolution at \(X\) followed by Jensen's inequality,
since the mean slope at the last factor is
\(-\nu B-E(B,t)/t\).
Impose an additional edge \(G:Y\to Z'\) at fixed actual widths,
where \(G\) runs through a focus sequence at the identity for width
\(t+\mu B\).  Write \(\rho=\mu G,\ \rho'=\nu G\sim\rho\) and
\(\Delta V\) for the volume lost.  We claim
\begin{equation}\label{cv:drop}
 (1/k+1/t)V\le\liminf\frac{\Delta V}{\rho}
 \le\limsup\frac{\Delta V}{\rho}\le\mathcal V(D+B,x,k+t).
\end{equation}
For the upper bound apply Lemma~\ref{cv:layer} at \(i=Y\) with
increment \(G\) and a compactly contained shrink of \(\check B\)
on \(Y\to X\).  Such shrinks can be chosen in the profile class
by cutting off near zero as in \eqref{cv:inner} below.
Compact containment gives \eqref{cv:rect} for sufficiently thin
\(G\).  The slopes of the layer have mean absolute deviation \(o(1)\)
from \(t+\mu B\), by the focus estimate in
\cite[Theorem~10.19(iii)]{I}.  The secant bound permits this
replacement in the integral, with error \(o(\rho)\).
Exhausting \(\check B\) then gives the indicated effective widths.

For the lower bound put \(b=x+\nu D+\nu B\).  The cuts at \(Y,Z'\)
before imposing the edge are \(K_Y(D),K_{Z'}(B)\).
Round their slopes down on a finite mesh of \([-b,0]\), assigning
score \(-b\) to the rest.  Use strict slope prefixes at mesh points
so that the rounding error above \(-b\) is at most the mesh size.
Write \(L_s,R_s\) for the two flags of scores \(>s\), and \(T_u\)
for the sum of products whose scores add to more than \(u\).
For any such flags, also after projecting each factor separately,
the grid formula gives
\begin{equation}\label{cv:grid}
 \int_{-b}^0 |T_u|\,du
   =\int_{-b}^0 |L_s|\,|R_{-b-s}|\,ds.
\end{equation}
A cell of scores \(a,a'\) contributes over length \((b+a+a')_+\)
on each side.  For the initial flags the integral tends to \(V\)
as the mesh tends to zero.  Moreover,
\(\int_{-b}^0 |T_u:D_{YZ'}(G)|\,du\) starts at a value at most
\(\Delta V\).  Indeed \(T_u\) lies in the old strict prefix above
\(u\) by slope convolution, and the new strict prefix lies in the
intersection of that old prefix with \(D_{YZ'}(G)\).

At a left step intersect the left flag with a translate of
\(K_Y(\check G)\), and at a right step intersect the right flag
with a translate of \(K_{Z'}(G)\).  Immediately before a step put
\[
 l_s=\sup_z |L_s:K_Y((\check G)_z)|/\rho',\qquad
 r_s=\sup_z |R_s:K_{Z'}(G_z)|/\rho.
\]
These rates lie in \([0,1]\) and decrease as the flags shrink.
Either step can decrease the last integral of directed ranks by at
least
\begin{equation}\label{cv:rates}
 \rho\rho'\int_{-b}^0 l_s r_{-b-s}\,ds
\end{equation}
up to an arbitrarily small error for fixed \(G\) and mesh.
For a left step, by \cite[(10.8)]{I} a
sufficiently low translate attains all left suprema within a
prescribed tolerance.  Subdivide the translated profile into thin
increments, up to an arbitrarily small final remainder in mass.
One can use finite maxima of boxes inside its strict hypograph.
For each increment project on the left modulo the increased kernel
and on the right modulo the translate of a fixed inner approximation
to \(G\) by the centre of the increment.  The centre can be made
uniformly low by the original translation.  The right projected ranks
are then as close as desired to \(\rho r_s\) by \cite[(10.8)]{I}
and rank continuity.  By the rectangle rule \cite[(10.14)]{I} and
its increment form, this joint projection kills the part of the
current \(T_u\) on the diagonal and kills the next \(T'_u\).
Its rank is at most
\(|T_u:D_{YZ'}(G)|-|T'_u:D_{YZ'}(G)|\).
By \eqref{cv:grid} its integral is the integral of the left prefix
rank losses times the right projected ranks.  The left losses
telescope, proving \eqref{cv:rates}.  Reversing the diagonal gives
the right step.

Take \(N_l=\lceil k/\rho'\rceil,\ N_r=\lceil t/\rho\rceil\)
steps at times \(j/N_l\) and \(j/N_r\), ordering ties arbitrarily.
Choose supports on each side successively disjoint from earlier
tests and the original kernel profile on that side.  The mass rule
exhausts both flags.  Thus the mean left rate on left steps is at
least \(|L_s^0|/(\rho'N_l)\), and the corresponding right mean at
least \(|R_s^0|/(\rho N_r)\), where the superscript denotes the
initial flags.  Replacing each mean by the mean over all steps costs
\(O(1/N_l+1/N_r)\), uniformly in \(s\).  Indeed, each upper level
set of a rate is an initial segment, on which the two schedules have
this discrepancy.  The mean of the product is at least the product
of the means since both rates decrease.  Summing
\eqref{cv:rates}, dividing by \(\rho\), refining the mesh and using
\(\rho'(N_l+N_r)\to k+t\) proves the lower bound in
\eqref{cv:drop}.  At fixed \(G\) and mesh the number of steps is
finite, so the projection tolerances can be sent to zero first.

Combining \eqref{cv:drop} with the Jensen bound gives
\[
 \frac{\mathcal V(D+B,x,k+t)}{k+t}\ge
 \frac{\mathcal V(D,x-E(B,t)/t,k)}{k}.
\]
Subtracting the volumes per unit target width from \(x\) and
sending \(x\) to infinity proves \eqref{cv:compare}.  Apply it
to \(aD,(1-a)B\) and widths \(av,(1-a)v\), for \(0<a<1\).
Equation~\eqref{cv:hom} gives convexity of \(E(\cdot,v)\).
Iteration and \(v\downarrow0\) give the first inequality of
\eqref{cv:ineq}.

\subsection{A secant bound for a triangle}\label{cv:triangle}

We need the estimate before the final centering limit in
\cite[proof of (8.45), lines 47535--47627]{II}.

\begin{lemma}\label{cv:secant}
Let \(A:Y\to X,\ B:Y\to Z'\) and \(D:X\to Z'\) be regular
profiles, with respective vertex widths \(u,v,w\) at \(X,Y,Z'\),
all effective.  The actual width at \(Y\) is
\(b=v+\nu A+\nu B>0\).  Denote the volume by \(V_3\).
For an increase \(\Delta\) in \(u\) from \(u_1\) to \(u_2\),
\(0\le u_1<u_2\), with \(v,w>0\), one has
\begin{equation}\label{cv:secantineq}
 \Delta V_3
 \le \frac{\Delta\mathcal V(A,v+\nu B,u+\nu D)}{b}
                  \mathcal V(B,v+\nu A,w).
\end{equation}
\end{lemma}

\begin{proof}
Start at the larger width.  At \(Y\) the opposite cut is
\[
 T=(L\otimes N)\cap D_{XZ'}(D),\qquad
 L=K_X(A),\quad N=K_{Z'}(B).
\]
Choose a regular \(D^-\Subset D\), and take disjoint translates at
\(X\) of a sufficiently thin regular profile, with total mass just
below \(u_2-u_1\).  The shortfall can be made arbitrarily small.
For this fixed list move all centres towards frequency zero by a
common time translation.  In each step let \(J\) be the test kernel
on \(X\) and \(J'\) the kernel of \(D^-\) translated by the same
centre on \(Z'\).  By \cite[(10.17)]{I}, \(T\subseteq J+J'\).
For \(D=0\) use the entire last factor for \(J'\).
After each step replace \(L,T\) by their intersections with \(J\).
At fixed list length both quotient bundles by \(J,J'\) have
nonnegative slopes of total integral \(o(1)\) by the degree
translation rule.

Choose an optimizer \(L_0\) for \(\mathcal H(L\cap J,b)\).
Put \(I=L/L_0,\ I_0=(L\cap J)/L_0\).  Supermodularity of
\(\deg+b|\cdot|\) permits adding \(L_0\) to an optimizer on \(L\).
Consequently
\[
 \mathcal H(I,b)=\mathcal H(L,b)-\mathcal H(L\cap J,b),\qquad
 \mathcal H(I_0,b)=0.
\]
The map \(I\to T_X/J\), where \(T_X\) is the ambient bundle,
has kernel \(I_0\).  Hence \(\mathcal H(I,0)=o(1)\).
Project \(T\) first to \(I\otimes T_{Z'}\), then modulo \(J'\)
in the second factor.  The first kernel lies in \(T\cap J\),
the next in \(I\otimes(N\cap J')\), and the final image in
\(I_0\otimes(T_{Z'}/J')\), since \(T\subseteq J+J'\).
By slope convolution this last target has capacity at \(b\) at most
\(|I_0|\deg(T_{Z'}/J')=o(1)\).  For the middle target integrate
\[
 \mathcal H(N\cap J',b+s)
 \le \frac{(b+s)_+}{b}\mathcal H(N\cap J',b)+|T_{Z'}|s_+
\]
against \(\sigma_I\).  This estimate follows from convexity up
to \(b\), vanishing for nonpositive arguments and the rank bound
on secants above \(b\).  We obtain
\[
 \mathcal H(T,b)-\mathcal H(T\cap J,b)
 \le b^{-1}\mathcal H(I,b)\mathcal H(N\cap J',b)+o(1).
\]

Sum over the fixed list.  The intersection of the preceding test
kernels, also when intersected with the clear diagonal on \(X,Z'\),
has degree tending to zero by supermodularity.  Thus the comparison
\cite[(10.18)]{I} with identical profiles on both sides applies,
since all factors are fixed.  By deletion in \cite[(10.19)]{I},
the two telescoping drops tend to the drops of the triangle and of
the edge \(A\) when the mass of the list is subtracted from the
actual width at \(X\).  Each \(\mathcal H(N\cap J',b)\) tends to
\(\mathcal V(B,v+\nu A,w+\mu D-\mu D^-)\).  Let the test mass
approach \(u_2-u_1\) and let \(\mu D^-\) approach \(\mu D\).
Continuity of the volumes in their widths gives \eqref{cv:secantineq}.
\end{proof}

\subsection{Adding a profile in finitely many layers}\label{cv:layers}

Fix \(\lambda,c>0\), and write
\[
 b=M+c,\qquad W=\lambda m+b.
\]
On the two base vertices \(1,2\) take an edge \(D/\epsilon\)
with \(D\) in the class of Proposition~\ref{cv:bounds}.  Put
\(d_D=\nu D\).  The actual widths at \(1,2\) and a third vertex
\(Z'\) are
\[
 w_1=(x+d_D)/\epsilon+\lambda p,\qquad
 w_2=(y+\mu D)/\epsilon,\qquad w_{Z'}=W.
\]
Here \(x,y>0\), \(0<\epsilon q<y\).  Keep the edge
\(\lambda P:1\to Z'\) throughout and increase the edge \(2\to Z'\)
from zero to \(Q\).  The effective widths change from
\((x/\epsilon,y/\epsilon,b)\) to \((x/\epsilon,Y/\epsilon,c)\),
where
\[
 h=\epsilon\lambda p,\qquad A=\epsilon q,\qquad Y=y-A.
\]
Write \(V_{\rm in},V_{\rm out}\) for the two volumes multiplied by
\(\epsilon^2\).  The initial volume is computed at vertex \(1\),
where the two other factors are independent.  Equations
\eqref{cv:loss} and \eqref{cv:hom} give
\begin{equation}\label{cv:initial}
 \begin{aligned}
 V_{\rm in}
 &=\int\mathcal V(D,x-\epsilon z,y)\,d\eta_{\lambda P,b}(z)\\
 &\ge b\,\mathcal V(D,x,y)-\epsilon y E(\lambda P,b).
 \end{aligned}
\end{equation}

To specify the layer increments put \(F=\lambda\check P\),
\(a(t)=\int_K F(t,k)\,dk\).  For \(0<\kappa<1\) choose a smooth
nondecreasing \(\chi\) equal to zero on \((-\infty,2]\) and one
on \([3,\infty)\).  Take
\begin{equation}\label{cv:inner}
 F^-=(1-\kappa)\chi(a(t)/\kappa)F.
\end{equation}
On the support of \(F^-\) we have \(F\ge\kappa\), so that
\(F-F^-\ge\kappa^2\) there.  In particular \(F^-\Subset F\),
and \(F^-\to F\) uniformly.  These shrinks stay in the same
profile class.

Use a regular chain \(0=Q_0\le\cdots\le Q_l=Q\) as in
Subsection~\ref{cv:widths}.  Set \(H_i=Q_i-Q_{i-1}\),
\(m_i=\mu H_i>0\), omitting null steps.  Pick
\(z_i\in\supp H_i\) and put \(B_i=(F^-)_{z_i}\).
For each fixed \(\kappa\) make the increments sufficiently small
in height and diameter that
\begin{equation}\label{cv:allow}
 B_i(a')+R(v(a')^{-1})H_i(v)\le F(a'v^{-1})
                \qquad(B_i(a')H_i(v)>0).
\end{equation}
Indeed, \(a'z_i^{-1}\) belongs to \(\supp F^-\), \(vz_i^{-1}\)
is close to the identity, and the displayed ratio of frequencies
is bounded on these sets.  The margin \(\kappa^2\) and uniform
continuity suffice.  Multiplication by \(R(a')\) gives
\eqref{cv:rect} for \(P_j=\lambda P\).  Also \(B_i\le F_v\)
whenever \(H_i(v)>0\).  Arrange that all support diameters tend
to zero with \(\kappa\).

Let \(\sigma_i\) be the slope measure of
\(K_W(Q_{i-1})/K_W(Q_i)\).  It has mass \(m_i\) and finite first
absolute moment.  Make the definitions
\begin{equation}\label{cv:steps}
 \begin{aligned}
 \tau&=\epsilon\lambda,&
 G_i&=\lambda^{-1}\check B_i,\\
 \beta_i&=\lambda^{-1}(\lambda p-\mu B_i),&
 z'_i(\theta)&=\lambda^{-1}(\theta-\nu B_i).
 \end{aligned}
\end{equation}
On projecting out layer \(i\), Lemma~\ref{cv:layer} adds \(B_i\)
on \(2\to1\) and \(\theta\) to \(w_2\).  Reversing this edge and
scaling both remaining vertices by \(\epsilon\) gives
\begin{equation}\label{cv:sum}
 \sum_i\int \mathcal V(D+\tau G_i,x+\tau\beta_i,y+\tau z'_i)
                    \,d\sigma_i\ \ge\ V_{\rm in}-V_{\rm out}.
\end{equation}
Thus the two sums of the profile and width increments, with their
actual layer masses, satisfy
\begin{equation}\label{cv:mean}
 \begin{aligned}
 &0\le C_\kappa:=\sum_i m_i G_i\le C,\qquad
   \|C_\kappa-C\|_\infty\longrightarrow0,\qquad
   0\le\beta_i,\quad\max_i\beta_i\longrightarrow0,\\
 &v_\kappa:=\sum_i\int z'_i\,d\sigma_i
     =\frac{E(Q,\lambda m+c)+cq+\omega_\kappa}{\lambda},
 \qquad
 \omega_\kappa=\lambda mq-\sum_i m_i\nu B_i\longrightarrow0.
 \end{aligned}
\end{equation}
For the first line use
\(\lambda^{-1}\check{(F_v)}(u)=R(v)P(vu)\) in \eqref{cv:star}.
Indeed, wherever \(H_i(v)>0\), applying the profile involution to
\(B_i\le F_v\) gives
\(G_i(u)\le R(v)P(vu)\). Integrating against \(H_i(v)\,dv\)
and summing gives the bound by \(C\), since \(\sum_i H_i=Q\).
Right translation preserves mass, so every \(\beta_i\) equals
\(\mu(F-F^-)/\lambda\).
For the second, the degrees telescope to
\(\sum_i\int\theta\,d\sigma_i=-\deg K_W(Q)\).
Also \(\nu B_i\le\lambda mR(v)\) on \(H_i(v)>0\), so
\(\omega_\kappa\ge0\).  All approximation errors tend to zero
uniformly on the fixed compact sets of translates.  In particular
these finite data are chosen independently of \(D,x,y,\epsilon\).

\subsection{The terminal volume and the mean direction}\label{cv:direction}

Allow the terminal effective widths to be
\((x/\epsilon,u/\epsilon,v)\).  Write \(d=d_D\) locally, and put
\[
 \begin{aligned}
 S&=x+d+h,\qquad K_*=\frac{(x+h)(x+d)}{S},\\
 f(u)&=\frac{\mathcal V(D,x+h,u)}{x+h}=u-a(u),\\
 g(v)&=\frac{\epsilon}{x+d}
             \mathcal V(\lambda P,(x+d)/\epsilon,v)=v-j(v).
 \end{aligned}
\]
All four functions \(f,g,a,j\) vanish at zero and have secants in
\([0,1]\).  Apply Lemma~\ref{cv:secant} with common vertex \(1\),
of actual width \(S/\epsilon\).  Increasing \(u\) brings back the
effective widths \(h,A\) in the scaled base edge.  Increasing \(v\)
brings back \(d/\epsilon,M\) in the edge \(\lambda P\).
Consequently the two step bounds for the volume times \(\epsilon^2\)
are \(K_*g(v)\Delta f(u+A)\) and \(K_*f(u)\Delta g(v+M)\).
Sum on a monotone staircase from \((0,0)\) to \((Y,c)\) and let it
approach \(v=cu/Y\).  Continuity and bounded variation give
\[
 V_{\rm out}\le K_*\int\big[g(v)\,df(u+A)+f(u)\,dg(v+M)\big].
\]
With \(\Delta_A a(u)=a(u+A)-a(u)\) and likewise for \(\Delta_M j\),
integration by parts writes the integral as
\[
 \begin{aligned}
 &(Y-a(y))(c-j(b))-\Delta_A a(Y)\Delta_M j(c)+\mathcal I,\\
 \mathcal I&=\int\big[\Delta_A a(u)\,dg(v)+\Delta_M j(v)\,df(u)\big]\\
 &\le \frac{cA}{Y}a(y)
          +\frac{Y}{c}\left[Mj(b)-\int_0^M j(v)\,dv\right].
 \end{aligned}
\]
Indeed \(dg\le dv,\ df\le du\). For example,
\[
 \int_0^c\Delta_M j(v)\,dv
    =\int_c^{c+M}j(v)\,dv-\int_0^M j(v)\,dv
    \le Mj(b)-\int_0^M j(v)\,dv .
\]
The identity holds also when \(c<M\), by evaluating a primitive
at the four endpoints. The same argument with \(a\) gives
\(\int_0^Y\Delta_A a(u)\,du\le A a(y)\).
We discard the nonpositive product term.

Put
\[
 L=\ell_D(x,y),\qquad B_\lambda=E(P,b/\lambda),\qquad
 R_\lambda=MB_\lambda-\int_0^M E(P,v/\lambda)\,dv.
\]
At fixed \(\lambda,c,x\) the preceding estimates give
\begin{equation}\label{cv:out}
 \begin{aligned}
 \limsup_{\epsilon\downarrow0}
  \frac{V_{\rm out}-c\mathcal V(D,x,y)}{\epsilon}
 &\le -cxq+\frac{c\lambda p}{x+d}(L+dy)
           +\frac{\lambda^2B_\lambda}{x+d}(L-xy)\\
 &\quad+\frac{cq}{y}L+\frac{x\lambda^2y}{(x+d)c}R_\lambda.
 \end{aligned}
\end{equation}
For clarity, \(K_*-x=hd/S\) and
\(K_*a(y)=(1-h/S)\ell_D(x+h,y)\ge(1-h/S)L\).
Also
\[
 \frac{j(v)}{\epsilon}
 =\frac{\ell_{\lambda P}((x+d)/\epsilon,v)}{x+d}
 \longrightarrow \frac{\lambda^2 E(P,v/\lambda)}{x+d}
 \quad(v>0).
\]
The numerator is at most \(\lambda^2H(P)\), so this limit can
be integrated in \(v\).  These identities give the two terms with
denominator \(x+d\) on the first line of \eqref{cv:out}, and
\(K_*\mathcal I/\epsilon\) gives the second line.  They also give
a uniform upper bound for the quotient on compact ranges of \(d,y\)
with \(d\ge0,\ y>0\).

In \eqref{cv:sum} lower the first output width to \(x\).
The lost volume is at most
\(\tau\sum_i\beta_i\int(y+\tau z'_i)_+\,d\sigma_i\).
Subtract from \(x(y+\tau z'_i)\) in each layer, use
\eqref{cv:initial}, and divide the resulting change of loss by
\(\tau=\epsilon\lambda\).  By \eqref{cv:out} and \eqref{cv:mean}
we have
\[
 \limsup_{\tau\downarrow0}
 \sum_i\int
 \frac{\ell_{D+\tau G_i}(x,y+\tau z'_i)-\ell_D(x,y)}{\tau}
            \,d\sigma_i\le\Phi_\kappa(D,y),
\]
where
\begin{equation}\label{cv:phi}
 \begin{aligned}
 \Phi_\kappa(D,y)
   ={}&\frac{x}{\lambda}\big(E(Q,\lambda m+c)+\omega_\kappa\big)
       +\frac{cp+\lambda B_\lambda}{x+d_D}(L+d_D y)\\
      &+\frac{cq}{\lambda y}L
       +\frac{x\lambda y}{(x+d_D)c}R_\lambda
       +y\sum_i m_i\beta_i.
 \end{aligned}
\end{equation}
Here \(x c q/\lambda\) from the mean cancels the first term of
\eqref{cv:out} divided by \(\lambda\).  The loss in
\eqref{cv:initial} contributes \(\lambda yB_\lambda\), which
combines with \(\lambda B_\lambda(L-xy)/(x+d_D)\).

We now justify taking the derivative in the averaged direction.
For \(r_i\ge0\) set
\[
 D(r)=C+\sum_i r_iG_i,\qquad l(r,y)=\ell_{D(r)}(x,y).
\]
This is continuous on the closed orthant times \(\R\).
Indeed \(G_i\le C/m_i\) by \eqref{cv:mean}, so a small change of
\(r\) bounds the new profile between \((1\pm\delta)D(r)\), with
\(\delta\to0\).  Compare the diagonals at equal actual widths,
then use \eqref{cv:hom} and continuity of the widths.  At and below
zero use the signed extension of the loss.

On \(r_i>0,\ y>0\), multiply the preceding finite step estimate
by a nonnegative smooth test function of compact support.
For each layer the difference quotient on its left is
\[
 \frac{l(r+\tau e_i,y)-l(r,y)}{\tau}
 +\frac{l(r+\tau e_i,y+\tau z'_i)-l(r+\tau e_i,y)}{\tau}.
\]
In the first term transfer the translation to the test function.
Its integral over the layer carries the factor
\(\sigma_i(\R)=m_i\). In the second term transfer the translation
in \(y\) at fixed \(\theta\). Before transfer the absolute value
of this quotient is bounded by \(x|z'_i|\) for all \(y\), including
steps that cross zero. Thus dominated convergence at this fixed
chain gives the coefficient \(\sum_i\int z'_i\,d\sigma_i=v_\kappa\).
The uniform upper bound after \eqref{cv:out} and the first moment
bound in the width correction allow reverse Fatou on the support
of the test function. We obtain in distributions
\begin{equation}\label{cv:weak}
 \left(\sum_i m_i\partial_{r_i}+v_\kappa\partial_y\right)l
           \le \Phi_\kappa(D(r),y).
\end{equation}
Convolve locally with a nonnegative smooth approximate identity,
integrate along an interior segment in the indicated direction, and
remove the smoothing using continuity of both functions.  Thus the
integrated inequality holds for every such segment.  Take
\(r_i=(s-1)m_i,\ y=u+(s-1)v_\kappa\), where \(u>0\), and let the
initial value of \(s\) decrease to \(1\).

For \(1\le s\le1+\eta\) we may now let \(\kappa\downarrow0\).
The profile \(C+(s-1)C_\kappa\) lies between
\(C+(s-1)(C-\delta)_+\) and \(sC\), with
\(\delta=\|C-C_\kappa\|_\infty\).
At fixed actual widths use continuity for increasing profiles
\cite[(10.19)]{I} on the lower comparison.  The masses and first
moments also converge.  The lower bound \(y\ge u\) and
\(0\le\ell_D(x,y)\le xy\) justify dominated convergence in the
integral.  Writing
\[
 d_s=sMp,\qquad
 y_s=u+(s-1)\frac{E(Q,\lambda m+c)+cq}{\lambda},
 \qquad L_s=\ell_{sC}(x,y_s)
\]
gives
\begin{equation}\label{cv:path}
 \begin{aligned}
 [L_s]_1^{1+\eta}\le
 \int_1^{1+\eta}\bigg[
  &\frac{x}{\lambda} E(Q,\lambda m+c)
       +\frac{cp+\lambda B_\lambda}{x+d_s}(L_s+d_s y_s)\\
  &+\frac{cq}{\lambda y_s}L_s
       +\frac{x\lambda y_s}{(x+d_s)c}R_\lambda\bigg]\,ds.
 \end{aligned}
\end{equation}

\subsection{Passage to the zero endpoint}\label{cv:endpoint}

In \eqref{cv:path} set \(\lambda=x/F,\ c=\lambda t\), with
\(F,t,\eta,u>0\) fixed.  Send \(x\) to infinity.  Put
\[
 r_s=u+(s-1)tq,\quad B=E(P,t),\quad B_0=E_0(P),\qquad
 W(s)=s^2 E(C,r_s/s).
\]
Then \(y_s\to r_s>0\) and \(L_s\to W(s)\).  For the latter limit
bound \(y_s\) between \(r_s\pm\delta\) and use continuity of
\(E(C,\cdot)\) on the positive axis.  We have \(L_s\le s^2H(C)\).
Since \(b/\lambda=t+M/\lambda\), \(B_\lambda\to B\) and
\(R_\lambda\to M(B-B_0)\) by dominated convergence.  We obtain
\[
 \begin{aligned}
 [W(s)]_1^{1+\eta}\le \int_1^{1+\eta}\bigg[
 &F H(Q)+\frac{tp+B}{F}\big(W(s)+d_s r_s\big)\\
 &+\frac{tq}{r_s}W(s)+\frac{r_sM}{t}(B-B_0)\bigg]\,ds.
 \end{aligned}
\]
Now set \(k(t)=(t+B-B_0)^{-1/2}\), \(u=tk(t)\).
As \(t\downarrow0\), \(k(t)\to\infty\), \(tk(t)\le\sqrt t\), and
\(k(t)(B-B_0)\le\sqrt{B-B_0}\).  Hence the last two terms tend
uniformly to zero, while \(W(s)\to s^2 E_0(C)\).  Pass to the
limit, divide by \(\eta\), and let \(\eta\downarrow0\).  This gives
\[
  2E_0(C)\le F H(Q)+B_0 E_0(C)/F.
\]
Take \(F=B_0\) if \(B_0>0\) and let \(F\downarrow0\) otherwise.
This proves the second inequality of \eqref{cv:ineq}.

\subsection{One projection for the total energy}\label{cv:project}

We turn to the third inequality of \eqref{cv:ineq}.  Fix
\(\delta>0\).  The actual column width \(w_0\), its two kernels,
and the quotient by the second kernel are given by
\[
 \begin{aligned}
 b&=M+\delta,\qquad w_0=m+b,\qquad T_0=T(w_0),\\
 \mathcal A&=K_{w_0}(P),\qquad \mathcal B=K_{w_0}(Q),\qquad
 \pi:T_0\longrightarrow\mathcal U=T_0/\mathcal B,\\
 |\mathcal U|&=M,\qquad a_U=\deg(\mathcal U)/M,\qquad
 Y=\deg(\mathcal U)-mq=\delta q+E(Q,m+\delta).
 \end{aligned}
\]
For \(t>p\) take one row of width \(w=nt\) and \(n\) columns of
width \(w_0\).  Let \(I_n\) be the saturated image in
\(T(w)\otimes\mathcal U^{\otimes n}\) of
\begin{equation}\label{cv:image}
 D_n=\Gamma_w(\mathcal A^{\otimes n})
           =\bigcap_{j=1}^n D_{0j}(P)
 \quad\text{under}\quad 1\otimes\pi^{\otimes n},
\end{equation}
where \(0\) denotes the row.  This equality uses the section rule
for a star of ordinary edges.  The same saturated image will be used
throughout the degree comparison.

\begin{lemma}\label{cv:upper}
Put \(D_*=\check C/M\).  Then
\begin{equation}\label{cv:upperformula}
 \limsup_{n\to\infty}\frac{\deg I_n}{n^2 M^n}
 \le\mathcal H(K_t(D_*),a_U)
 =M^{-2}\mathcal V(C,M(t-p),Y).
\end{equation}
\end{lemma}

The proof will use two flags on the same column quotient.  We first
give the local fact that allows durations from the individual columns
to be added.

\begin{lemma}\label{cv:durations}
Use a germ with displacement limit the identity as in
Section~\ref{sec:sections}.  Let \(\overline{A}_d\) denote the
reduction of a cut on the final interval of scaled duration \(d\).
In fixed bundles \(T_i\) of bounded rank let \(A_i,F_i\) be
rational cuts, allowed to vary along the germ.  If
\(\overline{A_i}_{d_i}\subseteq\overline{F_i}_{d_i}\) for
\(d_i\ge0\), then for \(D=\sum_i d_i\) we have
\[
 \overline{\bigotimes_i A_i}_{D}
       \ \subseteq\ \overline{\sum_i F_i}_{D},
\]
where the sum on the right is the sum of the cylinders.
\end{lemma}

\begin{proof}
At the prime \(r\) put \(\delta_r=(\log r)/r\).  Before taking the
germ, use the saturated representatives of the cuts, set
\(B_i=T_i/F_i\), and form the actual subbundle
\[
 A'_i=\ker\big(A_i\longrightarrow B_i
                    \longrightarrow B_i[-\delta_r d_i,0]\big).
\]
It has the same rank as \(A_i\).  Retain this kernel with its
integral structure.  Its quotient \(J_i=A_i/A'_i\) is local
torsion, and \(L_\omega(J_i)/\delta_r\to0\) along the germ.
Indeed \(L_\omega(J_i)\) is the directed distance from the
specialization of \(A_i\) to that of \(F_i\) on this interval.
This uses the exactness of interval quotients on bundles
\cite[\S 5.3, lines 31445--31470]{I}.  For \(d_i=0\) take
\(A'_i=A_i\).

The image of \(\bigotimes_i A'_i\) in \(\bigotimes_i B_i\) factors
through \((\bigotimes_i B_i)[-\delta_r D]\) by additivity of the
shifts under tensor product, so it dies on the final interval of
duration \(\delta_r D\).  Replace the \(A_i\) one at a time by
\(A'_i\).  Each quotient is \(J_i\) tensored with the other
bundles, by exactness.  Its evaluated length is
\(L_\omega(J_i)\prod_{j\ne i}|A_j|\) by \cite[(9.22)]{I}, since
a bundle reduced over this duration has constant length density
equal to its rank.  The sum of these lengths is \(o(\delta_r)\)
for a fixed number of factors.  The source rectangle and the
kernel of the projection to \(\bigotimes_i B_i\) are saturated
by the product grid rule.  Reduction gives the claimed inclusion.
This argument adds the shifts on the tensor product of the
subbundles.  Intersecting their separate conditions in an already
reduced ambient object would only control the largest shift.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{cv:upper}]
Fix a nonzero regular shrink \(D\Subset D_*\), chosen as in
\eqref{cv:inner}.  Since
\[
 R(x)D_*(x)=M^{-1}\int R(v)P(vx^{-1})Q(v)\,dv,
\]
the right side exceeds \(R(x)D(x)\) by a uniform positive amount
on \(\supp D\).

\paragraph{Two orderings of the column.}
Cover \(\supp D\) by finitely many relatively compact open sets
\(E_j\).  Take small open column cells \(V_i\) with disjoint compact
closures and regular profiles \(Q_i\le\one_{V_i}Q\), of masses
\(m_i\).  Set
\[
 \begin{aligned}
 L_j&=\sup_{E_j}R,\qquad R_i^+=\sup_{V_i}R,\qquad
 \beta_{ji}=\inf_{\substack{x\in\overline E_j\\ v\in\overline V_i}}
                                R(v)P(vx^{-1}),\\
 \bar\beta_j&=M^{-1}\sum_i m_i\beta_{ji}.
 \end{aligned}
\]
The cells and profiles can be chosen so that for some \(\eta>0\)
\begin{equation}\label{cv:margin}
 \bar\beta_j-3\eta>L_j\sup_{E_j}D\qquad(\sup_{E_j}D>0).
\end{equation}
In fact take a fine Borel partition on the column side and compact
cores losing arbitrarily little \(Q(v)\,dv\) mass.  Separate them by
the \(V_i\) and use regular approximation from below.  The error in
replacing the integral by the lower sum is bounded by the oscillation
on the product cells plus a constant times \(M-\sum_i m_i\).
The extra error from replacing \(R(x)\) by \(L_j\) is bounded by
its oscillation times \(\|D\|_\infty\).  Uniform continuity on the
compact sets permits \eqref{cv:margin}.

Project \(\mathcal U\) onto the quotients corresponding to all
\(Q_i\).  The joint map is generically onto since its kernel in
\(T_0\) corresponds to \(\max_i Q_i\), of mass \(\sum_i m_i<w_0\).
The remaining kernel in \(\mathcal U\) has rank \(M-\sum_i m_i\).
Within cell \(i\) use the successive vanishing conditions
\(\min(Q_i,a)\) to divide the age interval from zero to
\(\sup Q_i\) into pieces \([a,h]\) with \(R_i^+(h-a)\le\eta\).
The truncations are regular by comparison with a constant box
and the minimum rule.  We can take the cells in short time bands.
Give such a piece the input and output scores
\[
 b(i,[a,h])=R_i^+a,\qquad b_j(i,[a,h])=R_i^+a-\beta_{ji}.
\]
Give the remaining kernel a common score \(B\) strictly larger
than every \(R_i^+h\).  Each order reads pieces in increasing
score, taking the joint kernel of the initial parts already read.
Scores increase on each individual cell.  This gives decreasing
saturated flags, one for the input and one for each \(j\).
Using grade ranks divided by \(M\) as probabilities, the mean input
score is some \(\bar b\) and the mean output score is
\(\bar b-\bar\beta_j\).

\paragraph{Removing small parts.}
On \(\mathcal U^{\otimes n}\) take the input quotient \(E_n^-\)
of total score \(<n(\bar b-\eta)\) and the output subbundles
\(B_{j,n}\) of total score \(>n(\bar b-\bar\beta_j+\eta)\).
Let \(B_n\) be the saturation of their sum.  These are defined by
the product grid of each flag separately.  The product rank formula
and the law of large numbers, at the fixed finite partition, give
\[
 |E_n^-|+|B_n|=o(M^n),\qquad
 \mathcal H(E_n^-,0)+\mathcal H(B_n,0)=o(nM^n).
\]
For the input capacity, each grade in the product has first
absolute slope moment at most \(nC_0\) times its rank, where
\(C_0\) is the maximum normalized first absolute moment of a
nonzero input grade.  Sum by subadditivity over extensions.
For the output let \(S_n\) be a sum of \(n\) independent variables
of law \(\sigma_{\mathcal U}/M\).  Then
\(\E|S_n-na_U|=o(n)\) by the law of large numbers in \(L^1\).
As \(a_U\ge0\),
\[
 \mathcal H(B_n,0)
 \le na_U |B_n|+\mathcal H(\mathcal U^{\otimes n},-na_U)
 =na_U |B_n|+M^n\E(S_n-na_U)_+.
\]
Thus for \(J_n=\ker(I_n\to T(w)\otimes E_n^-)\),
\begin{equation}\label{cv:strip}
 \deg I_n\le\deg J_n+w\mathcal H(E_n^-,0)
                  =\deg J_n+o(n^2M^n).
\end{equation}
We will prove the generic inclusion
\begin{equation}\label{cv:keyinc}
 J_n\subseteq K_w(nD)\otimes\mathcal U^{\otimes n}
                         +T(w)\otimes B_n.
\end{equation}

\paragraph{One column at a time.}
Fix \(j\), abbreviate \(E=E_j,\ l=\inf_E R,\ L=L_j\), and
suppose \(c_*=n\sup_E D>0\).  Choose \(\zeta>0\) and then an
integer \(N\) sufficiently large that with \(u=c_*/N\)
\begin{equation}\label{cv:gap}
 Lc_*<n(\bar\beta_j-3\eta-Lu-\zeta).
\end{equation}
We work at fixed \(n\) in a germ of limit displacement the identity.
Such a germ exists by the limiting Haar law.  Write \(\tau\) for
the low frequency translation in this germ.  We use two features of
\cite[\S 10.4, lines 46186--46199]{I}.  Reduction at any fixed
scaled duration preserves intersections of fixed visible cuts and
multiplies their rank distances by the duration.  The estimate
\cite[(10.7)]{I} can start on a longer interval or finish on a
shorter one.  Subdivision into short bands is allowed since the
fixed output conditions can be intersected after reduction.

Choose regular profiles \(G,J\) supported in small enlargements
\(E^+,V_i^+\) of the closed cells, with the \(V_i^+\) disjoint,
so that
\[
 \begin{aligned}
 u\one_{\overline E}&\le G\le(u+\xi)\one_{E^+},\\
 \sum_i(\beta_{ji}-Lu-\zeta)_+\one_{\overline V_i}
    &\le RJ\le\sum_i(\beta_{ji}-Lu-\zeta/2)_+\one_{V_i^+}.
 \end{aligned}
\]
Take \(\xi>0\) and the enlargements small enough that
\((u+\xi)\sup_{E^+}R\le Lu+\zeta/4\) and
\(R(v)P(vx^{-1})\ge\beta_{ji}-\zeta/4\) on \(E^+\times V_i^+\).
The strict margins on the compact sets give the displayed lower
bounds at a finite stage of regular approximation to the upper
bounds.  Thus \(G,J\) satisfy the rectangle condition on \(P\),
also after a common right translation.  Define
\[
 L^\sharp_\tau=K_w(G_\tau),\qquad Z_\tau=K_{w_0}(J_\tau),\qquad
 L_\tau=K_w(u\one_{E\tau}).
\]
The first two cuts are rational and \(L^\sharp_\tau\subseteq L_\tau\).

Let \(A_s\) be the preimage in \(T_0\) of the input tail \(b\ge s\)
and \(C_z\) that of the output tail \(b_j>z\).  We claim that
\begin{equation}\label{cv:onecolumn}
 \overline{A_s\cap Z_\tau}_{d}
      \subseteq\overline{C_z}_{d}
 \qquad (0<d<s-z-\eta-Lu-\zeta).
\end{equation}
If \(s>B\), the input tail consists only of \(\ker\pi\),
which lies in every \(C_z\), and the inclusion follows.
Otherwise \(s\le B\) and the strict inequality implies \(z<B\).
In cell \(i\) let
\(a,h\) be the ends of the initial parts read in the input and
output flags, respectively, using zero for an empty part.  The
conditions are \(\min(Q_i,a)\) and \(\min(Q_i,h)\).
Only \(h>a\) on \(\{Q_i>a\}\) requires proof.  The first unread
input piece and last read output piece give
\[
 R_i^+a\ge s,\qquad R_i^+h\le z+\beta_{ji}+\eta,\qquad
 \beta_{ji}-Lu-\zeta-R_i^+(h-a)>d.
\]
Subdivide this set into finitely many Borel cells with sufficiently
close frequency bounds \(l',L'\).  On such a cell the low condition
allows thickness \(b'=(\beta_{ji}-Lu-\zeta)/L'\), and
\(l'(a+b'-h)>d\).  On an interval of scaled duration at least
\(L'(a+b')\) the reduction of the intersection is contained in the
intersection of the two reductions.  Apply \cite[(10.7)]{I} with
loss \(d/l'\) to obtain high thickness at least \(h\) on the final
interval of duration \(d\).  The interval of the saturated
intersection projects onto its own final interval.  Intersecting
the fixed output conditions now proves \eqref{cv:onecolumn}.
Only an inclusion was used for the intersection involving the
moving \(Z_\tau\).

\paragraph{The tensor product of the input flag.}
Let \(S\) be the kernel of \(T_0^{\otimes n}\to E_n^-\),
\(F_j\) the kernel of
\(T_0^{\otimes n}\to\mathcal U^{\otimes n}/B_{j,n}\), and
\(Y_0=D_n\cap(T(w)\otimes S)\).
The generic fibre of \(J_n\) is the projection of \(Y_0\).
Modulo \(L^\sharp_\tau\) the rectangle condition on every edge
places the column part in \(Z_\tau^{\otimes n}\), with \(S\)
still imposed.  Hence
\[
 Y_0\subseteq L^\sharp_\tau+X_\tau,\qquad
 X_\tau=S\cap Z_\tau^{\otimes n}.
\]
In the input flag on \(T_0\) give \(\ker\pi\) the additional score
\(+\infty\).  Then \(S\) is the sum of the rectangles with
\(\sum_i s_i\ge n(\bar b-\eta)\), allowing this extra score.

Replace every member of each input flag by its intersection with
\(Z_\tau\), retaining the same set of words.  The new sum equals
\(X_\tau\) generically.  Indeed, at one position project modulo
\(Z_\tau\).  The image is the grid for the image flag.  At each
grade the original rank is the sum of the image and intersection
grade ranks.  Since the grid rank is linear in the grade ranks of
each position separately, the intersection grid accounts for the
entire kernel.  Repeat for all positions.  There is now just one
flag per position in this sum, so the sum of its actual rectangles
is saturated by \cite[\S 5.1, lines 31294--31304]{I}.
Its reduction is the sum of their reductions.  In detail the map
from the direct sum of the rectangles onto this saturated bundle
is onto with a bundle kernel, so the interval functor preserves
that surjection.

For the output take a word \((z_i)\) of total score at most
\(n(\bar b-\bar\beta_j+\eta)\) and project to
\(\bigotimes_i(T_0/C_{z_i})\).  The intersection of the kernels of
all these projections is \(F_j\) by the grid rule for the output
flag.  Input words containing \(\ker\pi\) are killed.  For any
remaining admissible input word,
\[
 \sum_i(s_i-z_i-\eta-Lu-\zeta)_+
          \ge n(\bar\beta_j-3\eta-Lu-\zeta).
\]
By \eqref{cv:gap} choose \(D_0\) strictly between \(Lc_*\) and
this last lower bound.  For each pair of words choose nonnegative
durations summing to \(D_0\), strictly below the positive summands
where these occur and zero elsewhere.  Applying
\eqref{cv:onecolumn} and Lemma~\ref{cv:durations} to the intersection
rectangle shows it dies in this output quotient on the final
interval of duration \(D_0\).  First sum the input rectangles and
then intersect the fixed output kernels.  This proves
\(\overline{X_\tau}_{D_0}\subseteq\overline{F_j}_{D_0}\).
Reduction respects sums of cylinders on distinct factors, even for
varying rational cuts \cite[lines 46161--46163]{I}.  Hence
\begin{equation}\label{cv:fixedquot}
 \overline{Y_0}_{D_0}
   \subseteq\overline{L_\tau}_{D_0}+\overline{F_j}_{D_0}.
\end{equation}

\paragraph{Accumulating the row condition.}
Start at \(c=0\) and suppose \(Y_0\subseteq K_w(c\one_E)+F_j\)
with \(c+u\le c_*\).  Reduce this inclusion and
\eqref{cv:fixedquot} to duration \(L(c+u)\le D_0\) and pass
to the same column quotient \(T_0^{\otimes n}/F_j\).
Tensoring by its reduction is exact on objects killed by this
duration \cite[\S 5.3, line 31461]{I}.  Thus one may first take
the intersection of the two row conditions on the row alone.
Apply \cite[(10.7)]{I} with high and low thicknesses \(c,u\).
For \(0<\xi<c+u\) we obtain
\[
 \overline{Y_0}_{l\xi}
  \subseteq\overline{K_w((c+u-\xi)\one_E)+F_j}_{l\xi}.
\]
Both cuts are fixed and visible.  The directed distance on the
generic fibre is therefore zero.  Letting \(\xi\downarrow0\)
proves the next step by rank continuity.  Iterate to \(c_*\).
Now pass from all these quotients to
\(\mathcal U^{\otimes n}/B_n\).  On that common quotient the
maximum of the resulting row profiles dominates \(nD\).  This
gives \eqref{cv:keyinc}.

\paragraph{Degree of the image.}
Write \(K'=K_w(nD),\ Z'=T(w)/K'\).  The quotient \(Z'\) has
nonnegative slopes, rank at most \(nt\) and degree
\(n^2h_t(D)\), since \(t>p=\mu D_*\).
Project \(J_n\) to \(Z'\otimes\mathcal U^{\otimes n}\).
Its image lies integrally in the saturated \(Z'\otimes B_n\)
by \eqref{cv:keyinc}.  The kernel lies in
\(K'\otimes\mathcal U^{\otimes n}\).  We have
\[
 \begin{aligned}
 \mathcal H(Z'\otimes B_n,0)
 &\le\deg(Z')|B_n|+|Z'|\mathcal H(B_n,0)=o(n^2M^n),\\
 M^{-n}\mathcal H(K'\otimes\mathcal U^{\otimes n},0)
 &=\E\mathcal H(K',S_n)\\
 &\le\mathcal H(K',na_U)+nt\,\E|S_n-na_U|\\
 &=n^2\mathcal H(K_t(D),a_U)+o(n^2).
 \end{aligned}
\]
The last equality follows from \eqref{cv:hom} and \eqref{cv:loss}
since \(a_U>\nu D_*=mq/M\).
Together with \eqref{cv:strip} this gives the required upper
bound for each fixed \(D\) in place of \(D_*\).  Let \(D\) increase
to \(D_*\) and use continuity of the volumes at fixed actual widths.
Reversal and scaling give
\[
 \mathcal H(K_t(D_*),a_U)
    =M^{-2}\mathcal H(K_{Mt}(\check C),Ma_U)
    =M^{-2}\mathcal V(C,Mt-Mp,Ma_U-mq),
\]
as asserted.
\end{proof}

\subsection{Strict prefixes and the column quotient}\label{cv:occupancy}

Keep \(\delta,b,w_0,\mathcal A,\mathcal B,\mathcal U\) as in
Subsection~\ref{cv:project}.  Define
\[
 \begin{gathered}
 N_s=\mathcal A_{>-p-s},\qquad c_s=b-|N_s|,\qquad
 a=\sup\{s\ge0:\mathcal V(P,s,\delta)=0\},\\
 V=\delta q+E(Q,\delta).
 \end{gathered}
\]
These prefixes are core cuts since the slope optimizers are core.
By \eqref{cv:loss}, \(a\delta=\ell_P(a,\delta)\le H(P)\) and
\begin{equation}\label{cv:cfunction}
 c_s=\partial_s^-\ell_P(s,b),\qquad
 \int_\alpha^\beta c_s\,ds=\ell_P(\beta,b)-\ell_P(\alpha,b)
           \quad(0\le\alpha<\beta).
\end{equation}
In particular \(c_s\) is nonincreasing and left continuous on
\(s>0\), with integral \(E(P,b)\).

Translate all \(N_s\) and \(\mathcal A\) together towards frequency
zero, keeping \(\mathcal B\) fixed, and take a strong diagonal
ultrapower as in \cite[Theorem~5.62 and Corollary~10.20]{I}.
Call the resulting cuts \(C_s\subseteq W\), respectively.
They are clear.  Indeed the translated subbundles and ambient
quotients have slopes of opposite signs, and the absolute first
moments on both sides are the original costs times the translation
frequency.  They tend to zero, giving the required uniform
integrability and degree recovery in the limit.  Ranks, finite
generic lattice operations and sections of fixed cuts are preserved.
All degrees involving intersections with \(\mathcal B\) below
are computed in this extension.

\begin{lemma}\label{cv:full}
For \(s>a\) the map \(C_s\to\mathcal U\) has generic rank \(M\).
Let \(X=W\cap\mathcal B\) and let \(L_s\) be the actual image
\(C_s/(C_s\cap\mathcal B)\).  Then
\begin{equation}\label{cv:g}
 \begin{aligned}
 |X|&=\delta,\qquad -\deg X=V,\qquad
 \mathcal H(X,q+v)=\mathcal V(Q,v,\delta),\\
 g_s:=\deg L_s
   &\ge V-(q+v)c_s-E(Q,\delta)+\ell_Q(v,\delta)
                 \qquad(v>0).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Work first before passage to the extension, with \(s>a\).
Put \(u=p+s\), \(K'=K_u(\check P)\) and
\(V_0(y)=\mathcal V(P,s,y)=\mathcal H(K',m+y)\).
The diagonal in the row of width \(u\) and column of width \(w_0\)
is
\[
 D'=\Gamma_u(N_s)=\Gamma_{w_0}(K').
\]
Indeed restriction to the strict prefix leaves the positive part
of the slope integral unchanged, so the inclusion of sections is
an equality by rank.  We have \(V_0(\delta)>0\).

Partition \([\delta,b]\) with mesh at most \(\alpha\).
Place the regular profiles \((b-y)Q/M\) at its endpoints \(y\).
Between successive endpoints in decreasing order of \(y\), refine
by a chain \(0=Q_0\le\cdots\le Q_l=Q\) with thin increments.
Put
\[
 y_i=b-\mu Q_i,\qquad A_i=K_{w_0}(Q_i),\qquad
 G_i=A_{i-1}/A_i,\quad m_i=|G_i|=y_{i-1}-y_i.
\]
Let \(R_i\) be the generic image of \(D'\cap A_{i-1}\) in
\(T(u)\otimes G_i\).  For every row cut \(J\) one has
\begin{equation}\label{cv:rowrank}
 \begin{aligned}
 |R_i\cap(J\otimes G_i)|&\le r_i |J|,\\
 r_i&=\inf_z|(N_s)_z\cap A_{i-1}|-\inf_z|(N_s)_z\cap A_i|,
 \qquad 0\le r_i\le m_i.
 \end{aligned}
\end{equation}
To prove this, impose \(\lceil u/\rho\rceil\) disjoint translates
of a thin test of mass \(\rho\) in the row, exhausting its rank.
At a step of centre \(z\), the image of \(\Gamma_u(N_s)\) in the
test quotient lies in the cylinder of \((N_s)_z\) up to rank
\(o(\rho)\) by \cite[(10.9)]{I}.  Imposing \(A_{i-1}\) and passing
to \(G_i\) leaves, up to the same error, the image of
\((N_s)_z\cap A_{i-1}\) in \(G_i\).
Its rank is at most \(r_i+o(1)\) by \cite[(10.8)]{I} at sufficiently
low centres, simultaneously for the two intersections.  This
also proves \(0\le r_i\le m_i\).  On the row side we have the
image of the part of \(J\) remaining after the previous tests.
The loss is therefore at most that row rank drop times
\(r_i+o(1)\), plus \(o(\rho)\).  The estimate holds for the
projection of any subcut of \(R_i\), as its image is contained
in the projection of all of \(R_i\).  Sum and shrink the tests
to get \eqref{cv:rowrank}.

For \([y_i,y_{i-1}]\) inside a coarse interval of right endpoint
\(e\), put \(K_e=K'_{\ge-m-e}\), \(k_e=|K_e|=V'_{0,+}(e)\).
Deleting widths by \cite[(10.12)]{I} gives
\[
 |R_i|=V_0(y_{i-1})-V_0(y_i),\qquad
 D'\cap A_{i-1}=\Gamma_{w_0}(K_e)\cap A_{i-1}.
\]
For the latter equality, all slopes contributing to the capacity at
\(m+y_{i-1}\) are retained in \(K_e\).  The masked test in the same
formula puts \(R_i\) in \((K_e)_{z_i}\otimes G_i\) up to rank
\(\eta m_i\), where \(z_i\) is the centre of the increment.
There are only finitely many \(K_e\), so this is possible by
refining after \(\alpha,\eta\) have been fixed.  By convexity,
\(k_e\ge V_0(\delta)/\delta\), and \(k_e\le |K'|=s\).
Equation~\eqref{cv:rowrank} and the upper sums for \(V'_{0,+}\)
therefore give
\[
 0\le \frac{V_0(\delta)}{\delta}\sum_i(m_i-r_i)
 \le \sum_i(k_e m_i-|R_i|+\eta m_i)
 \le \alpha s+\eta M.
\]
Both sums on the left telescope to quantities independent of the
chain.  Letting \(\alpha,\eta\downarrow0\) yields
\(|N_s|-\inf_z |(N_s)_z\cap\mathcal B|=M\), proving full rank
in the extension by \cite[(10.8)]{I}.

In particular \(W\) also maps onto the generic column quotient,
so \(|X|=b-M=\delta\).  Since \(W\) is clear, sections with
coefficients in \(X\) are the intersection of the fixed \(Q\)
diagonal with the cylinder of \(W\).  Its rank is the limit of the
ranks obtained with translates of \(\mathcal A\) in that cylinder.
In the original system the translates are kernels of mass \(m\).
Deletion of this mass gives \(\mathcal V(Q,v,\delta)\) at row
width \(q+v\).  Thus \(\mathcal H(X,q+v)=\mathcal V(Q,v,\delta)\),
and taking \(v\to\infty\) gives \(-\deg X=V\).

The bundle \(L_s\) embeds integrally in \(W/X\) with the same
rank.  Put \(J_s=X/(X\cap C_s)\), so \(|J_s|=c_s\) and
\(-\deg J_s=V-g_s\).  The negative slope integral cannot increase
under a bundle quotient.  Indeed, lift a capacity optimizer from
the quotient and subtract the affine term \(\deg+u|\cdot|\)
from the capacity on both sides.  Hence
\[
 \begin{aligned}
 V-g_s&\le(q+v)c_s+\mathcal N(J_s,q+v)\\
      &\le(q+v)c_s+\mathcal N(X,q+v)\\
      &=(q+v)c_s+E(Q,\delta)-\ell_Q(v,\delta).
 \end{aligned}
\]
This proves \eqref{cv:g}.
\end{proof}

\subsection{An auxiliary row}\label{cv:reverse}

For the projection \eqref{cv:image} let
\[
 \mathcal B_n=\ker(T_0^{\otimes n}\to\mathcal U^{\otimes n}),\quad
 R_n(s)=(\mathcal A^{\otimes n})_{>-ns}.
\]
The cut \(\mathcal B_n\) is the sum of the \(\mathcal B\) cylinders.
For a second row of width \(\rho>0\), write \(\pi_\rho\) for the
quotient by the clear cut \(\Gamma_\rho(\mathcal B_n)\).

\begin{lemma}\label{cv:lower}
With \(w=nt\), we have
\begin{equation}\label{cv:reverseformula}
 \deg I_n+\rho|I_n|
       \ \ge\ n\int_0^t
             |\pi_\rho(T(\rho)\otimes R_n(s))|\,ds.
\end{equation}
\end{lemma}

\begin{proof}
Put \(B'=T(w)\otimes\mathcal B_n\).
The clear source \(D_n\) maps generically onto \(I_n\), so all
slopes of \(I_n\) are nonnegative.  Sections preserve intersections
and take clear cuts to cylinders.  By subadditivity of capacity,
\[
 \begin{aligned}
 |T(\rho)\otimes D_n:\Gamma_\rho(B')|
 &\le \mathcal H(D_n+B',\rho)-\mathcal H(B',\rho)\\
 &\le \mathcal H(I_n,\rho)=\deg I_n+\rho|I_n|.
 \end{aligned}
\]
In the second line \((D_n+B')/B'\) is the saturated image.  Interchange
the rows.  Since \(\ker\pi_\rho\) is clear, the directed rank on
the left equals
\[
 \mathcal H(T(\rho)\otimes\mathcal A^{\otimes n},w)
 -\mathcal H((T(\rho)\otimes\mathcal A^{\otimes n})
                        \cap\ker\pi_\rho,w).
\]
Both terms vanish at \(w=0\).  At \(ns\) the strict prefix of
the second cut is contained in the strict prefix of the first
intersected with \(\ker\pi_\rho\).  The first strict prefix is
\(T(\rho)\otimes R_n(s)\) by neutrality.  Integrating the
difference of left derivatives proves \eqref{cv:reverseformula}.
\end{proof}

\subsection{Counting the images of tensor rectangles}\label{cv:lex}

We give a rank estimate for the auxiliary row.  We use the same
\(\rho\) at every tensor length \(0\le j\le n\).
Suppose \(W\) is clear, \(X\subseteq W\) is a core cut of finite
degree, \(|W/X|=M>0\), and \(-\deg X=V\).  These are precisely
the data of Lemma~\ref{cv:full}.  Write
\[
 \mathcal X_j=\ker\big(W^{\otimes j}\to(W/X)^{\otimes j}\big),
 \qquad
 Y_j=\frac{T(\rho)\otimes W^{\otimes j}}{\Gamma_\rho(\mathcal X_j)},
 \qquad Y_0=T(\rho).
\]
Here \(W/X\) has its quotient structure.  Since \(W\) is clear,
inserting a factor at any prescribed position gives a generic
surjection
\begin{equation}\label{cv:delete}
 W\otimes Y_{j-1}\twoheadrightarrow Y_j.
\end{equation}
Indeed \(\mathcal X_{j-1}\otimes W\) lies in \(\mathcal X_j\) at
that position, and taking sections respects this containment.

Fix \(\epsilon>0\) and set \(\rho=n\epsilon\).
By the degree formula for tensor products,
\(\deg\mathcal X_j=-jM^{j-1}V\) for \(j\ge1\).
The capacity formula for the sections therefore gives
\begin{equation}\label{cv:totalrank}
 |Y_j|=M^j(\rho+jV/M)-\mathcal N(\mathcal X_j,\rho),\qquad
 \mathcal N(\mathcal X_n,\rho)=o(nM^n).
\end{equation}
To verify the estimate set \(k(v)=\sigma_X((-\infty,-v))\).
Add the cylinders of \(X_{\ge-v}\) at every position and saturate.
Their sum is in \(\mathcal X_n\) and has minimum slope at least
\(-v\), since each remaining factor is clear.  Its codimension
in \(\mathcal X_n\) is \((M+k(v))^n-M^n\).  Thus
\[
 \mathcal N(\mathcal X_n,\rho)
 \le\int_\rho^\infty\big[(M+k(v))^n-M^n\big]\,dv
 \le n(M+k(\rho))^{n-1}\int_\rho^\infty k(v)\,dv=o(nM^n).
\]
We used that \(k\) is integrable and nonincreasing, so
\(nk(n\epsilon)\to0\).

\begin{lemma}\label{cv:ranklemma}
Let \(C_s\subseteq W\) be increasing clear cuts for \(s>0\) with
integrable codimensions \(c_s\), and put
\(L_*=\int_0^\infty\min(M,c_s)\,ds\).
If \(a'>L_*/M\), the sum of the images in \(Y_n\) of the rectangles
\[
 T(\rho)\otimes\bigotimes_{i=1}^n C_{s_i},
 \qquad s_i>0,\qquad \sum_i s_i<na'
\]
has codimension \(o(nM^n)\).  A finite selection for each \(n\)
suffices.
\end{lemma}

\begin{proof}
Fix a mesh \(h>0\) independently of \(n\).  At tensor length \(n\)
use the flag
\(C_h,C_{2h},\ldots,C_{nh},W\), with scores
\(h,2h,\ldots,nh,(n+1)h\).
Add the images of its tensor rectangles in lexicographic order.
Give a word its rank increment divided by
\(B_n'=M^n(\rho+nV/M)\).  By \eqref{cv:totalrank} this defines
a subprobability measure \(\mathbb P_n\).  Write \(Z_i\) for its
coordinate scores.  For a set \(I\) of positions and integers
\(1\le k_i\le n\) we have
\begin{equation}\label{cv:tails}
 \mathbb P_n\Big(\bigcap_{i\in I}\{Z_i>k_i h\}\Big)
        \le \prod_{i\in I}\min(1,c_{k_i h}/M).
\end{equation}

For the proof omit the normalization and take \(r=\max I\).
Fix the first \(r-1\) letters.  In \(Y_{n-1}\), with position \(r\)
deleted, let \(G\) be the grade for this prefix.  That is, take the
sum of images for this and earlier prefixes modulo the sum for
earlier prefixes, allowing all subsequent factors to be \(W\).
By \eqref{cv:delete}, \(W\otimes G\) maps onto the corresponding
prefix grade in \(Y_n\).  Its part of score at most \(k_rh\) in
position \(r\) is the image of \(C_{k_rh}\otimes G\), since all
later letters are free.  The remaining rank is at most
\(c_{k_rh}|G|\).  Sum over the permitted prefixes, then delete
the other specified positions in decreasing order.  The upper
bound is
\[
 |Y_{n-|I|}|\prod_{i\in I} c_{k_i h}
       \le B_n'\prod_{i\in I}(c_{k_i h}/M).
\]
Discarding constraints with \(c_{k_i h}>M\) proves
\eqref{cv:tails}.  This argument uses only one order of taking
successive grades.

Let \(Z^\circ\) be supported on the positive multiples of \(h\)
with \(\Pr(Z^\circ>kh)=\min(1,c_{kh}/M)\) for \(k\ge1\).
Then \(\E Z^\circ\le h+L_*/M\).  Choose \(h\) small and
\(a''\) so that \(\E Z^\circ<a''<a'\).
For fixed \(R_0>0,\theta>0\), expand each increasing exponential
as a constant plus its nonnegative step increments.  The joint
bounds \eqref{cv:tails} give
\[
 \int\exp\Big(\theta\sum_i (Z_i\wedge R_0)\Big)\,d\mathbb P_n
       \le\big(\E e^{\theta(Z^\circ\wedge R_0)}\big)^n.
\]
For sufficiently small \(\theta>0\) the measure where this
truncated sum is at least \(na''\) tends to zero exponentially.
By the one position bounds, the measure where the omitted sum
is at least \(n(a'-a'')\) is at most
\(\E(Z^\circ-R_0)_+/(a'-a'')\), tending to zero with \(R_0\to\infty\).
Finally the extra letter \(W\) occurs with measure at most
\(nc_{nh}/M\to0\), since \(h\) is fixed and \(c_s\) is nonincreasing
and integrable.  All remaining words of score sum \(<na'\)
are admissible.  Their rank increments can only increase if the
other words are omitted from the ordered sum.  Since
\(B_n'=O(nM^n)\), the assertion follows.
\end{proof}

\subsection{Comparison of the two degree estimates}\label{cv:finish}

Return to the notation of Lemma~\ref{cv:full}.  Use \(\rho=n\epsilon\)
in the auxiliary row, and define
\[
 r_n(z)=\big|\pi_\rho\big(T(\rho)\otimes
                    R_n(p+z/M)\big)\big|.
\]
For \(s_i>0\) with \(\sum_i s_i<nz/M\), slope convolution puts
\(\bigotimes_i N_{s_i}\) in \(R_n(p+z/M)\).
For any finite collection of such rectangles their joint image rank
is unchanged by translating all the \(N_{s_i}\) together, since the
kernel of \(\pi_\rho\) is clear.  Thus that rank can be computed with
the \(C_{s_i}\) in the extension.  The restriction of
\(\ker\pi_\rho\) to \(T(\rho)\otimes W^{\otimes n}\) is
\(\Gamma_\rho(\mathcal X_n)\) by preservation of intersections
and clearness of \(W\).  These comparisons are made at fixed \(n\),
so the finite collection can depend on \(n\).

Consequently \eqref{cv:totalrank} and Lemma~\ref{cv:ranklemma} imply
\begin{equation}\label{cv:late}
 \liminf_{n\to\infty}\frac{r_n(z)}{n M^{n-1}}\ge V
                        \qquad (z>L_*).
\end{equation}
For \(z>Ma\) take just one rectangle, all of whose factors have
the same \(s\) with \(a<s<z/M\).  By Lemma~\ref{cv:full} we can
apply \eqref{cv:totalrank} with \(C_s,C_s\cap\mathcal B\) in
place of \(W,X\) and \(g_s\) in place of \(V\).  Let \(s\uparrow z/M\).
By \eqref{cv:g} and left continuity of \(c_s\),
\begin{equation}\label{cv:early}
 \liminf_{n\to\infty}\frac{r_n(z)}{n M^{n-1}}
 \ge V-(q+v)c_{z/M}-E(Q,\delta)+\ell_Q(v,\delta).
\end{equation}
In both estimates the nonnegative contribution of \(\rho M^n\)
was discarded.

By \eqref{cv:cfunction}, for every \(s_0>0\),
\[
 L_*\le Ms_0+E(P,b)-\ell_P(s_0,b).
\]
First let \(\delta\to\infty\) and then \(s_0\downarrow0\).  This
gives \(\limsup_{\delta\to\infty}L_*\le H_*\), where
\(H_*=H(P)-E_0(\check P)\ge0\).
Fix \(L>H_*,\ x>L,\ y>0\).  For all sufficiently large \(\delta\)
we have
\[
 Ma<L,\qquad L_*<L,\qquad Y\ge y.
\]
Here \(a\le H(P)/\delta\).  Hold such a \(\delta\) fixed and set
\(t=p+x/M\).  Comparing \eqref{cv:upperformula} with
\eqref{cv:reverseformula}, changing variables \(s=p+z/M\), gives
\[
 \mathcal V(C,x,Y)\ge
 M\liminf_n\frac{\deg I_n}{n^2M^{n-1}}
 \ge\int_0^x\liminf_n\frac{r_n(z)}{n M^{n-1}}\,dz-\epsilon tM^2.
\]
Indeed \(|I_n|\le ntM^n\), and Fatou's lemma applies to the
nonnegative ranks, which are monotone in the threshold.  Apply
\eqref{cv:early} for \(Ma<z<L\) and \eqref{cv:late} for \(L<z<x\).
Let \(\epsilon\downarrow0\).  Subtracting from \(xY\) gives
\[
 \begin{aligned}
 \ell_C(x,y)\le\ell_C(x,Y)
 &\le x(Y-V)+MaV+(q+v)\int_{Ma}^L c_{z/M}\,dz\\
 &\qquad +(L-Ma)\big[E(Q,\delta)-\ell_Q(v,\delta)\big].
 \end{aligned}
\]
The terms containing \(a\delta\) must be combined.  Since
\(\ell_P(a,b)\ge\ell_P(a,\delta)=a\delta\), we have
\[
 \begin{aligned}
 Ma\delta q+(q+v)\int_{Ma}^L c_{z/M}\,dz
 &=Mq\,a\delta+M(q+v)\big[\ell_P(L/M,b)-\ell_P(a,b)\big]\\
 &\le M(q+v)E(\check P,L/M).
 \end{aligned}
\]
The remaining part \(Ma E(Q,\delta)\) of \(MaV\) is at most
\(MH(P)H(Q)/\delta\).  Also \(Y-V\to0\) and
\(\ell_Q(v,\delta)\to E(\check Q,v)\).  Let \(\delta\to\infty\)
at fixed \(x,y,L,v\), then take the supremum over \(x>L,\ y>0\).
We have proved
\begin{equation}\label{cv:before}
 H(C)\le M(q+v)E(\check P,L/M)
                  +L\big[H(Q)-E(\check Q,v)\big]
                         \qquad(L>H_*).
\end{equation}

Finally replace \(P,Q,v,L\) by
\(\lambda P,Q/\lambda,v/\lambda,\lambda^2 L\), respectively.
The convolution stays fixed and \(H_*\) scales by \(\lambda^2\).
The first term of \eqref{cv:before} becomes
\[
 \frac{M(q+v)}{\lambda^2}
     E(\lambda\check P,\lambda^3L/M)
   =M(q+v)E(\check P,\lambda^2L/M),
\]
and the second stays fixed.  Let \(\lambda\downarrow0\), then
\(L\downarrow H_*\), to obtain
\[
 H(C)\le M(q+v)E_0(\check P)
        +\big[H(P)-E_0(\check P)\big]\big[H(Q)-E(\check Q,v)\big].
\]
Since the last bracket is nonnegative, this implies the third
inequality of \eqref{cv:ineq} and completes the proof of
Proposition~\ref{cv:bounds}.

\addtocontents{toc}{\protect\newpage}
\section{The boundary measure near the central point}\label{sec:density}

The mass $A=Z_V(\{0\})$ determines a limit from the right in
\eqref{bd:transform}. Two facts suffice to obtain a germ of the
logarithmic derivative. First, the singular part of $Z_V$ vanishes
in a punctured neighbourhood of zero. Second, the density has a real
analytic representative on an interval containing zero.
We prove the first assertion by taking powers of a Fourier multiplier.
For the second, we construct profiles of arbitrarily small total energy
that retain a prescribed contribution against the density.

Throughout this section we assume the profile and contact estimates of
Section~\ref{sec:sections}, the measure and transform formulas
\eqref{bd:measure} and \eqref{bd:transform}, and the convolution
inequalities \eqref{cv:ineq}. More precisely, write $\mathscr E$
for a quadratically homogeneous functional with
$0\le\mathscr E\le H$ that satisfies all
three inequalities there in place of $E_0$. One may use
$\mathscr E=E_0$ by Proposition~\ref{cv:bounds} or
$\mathscr E=\mathcal J$ by Proposition~\ref{la:bounds} in the
appendix. The scalar measure uses the same excluded set $S$
as the measure of $V$.

\subsection{An angular function for all the constituents}

Write $V=\bigoplus_{\pi\in\mathcal I} n_\pi\pi$ and
$d_\pi=\dim_{\C}\pi$. Put
\[
 D=\bigoplus_{\pi\in\mathcal I}d_\pi\pi,\qquad
 h_0=\overline{\chi_D},\qquad D_0=\one,\quad D_1=D.
\]
Since $V$ is isomorphic to its dual and has no invariant vectors,
$\mathcal I$ is closed under conjugation and omits $\one$. Both $h_0$
and $\chi_V$ are real, invariant under inversion and of Haar mean zero.
The additivity of the measures and positivity of their singular parts give
\begin{equation}\label{den:dominate}
 0\le\Sigma_V\le C_*\Sigma_D,\qquad
 C_*=\max_{\pi\in\mathcal I}\frac{n_\pi}{d_\pi}.
\end{equation}
We use this comparison only for the singular parts.

Let $dk$ be Haar probability on $K$. Schur orthogonality gives
\[
 \int_K\overline{\chi_\pi(k)}\chi_\rho(ka)\,dk
 =\mathbf{1}_{\pi\simeq\rho}\frac{\chi_\pi(a)}{d_\pi}.
\]
Consequently, for every $a\in K$,
\begin{equation}\label{den:orthogonality}
 \begin{aligned}
 \int_K h_0(k)h_0(ka)\,dk&=h_0(a),\\
 \int_K h_0(k)\chi_V(ka)\,dk
     &=\int_K\chi_V(k)h_0(ka)\,dk=\chi_V(a).
 \end{aligned}
\end{equation}
The multiplicities $d_\pi$ make $h_0$ idempotent under correlation,
while the second identity preserves the $n_\pi$ in $V$.

We first restrict attention to profiles of the form
\begin{equation}\label{den:cone}
 \begin{gathered}
 F_P(t,k)=e^{t/2}P(t,k)=f_0(t)+f_1(t)h_0(k),\\
 f_i\in C_c^\infty(\R,\R),\qquad 2\|h_0\|_\infty |f_1|\le f_0 .
 \end{gathered}
\end{equation}
For the estimates of Proposition~\ref{cv:bounds} we take as ambient
space the real span of the real and imaginary parts of all matrix
coefficients of $\one\oplus D$. This space is stable under left and
right translations and inversion. For $F_Q=q_0+q_1 h_0$ in the same
class as $F_P$, the two coefficients of
$F_{P\star Q}$ are $\int_\R f_i(s+t)q_i(s)\,ds$ by
\eqref{den:orthogonality}. Their Fourier transforms are
$\widehat f_i\,\overline{\widehat q_i}$. The constraint in
\eqref{den:cone} is preserved since $2\|h_0\|_\infty\ge1$.
If both $f_i$ are even, then $\check P=P$.

In normalized coordinates the forward contact of \cite[(9.41)]{I} is
\begin{equation}\label{den:contact}
 C_p(P,Q)=
 \sum_{j\ge1}\frac{\log p}{p^{j/2}}
 \int_{\R\times K} F_P(t,k)\,
       \mathbb E_p F_Q(t+j\log p,kk_p^j)\,dt\,dk .
\end{equation}
Prime sums of contacts are finite for fixed profiles. Define
\[
 \mathcal B(P)=(\mu P)(\nu P)-\sum_{p\notin S} C_p(P,P).
\]
For $P$ as in \eqref{den:cone},
\begin{equation}\label{den:form}
 \mathcal B(P)=\frac12\sum_{i=0}^1
          \int_\R |\widehat f_i(\gamma)|^2\,dZ_{D_i}(\gamma).
\end{equation}
Indeed, the terms linear in $h_0$ vanish on integration over $K$.
For the quadratic term, \eqref{den:orthogonality} at $a=k_p^j$
gives the character of $D$ at that power, before averaging over the
local evaluation. The autocorrelation of a real function $u$ is even
with transform $|\widehat u|^2$, so the two opposite lags in $M_{D_i}$
give twice the forward sum. In the trivial component, integration of
the autocorrelation against $\cosh(t/2)\,dt$ gives $(\mu P)(\nu P)$.
This proves \eqref{den:form} with $Z_{D_i}=-\widehat M_{D_i}/(2\pi)$.

\subsection{A lower bound for the singular part}

For $f=(f_0,f_1)$ as in \eqref{den:cone}, set
\[
 \begin{aligned}
 \mathcal S(P)&=\tfrac12\sum_{i=0}^1\int |\widehat f_i|^2\,d\Sigma_{D_i},\\
 \mathcal L(P)^2&=\tfrac12\sum_{i=0}^1\int
                   |\widehat f_i(\gamma)|^2 |g_{D_i}(\gamma)|\,d\gamma,\\
 \|f\|_{H^1}^2&=\sum_{i=0}^1\bigl(\|f_i\|_2^2+\|f_i'\|_2^2\bigr).
 \end{aligned}
\]
The bound on the variation of $Z_{D_i}$ on unit intervals makes these
integrals finite.

\begin{lemma}\label{den:sandwich}
There is a constant $C$ independent of the location and length of the
time support such that
\begin{equation}\label{den:bounds}
 \mathcal S(P)\le H(P)
       \le \mathcal S(P)+\mathcal L(P)^2+C\|f\|_{H^1}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Let $R$ be another profile of the form \eqref{den:cone}, with coefficients
$u=(u_0,u_1)$ and time support disjoint from that of $P$. At a common
width $w>\mu(P+R)$, subdivide $R$ into short bands and apply the
increment of cost of Section~\ref{sec:sections}, as in
\cite[(9.42), (11.4)]{I}. By the short interval estimate
of Lemma~\ref{sec:cost}, the sum of the constant terms of the new slot costs
is at most $C\|u\|_{H^1}^2$.
In this class we can see the required uniformity by writing $F_R$
as a nonnegative combination of the two angular functions
\[
 1\pm\frac{h_0}{2\|h_0\|_\infty}
 \quad\text{with coefficients}\quad
 \frac{u_0\pm 2\|h_0\|_\infty u_1}{2}.
\]
On each interval of a grid of fixed short length, the supremum and
total variation of each coefficient are bounded by a constant times
the local $H^1$ norm. The squares of these bounds sum to
$O(\|u\|_{H^1}^2)$.

The increment counts all contacts of $R$ with itself. For contacts
between $P$ and $R$ the omitted primes satisfy
$\log p\le\operatorname{diam}_t(\supp P)$, where the diameter refers
to the time projection. By \eqref{den:contact}, the omitted sum is at
most $C_P\|F_R\|_\infty$, with
\[
 C_P=2\|F_P\|_1
       \sum_{\log p\le\operatorname{diam}_t(\supp P)}
                       \frac{\log p}{\sqrt p-1},
 \qquad C_0=0 .
\]
Subtract the linear term in $w$, add the increment of $\mu\nu$, and
let $w$ tend to infinity. This yields
\begin{equation}\label{den:increment}
 0\le H(P+R)\le H(P)+\mathcal B(P+R)-\mathcal B(P)
                  +C\|u\|_{H^1}^2+C_P\|F_R\|_\infty .
\end{equation}
Taking the old profile to be zero gives the upper bound in
\eqref{den:bounds} by \eqref{den:form}.

For the lower bound we fix $P$ and construct perturbations on both
sides of its support. Choose a symmetric Lebesgue null set $N_0$
carrying $\Sigma_{\one}$ and $\Sigma_D$. The measure
\[
 d\lambda=\sum_{i=0}^1|\widehat f_i(\gamma)|^2
   \bigl(d|Z_{D_i}|(\gamma)+(1+\gamma^2)\,d\gamma\bigr)
\]
is finite and even. By regularity of $\lambda$, smooth approximation
and reflection, choose real even $b_j\in C_c^\infty(\R)$ with
$0\le b_j\le1$ and $b_j\to\mathbf{1}_{N_0}$ in $L^2(\lambda)$.
Define real Schwartz functions $a_{ij}$ by
$\widehat a_{ij}=-b_j\widehat f_i$. Then
\begin{equation}\label{den:singular-approximation}
 \|a_{ij}\|_{H^1}\longrightarrow0,\qquad
 \widehat a_{ij}\longrightarrow-\mathbf{1}_{N_0}\widehat f_i
                         \quad\text{in }L^2(|Z_{D_i}|).
\end{equation}
The first limit follows by Plancherel since $N_0$ is Lebesgue null.

We restore the sign constraint using a scalar function whose transform
is supported near the origin. Choose a nonnegative Schwartz function
$\varphi$ with $\varphi\ge6$ on $[-1,1]$ and $\supp\widehat\varphi$
in an interval about zero on which $Z_{\one}$ has bounded density and
no singular part. Such a function is obtained by dilating the squared
modulus of the inverse transform of a smooth bump of positive integral
and multiplying by a constant. Put
\[
 G_j=|a_{0j}|+|a_{0j}'|+
                \|h_0\|_\infty(|a_{1j}|+|a_{1j}'|),\qquad
 B_j=\varphi*G_j .
\]
For a differentiable function $a$, averaging the fundamental theorem
of calculus over starting points in $[t-1,t+1]$ gives
$|a(t)|\le\int_{t-1}^{t+1}(|a|+|a'|)$. Hence
$B_j\ge6(|a_{0j}|+\|h_0\|_\infty |a_{1j}|)$ pointwise. In particular
$(B_j+a_{0j},a_{1j})$ satisfies the inequality in \eqref{den:cone}.
The functions $G_j$ have finite moments of every order and tend to
zero in $L^2$. Thus $B_j$ is Schwartz and
\[
 \|B_j\|_{H^1}\le(\|\varphi\|_1+\|\varphi'\|_1)\|G_j\|_2\to0,\qquad
 \|\widehat B_j\|_{L^2(|Z_{\one}|)}\to0 .
\]
The second limit uses the chosen support and Plancherel.

Multiply both coefficients by a fixed smooth cutoff in $[0,1]$ which
vanishes near the time support of $P$ and equals one outside a compact
set. On the fixed compact set the change tends to zero in $H^1$ and
$W^{1,1}$ by Cauchy--Schwarz. For each $j$, truncate both tails
smoothly so that the further change in these norms is less than $1/j$.
The errors in the transforms are $o(1)/(1+|\gamma|)$ by integration
by parts. Their $L^2(|Z_{D_i}|)$ norms tend to zero by the logarithmic
bound on unit intervals. The resulting pair $u_j$ defines a profile
$R_j$ disjoint from $P$ and retains both limits in
\eqref{den:singular-approximation}. In particular
$\|F_{R_j}\|_\infty\to0$ by the Sobolev inequality on $\R$.
The squared norms in \eqref{den:form} now give
\[
 \mathcal B(P+R_j)-\mathcal B(P)\longrightarrow-\mathcal S(P).
\]
Applying \eqref{den:increment} proves the lower bound. The width limit
in that inequality was taken separately for each $R_j$, so neither
$\mu R_j$ nor $\nu R_j$ needs to be uniformly bounded.
\end{proof}

\subsection{Isolation of the central atom}

\begin{lemma}\label{den:gap}
For an even pair $f_0,f_1$ in \eqref{den:cone} one has
\begin{equation}\label{den:multiplier}
 |\widehat f_i(\gamma)|^2\le H(P)
       \qquad(\gamma\in\supp\Sigma_{D_i},\ i=0,1).
\end{equation}
Every nonzero point of $\supp\Sigma_D$ has mass at least one.
There is $\epsilon>0$ such that, on $(-\epsilon,\epsilon)$,
\[
 dZ_\pi=a_\pi\delta_0+g_\pi\,d\gamma,\qquad
 a_\pi=Z_\pi(\{0\})\ge0
 \quad(\pi\in\mathcal I).
\]
The same statement holds for $V$ with $a_V=A$.
\end{lemma}

\begin{proof}
Set $P_1=P$ and $P_{m+1}=P_m\star P$. The normalized coefficients
have transforms $\widehat f_i^{\,m}$, since $\widehat f_i$ is real.
In particular $\check P_m=P_m$. Put $\alpha=H(P)$ and
$C_P'=(\mu P)(\nu P+1)$. Using \eqref{cv:ineq} with the second
factor fixed and the auxiliary width equal to one gives
\[
 \mathscr E(P_m)\le \alpha^m,\qquad
 H(P_{m+1})\le C_P' \alpha^m+\alpha H(P_m).
\]
When $\alpha>0$ it follows that
$H(P_m)\le \alpha^m+(m-1)C_P' \alpha^{m-1}$. For any bounded open
interval $I$ containing a point of $\supp\Sigma_{D_i}$, we have
\[
 0\le\tfrac12\Sigma_{D_i}(I)\inf_{\gamma\in I}|\widehat f_i(\gamma)|^{2m}
     \le\mathcal S(P_m)\le H(P_m).
\]
Taking $m$th roots and shrinking $I$ to the point proves
\eqref{den:multiplier}. If $\alpha=0$, continuity and
$\mathcal S(P)=0$ give the same result.

Fix a nonzero $\gamma_0\in\supp\Sigma_D$. Let $\varphi_0$ be a smooth
even probability density of compact support. For $L\ge1$ take
\[
 F_{P_L}(t,k)=\frac{\varphi_0(t/L)}{L}
                 \bigl(b_0+2\cos(\gamma_0t)h_0(k)\bigr),
 \qquad b_0>4\|h_0\|_\infty .
\]
The second Fourier multiplier is
$\widehat\varphi_0(L(\gamma-\gamma_0))+
  \widehat\varphi_0(L(\gamma+\gamma_0))$.
At $\gamma_0$ it tends to one, so
$\liminf_{L\to\infty}H(P_L)\ge1$ by \eqref{den:multiplier}.
The squared $H^1$ norm of the coefficients is $O_{\gamma_0}(L^{-1})$.
For each peak the bound
$|\widehat\varphi_0(Lx)|\ll_m(1+|x|)^{-m}$ is uniform in $L\ge1$.
Hence \eqref{bd:measure} permits dominated convergence on the right
of \eqref{den:bounds}. The scalar peak contributes zero because
$Z_{\one}(\{0\})=0$. By the symmetry of $\Sigma_D$ we get
\[
 1\le\limsup_{L\to\infty}H(P_L)
 \le\tfrac12\bigl(\Sigma_D(\{\gamma_0\})+\Sigma_D(\{-\gamma_0\})\bigr)
 =\Sigma_D(\{\gamma_0\}).
\]
Local finiteness now allows only finitely many nonzero support points
in each compact interval, including intervals containing zero. Since
$\Sigma_D=\sum_\pi d_\pi\Sigma_\pi$ with all summands nonnegative,
this gives a common gap for all the constituents. At a nonzero
atom $\gamma$ the two relevant masses are
\[
 \Sigma_D(\{\gamma\})=\sum_\pi d_\pi\Sigma_\pi(\{\gamma\}),
 \qquad
 \Sigma_V(\{\gamma\})=\sum_\pi n_\pi\Sigma_\pi(\{\gamma\}).
\]
The lower bound of one applies to the first sum.
The second sum vanishes in the same punctured neighbourhood
by \eqref{den:dominate}.
\end{proof}

\subsection{Alternating translates}

We next construct profiles with one fixed band at zero. Their remote
bands will have negligible contribution to the absolutely continuous
pairing. To control the singular contribution we arrange that the
total energy tends to zero.

Let $\ell$ be an admissible short band length and fix
$0<r<\min(\log 2,\ell/10)$. Take an even nonnegative
$\psi\in C_c^\infty((-r/16,r/16))$ with integral one, and put
$c>2\|h_0\|_\infty+1$. For $N=4n$ and
$J_n=\{-2n,\ldots,-1,1,\ldots,2n\}$ set
\begin{equation}\label{den:windows}
 \begin{aligned}
 F_Q(t,k)&=\psi(t)(1+c^{-1}h_0(k)),\\
 F_{Q_{N,a}}(t,k)&=\frac1N\sum_{j\in J_n}
      \psi(t-ja)\bigl(1+(-1)^j c^{-1}h_0(k)\bigr).
 \end{aligned}
\end{equation}
For each $N$ there are arbitrarily large real $a$ for which
\begin{equation}\label{den:small-window}
 H(Q_{N,a})\le C/N
\end{equation}
with $C$ independent of $N$. Indeed, once the translates are disjoint
the squared $H^1$ norm is $O(1/N)$. In the two spectral integrals in
the upper bound of \eqref{den:bounds} the multipliers have the factors
\[
 \frac1N\sum_{j\in J_n}\sigma^j e^{-ija\gamma},
 \qquad \sigma=1,-1,
\]
respectively. At $\gamma\ne0$ their squared moduli have mean tending
to $1/N$ over $a\in[X,2X]$ as $X\to\infty$ for fixed $N$, by expanding
the square. At $\gamma=0$ the alternating sum vanishes, and the
other multiplier is integrated against a measure with no atom there.
The measures $|\widehat\psi|^2\,d|Z_{D_i}|$ are finite and the displayed
factors have modulus at most one. Averaging just the upper bound in
\eqref{den:bounds} therefore proves \eqref{den:small-window}.

Starting with $Q$, apply $X\mapsto X\star Q_{N,a}$ four times to
obtain $B_a$. All coefficients are even. Let $p_m$ denote the
probability that four independent uniform elements of $J_n$ sum to $m$.
Then
\begin{equation}\label{den:fourfold}
 F_{B_a}(t,k)=\sum_{|m|\le2N}p_m\,\psi^{*5}(t-ma)
                      \bigl(1+(-1)^m c^{-5}h_0(k)\bigr),
 \qquad p_0\ge\frac1{2N+1}.
\end{equation}
Here $\psi^{*j}$ is the ordinary $j$th convolution power on $\R$.
For the lower bound, the sum of two uniform elements has symmetric
law on at most $2N+1$ integers, and $p_0$ is the sum of the squares
of its probabilities. For the spacings in \eqref{den:small-window},
\eqref{cv:ineq} and \eqref{den:multiplier} give
\begin{equation}\label{den:four-bounds}
 \mathscr E(B_a)\le \mathscr E(Q)(C/N)^4,\qquad
 \mathcal S(B_a)\le \mathcal S(Q)(C/N)^4.
\end{equation}
Indeed, each convolution multiplies the squared modulus on the
appropriate singular support by at most $H(Q_{N,a})$. Thus the two
bounds follow separately, without any comparison of $\mathcal S$ with
$\mathscr E$.

Fix $T>4r$. For each $N$ and each positive integer $J$, choose
$a_1,\ldots,a_J$ satisfying \eqref{den:small-window} and
\begin{equation}\label{den:spacing}
 a_1>10(J+T+r+1),\qquad
 a_{i+1}>10(2Na_i+J+T+r+1).
\end{equation}
The spacings can be chosen anew for each $J$. Define
\begin{equation}\label{den:mean}
 A_J=J^{-1}\sum_{i=1}^J B_{a_i},\quad
 P=p_0^{-1}(A_J\star Q),\quad
 f=\psi^{*6},\quad F_W(t,k)=f(t)(1+c^{-6}h_0(k)).
\end{equation}
The symbols $A_J$ and $P$ in this construction depend also on $N,T$.
By \eqref{den:fourfold} the central band of $P$ is $W$. Each other
band has centre $ma_i$ with $0<|m|\le2N$, shape
$f(t-ma_i)(1+(-1)^m c^{-6}h_0(k))$ in normalized coordinates and
weight $p_m/(Jp_0)$. Their total weight is at most $1/p_0$.

\begin{lemma}\label{den:dispersal}
For each fixed $T>4r$ the profiles of \eqref{den:mean} satisfy
\begin{equation}\label{den:zero-energy}
 \limsup_{N\to\infty,\ 4\mid N}\ \limsup_{J\to\infty} H(P)=0.
\end{equation}
For fixed $N,T$, the Fourier transforms of both coefficients of
$F_P-F_W$ tend to zero in $L^2(|g_B|\,d\gamma)$ for
$B=\one,V$ as $J\to\infty$.
\end{lemma}

\begin{proof}
The bounds in \eqref{den:four-bounds} hold also for $A_J$ by convexity
of $\mathscr E$ in \eqref{cv:ineq} and convexity of a squared seminorm.
Remove the central term from $F_{A_J}$. The remaining centres have
mutual distances greater than $J$. Their weights $w_s=p_m/J$ at
$s=ma_i$ satisfy
$\sum_s w_s\le1$ and $\sum_s w_s^2\le1/J$.
By disjointness, the squared $H^1$ norm of the remaining terms is
$O(1/J)$. For any $B\in\{\one,D,V\}$ the function
\[
 U_B(\gamma)=|\widehat\psi(\gamma)|^{10}|g_B(\gamma)|
\]
is integrable by \eqref{bd:measure}. Up to a fixed constant, the
squared norm of either remaining Fourier coefficient in
$L^2(|g_B|\,d\gamma)$ is bounded by
\[
 \|U_B\|_1\sum_s w_s^2+
     \sup_{|x|\ge J}|\widehat U_B(x)|\left(\sum_s w_s\right)^2 .
\]
This tends to zero by the Riemann--Lebesgue lemma. The same calculation
with the power $12$ in place of $10$ and the weights divided by $p_0$
proves the assertion for $P-W$ when $N$ is fixed. In particular this
calculation applies directly to $|g_V|$.

The central term of $F_{A_J}$ has weight $p_0$ and fixed shape.
Applying \eqref{den:bounds} and using $N^{-4}\ll p_0^2$ gives
\[
 \limsup_{J\to\infty} H(A_J)\le C_1 p_0^2
\]
with $C_1$ independent of $N,T$. Since $\check A_J=A_J$, quadratic
homogeneity and the last inequality of \eqref{cv:ineq} give, for
every fixed $v>0$,
\begin{equation}\label{den:tail}
 \begin{aligned}
 \limsup_{J\to\infty}H(P)
 &\le C_2(\mu Q)(\nu Q+v)\frac{(2N+1)^2}{N^4}\\
 &\quad + C_1\bigl(H(Q)-E(\check Q,v)\bigr).
 \end{aligned}
\end{equation}
The second factor $Q$ in this last convolution is fixed. Consequently
the coefficient of the first term is independent of all the spacings.
Let $N$ tend to infinity through multiples of four, then let $v$ tend
to infinity. The last difference vanishes because $H(\check Q)=H(Q)$.
This proves \eqref{den:zero-energy}.
\end{proof}

\subsection{Choosing one old band at each prime}

The test against $P$ will use one new band $Y$. In the increment
estimate used for \eqref{den:increment}, the bound for the omitted
mixed contacts depends on the diameter of the old support. For the
profiles \eqref{den:mean} this diameter grows with the spacings.
We return to the local length inequality to keep the required
contacts even for small primes.

Write the mixed term of the full form as
\begin{equation}\label{den:mixed}
 \begin{aligned}
 \Delta\mathcal B(P,Y)
   &=\mathcal B(P+Y)-\mathcal B(P)-\mathcal B(Y)\\
   &=(\mu P)(\nu Y)+(\mu Y)(\nu P)
       -\sum_{p\notin S}\bigl(C_p(P,Y)+C_p(Y,P)\bigr).
 \end{aligned}
\end{equation}

\begin{lemma}\label{den:one-band}
Suppose $P$ is a sum of regular profiles on disjoint short bands
and $Y$ is regular on a single short band disjoint from them. Each
band is contained in one box and has length less than $\log 2$.
For each $p\notin S$ choose one summand $P[p]$ of $P$ or zero. Set
\[
 \mathcal R_{\rm omit}=
 \sum_{p\notin S}\bigl(C_p(P-P[p],Y)+C_p(Y,P-P[p])\bigr).
\]
For every $\delta>0$,
\begin{equation}\label{den:one-band-ineq}
 \Delta\mathcal B(P,Y)\ge
       -\delta^{-1}H(P)-\delta H(Y)-\mathcal R_{\rm omit}.
\end{equation}
\end{lemma}

\begin{proof}
Take one actual width $w>\mu(P+\delta Y)$. Define
\[
 \Xi(X)=H(X)-(\mu X)(\nu X)
       =\lim_{w\to\infty}\bigl(h_w(X)-w\nu X\bigr).
\]
Use Proposition~\ref{sec:loss} with $P$ as the old condition and
$\delta Y$ as the single new band. Restrict the evaluation into the
new slot quotient to the saturated representative of $K_w(P)$.
Its generic kernel is $K_w(P+\delta Y)$, so the drop in rank is
$\delta\mu Y$, the full rank of the new quotient.
For each prime the old band $P[p]$ gives a lower bound for the
local loss of this fixed map. Its source still imposes all of $P$
when $P[p]$ varies. We can therefore sum these bounds in the
degree inequality for one map. The new band has no contact with itself and
$\xi(\delta Y)=\Xi(\delta Y)$ by \eqref{sec:slot}. Letting
$w\to\infty$ gives
\[
 \Xi(P+\delta Y)\le \Xi(P)+\Xi(\delta Y)
   -\delta\sum_{p\notin S}\bigl(C_p(P[p],Y)+C_p(Y,P[p])\bigr).
\]
Adding the product of mass and first moment, and using homogeneity,
we obtain
\[
 0\le H(P+\delta Y)\le H(P)+\delta^2 H(Y)
        +\delta\Delta\mathcal B(P,Y)+\delta\mathcal R_{\rm omit}.
\]
Dividing by $\delta$ proves the assertion.
\end{proof}

Take the old profile $P$ of \eqref{den:mean}. Choose
$b>2\|\chi_V\|_\infty+1$ and use in turn the new bands
\begin{equation}\label{den:targets}
 F_{Y^\pm}(t,k)=f(t-T)\bigl(b\pm\chi_V(k)\bigr).
\end{equation}
The support radius of each band is at most $3r/8$. They satisfy
the regularity and length conditions of Lemma~\ref{den:one-band} by
Lemma~\ref{sec:cost} and the choice of $r$.
For fixed $N,T$ there is a choice of $P[p]$ such that for either sign
\begin{equation}\label{den:omit}
 0\le\mathcal R_{\rm omit}\le
 \frac{C}{p_0}
 \sum_{\substack{p,\ j\ge3\\ j\log p\ge a_1-T-r}}
           (\log p)p^{-j/2}\longrightarrow0
      \quad(J\to\infty).
\end{equation}

To prove this, write $d_s=|s-T|$ for the distance from an old centre
$s$ to the new one. A contact at power $j$ requires
$|d_s-j\log p|<r$. Give priority to $s=0$ whenever it satisfies
this test for any $j$. In that case $\log p<T+r$ and every other
distance is larger than $2(T+r)+r$ by \eqref{den:spacing}. Otherwise
choose an old band passing the test for $j=1$ or $2$, if one exists.

There is at most one such remote band. For different spacings the
larger distance exceeds twice the smaller by more than $3r$.
For a common spacing $a_i$ we have
$d_{ma_i}=|m|a_i-\operatorname{sgn}(m)T$. At equal powers two distinct
distances differ by at least $\min(2T,a_i-2T)>2r$. For a first power
and a second power the test would require
$|2d_{ma_i}-d_{m'a_i}|<3r$, whereas
\[
 \begin{aligned}
 |2d_{ma_i}-d_{m'a_i}|
 &=\big|(2|m|-|m'|)a_i+
       (\operatorname{sgn}(m')-2\operatorname{sgn}(m))T\big|\\
 &\ge\min(T,a_i-3T)>3r .
 \end{aligned}
\]
Thus every omission comes from a remote band and a power $j\ge3$.
The total remote weight is at most $1/p_0$ and the shapes are fixed,
so \eqref{den:contact} gives \eqref{den:omit} by convergence of
$\sum_p(\log p)p^{-3/2}/(1-p^{-1/2})$.

\subsection{The comparison with the scalar density}

For $B=\one,V$ set
\begin{equation}\label{den:kernels}
 K_B(T)=\int_\R e^{iT\gamma}|\widehat f(\gamma)|^2
                                     g_B(\gamma)\,d\gamma .
\end{equation}
Both kernels are bounded, continuous, real and even by \eqref{bd:measure}
and the symmetry of the corresponding measures.

\begin{proposition}\label{den:comparison}
For the fixed $f,b,c$ above,
\begin{equation}\label{den:signs}
 b K_{\one}(T)\pm c^{-6}K_V(T)\ge0
 \qquad(T>4r).
\end{equation}
In particular $|K_V(T)|\le b c^6 K_{\one}(T)$ in this range.
\end{proposition}

\begin{proof}
Write $F_P=u_0+u_1 h_0$ for the profile of \eqref{den:mean}.
Using \eqref{den:orthogonality} in both orders of the mixed contacts
in \eqref{den:mixed} gives
\begin{equation}\label{den:polarization}
 \begin{aligned}
 \Delta\mathcal B(P,Y^\pm)
 &= b\,\Re\int e^{iT\gamma}\overline{\widehat f(\gamma)}
                          \widehat u_0(\gamma)\,dZ_{\one}(\gamma)\\
 &\quad{}\pm\Re\int e^{iT\gamma}\overline{\widehat f(\gamma)}
                          \widehat u_1(\gamma)\,dZ_V(\gamma).
 \end{aligned}
\end{equation}
The two orders cancel the factor $1/2$ in the quadratic form.
In particular the measure paired with $\widehat u_1$ here is
$Z_V$, while the energy bound for $P$ uses $Z_D$. By
\eqref{den:dominate},
\[
 \int |\widehat u_1|^2\,d\Sigma_V
 \le C_*\int |\widehat u_1|^2\,d\Sigma_D
 \le 2C_*\mathcal S(P).
\]
The scalar integral of $|\widehat u_0|^2$ against $\Sigma_{\one}$
is at most $2\mathcal S(P)$. Since $\int|\widehat f|^2\,d\Sigma_B$
is finite for both $B$, Cauchy--Schwarz bounds the absolute singular
contribution by $C_f\sqrt{\mathcal S(P)}\le C_f\sqrt{H(P)}$,
uniformly in the spacings and in the choice of sign.
By Lemma~\ref{den:dispersal}, for each fixed $N,T$ the absolutely
continuous contribution converges as $J\to\infty$ to the one obtained
by putting $P=W$. Its value in that limit is the left hand side
of \eqref{den:signs}.

For fixed $\delta>0$ use \eqref{den:one-band-ineq} with the choices
giving \eqref{den:omit}. Move the singular contribution to the right
and bound it by its absolute value. First let $J$ tend to infinity
and then $N$ tend to infinity through multiples of four. By
\eqref{den:zero-energy} the resulting lower bound is $-\delta H(Y^\pm)$.
These two energies are finite for fixed $T$. Letting $\delta$ decrease
to zero proves both inequalities.
\end{proof}

\subsection{Exponential decay and the germ}

\begin{lemma}\label{den:decay}
Write $C_f(x)=\int_\R f(y)f(y+x)\,dy$. For $T>4r$,
\begin{equation}\label{den:scalar}
 \begin{aligned}
 K_{\one}(T)
   &=\int_0^\infty C_f(T-t)\frac{e^{-t/2}}{1-e^{-2t}}\,dt\\
   &\quad+\sum_{p\in S}\sum_{j\ge1}
            (\log p)p^{-j/2}C_f(T-j\log p).
 \end{aligned}
\end{equation}
Consequently $|K_V(T)|\ll_{f,b,c,S,r}e^{-|T|/2}$ on $\R$.
\end{lemma}

\begin{proof}
In the scalar explicit formula of Section~\ref{sec:boundary}, the
two poles are accounted for by the $\cosh$ term. With
$\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$ the density is
\[
 g_{\one}(\gamma)
  =-\frac1\pi\Re\frac{\Gamma_{\R}'}{\Gamma_{\R}}(1/2+i\gamma)
    +\frac1\pi\sum_{p\in S}\sum_{j\ge1}
                  (\log p)p^{-j/2}\cos(j\gamma\log p).
\]
For the first term use, for $\Re w>0$,
\[
 \frac{\Gamma'}{\Gamma}(w)
  =-\gamma_{\rm E}+
     \int_0^\infty\frac{e^{-v}-e^{-wv}}{1-e^{-v}}\,dv ,
\]
where $\gamma_{\rm E}$ is Euler's constant. Subtract the value of
the first term at $\gamma=0$ and put $w=1/4+i\gamma/2$, $v=2t$.
The difference is
\[
 \frac1\pi\int_0^\infty
        \bigl(\cos(\gamma t)-1\bigr)\frac{e^{-t/2}}{1-e^{-2t}}\,dt .
\]
This expression can be integrated against
$e^{iT\gamma}|\widehat f(\gamma)|^2$ in either order, since
$\int_0^1 |1-\cos(\gamma t)|\,dt/t\ll\log(2+|\gamma|)$
and $\widehat f$ decreases rapidly. Fourier inversion gives
\[
 \int_\R e^{iT\gamma}|\widehat f(\gamma)|^2\cos(\gamma t)\,d\gamma
    =\pi\bigl(C_f(T-t)+C_f(T+t)\bigr).
\]
The support of $C_f$ lies in $[-3r/4,3r/4]$. Thus $C_f(T)=0$ and
$C_f(T+t)=0$ for $T>4r$ and $t\ge0$. This removes the constant terms
and proves \eqref{den:scalar}, including the contributions of the
excluded primes. In the integral $|T-t|\le3r/4$, and for each
$p\in S$ only a bounded number of $j$ have $|T-j\log p|\le3r/4$.
All terms are nonnegative and their sum is $O_{f,S,r}(e^{-T/2})$.
Now apply Proposition~\ref{den:comparison}, evenness and boundedness
on compact sets.
\end{proof}

\begin{theorem}\label{den:germ}
Under the hypotheses of this section there exist $\epsilon>0$ and
a function $G$ holomorphic for $|\gamma|<\epsilon$ such that,
on the real interval $(-\epsilon,\epsilon)$,
\[
 dZ_V(\gamma)=A\delta_0+G(\gamma)\,d\gamma .
\]
There is a function $B$ holomorphic in a disc about zero such that
on the part of this disc with $\Re z>0$ one has
\begin{equation}\label{den:remainder}
 \frac{(L^S)'(E/F,1+z)}{L^S(E/F,1+z)}
         =\frac{A}{z}+B(z).
\end{equation}
\end{theorem}

\begin{proof}
Lemma~\ref{den:decay} makes the integral
\[
 W_0(\zeta)=\frac1{2\pi}\int_\R e^{-i\zeta T}K_V(T)\,dT
\]
locally uniformly convergent and holomorphic for $|\Im\zeta|<1/2$.
By Fourier inversion in \eqref{den:kernels},
$W_0(\gamma)=\widehat f(\gamma)\widehat f(-\gamma)g_V(\gamma)$ for
almost every real $\gamma$. Both factors multiplying $g_V$ are
entire and equal one at zero. Their product is nonzero on a small
disc, where the quotient defines $G$. Together with Lemma~\ref{den:gap}
this gives the asserted measure identity.

Choose $0<a<\epsilon$ so small that $G$ is holomorphic in a neighbourhood
of the closed disc of radius $a$. Split the integral in
\eqref{bd:transform} at $[-a,a]$. For $|z|<a/2$ the contribution
from $|\gamma|>a$ is holomorphic by rapid decrease of $\Psi$ on
vertical strips and \eqref{bd:measure}. In the remaining part write
\[
 \frac{\Psi(u)}u=\frac1u+\frac{\Psi(u)-1}u,\qquad u=z-i\gamma.
\]
The second summand extends to an entire function since $\Psi(0)=1$.
The atom in the first gives $A/z$. For the density its contribution
is
\[
 \int_{-a}^a \frac{G(\gamma)}{z-i\gamma}\,d\gamma .
\]
When $\Re z>0$ the pole $\gamma=-iz$ lies strictly below the real
axis. We may therefore deform the oriented segment from $-a$ to $a$
to the upper semicircle of radius $a$ with the same endpoints.
On that arc $|z-i\gamma|\ge a/2$ for $|z|<a/2$, giving a holomorphic
function on the entire smaller disc. This proves \eqref{den:remainder}.
\end{proof}

So far $A$ is the nonnegative mass assigned to zero. Recovering a
holomorphic function at the centre from
\eqref{den:remainder} requires $A$ to be an integer.

\section{The mass at zero and the order of vanishing}\label{sec:integrality}

Write $a_\pi=Z_\pi(\{0\})$ and recall that
$A=\sum_{\pi\in\mathcal I}n_\pi a_\pi$.  The logarithmic derivative in
Section~\ref{sec:density} has residue $A$.  At this stage $A$ is a
nonnegative real number.  To integrate across the centre we shall prove
that it is an integer.  We use the volume argument of
\cite[Chapter~8]{II} up to the determinant formula, with two changes.
The translates of a coefficient on the stabilizer require all the
matrix coefficients of the induced representation.  Also, the exponent
in the determinant has to remain real until the formula itself has been
proved.

\subsection{Waves with matrix coefficients}\label{int:matrix}

The absence of singular support near zero off the origin, proved in
Section~\ref{sec:density} for $D=\bigoplus d_\pi\pi$, holds for each
constituent by positivity of the singular parts.  The density $g_V$ is
bounded there.  Since every $g_\pi$ has a common local lower bound by
\eqref{bd:measure} and every $n_\pi$ is positive, the relation
$g_V=\sum n_\pi g_\pi$ gives an upper bound for each $g_\pi$ as well.
Upon decreasing $\eta>0$, we therefore have
\[
 Z_\pi|_{(-\eta,\eta)}=a_\pi\delta_0+g_\pi(\gamma)\,d\gamma,
 \qquad \|g_\pi\|_{L^\infty(-\eta,\eta)}\ll 1
 \qquad(\pi\in\mathcal I\cup\{\one\}).
\]
Here $a_{\one}=0$ and the scalar bound follows from the scalar
explicit formula.  For $L\ge1$ this implies
\begin{equation}\label{int:tail}
 \int_{\gamma\ne0}\min\{1,4/(L\gamma)^2\}\,d|Z_\pi|(\gamma)
       \ll L^{-1}.
\end{equation}
Inside the interval substitute $u=L\gamma$.  Outside it the integral
of $\gamma^{-2}$ against the variation is finite by the bound on unit
intervals in \eqref{bd:measure}.

For a real profile $P$ put
\[
 Q_{\pi,\gamma}(P)
   =\int_{\R\times K}F_P(t,k)e^{-i\gamma t}\pi(k)\,dt\,dk,\qquad
 Q_\pi(P)=Q_{\pi,0}(P).
\]
The tuple $Q(P)$ omits the trivial representation.  To specify its
real structure choose antiunitary intertwiners $J_\pi$ from $\pi$ to
the chosen representative of $\bar\pi$, mutually inverse for distinct
classes.  For a self-conjugate class $J_\pi^2=\pm1$.  Write
\[
 \begin{split}
 \mathcal A&=\{(M_\pi)_{\pi\in\mathcal I}:
     M_\pi\in\End_{\C}(V_\pi),\
     M_{\bar\pi}=J_\pi M_\pi J_\pi^{-1}\},\\
 \|M\|_a^2&=\tfrac12\sum_{\pi\in\mathcal I}a_\pi
                         \Tr(M_\pi M_\pi^*).
 \end{split}
\]
The reflection law gives $a_{\bar\pi}=a_\pi$.  The null space of this
seminorm consists of the tuples supported on the blocks of weight zero,
so it is a two-sided ideal stable under adjoint.  Denote the quotient
by $\mathcal A_+$.  We use the same notation for a tuple and its image
when computing its norm.  Reversal sends $Q(P)$ to $Q(P)^*$, and right
translation $P_y(x)=P(xy^{-1})$ gives
\begin{equation}\label{int:translation}
 Q_\pi(P_y)=Q_\pi(P)e^{v/2}\pi(k),\qquad y=(v,k).
\end{equation}
Both operations descend to the quotient.

A wave, or a finite sum of waves, will have the form
\begin{equation}\label{int:shape}
 F_P(t,k)=\sum_j\frac{\one_{I_j}(t)}{L_j}(b_j+f_j(k)),\qquad
 L_j=|I_j|\ge1,\qquad \delta(P)=\sum_j b_j L_j^{-1/2}.
\end{equation}
The intervals are bounded and open.  Each $f_j$ is a real linear
combination of real and imaginary parts of matrix coefficients of
$\mathcal I$, with $\|f_j\|_\infty\le b_j/2$.  Its mean is zero since
$\mathcal I$ omits $\one$.
We allow overlaps and retain the indicated decomposition in $\delta$.
Every $M\in\mathcal A_+$ occurs as $Q(P)$ for a single wave.  Take its
lift that vanishes on the blocks of weight zero and use
\[
       f_M(k)=\sum_{\pi\in\mathcal I}d_\pi
                          \Tr(M_\pi\pi(k)^*).
\]
Conjugation and the relations defining $\mathcal A$ make this function
real.  Schur orthogonality gives $\int_K f_M(k)\pi(k)\,dk=M_\pi$.
We may take $b=2\|f_M\|_\infty\ll\|M\|_a$ for this lift.

\begin{lemma}\label{int:energy}
Every sum in \eqref{int:shape} is regular.  For every effective width
$v>0$,
\begin{equation}\label{int:waves}
       0\le E(P,v)-\|Q(P)\|_a^2\le C\delta(P)^2 .
\end{equation}
The constant depends only on the fixed system and coefficient space.
\end{lemma}

\begin{proof}
Use the angular average of the contact form in \eqref{bd:pair},
denoted here by $\mathcal B_{\rm av}$.  Thus
\[
 \mathcal B_{\rm av}(P)=\frac12
    \sum_{\pi\in\mathcal I\cup\{\one\}}
       \int_{\R}\|Q_{\pi,\gamma}(P)\|_{\rm HS}^2\,dZ_\pi(\gamma).
\]
A single summand of \eqref{int:shape} has transform of norm at most
$C b_j\min\{1,2/(L_j|\gamma|)\}$.  By \eqref{int:tail} and the triangle
inequality in $L^2(|Z_\pi|)$ off zero, its sum contributes at most
$C\delta(P)^2$ there in absolute value.  At zero the contribution is
exactly $\|Q(P)\|_a^2$.  The short interval estimate
of Lemma~\ref{sec:cost} applies to the fixed coefficient space
and its pairwise products.  On each short grid interval $J$ the bound
for the cost is $C(\sum_{j:I_j\cap J\ne\varnothing} b_j/L_j)^2$.
Taking the $\ell^2$ norm before squaring and summing gives
$O(\delta(P)^2)$, since $I_j$ meets $O(L_j)$ grid intervals.
This proves regularity and, by Proposition~\ref{sec:loss} with empty
initial profile, the upper bound.  In passing to the averaged form we
use invariance of the energy under a common right translation in $K$.

For the lower bound keep the actual width $w=v+\mu P$ fixed and set
$E_w(B)=E(B,w-\mu B)$.  Add a single wave $W_L$ realising $-Q(P)$,
with fixed amplitude and interval $(T,T+L)$ starting to the right of
the support of $P$.  Then $\mu W_L=O_T(L^{-1})$, so for large $L$
both energies below are defined at the same $w$.  Applying the
contact comparison with $P$ as initial profile gives
\[
 -E_w(P)\le E_w(P+W_L)-E_w(P)
 \le \mathcal B_{\rm av}(P+W_L)-\mathcal B_{\rm av}(P)+O_P(L^{-1}).
\]
Indeed, the new short interval costs sum to $O_P(L^{-1})$.
For the omitted mixed contacts the absolute error is bounded by
\[
  2\|F_P\|_1\|F_{W_L}\|_\infty
       \sum_{\log p\le\operatorname{diam}_t(\supp P)}
                      \frac{\log p}{\sqrt{p}-1}.
\]
Here one first combines the terms in $(\mu B)(\nu B)$ with the
contacts, since $\nu W_L$ can grow.  Off zero the transform of
$W_L$ tends to zero in each of the preceding $L^2$ spaces.  The
atom of the trivial representation has weight zero, and on every
other block of positive weight the two matrices cancel at zero.
The right side therefore tends to $-\|Q(P)\|_a^2$.
\end{proof}

\paragraph{Inner approximations at the length threshold.}
When a window of length one is trimmed, the new interval has
length less than one. For the inner approximations below we may
use any $L_j>0$ in \eqref{int:shape}, with \eqref{int:waves}
and the same dependence of the constant after replacing $\delta$ by
\[
             \delta_*(P)=\sum_j \frac{b_j}{L_j}
                                      \sqrt{\max(1,L_j)} .
\]
Indeed, each window meets $O(1+L_j)$ intervals of the fixed grid.
For $0<L\le1$ the Fourier estimate follows from
\[
  \min\{1,2/(L|\gamma|)\}\le \frac{3}{L\sqrt{1+\gamma^2}},
  \qquad \int_\R\frac{d|Z_\pi|(\gamma)}{1+\gamma^2}<\infty .
\]
The lower bound still uses a single long wave with the original
profile fixed.

For $0<\alpha<1/4$ trim each interval symmetrically to length
$(1-\alpha)L_j$ and multiply $(b_j,f_j)$ by $(1-\alpha)^2$.
On its retained interval each term is now $1-\alpha$ times its
old value. The closure of each retained interval lies inside the
original one. Thus even at a new endpoint the upper limit of the
sum is at most $1-\alpha$ times the original value there, which is
positive on the new support after omitting zero terms. This gives
compact containment for finite sums, including overlapping windows.
Both masses $\mu P$ and $\nu P$ are recovered from below as
$\alpha\downarrow0$, and $\delta_*$ does not increase.

\subsection{The algebra selected by the stabilizer}\label{int:stabilizer}

Use the alternatives of Lemma~\ref{loc:types}.  In a basis in which the
circle, when present as a component, lies in $\C\subset\HH$, put
\begin{equation}\label{int:types}
 (\mathbb D,r_0,c_d)=
 \begin{cases}
   (\HH,A,4d),& H_o\text{ irreducible over }\C,\\
   (\C,A/2,2d),& h(U)\text{ a circle}.
 \end{cases}
\end{equation}
For $q\in\mathbb D$ set $b_q(k)=c_d\Re(q\overline{h(k)})$ on $U$
and zero elsewhere.  Define $B_\pi(q)=\int_K b_q(k)\pi(k)\,dk$.
These functions have mean zero and lie in the coefficient space of
\eqref{int:shape}.  In fact integration over $U$ introduces the
factor $1/d$.  In the first case
$4\Re(q\overline{h(k)})=2\Tr(qH_o(k)^*)$ in the complex matrix
model of $\HH$.  By Schur orthogonality $B_\pi(q)$ acts as $q$ on
each copy of $H_o$ in $\pi|_U$ and vanishes on its orthogonal
complement.  In the second case, writing $\chi=h$, it acts as $q$
on the $\chi$ space and $\bar q$ on the $\bar\chi$ space, and as zero
elsewhere.  The multiplicity of $H_o$ in the first case and the sum
of the two weight multiplicities in the second are both $n_\pi$ by
Frobenius reciprocity.  This computation also gives zero outside
$\mathcal I$ and proves the coefficient assertion by Fourier inversion.
In particular
\begin{equation}\label{int:algebra}
  B(q)B(q')=B(qq'),\qquad B(q)^*=B(\bar q),\qquad
  \|B(q)\|_a^2=r_0|q|^2 .
\end{equation}
The factor $1/2$ in the norm cancels the complex dimension two of a
quaternionic block.  In the circle case each weight has dimension one.
A wave with angular part $b_q$ can use the constant $8d|q|$ on all of
$K$.  Restricting this constant to $U$ could introduce further
nontrivial representations.  We will use only the corner with unit
$B(1)$ at the ends of a variation.  In the intervening projections
\eqref{int:translation} must be applied in $\mathcal A_+$.

\subsection{The ordinary section estimates}\label{int:ordinary}

Here are the precise geometric inputs to the variation.  We spell them
out because the assertion about waves for a rational elliptic curve in
\cite[(8.2)]{II} has already used its analytic rank.  We use
\eqref{int:waves} in its place.

Use the ordinary sections of \cite[Section~8.1]{II} on $\R\times K$.
For the common diagonals use the lower semicontinuous profiles
of that construction. A Borel increment is allowed when the
two endpoint profiles meet the stated hypotheses
\cite[source lines 44320--44323 and 46315--46324]{II}.
At vertices with actual widths $w_i$ impose diagonal conditions on
ordered edges $i\to j$, with $P_{ji}=\check P_{ij}$.  The diagonal for
$P_{ij}$ is the intersection of the sums of the two kernel cylinders
for $F_1,F_2$ satisfying
\[
     R(u)F_1(u)+R(v)F_2(v)\le R(v)P_{ij}(vu^{-1})
       \quad\text{if }F_1(u)F_2(v)>0,\qquad R(t,k)=e^t .
\]
A cylinder means extension by the full remaining factors.  Besides the
common diagonals we allow the fixed background of that section.  Thus
there may be spectator factors subject to a cut $B_0$ of finite degree
and additional conditions formed by adding a fixed profile to a common
one and imposing the resulting diagonal modulo a fixed spectator cut
of finite degree disjoint from the edge.  An edge to a spectator has
zero common profile.  In the absence of spectators put $|B_0|=1$.
Write $V_{\rm ord}$ for the normalised rank of the section and set
\[
           k_i=w_i-\sum_{j\ne i}\mu P_{ji}.
\]
On deleting a vertex we remove its incident conditions and keep all
remaining $k_i$ fixed.  A probe is a new vertex with common edges only.
For a probe of effective width $t$ write $V_{\rm ord}(t)$ for the
augmented volume and $\mathcal L_t=tV_{\rm ord}-V_{\rm ord}(t)$.
We extend the numerical volume by zero whenever an actual
width is nonpositive. This convention also applies to a
shifted width in $V_*(\lambda)$ below. We form the cut $Y_i(y)$
only when the actual widths of all remaining factors are positive
\cite[source lines 44444--44446 and 45807--45809]{II}.

\begin{proposition}[Ordinary comparisons]\label{int:comparisons}
In the common arithmetic system of Proposition~\ref{sec:transport}
the following comparisons hold for the finite diagrams just
described, including diagrams after adjoining probes. The spectator
bundles are neutral and the background cuts have finite degree.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The integration, deletion and approximation rules of
\cite[(8.12), (8.17)--(8.20)]{II} hold.  In particular, on replacing
the diagonals out of $i$ by the corresponding kernels translated by
$y$ at their other ends, the resulting cut $Y_i(y)$ satisfies
\[
 V_{\rm ord}=\lim_{R(y)\to\infty} H_R(Y_i(y),w_i),\qquad
 H_R(M,w)=\sup_{X\subseteq M}\{\deg(X)/R(y)+w|X|\}.
\]
Here $|X|$ is normalised rank.  For fixed incident profiles and
compactly contained smaller profiles, the upper estimate (8.20)
for a cut $M$ on the other factors has error
$\epsilon |M|-C_\epsilon\deg(M)/R(y)+o(1)$ above the rank with the
smaller incident conditions imposed on $M$.  The constant is independent
of the other widths, with the limit first taken at fixed widths.
An extra kernel at a vertex subtracts its mass from the actual width.
The volume is continuous under increasing exhaustion of profiles,
factors over disjoint systems without common spectators and vanishes
if any $k_i\le0$.  It is convex separately in $k_i$ with secant
slopes between zero and $V_{{\rm ord},-i}$.
\item Projection onto a layer obeys \cite[(8.24)]{II}.  If $P_i$ on
$i\to\text{probe}$ is increased by $h'\ge0$ at fixed actual widths,
the drop of volume is at most
$\int V_*(\lambda)\,d\sigma(\lambda)$.  Here $\sigma$ is the slope
measure of $K_W(P_i)/K_W(P_i+h')$ at the actual probe width $W$,
with both endpoints regular.  The output $V_*(\lambda)$ removes
the probe, shifts $w_i$ by $\lambda$ and adds on $i\to j$ any
profile allowed with $h'$ by the rectangle condition on
$j\to\text{probe}$, at every occurrence of that edge.
\item The width comparison of \cite[(8.26)]{II} holds. For $s>0$
suppose $E(P,s)<\infty$. Adding $P$ on $i\to j$ and increasing
$k_j$ by $s$ gives, for positive initial effective widths,
\[
       \frac{V_{\rm new}}{k_j+s}\ge
       \frac{V_{\rm old}(k_i-E(P,s)/s)}{k_j}.
\]
Only the indicated width varies on the right.
\item The two projection bounds \cite[(8.32)--(8.33)]{II} hold.
For $0<t<T$ and a difference $\Delta$ of step $s>0$ in $k_i$
(larger value minus smaller),
\begin{equation}\label{int:projection}
 \Delta V_{\rm ord}(T)
 \le (T-t)\Delta V_{\rm ord}+s V_{{\rm ord},-i}(t).
\end{equation}
For two lists of additions to the probe edges with disjoint supports
on each edge, let $u,v$ be the respective vectors of costs at the
base.  Suppose the costs at the probe are each less than $t$.  Write
$\mathcal L',\mathcal L''$ for the two losses after the respective
additions at the actual widths of the problem with effective probe
width $T$.  Then, with $\Delta_u f(k)=f(k)-f(k-u)$,
\begin{equation}\label{int:box}
 \mathcal L_T-\mathcal L_t
   \le\mathcal L'+\mathcal L''+(T-t)\Delta_u\Delta_v V_{\rm ord}.
\end{equation}
Sending $t$ to zero in \eqref{int:projection} gives monotonicity of
the loss in the base widths.  The secant bound at the probe and
vanishing at zero give monotonicity in $T$ and nonnegativity.
\end{enumerate}
\end{proposition}

\begin{lemma}[Intervals and spectators]\label{int:transfer}
In the setting of Proposition~\ref{int:comparisons}, rational
intervals satisfy the integral image inequality and the tensor
rule for slope measures. The visible cuts needed for the comparison
remain visible on taking cylinders with a fixed neutral spectator.
The calculations can be performed in a full system.
\end{lemma}

\begin{proof}
An interval between rational cuts is represented by the quotient
of their saturated representatives. It is a bundle. For an integral
map of bundles the sum of the degrees of its kernel and saturated
image exceeds the source degree by the length of the torsion
between the actual and saturated images \cite[(5.2)--(5.3)]{I}.
Tensor product is exact in each variable on the generic fibre.
In the integral category, tensoring with a bundle is exact, and a
short exact sequence of bundles stays exact after tensoring with any
object \cite[source lines 31219--31225 and 31290]{I}.
Thus the lower sets of a product of saturated flags have the
saturated representatives and tensor grades of \cite[source
lines 31294--31304]{I}. The rule for tilted slope laws in
Proposition~\ref{sec:transport}, with the empty tilt, gives
convolution on these quotient bundles
\cite[source lines 31403--31412 and 45807]{I}.

Every cut of finite degree is rational. Forming a cylinder with
a bundle multiplies the rank distance by its rank, hence preserves
the closure of rational cuts. This also gives the matching
estimates with a fixed spectator \cite[source lines 46159--46163]{I}.
If the ambient system after extension is not dense, restrict its
generic category to intervals of visible cuts and to maps with
visible graphs. Rational representatives and the integral category
are unchanged. The resulting system is dense, hence full, and
the inclusion back into the ambient system is a strong extension
\cite[source lines 32400 and 32429--32438]{I}. The projectors,
kernel cuts and sections used here lie in this category by their
construction from rational cuts, finite lattice operations and
rank limits. Their degrees and section spaces are preserved by
the inclusion, by \cite[(5.22) and Corollary~10.20]{I} and
Section~\ref{sec:sections}. This supplies the interval rules used
in \cite[source lines 45531--45538]{II}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{int:comparisons}]
We use Lemma~\ref{int:transfer} throughout.
We describe the argument for arbitrary background conditions.  The
point of treating the spectators is the uniformity of the estimate in
(i) when actual widths at other vertices become large.

\emph{One distinguished vertex.}
Let $T$ be its factor, of width $w$.  In the product of the other
factors fix a finite degree cut $M$.  Denote the incident conditions
by $D(P_j)+A_j$, where $A_j$ is on factors disjoint from the edge,
including $A_j=0$ for a common condition.  Repeated occurrences of
one other vertex are allowed.  Let $S_0$ be their intersection with
$M$, and $Y(y)$ the intersection on replacing $D(P_j)$ by
$K_j((P_j)_y)$.  A superscript minus replaces each $P_j$ by
$P_j^-\Subset P_j$.  Write $d_R=\deg/R(y)$, and put
\[
             c=-d_R(M)-\sum_j d_R((A_j)_{\rm cyl}).
\]
The cylinders here are taken on the product away from $T$.
At first let all profiles be regular.  Use a focus $F$ at the
identity, with $m=\mu F$, $b=\nu F\sim m$, and let $T_0=K_w(F_y)$.
Take $L=T$, or take a fixed regular extra kernel $L$ on $T$ and
$y=(n,1)$ with $n\to\infty$ after fixing the focus.  In the latter
case also impose $L$ in $S_0$ and $S_0^-$.  Write
$u=|L|>0$, $N=L\cap T_0$ and $J_0=L/N$.  The focus estimates in
Proposition~\ref{sec:transport} give
\[
 |J_0|=m,\qquad
 \int|\lambda-u|\,d\sigma_{J_0,R}(\lambda)=o(m),\qquad
 d_R(N)+b|N|=o(m).
\]
Here the slopes are divided by $R(y)$, and the errors in the case
$L=T$ are uniform in $y$.  These are precisely the estimates
\cite[(8.14)]{II}.

Lift $J_0\otimes X$ to $L\otimes M$ for an optimiser $X$ of
$H_R(Y(y),u)$.  The lift has value
$|N|d_R(M)+m H_R(Y(y),u)+o(m)|M|$ for the objective
$d_R+b|\cdot|$.  For the $j$th condition it is contained in
$T_0+K_j((P_j)_y)+A_j$.  Put $U_j=T_0+K_j((P_j)_y)$ on the
two indicated factors.  By \cite[(10.17)]{I} and transport, the
slopes on $U_j/(U_j\cap D(P_j^-))$ are at most $-b$ in the
rescaled units.  In imposing $D(P_j^-)+A_j$, the discarded image maps
integrally into the tensor product of this quotient with the spectator
quotient by $A_j$.  The latter has nonnegative slopes.  By convolution,
the loss in the objective is at most $-w\,d_R((A_j)_{\rm cyl})$.
This works on successive intersections, including when two conditions
involve the same edge.  Conversely, projection to $J_0$ sends $S_0$
into $J_0\otimes Y^-(y)$ by the other inclusion of
\cite[(10.17)]{I}.  Its kernel has nonpositive objective, since
$T_0$ has slopes at most $-b$.  The degree of $S_0$ in these units is
at least $-wc-o(m)|M|$ by supermodularity and neutrality.
The two bounds give
\[
 \begin{aligned}
 m H_R(Y(y),u)&\le b|S_0^-|+wc+o(m)|M|,\\
 b|S_0|&\le m H_R(Y^-(y),u)+wc+o(m)|M|.
 \end{aligned}
\]
The thinness needed for \cite[(10.17)]{I} depends on the incident
pairs alone.  This proves the uniform assertion in (i), by choosing
the focus before the remaining widths.

Between compactly contained profiles insert regular inner
approximations as in Section~\ref{cv:widths}.  At fixed widths the
rank changes for the diagonals tend to zero by continuity under
exhaustion.  For capacity, intersection with any common cut only
decreases the change between nested domains, by supermodularity.
For the following capacity arguments, including projection and
width change, the tensor identity is needed for an arbitrary
cut $Y$, possibly of degree $-\infty$. For a bundle $B$ it reads
\[
    H_R(B\otimes Y,t)=\int H_R(Y,t+\lambda)\,
                              d\sigma_{B,R}(\lambda).
\]
Apply the slope formula with a finite penalty off $Y$ and
send the penalty to infinity. The unpenalized capacity gives
an integrable majorant by the first moment bound on the slope
measure \cite[(10.40), source lines 46547--46551]{I}%
\cite[source lines 45875--45886]{II}.
For a single condition one has
\[
 H_R(K_j((P_j)_y)+A_j,u)
   =u|(A_j)_{\rm cyl}|+|Q_j|\mathcal H(K_j(P_j),u)+O(c),
\]
where $Q_j$ is the complementary product modulo $A_j$.
Indeed, passing to the quotient and lifting optimisers costs at most
$-d_R((A_j)_{\rm cyl})$, and replacing the slopes of $Q_j$ by zero
in the convolution costs at most the same amount.  This proves the
capacity approximation by continuity on decreasing cuts, also when
the limiting kernel has infinite cost.  Now let $R(y)$ tend to infinity
at fixed widths.  The preceding bounds give the integration formula
and deletion of an extra regular kernel, and $L^1$ approximation gives
deletion for arbitrary Borel kernels.  The upper bound on secant slopes
follows by dropping the additional incident conditions and deleting
the common translated kernels.  The rank left on the other factors
is $V_{{\rm ord},-i}$.  This proves (i), with the remaining continuity
and product statements following as in
\cite[source lines 45824--45873]{II}.

\emph{Projection and width change.}
The proof of Lemma~\ref{cv:layer} applies in the presence of all these
conditions.  Integrate at $i$ using (i).  Modulo each spectator cut
the projection on the layer leaves the increased kernel at $j$ by
the increment form of the rectangle rule.  These containments hold
simultaneously since they concern the same projection, and the
unaffected conditions persist by exactness.  The rescaled slopes of
the layer are unchanged by translation.  The capacity bound for an
integral map and convolution give (ii), passing to the limit by the
finite first moment of the layer slopes.

For (iii) use the proof of \eqref{cv:drop} with $X=i$, $Y=j$ and
$Z'$ the auxiliary probe, with $B$ there equal to the added $P$.
The initial Jensen bound at $X$ is now
$t V_{\rm old}(k_i-E(P,t)/t)$ for the probe width $t$.
The upper bound on the loss per unit focus mass follows from (ii),
using a smaller reverse profile and then exhausting it.  For the lower
bound the left flag is on the whole old product away from $X$, already
subject to the other conditions.  Work at the fixed translation in
(i), with the slopes divided by its frequency.  In \eqref{cv:grid}
the product ranks still multiply, and in \eqref{cv:rates} the two
rates are bounded by the complementary ambient ranks.  At this point
the widths are fixed.  The simultaneous projection rank estimates
follow from \cite[(10.8)]{I} with spectators.  Indeed tensoring the
matching estimate with a spectator multiplies the error by its fixed
rank before the limit, as in \cite[source lines 45888--45919]{II}.
The lists exhaust both flags since dropping the extra conditions
leaves the common kernels, for which (i) subtracts the entire
effective width.  The argument of Section~\ref{cv:convex} thus gives
the same lower bound $(1/k_j+1/t)$ times the initial volume with the
probe attached.  Refine the flags at fixed focus, take the frequency
limit in (i), then let the focus mass tend to zero.  This gives (iii).

\emph{The two differences.}
For \eqref{int:projection}, project at $i$ onto disjoint thin cells
of total mass $s$ and then at the probe onto cells of total mass
$T-t$.  Separate the two lists in the real coordinate so neither meets
the profiles induced by the other.  Deletion identifies the first
image rank with the left side.  For the joint image, project at the
probe first.  In each probe cell the opposite kernels of slightly
smaller profiles leave the base difference $\Delta V_{\rm ord}$
up to an error tending to zero by (i).  For the kernel of the second
projection work in each $i$ cell.  The opposite kernels there and
the vanishing on the probe cells leave at most $V_{{\rm ord},-i}(t)$
in the limit.  This proves \eqref{int:projection} by adding the two
bounds with their cell masses.  A step across zero can be shortened
to end at zero.

Finally, integrate at the probe over the interval of actual widths
corresponding to $[t,T]$.  At each width the strict slope prefixes
after either addition lie in the original prefix.  Their intersection
has rank at most $V_{\rm ord}(k-u-v)$ by deletion, since the two
additions have disjoint supports on each edge and hence add under
the maximum of the two profiles.  Modularity bounds the original prefix
rank below by the sum of the new ranks less this bound.  Integrating
the prefix ranks gives the volume increments by (i).  For the first
list that increment is at least $(T-t)V_{\rm ord}(k-u)-\mathcal L'$
by nonnegativity of the lower endpoint loss, and likewise for the
second.  Subtraction gives \eqref{int:box}.  This proves (iv).
\end{proof}

\subsection{Centring and control at large widths}\label{int:centering}

For a fixed background, add a wave sum $W_{ij}$ to every occurrence
of $P_{ij}$, with the reverse choice on $j\to i$.  Adjust the actual
widths to keep the effective widths prescribed.  A centring sequence
has convergent effective widths and convergent $Q(W_{ij})$ in
$\mathcal A_+$.  It satisfies
\[
     \sum_{i<j}\delta(W_{ij})\longrightarrow0,\qquad
     \max_{i\prec j}\nu W_{ij}\longrightarrow0
\]
for some ordering $\prec$ of the vertices at each stage.  A wave of
given matrix and amplitude can be placed on $(u,u+L)$ with
\begin{equation}\label{int:mass}
 \mu W=\frac{2b}{L}e^{-u/2}(1-e^{-L/2}),\qquad
 \nu W=\frac{2b}{L}e^{u/2}(e^{L/2}-1).
\end{equation}
Thus we can prescribe all limiting matrices by taking long intervals
sufficiently far to the left in the forward orientation.  The
forward masses $\mu W_{ij}$ may then tend to infinity.

\begin{lemma}\label{int:center}
The volume has a unique limit
on each such sequence.  It is locally Lipschitz in the effective widths
and the matrix entries in $\mathcal A_+$, and agrees with the ordinary
volume when the limiting matrices are zero.
\end{lemma}

\begin{proof}
Here and below all widths held fixed in a deletion are effective
widths.  With $n$ vertices and $k_i\le H_*$ for $H_*>0$, the drop
in ordinary volume when $W$ is added to one edge is at most
\begin{equation}\label{int:drop}
       2|B_0|H_*^{n-1}p(W),\qquad
       p(W)^2=\|Q(W)\|_a^2+C\delta(W)^2 .
\end{equation}
Indeed, Proposition~\ref{int:comparisons}(iii) and \eqref{int:waves}
bound it by
$|B_0|H_*^{n-1}(s+p(W)^2/s)$ for any $s>0$, by the two secant
bounds.  This proves the assertion after minimisation.  A nonpositive
effective width makes both volumes zero.

For zero limiting matrices the lower bound now follows by summation.
For the upper bound take a subsequence with a fixed order and fixed
limiting widths, resetting the latter by the secant bounds.  At the
first vertex $i$ carrying additions, every such addition $N_j$ is
outgoing.  Reset the actual width there to its background value $w$,
at cost $o(1)$ by \eqref{int:mass} and the centring condition.  Omit
temporarily the incident background, leaving the $N_j$ in place.
In the integration rule (i) the opposite cut $M$ then has bounded
rank by deletion, because the only excess widths are the fixed masses
of the omitted profiles.  At the same effective widths, removing all
$N_j$ would give $(w-o(1))|M|$.  Restoring them costs $o(1)$ by
\eqref{int:drop}.  Therefore, for a sufficiently large rescaling
frequency $R$ at each stage,
\[
     H_R(M,w)\ge w|M|-o(1).
\]
A strict optimiser $M_0$ satisfies
\[
  0\le -\deg(M_0)/R+w(|M|-|M_0|)=w|M|-H_R(M,w)=o(1).
\]
Both terms on the left are nonnegative by neutrality and inclusion.
After restoring the incident background, the new strict optimiser lies
in $M_0$ by monotonicity of slope prefixes.  Apply (8.20) of
\cite{II} to $M_0$ with the fixed background at $i$ and smaller
profiles compactly inside it.  The result is at most the rank with
these smaller incident conditions on $M$, plus
$\epsilon |M|+o(1)$.  This uses independence of $C_\epsilon$ from
the other actual widths.  The $R$ limit for both integration formulas
is taken separately at each stage.  Deletion now removes the translated
kernels of the $N_j$ in $M$ and subtracts their exact masses.  The
resulting problem has fewer edges carrying additions.  Induction,
followed by exhaustion of the fixed profiles and
$\epsilon\downarrow0$, proves the upper bound.  This argument uses
only the sizes $p(N_j)$ and the forward first moments, so allows
arbitrary components in the null ideal.

For general limiting matrices $M_{ji}$ take a centring sequence
$W'$ for their negatives using the same orders as a given sequence
$W$.  For a fixed set $Y$ of additions, the volumes for $Y+W+W'$
tend to the one for $Y$ by the zero case.  Starting instead at $W$
and adding $Y+W'$ gives by \eqref{int:drop}
\[
 \limsup V_{\rm ord}(W)\le V_{\rm ord}(Y)
   +2|B_0|H_*^{n-1}
      \sum_{i<j}\bigl(\|Q(Y_{ij})-M_{ji}\|_a^2
                       +C\delta(Y_{ij})^2\bigr)^{1/2}.
\]
Let $Y$ run through a second centring sequence.  This proves uniqueness
and the asserted Lipschitz bound.  The secant estimates in (i) deal with
converging widths.
\end{proof}

Suppose for now that $r_0>0$.  For a Hermitian matrix $D$ over
$\mathbb D$ denote by $\mathcal V(D)$ the centred volume with
$k_i=r_0D_{ii}$ and limiting matrices $M_{ji}=B(D_{ji})$ for
$i\ne j$.  Write
\[
 [x]=xx^*,\qquad D[x,t]=
 \begin{pmatrix}D&x\\ x^*&t/r_0\end{pmatrix},\qquad
 R_t(D,x)=t\mathcal V(D)-\mathcal V(D[x,t]).
\]
In particular the edge from $i$ to the last vertex has limiting
matrix $B(x_i)^*$.  We use the subscript $-J'$ for deletion of all
indices in $J'$ together with their incident conditions.

\begin{lemma}\label{int:large}
The increasing limit $R(D,x)=\lim_{t\to\infty}R_t(D,x)$ is finite
and lower semicontinuous.  If $J'$ contains the support of $x$ and
$I_{J'}$ is the diagonal projection onto it, then
\begin{equation}\label{int:uniform}
 \begin{split}
 R(D,x)&\ll\mathcal V_{-J'},\\
 R(D-r_0^{-1}t^{-1/4}I_{J'},x)
       &\le R_t(D,x)+O(\mathcal V_{-J'}/\log t)\qquad(t\ge2).
 \end{split}
\end{equation}
Besides the fixed system and $r_0$, the constants use only $|J'|$
and upper bounds for $k_i,|x_i|$ on $J'$.  Along centring sequences
with the effective probe width $T$ tending to infinity and the other
data tending to $(D,x)$, one has, for all $\epsilon>0$,
\begin{equation}\label{int:limits}
 R(D,x)\le\liminf\mathcal L_T\le\limsup\mathcal L_T
                         \le R(D+\epsilon I,x).
\end{equation}
Here the probe can have vanishing limiting entries outside $J'$.
\end{lemma}

\begin{proof}
Add $W$ from $i$ to the probe at fixed effective widths.
Proposition~\ref{int:comparisons}(iii) with probe increment $\lambda t$
gives, by monotonicity and the secant estimate at $i$,
\[
 \mathcal L_{\rm new}\le(1+\lambda)
     \bigl(\mathcal L_{\rm old}+V_{{\rm ord},-i}p(W)^2/\lambda\bigr).
\]
Minimising over $\lambda$ bounds the increase in $\sqrt{\mathcal L}$ by
$p(W)\sqrt{V_{{\rm ord},-i}}$.  Apply this one edge at a time from the
empty star and take the centred limit.  By \eqref{int:algebra},
\[
 \sqrt{R_t(D,x)}\le\sqrt{r_0}
       \sum_{i\in J'}|x_i|\sqrt{\mathcal V_{-i}},\qquad
 \mathcal V_{-i}\le\mathcal V_{-J'}
              \prod_{j\in J'\setminus\{i\}}(k_j)_+ .
\]
The supremum of the continuous $R_t$ is lower semicontinuous.  Comparing
with every fixed $t$ gives the lower bound in \eqref{int:limits}.

For the other bound, at each fixed member of the sequence replace the
incident waves by one wave from the probe to each $i\in J'$ with matrix
$B(x_i)$, amplitude $8d|x_i|$ and length at least $\max(T,100)$.
Choose the windows sufficiently far to the left.  The original loss is
at most this new loss plus $o(1)$.  Indeed, adding both the replacement
waves and waves with opposite matrices to the original ones changes the
loss arbitrarily little by Lemma~\ref{int:center} at this fixed $T$,
with the probe first.  Starting with the replacements alone, the
original waves and the opposite waves together have $p=o(1)$, so the
square root estimate gives the claim.  This argument permits base data
converging through the whole algebra $\mathcal A_+$.

Follow the width comparison of \cite[Section~8.10]{II}.
Fix $t_0$ large and increase the effective base widths on $J'$
independently and uniformly in $[0,t_0^{-1/4}]$.  For a step from $t$
to $t'=\min(t^{1.3},T)$ use \eqref{int:box} with two lists of waves,
each cancelling the replacement matrices.  Use disjoint intervals of
length $0.1\log t$ in $[1.6\log t,1.9\log t]$.  By \eqref{int:mass}
the cost of each list at the probe is $O(t^{0.95}/\log t)<t$,
and at each affected base vertex it is $O(t^{-0.8})$.
For each list the combined $p$ on every edge is
$O((\log t)^{-1/2})$, so each resulting loss is
$O(V_{{\rm ord},-J'}/\log t)$.  A single base difference is
$O(t^{-0.8}V_{{\rm ord},-J'})$ by the secant bound.
In averaging the double difference, the two translated boxes have
relative symmetric difference $O(t^{-0.8}t_0^{1/4})=O(t^{-0.55})$.
After multiplication by $t'-t$ this costs
$O(t^{-0.05}V_{{\rm ord},-J'})$.  The deletion volume is constant on
the box.  Summing the bounds costs $O(V_{{\rm ord},-J'}/\log t_0)$
since the successive logarithms grow geometrically up to the last step.

Monotonicity in the base widths puts the initial and terminal losses
at the two opposite corners.  Passing to the upper limit at fixed $t_0$
yields
\[
 \limsup\mathcal L_T\le
 R_{t_0}(D+r_0^{-1}t_0^{-1/4}I_{J'},x)
                       +O(\mathcal V_{-J'}/\log t_0).
\]
Increasing $t_0$ proves \eqref{int:limits}.  Apply the lower bound
there at the negatively shifted base to obtain \eqref{int:uniform},
using the first bound of \eqref{int:uniform} for bounded $t_0$.
\end{proof}

\subsection{Variation in a positive direction}\label{int:step}

\begin{proposition}\label{int:variation}
Assume the profile and spectral estimates used in
Lemma~\ref{int:energy}. For $r_0>0$, on every
fixed background and for all Hermitian $D$ over $\mathbb D$,
\begin{equation}\label{int:integral}
  \mathcal V(D+c[x])-\mathcal V(D)=
         \int_0^c R(D+s[x],x)\,ds \qquad(c\ge0).
\end{equation}
The functions $\mathcal V$, $R_t$ and $R$ are nondecreasing in the
positive semidefinite order on $D$.  For $H=\sum_j[x_j]$,
\begin{equation}\label{int:left}
 \partial_H^-\mathcal V(D):=
 \lim_{\epsilon\downarrow0}
      \frac{\mathcal V(D)-\mathcal V(D-\epsilon H)}{\epsilon}
           =\sum_j R(D,x_j).
\end{equation}
In particular \eqref{int:uniform} and \eqref{int:left} give the
large width and variation estimates of \cite[(8.3)--(8.4)]{II}
with parameter $r_0$.
\end{proposition}

\begin{proof}
We give the transfer of \cite[Sections~8.11--8.12]{II}.  First work on
a segment on which all diagonal entries are positive.  Multiplying an
actual width by $a>0$ and translating all profiles out of that vertex,
including the additional ones, by $(\log a,1)$ multiplies the volume by
$a$.  In the integration rule the opposite translation cancels this one
and both terms of the capacity acquire the factor $a$.  The effective
width scales by $a$ and each incident wave amplitude by $\sqrt a$.
At a vertex untouched by the background this gives the same rule
for the centred volume on multiplying the row and column by $\sqrt a$.

\emph{The comparison for one step.}
Fix $L$ large.  Enlarge all $n$ base widths by the factor $1/\epsilon$
using this rule and add a probe of actual width $W$.  Let $P_i$ be
the profile from $i$ to the probe.  For a positive step start with
zero profiles and add waves with matrices $B(x_i)^*$.  For a negative
step start with these waves and add waves with opposite matrices.
Both choices on edge $i$ use the same interval of length $L$, and
successive intervals in vertex order have gaps at least $2L$.
Take $W$ larger than the sum of the final masses.  Adjust the initial
actual base widths to have the scaled effective widths and then keep
all actual widths fixed throughout the additions.  Write $t,t'$ for
the initial and final effective probe widths.  The choices of waves,
$W,t,t'$ depend on $L,x$ and the sign alone.

Make the additions in order of $i$, by increasing chains with regular
endpoints and increments of small height and small support diameter.
Such chains between the two ordered profiles can be made using
regular caps in arbitrarily small neighbourhoods, available by
Section~\ref{sec:sections}.  A finite collection of translates and
multiples has maximum above the final profile on its compact support.
Increase their coefficients in small steps, taking the maximum with
the initial profile and the minimum with the final one.  For each
increment choose a point $y=(v,k)$ of its support.  In
Proposition~\ref{int:comparisons}(ii) take as output on $i\to j$ the
right translate by $y$ of a shrink of $\check P_j$, $j\ne i$.
Here we may preserve the zero-frequency matrices $Q_\pi$ for
$\pi\in\mathcal I$ exactly. For each wave used in this step choose
$b\ge4\|f\|_\infty$ in \eqref{int:shape}. In particular, take
$b=16d|q|$ for angular part $b_q$. Trim its interval to length $(1-\alpha)L$
as above, now replacing $b$ by $(1-2\alpha)b$ and keeping $f$
fixed. For a nonzero term,
\[
 |f|\le (1-2\alpha)b/2,\qquad
 0<\frac{(1-2\alpha)b+f}{1-\alpha}<b+f .
\]
This gives compact containment. In $Q_\pi$ the time integral
cancels the new length denominator and the constant term integrates
to zero for $\pi\in\mathcal I$. Thus the shrunk profile has the
same $Q_\pi$ before translation. Fix this shrink first. Compactness
of the retained supports and lower semicontinuity of the original
profiles give a common positive margin in the rectangle condition
for all $j\ne i$ once the increments are sufficiently thin.
In the forward orientation the new windows lie to the left of $-L$,
since their coordinates are differences between ordered windows.
Their lengths are at least $L-o(1)$ by taking $\alpha L\to0$.

Sum the layer comparisons.  If $V_{\rm in},V_{\rm end}$ are the
base volumes after deleting the probe at the two endpoints, in
the enlarged units this gives
\[
   tV_{\rm in}-\mathcal L_{\rm in}\le
   t'V_{\rm end}-\mathcal L_{\rm end}
       +\sum_{\rm layers}\int V_*(\lambda)\,d\sigma(\lambda).
\]
The slope measures have total mass $t-t'$ by the kernel rank formula.
Consequently the weights $t'/t$ for the final base and
$d\sigma(\lambda)/t$ for the layer outputs define a probability law.
Scale each output base back by $\epsilon$.  To rescale each loss
also multiply the probe width by $1/\epsilon$.  This translates the
windows towards the probe by $2\log\epsilon$ and leaves their
amplitudes fixed.  The volume scales by $\epsilon^n$ on the base
and the loss by $\epsilon^{n-1}$.  Let $S_*$ be the rescaled loss
at the endpoint with matrices $B(x_i)^*$ before any cancellation.
At the other endpoint the loss is zero in a positive step and
nonnegative in a negative step.  Thus, in the original units and with
$\tau=\epsilon/t$,
\[
   \E V_{\rm out}-V_{\rm input}\ \ge\ \pm\tau S_*.
\]

\emph{The mean increment.}
During the addition $W_i$ write $B(p_j)^*=Q(P_j)$ at the start of
this whole addition.  Other incident profiles stay fixed while
$P_i$ changes.  To compute the expected increment divided by $\tau$,
use the weights $t'$ and $d\sigma$ before rescaling, since the
increments of base widths and edge matrices scale by $\epsilon$.
With the preceding choice of shrink, the contribution at
$y=(v,k)$ on $i\to j$ is $B_\pi(p_j)e^{v/2}\pi(k)$ by
\eqref{int:translation}.  Only after taking the mean do we return to
the image of $\mathbb D$.  Indeed
\begin{equation}\label{int:mean}
  B_\pi(p_j)\int_{\R\times K} e^{v/2}\pi(k) W_i(v,k)\,dv\,dk
     =B_\pi(p_j)\Delta B_\pi(p_i)^*
     =B_\pi(p_j\Delta\bar p_i).
\end{equation}
Passing from the chosen centres to the integral incurs an error
tending to zero with the mesh size at fixed $L,W$, by uniform
continuity on the fixed compact sets and equality of each layer
mass with the mass of its increment. Equation~\eqref{int:mean} is the
change of entry $(j,i)$ of $B(pp^*)$, with $B$ applied entry by
entry.  The order of the factors is needed over $\HH$.

Put $\mu_j=\mu P_j$ and $\nu_j=\nu P_j$ at the same initial point.
A projected edge replaces exactly the cost $\nu_j$ at $j\ne i$
before trimming.  At $i$ the change on that output is
$\nu_i+\lambda-e^v\sum_{j\ne i}\mu_j$.  The layer slope integrals
telescope to $-\Delta\deg K_W(P_i)$.  The outputs retaining the probe
past this addition have weight $W-\sum_j\mu_j-\Delta\mu_i$, and
each contributes $-\Delta\nu_i$.  Hence the integrated change at $i$
is, before the small mesh errors,
\begin{align*}
 &\nu_i\Delta\mu_i-\Delta\deg K_W(P_i)
       -\Delta\nu_i\sum_{j\ne i}\mu_j
       -(W-\textstyle\sum_j\mu_j-\Delta\mu_i)\Delta\nu_i\\
 &\hspace{10mm}=\Delta\{-\deg K_W(P_i)-(W-\mu_i)\nu_i\}
       =r_0\Delta|p_i|^2+O(L^{-1}),
\end{align*}
by \eqref{int:waves} and \eqref{int:algebra}.  Dividing by $r_0$
gives the diagonal increment.  This division requires only $r_0>0$.
Summing the changes of $pp^*$ yields $[x]$ in the positive step and
$-[x]$ in the negative one.

Use as coordinates the effective widths divided by $r_0$ and all
real coordinates of the off-diagonal matrices in $\mathcal A_+$.
Let $\iota$ embed Hermitian matrices into these coordinates by leaving
the diagonals unchanged and applying $B$ to the other entries.
The total amplitude of the new base waves has bounded integral
before rescaling, since the translated amplitudes are $O(e^{v/2})$
and $\int e^{v/2}W_i(v,k)\,dv\,dk$ is the fixed amplitude.
Choose the mesh and shrink errors to have total integral at most
$1/L$.  At fixed $L,W$ the finitely many slope measures have finite
first moments, so truncate and round their slopes with total integrated
absolute error at most $1/L$.  Only one width depends on each slope,
and the secant bound for it involves only the other widths.  We obtain
a finite law for the coordinate change $\Delta Y$ and the added
amplitude $b_*$ satisfying
\begin{equation}\label{int:step-law}
 \begin{aligned}
 \E V_{\rm out}-V_{\rm input}&\ge \pm\tau S_*-O(\tau/L),\\
 \E\Delta Y&=\tau\bigl(\pm\iota([x])+O(1/L)\bigr),&
 \E b_*&=O(\tau).
 \end{aligned}
\end{equation}
For each fixed $L$ the joint law of $(\Delta Y,b_*)/\tau$ is
independent of the base and of $\epsilon$.  In particular the
intermediate edge matrices can leave $B(\mathbb D)$.

\emph{Passage to the integral.}
For $c>0$ take $N$ independent steps with $\tau=c/N$ and
$\epsilon=tc/N$.  At the initial endpoint choose centring waves
of length at least $L$, bounded total amplitude and forward windows
left of $-L$.  Stop just after the first deviation of the cumulative
coordinate change or amplitude from its mean exceeding $1/L$.
For fixed $L$ choose $N$ so large that the stopping probability and
each individual increment are at most $1/L$.  This follows, for
example, by the maximal inequality for partial sums in each coordinate
of the fixed finite law.  Also take $N$ large enough that the probe at
the endpoint defining $S_*$ has effective width at least $L$, its
windows towards it lie left of $-L$, and the effective base widths
there change by at most $1/L$ from the beginning of the step.

By \eqref{int:step-law} all histories up to stopping stay within
$O(1/L)$ of the intended segment.  Their total added amplitude is
bounded.  The base error parameters are $O(L^{-1/2})$ and the forward
first moments are $O(e^{-L/2})$.  Thus any sequence of histories
reaching times converging to $s$ centres at the matrix of that time,
also for the computation of $S_*$ with the probe last.
Summing conditional expectations in \eqref{int:step-law} telescopes
the volumes.  Lemma~\ref{int:center} gives convergence at the final
endpoint uniformly over histories reaching it, by the sequence
criterion.  The other histories contribute $o(1)$ by boundedness and
the stopping probability.  The losses are uniformly bounded by the
square root estimate used in Lemma~\ref{int:large}.

In the positive direction the lower bound of \eqref{int:limits} and
Fatou's lemma give at least the integral in \eqref{int:integral}.
For the reverse direction start at $D+c[x]-\eta I$ and end at
$D-\eta I$ for $\eta>0$ small.  At each time the upper bound in
\eqref{int:limits} with shift $\eta I$ bounds the unsigned loss by
the corresponding value on the original segment in the limit.
Apply the upper form of Fatou's lemma for bounded functions and let
$\eta\downarrow0$ by continuity of the endpoint volumes.  This gives
the other inequality without a continuity assumption on $R$.
If a segment meets the boundary of the positive diagonal region,
exhaust its part in that region by compact subsegments.  Elsewhere
the volume and loss vanish.  Local boundedness and continuity of the
volume give \eqref{int:integral} in general.

\emph{Two probes.}
For two probes of widths $t,u$ with no edge between them, write
$\mathcal V_1,\mathcal V_2,\mathcal V_{12}$ for the volumes with either
or both adjoined.  As in \cite[(8.44)]{II},
\[
       \mathcal V_{12}\ge u\mathcal V_1+t\mathcal V_2-tu\mathcal V.
\]
To see this, centre with both probes first.  On each choose disjoint
thin cells with total mass its actual width, so projection to their
quotients is a generic isomorphism.  Relaxing the conditions at a
probe imposes in each cell the translated kernels of slightly smaller
incident profiles at the base.  Separate the two lists in log frequency
so that the induced profiles from different probes have disjoint
supports on each base vertex.  The intersection of the two single
relaxations is the original section and their sum is contained in the
double relaxation.  Modularity of rank gives the inequality by
deletion, exhaustion of the smaller profiles, and passage to the
limit in which the two actual probe widths tend to $t,u$.

Apply \eqref{int:integral} to the two terms of $R_t$ along a direction
$[q]$, extending $q$ by zero at the first probe.  The integrand for
the change in $R_t$ is the limit as $u\to\infty$ of
$t(u\mathcal V-\mathcal V_2)-(u\mathcal V_1-\mathcal V_{12})$,
which is nonnegative.  This gives monotonicity of $R_t$ and $R$,
and \eqref{int:integral} gives it for $\mathcal V$.  A positive
semidefinite matrix is a sum of such directions by successive Schur
complements.  To go from $D-\epsilon H$ to $D$ add the
$\epsilon[x_j]$ in order.  The corresponding integrands lie between
$R(D-\epsilon H,x_j)$ and $R(D,x_j)$, which have the same limit by
monotonicity and lower semicontinuity.  This proves \eqref{int:left}.

In particular the functional $L_D(H)=\partial_H^-\mathcal V(D)$
is additive and homogeneous on the positive cone, so extends
linearly to Hermitian matrices.  Along positive directions the
volume is convex by monotonicity of $L_D$.  At a point where the
two-sided derivative along $I$ exists, $L_{D+sI}(I)$ is continuous
at $s=0$.  For $\|D'-D\|_{\rm op}\le s$, the bounds
$L_{D-sI}\le L_{D'}\le L_{D+sI}$ hold on the positive cone.
The dual norm of their positive difference is its value at $I$,
by $-I\le H\le I$ on the unit ball.  Hence $L_{D'}\to L_D$ there.
Integrating along a basis of directions $[x]$, in either orientation,
shows that $L_D$ is the differential at this point.  Convexity gives
at most countably many exceptions on each line parallel to $I$.
\end{proof}

\subsection{The determinant before repetition}\label{int:determinant}

For a square matrix $M$ over $\mathbb D$ write
$\det_{\mathbb D}M=|\det_{\R}M|^{1/e}$, where $e=\dim_{\R}\mathbb D$
and the real determinant is that of the action on columns.
This function is multiplicative.  It is analytic near the identity,
and on real matrices near the identity equals the usual determinant.
For complex Hermitian $D$ and real diagonal $U'$ the ordinary complex
determinant of $I+U'D$ is real by $\det(I+AB)=\det(I+BA)$ and
conjugate transpose.  It agrees with this convention near $U'=0$.

\begin{proposition}\label{int:poly}
With the hypotheses of Proposition~\ref{int:variation}, for zero
background and every positive semidefinite $D$ of size $n$,
\begin{equation}\label{int:det}
 \mathcal V(D)=
   [u_1\cdots u_n]\det_{\mathbb D}(I+\diag(u_1,\ldots,u_n)D)^{r_0}.
\end{equation}
The right hand side uses the real analytic power at the identity.
\end{proposition}

\begin{proof}
Denote the coefficient on the right by $F_0(D)$, a polynomial in the
real coordinates of $D$.  We include the argument of
\cite[Section~8.14]{II} to identify the point at which integrality
enters.  Taking the Schur complement in the last variable $v$ of the
germ for $D[q,t]$ gives the factor $(1+vt/r_0)^{r_0}$ and replaces
$D$ in the original germ by $D-v[q]/(1+vt/r_0)$.  Taking the
coefficient of $v$ yields
\begin{equation}\label{int:schur}
       F_0(D[q,t])=tF_0(D)-\partial_{[q]}F_0(D).
\end{equation}
In particular the slope in $k_i$ is $F_0(D_{-i})$.
Only the first Taylor coefficient of a real power has been used.

We argue by induction on $n$, the cases $n=0,1$ being immediate.
For $D$ positive definite write $h_*= \mathcal V-F_0$ and, for a fixed
increase $s>0$ of $k_i$, let $g=-\Delta h_*$.  The secant bound and
induction on $D_{-i}$ give $g\ge0$.  Also $h_*(D)\to0$ as
$k_i\to\infty$.  In fact, when $i$ is treated as the probe, the limit
of the volume loss is the left derivative on $D_{-i}$ by
\eqref{int:left}. If $q$ is the deleted column with its diagonal
entry removed, then $D_{-i}-\epsilon[q]$ remains positive definite
for all sufficiently small $\epsilon>0$. Induction applies at
both ends of this difference quotient, so its limit is the
polynomial derivative in \eqref{int:schur}. Thus $h_*\ge0$, and for any
choice of $i$ its vanishing at $D$ is equivalent to the vanishing
of $g(D)$ for all $s>0$.  Equality holds for matrices splitting
into two nonempty blocks by multiplicativity.

On a compact segment of velocity $[q]$ in the positive definite
cone, fix $0<t<T$.  Passing to the centred limit in
\eqref{int:projection} gives
\[
 \Delta\mathcal V(D[q,T])
 \le (T-t)\Delta\mathcal V(D)+s\mathcal V(D_{-i}[q_{-i},t]).
\]
For $F_0$ this is equality by \eqref{int:schur}.  The difference
of the left sides is
$-Tg(D)+\partial^-_{[q]}g(D)+o(1)$ as $T\to\infty$ by
\eqref{int:left}.  Subtracting and cancelling the terms in $T$ gives
\begin{equation}\label{int:propagate}
  \partial^-_{[q]}g(D)\le t\,g(D)
       \quad\text{provided }h_*(D_{-i}[q_{-i},t])=0 .
\end{equation}
The matrix in the proviso has size $n$, so a further argument is
needed.

For $n=2$, let $j$ be the other vertex.  Centre the three vertices
in the order $j,i,\text{probe}$.  In Lemma~\ref{cv:secant} the actual
width at $j$ tends to $k_j$ and the extra forward cost at $i$ tends
to zero.  Passing to this limit in \eqref{cv:secantineq} gives
\[
 \Delta\mathcal V(D[q,T])
       \le\frac{\Delta\mathcal V(D)}{k_j}
                       \mathcal V(D_{-i}[q_{-i},T]).
\]
The last volume is $Tk_j-r_0|q_j|^2+o(1)$ by \eqref{int:left}
at one vertex.  Since $\Delta F_0=sk_j$, subtraction and passage to
the limit give
$\partial^-_{[q]}g\le (r_0|q_j|^2/k_j)g$.
This coefficient is bounded on the segment.  A nonnegative locally
Lipschitz function satisfying $g'\le Cg$ almost everywhere remains
zero if it starts at zero.  Applying this to every $s>0$ propagates
the equality $h_*=0$.  Every positive definite matrix can be reached
from a small positive scalar matrix by adding positive matrices of
rank one.  This proves the formula in size two.

For $n\ge3$ we arrange the proviso of \eqref{int:propagate} in three
steps.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $j$ has just one neighbour $i$, meaning $D_{ij}\ne0$
and all other off-diagonal entries in column $j$ vanish.  For a small
$\delta>0$ take $q_j=\sqrt{D_{jj}-\delta}$,
$q_i=D_{ij}/q_j$ and all other $q_l=0$.  The matrix $D-[q]$
isolates $j$ with diagonal $\delta$, and its other block is positive
definite by continuity from the Schur complement at $\delta=0$.
On adding $[q]$ back along the segment, delete $i$ in
\eqref{int:propagate}.  The new probe couples only to $j$, and their
block is positive definite for $t/r_0>|q_j|^2/\delta$.  A nonempty
complement remains.  The proviso therefore holds by splitting, so
equality propagates.  An isolated index already gives a splitting.
\item Equality now propagates along every segment with $q$ supported
on at most two indices, since one deletion leaves the probe with
at most one neighbour.  Choose $t$ sufficiently large to ensure
positive definiteness throughout.  For a positive definite block
$D_0$, a column $c$ and $0<\delta<\lambda_{\min}(D_0)$ use
\[
 \begin{pmatrix}D_0&c\\ c^*&u\end{pmatrix}
 =\diag(D_0-\delta I,u-\|c\|^2/\delta)
   +\sum_j\bigl[\sqrt\delta\,e_j+
                (\bar c_j/\sqrt\delta)e_n\bigr].
\]
For $u>\|c\|^2/\delta$ the starting matrix splits and is positive
definite.  Hence equality holds for any appended column with
sufficiently large last diagonal, uniformly for $D_0$ in a compact
subset of the positive definite cone and $c$ bounded.
\item For an arbitrary compact segment delete any $i$.  Part (ii)
gives one $t$ which works in \eqref{int:propagate} along the entire
segment. Indeed, for the principal blocks $D_{-i}$ on that segment
let $m>0$ be a common lower bound for the least eigenvalue.
Use $\delta=m/2$ and $t/r_0>\|q_{-i}\|^2/\delta$ in (ii).
This only uses the formula for columns with large last diagonal
already proved at size $n$. The same differential inequality propagates
equality.  Starting again from a small scalar matrix gives all
positive definite matrices.
\end{enumerate}
This completes the induction.  Continuity gives \eqref{int:det}
on the closed cone.
\end{proof}

\begin{theorem}\label{int:order}
Assume the spectral and geometric inputs of
Sections~\ref{sec:sections}--\ref{sec:density} in the common
system of Proposition~\ref{sec:transport}.
Then $r_0$ in \eqref{int:types}
is a nonnegative integer.  The function $L(E/F,s)$ extends
holomorphically from the right to a neighbourhood of $s=1$, with
\[
              \ord_{s=1} L(E/F,s)=A .
\]
In particular the order is even if $h(U)$ is a circle.
\end{theorem}

\begin{proof}
If $A=0$ the assertion of integrality is immediate. Otherwise let
$D$ have every entry equal to one. For $\epsilon>0$ the coefficient
$F_0(D+\epsilon I)$ in \eqref{int:det} is nonnegative by the volume
formula on the positive definite cone. Letting $\epsilon\downarrow0$
in this polynomial gives $F_0(D)\ge0$. The determinant germ at $D$
reduces to $1+\sum_j u_j$, so
\[
 0\le [u_1\cdots u_n](1+u_1+\cdots+u_n)^{r_0}
   =r_0(r_0-1)\cdots(r_0-n+1)
       \qquad(n\ge1).
\]
For nonintegral $r_0$ the choice $n=\lfloor r_0\rfloor+2$ gives
exactly one negative factor.  Thus $r_0$ and $A$ are integers.
This precedes the use of $r_0$ copies of a vertex in
\cite[(8.48)]{II}.

By Theorem~\ref{den:germ} the logarithmic derivative of $L^S$ at
$1+z$ equals $A/z$ plus a holomorphic function on a disc about zero,
initially for $\Re z>0$.  Choose a primitive $\beta(z)$ of this
remainder.  Fix its constant so that at some real $z_0>0$ in the
disc we have $\exp\beta(z_0)=z_0^{-A}L^S(E/F,1+z_0)$.  Then
\[
             L^S(E/F,1+z)=z^A\exp\beta(z)
\]
on that half disc, hence the right side gives the required extension.
At $s=1$ the omitted inverse factors are $\#E_v(\kappa(v))/Nv$
at good places, $1\mp(Nv)^{-1}$ at multiplicative places and $1$
at additive places.  Each is nonzero, so restoring them preserves
the order.
\end{proof}

\section{From independent points to the central mass}\label{sec:from-points}

Write \(r_E=\rank E(F)\).  We compare the changes in height caused
by translating by \(r_E\) independent points with the mass
\(A=Z_V(\{0\})\).  The comparison uses the arithmetic of \(E\) on
one distinguished embedding \(o\in J\).  The other embeddings have
a separate role.  They complete the scalar part of the prime sum
so that it is controlled by the rectangle estimate for the ordinary
zeta function.  At the distinguished embedding the first return at
a place \(v\mid p\) takes \(f_v\) steps.  Its multiplicity will be
\(f_v\), even when \(F/\Q\) is not normal.

We give the prime estimates first.  We then describe the precise
arithmetic inputs from the construction of flags in
\cite[Part~I]{II} and the changes required for a curve over \(F\).
The final comparison uses the measure and the Euler coefficients
of Sections~\ref{sec:local} and~\ref{sec:boundary}.  It needs
neither integrality of the mass nor continuation across the centre.

\subsection{Primes with prescribed labels and angles}\label{fp:primes}

Denote the fixed Galois field of Section~\ref{sec:phases} by
\(N_0\), reserving \(L\) for an interval length.  We may enlarge
\(N_0\) before constructing the phases, and use
\(\Sigma=\Gal(N_0/\Q)\) as the finite label group. We include in \(S\)
the primes ramified in \(N_0\), the primes at most three and any
fixed exceptional primes of the arithmetic construction.
Prime sums for labels and Euler coefficients omit \(S\).
For \(v\mid p\) in \(F\) put \(q_v=p^{f_v}\) and write
\(a_v=2\sqrt{q_v}\cos\theta_v\), \(0\leq\theta_v\leq\pi\).
Recall from \eqref{loc:euler} that
\[
 a(p^j)=\sum_{\substack{v\mid p\\ f_v\mid j}}
       2f_v\cos\bigl((j/f_v)\theta_v\bigr).
\]
Write \(w_{p,j}=(\log p)p^{-j/2}\), \(y_{p,j}=j\log p\).

\begin{lemma}\label{fp:labels}
For every class function \(\phi\) on \(\Sigma\),
\begin{equation}\label{fp:pnt}
 \sum_{p\leq X}(\log p)\phi(\Frob_p)
   =X\,\frac{1}{|\Sigma|}\sum_{g\in\Sigma}\phi(g)
      +O_{\phi,N_0}(\sqrt X\log^2(2X)).
\end{equation}
For every fixed \(\epsilon>0\), the completely split primes at
which \(0<\theta_v<\epsilon\) for every \(v\mid p\) have
\(\sum_{X<p<2X}(\log p)/p\) bounded below by a positive constant
for all large \(X\).  The same holds with
\(2|\cos\theta_v|<\epsilon\) for every \(v\mid p\).
\end{lemma}

\begin{proof}
An irreducible character of \(\Sigma\) pulls back to an irreducible
character of \(K\), since the label map is onto.  Apply the Fourier
pairing of Section~\ref{sec:boundary} to these characters.  Put
\(T=\log X\), \(\Delta=X^{-1/2}\). Take
\(b_X(t)=e^{t/2}\chi(t)\chi_+((t-T)/\Delta)\), where \(\chi\)
vanishes on \(t\leq0\) and is one on \(t\geq\log2\), and
\(\chi_+\) is one on \((-\infty,0]\) and zero on \([1,\infty)\).
Both cutoffs are smooth and take values in \([0,1]\). Then
\begin{gather*}
 \|b_X\|_1+\|b_X'\|_1\ll\sqrt X,\qquad
 \|b_X''\|_1\ll\sqrt X/\Delta,\\
 |\widehat b_X(\gamma)|\ll
 \sqrt X\min(1,|\gamma|^{-1},\Delta^{-1}|\gamma|^{-2}).
\end{gather*}
Sum \eqref{bd:measure} over unit intervals on either side of
\(\Delta^{-1}\). For each character \(\pi\) this gives
\[
  \int_\R|\widehat b_X(-\gamma)|\,d|Z_\pi|(\gamma)
                    \ll_{\pi,N_0}\sqrt X\log^2(2X).
\]
Only positive lags occur. The trivial character also contributes
\[
     \int 2\cosh(t/2)b_X(t)\,dt=X+O(\sqrt X+\log(2X)).
\]
Changing the endpoint weight costs \(O(\sqrt X\log(2X))\) by
counting integers in \([X,Xe^\Delta]\). The powers \(j\geq2\)
up to \(X\) contribute at most a constant times
\[
       \sum_{2\leq j\leq\log_2 X} X^{1/j}\log(2X)
                                  \ll\sqrt X\log^2(2X).
\]
Expansion in characters proves \eqref{fp:pnt}.

The identity of \(K\) lies in the open set with trivial finite
label and all half traces greater than \(\cos\epsilon\), for
\(0<\epsilon<\pi/2\). The limiting Haar law \eqref{ph:haar},
tested inside this set and
inside \((0,\log2)\) in the time variable, gives the first lower
bound. At split primes the traces are fixed by point counts at the
places above \(p\), and \(2\sqrt p\) is not an integer.

To get the second open set, take a prime \(p_0>4\) splitting in
\(N_0\) and in the fields of all conjugate three-torsion points.
Each trace is \(2\bmod 3\) and has absolute value less than
\(p_0\). Choose a rotation over \(p_0\) in the support of its law
and diagonalize the individual blocks. Let \(\alpha_i\) be one
of the two normalized eigenvalues in block \(i\). At a single
valuation \(v_0\) on a field containing all these numbers,
normalized by \(v_0(p_0)=1\), one has
\(\epsilon_i=2v_0(\alpha_i)\in\{-1,1\}\). Indeed, the two roots
before normalization have valuations zero and one. Thus
\[
           \prod_i\alpha_i^{m_i}=1
            \quad\Longrightarrow\quad\sum_i m_i\epsilon_i=0 .
\]
Characters separate closed subgroups of a torus, so the closure
of the powers contains \((e^{iu\epsilon_i})_i\) for every \(u\).
At \(u=\pi/2\) all half traces vanish and the finite label is still
trivial.  Apply the same Haar law to a neighbourhood of this
element.  No independence of the conjugate angles is required.
\end{proof}

In particular for each fixed large \(L\) we can choose a completely
split \(P\) with
\begin{equation}\label{fp:near}
          \log P>20L,\qquad
          \max_{v\mid P}|1+e^{2i\theta_v}|<e^{-2L}.
\end{equation}
Only a fixed open set is used at each \(L\). The argument requires
no estimate for the first prime in a shrinking angular interval.

\subsection{One Gaussian projection for the return columns}\label{fp:gaussian}

Write \([x]_c=\max(-c,\min(c,x))\), with \([x]_\infty=x\).
For \(X,Y\) independent with law \(\mathcal N(0,2)\), set
\[
 C_{\psi,\phi}(\theta)=
  \E\big[\psi(X)\phi(X\cos\theta+Y\sin\theta)\big],
 \qquad C_\psi=C_{\psi,\psi}.
\]
Let \(\psi,\phi\) be arbitrary probability averages of the functions
\(x\mapsto[x]_c\) with \(c\in[R,\infty]\), where \(R\ge1\).
For bounded intervals \(I,J\) define
\[
 \mathcal T_{\psi,\phi}(I,J)=
 \sum_{p,j\ge1}' w_{p,j}|I\cap(J-y_{p,j})|
 \sum_{\substack{v\mid p\\ f_v\mid j}}
      f_v C_{\psi,\phi}\big((j/f_v)\theta_v\big).
\]
The prime allows the omission of one further prime outside \(S\).
Write \(\mathcal T_{\rm lin}\) when both tests are the identity.
Its inner sum is \(a(p^j)\).

\begin{lemma}\label{fp:projection}
Uniformly in the locations of the intervals, the two averages and
the further omission,
\begin{equation}\label{fp:rectangle}
\begin{aligned}
 |\mathcal T_{\rm lin}(I,J)|&\ll (1+|I|)(1+|J|),\\
 |\mathcal T_{\psi,\phi}(I,J)-\mathcal T_{\rm lin}(I,J)|
     &\ll (1+R^4)e^{-R^2/4}(1+|I|)(1+|J|).
\end{aligned}
\end{equation}
The constants may depend on the fixed arithmetic system.
\end{lemma}

\begin{proof}
We adapt the Gaussian projection of \cite[\S12.2,
lines 47438--47509]{I} to the representation with permuted blocks.
Identify a unit quaternion with its four real coordinates.
Write \(X_{ib}(g)\in\R^4\) for block \((i,b)\) of \(V(g)\),
including zero blocks. For a fixed \(z\in\R^4\) let
\[
             u_{ib,z,c}(g)=[\langle z,X_{ib}(g)\rangle]_c .
\]
This function has Haar mean zero. Indeed the torus in the proof
of Lemma~\ref{fp:labels} contains an element with trivial label
and block \(-1\) in column \(b\). Right multiplication by it
negates that column.

Choose a fixed mesh of width \(h\le h_*\) as in
Lemma~\ref{sec:cost}, with \(h<\log2\). Let \(I_0,J_0\) be
open subintervals of different cells with \(I_0\) on the left.
For any \(c,c'\in[0,\infty]\), put \(u=u_{ib,z,c}\) and
\(v=u_{ib,z,c'}\). We claim
\begin{equation}\label{fp:correlation}
 \left|\sum_{p,j\ge1}'w_{p,j}|I_0\cap(J_0-y_{p,j})|
       \E_p\int_K u(g)v(gk_p^j)\,dg\right|\ll |z|^2 .
\end{equation}
For \(z\ne0\), write \(l=\langle z/|z|,X_{ib}\rangle\) and
\(a=\min(1,c/|z|)\). Then \(u/|z|=[l]_a\). The real coordinates
of all blocks, their pairwise products and the constant function
span a fixed finite dimensional translation invariant space.
Since \(1\le (2\pm l)^2\le9\), the bound \eqref{sec:smallbox}
applies to these squares and to the constants \((2\pm a)^2\).
The identity
\[
 (2\pm[l]_a)^2=
  \max\big\{(2-a)^2,\min\{(2+a)^2,(2\pm l)^2\}\big\}
\]
still holds after multiplying all three entries by
\(\one_{I_0}e^{-t}\). Nonnegativity and submodularity of
\(\mathcal A\) bound the cost of each minimum and maximum by
the sum of the two costs. Thus the profile
\(\one_{I_0}e^{-t/2}(2+u/|z|)\) has bounded cost. The same
is true on \(J_0\) with either sign of \(v/|z|\).

Use \eqref{sec:degree} with zero initial profile and the sum
of these two pieces. The energy is nonnegative, there are no
lags within either piece, and the terms linear in a centred
test vanish. The scalar part of \(\mu Q\,\nu Q-\mathcal R(Q)\)
is bounded by \cite[(11.8)]{I} on these rectangles.
The two signs now give \eqref{fp:correlation}. Omitting a
prime \(p\) costs at most a constant times
\(|z|^2(\log p)/(\sqrt p-1)\), which is uniformly bounded
after division by \(|z|^2\). The case \(z=0\) is immediate.

Take one \(Z\sim\mathcal N(0,2I_4)\) independent of the local
evaluations and use it at every position and at both ends.
Fix \(g,k\) and write \(\sigma\) for the permutation of \(k\)
and \(h_b\) for its nonzero block in column \(b\).
If \(\sigma b\ne b\), the nonzero blocks of column \(b\)
in \(V(g)\) and \(V(gk)\) lie in different rows.
If \(\sigma b=b\), the two blocks in the common row are
\(x,xh_b\). Their projections have variance two and covariance
\(2\langle x,xh_b\rangle=2\Re h_b\). Consequently, writing
\(\psi_c(t)=[t]_c\), we have the pointwise identity
\begin{equation}\label{fp:gaussian-id}
 \sum_{i,b}\E_Z u_{ib,Z,c}(g)u_{ib,Z,c'}(gk)
       =\sum_{b:\,\sigma b=b}
         C_{\psi_c,\psi_{c'}}(\arccos\Re h_b).
\end{equation}
For \(k=k_p^j\) there are \(f_v\) such columns per returning
cycle and \(\Re h_b=\cos((j/f_v)\theta_v)\), by
Proposition~\ref{loc:returns}. The Gaussian correlation depends
only on this cosine.

Sum \eqref{fp:correlation} over the positions and then average
in \(Z\). This bounds the linear sum on \(I_0,J_0\). When
\(|Z|\le R\) the projections are unchanged by either clipping.
On the complement, apply \eqref{fp:correlation} separately to
the clipped and linear sums before taking the expectation.
The error is bounded by a constant times
\[
 \E[|Z|^2\one_{\{|Z|>R\}}]=4(s^2+2s+2)e^{-s},
                       \qquad s=R^2/4,
\]
since \(|Z|^2/4\) has density \(t e^{-t}\) for \(t>0\).
Integrate in \(c,c'\) against the two probability measures.
At fixed intervals only finitely many prime powers occur.
Finally split \(I,J\) by the same mesh. Equal or reversed cells
contribute zero, and the number of pairs is
\(O_h((1+|I|)(1+|J|))\).
\end{proof}

\subsection{The arithmetic data for the point comparison}\label{fp:setup}

Suppose \(r=r_E>0\), and choose lifts \(P_1,\ldots,P_r\) of a
basis modulo torsion. Let \(\Lambda=\sum_i\Z P_i\), with the
absolute canonical height. Fix \(N_0\) as above, large enough for
the two- and three-torsion of every conjugate and for good or
split multiplicative reduction over every place above two.
In the arithmetic construction write \(K'\supset N_0\) for the
varying auxiliary Galois field, reserving \(K\) for the compact
group. Put
\[
    \Gamma=\Gal(K'/\Q),\qquad D_F=\Gal(K'/F),\qquad
    J=\Gamma/D_F,\qquad o=D_F .
\]
Use \(s=e^x\) for the positive frequency within this construction.
A slot is a band of frequencies with a prescribed order of
restriction. On label \(a\in J\) keep precisely the branches
\(\sigma\in a\).  If its nominal thickness is \(t\), its order
is \(ndt\), rounded to the mesh of \cite[Part~I]{II}.  Thus
the actual thickness equals \(dt\).  For \(I=(u,b)\) and
\(l=\log(b/u)\) the ordinary and horizontal lengths are
\begin{equation}\label{fp:lengths}
                 \mu=tl,\qquad \nu=t(1/u-1/b).
\end{equation}
We write \(|C|\) for the ordinary length of a cut, and
\(|C|^h\) for its length with weight \(1/s\). A flag is a nested
family of upper cuts indexed by scores. Its pair law with another
flag is computed by the lengths of intersections of upper cuts.
We use normalized distances \(d_1\) and \(d_2=\rho\) given by the
mean absolute and root mean square differences of the two scores.
All quotients, degrees and limits of flags below use the
conventions of \cite[Part~I, Chapters~3--7]{II}.

We will need the same returns in several comparisons. We
state the precise scope of this choice here and prove it in
Section~\ref{fp:one-choice}. An index set is allowed if it is
internally finite and the logarithm of its size lies in the
additive cut called Small in \cite[lines 3292--3305]{II}.
Legality means joint representation in the arithmetic system
on such an index set, as in \cite[lines 4634--4647]{II}.

\begin{proposition}[A common choice on the projected slots]\label{fp:arithmetic}
Use the field and frames of Lemma~\ref{fp:frames} in the
restriction and optimization construction of
Proposition~\ref{fp:restriction-transfer}. For each fixed
\(\lambda\ge1\), large \(L\) and split \(P\) as in \eqref{fp:near},
the following choices can be made before varying the origin,
cell cuts and clipping radii in Section~\ref{fp:compare}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item One stage, one family of anchor inputs and the original
score grid give a single table of section cuts. For each input
one sample supplies the returns on the remote tiles as well as
the compatible images on all main slots in the ranges used below.
On the latter the critical images represent the same cuts as
the supplying images. This includes the two global bands in
the height calculation.
\item The joint lengths, restrictions and spectator actions
use this table on every allowed set of indices. The two exclusions
of primes apply simultaneously on the prescribed grids of
Section~\ref{fp:motion-section}. A common motion axis and tangent
limit may be used for all fixed standard layouts.
\item For each fixed layout and insertion table the degree
comparisons \eqref{fp:sweep-one} and \eqref{fp:sweep-many} use
the same references when their respective test conditions hold.
The ideal changes \eqref{fp:motion-value} can be fixed before
varying the stabilizing coefficient.
\end{enumerate}
\end{proposition}

The two rank implications in \cite[lines 273--292]{II} concern
a curve over \(\Q\). We use the underlying constructions of
Part~I with the modifications below. The only data shared with
the phase argument are the fixed field of labels, the prime
estimates and the Euler traces. The separate arithmetic
constructions need not have isomorphic spaces of sections.

\subsubsection{A common choice of frames}

Let \(\Theta=\mathcal O_E([0])\) with its rigidification and
canonical metric, and write \(D_*\) for the master dyadic level,
\(L_*'\) for the product of the auxiliary powers of \(5\) and \(7\)
of \cite[lines 3307--3354]{II}.  An allowed point is a sum of a
point whose \(D_*\)-multiple belongs to \(\Lambda\) and a point
of \(E[L_*']\).  We need the following replacement for exact
normalization at the archimedean places.

\begin{lemma}\label{fp:frames}
There is a fixed \(h_0\geq1\) such that for \(s_*=h_0D_*L_*'\)
all allowed points \(t\) admit frames \(e_t\) of \(\Theta(t)\)
over one Galois field \(K'\) as above, with
\[
 \log\|e_t\|_w=0\quad(w\nmid\infty),\qquad
 \log\|e_t\|_w=-\widehat h(t)+O_F(s_*^{-2})\quad(w\mid\infty).
\]
The error at each place depends only on \(s_*t\).
The degree of \(K'\) is bounded by a fixed power of \(s_*\) and
ramification is confined to fixed rational primes.
\end{lemma}

\begin{proof}
At the exceptional finite places choose a formal open subgroup
on which a frame extending the rigidification has norm one. Indeed
the duplication factor is a unit near zero, so iterating duplication
divides a bound for the log norm on this subgroup by arbitrary
powers of four. Compactness gives finite index. Multiply \(\Lambda\)
into all these subgroups. At good places the model metric already
has integral valuations. Multiplying once more by the exponent
of the ideal class group principalizes the fractional ideal of
the finite norms, since the multiplication isometry raises a
frame to the square of the multiplier. This gives \(h_0\).

At each \(Q\in h_0\Lambda\) choose one \(F\)-frame \(b_Q\) with
unit finite norms. The vector with entries
\(\log\|b_Q\|_w+\widehat h(Q)\) at infinity has weighted sum zero.
Use the unit lattice to place it in a bounded fundamental region
and use the rigidification at zero. Take the \(s_*^2\)-th root
of \(b_{s_*t}\) via the multiplication isometry. Then
\[
  \log\|e_t\|_w+\widehat h(t)
   = s_*^{-2}\big(\log\|b_{s_*t}\|_w+\widehat h(s_*t)\big)
       \quad(w\mid\infty).
\]
For \(\sigma\in D_F\), \(\sigma e_t/e_{\sigma t}\) is an
\(s_*^2\)-th root of unity.

To put all these choices in one field, adjoin one \(D_*\)-division
point of each \(P_i\), a basis of \(E[D_*L_*']\), and the
corresponding data for every conjugate curve. For each curve
adjoin the frame roots at these generators and their pair sums.
By the theorem of the cube the resulting frames at integral
combinations have \(s_*^2\)-th powers corresponding to frames
at the multiples over \(N_0\). Their ratios to the prescribed
frames there are units, by the finite norms. Thus roots of a
fixed set of unit generators of \(N_0\), together with the
required roots of unity, suffice. Closing under conjugation
introduces only the finitely many lists just described, since
conjugate division points differ from the chosen lifts by torsion
on the corresponding curve. Multiplication is finite étale away
from its degree and the bad places. At the remaining good places
the roots taken in the model frames are roots of local units of
order prime to the residue characteristic. This proves both
bounds on the field.
\end{proof}

The different and integral basis estimates of
\cite[Common field and normalized frames, lines 3151 ff.]{II}
now apply. Since the auxiliary torsion point \(b'\) has
\(s_*b'=0\), the frame errors in
\(\Theta(b'+t)-\Theta(b')-\Theta(t)\) cancel exactly.
Translation by \(m\)-torsion with \(m\mid D_*\) also preserves
the error. In an interpolation row with exponent \(m^2/2\)
the added error is \(O_F((h_0L_*')^{-2})\). For an unbounded
multiple of a point we use the frame chosen at that multiple.
The local normalization at the spectral origin cancels the
constant frame factor in the gates
\cite[lines 3803--3806, 3843--3848 and 31900--31906]{II}.
For each test prime the order of an ordinary point after
reduction divides \(D_*\#E_v(\F_{p^{f_v}})\). Both auxiliary
prime powers can exceed \((1+p^{d/2})^2\) throughout the test
range, since \(\log p=o(\log D_*)\).

All places enter the absolute height computation. For example
for a nonempty set \(B\) of branches and any function \(\varphi\)
of places above \(p\),
\[
 \frac1{|B|}\sum_{\sigma\in B}\sum_{\mathfrak w\mid p}
           n_{\mathfrak w}\varphi(\sigma^{-1}\mathfrak w)
   =\sum_{\mathfrak w\mid p}n_{\mathfrak w}\varphi(\mathfrak w),
 \qquad n_{\mathfrak w}=\frac{[K'_{\mathfrak w}:\Q_p]}{[K':\Q]}.
\]
For a stable cut, choose the scalar approximating a vertical
divisor of degree \(t_0\) at all places as in
\cite[lines 39345--39410, 40082--40141]{II}. Its action preserves
the underlying cut. The comparison by powers of two and three
commutes with the fixed label projections, so the twist changes
degree by \(t_0\) times the length of the cut, in the units of
that comparison. At each infinite place first take the maximum
frame error over the rows and then the weighted sum over places.
The total archimedean weight is one, and division by \(n\)
makes the additional error negligible. The Frobenius condition
will enter only when comparing two frequencies.

\subsubsection{Normalizing the directions of translation}

Use the height pairing
\[
 \langle x,y\rangle_\Theta=
       \tfrac12\big(\widehat h(x+y)-\widehat h(x)-\widehat h(y)\big)
\]
and let \(G=(\langle P_i,P_j\rangle_\Theta)_{i,j}\). This is a
fixed positive definite matrix. Choose a real matrix \(B_0\)
with \(B_0^{\mathsf T}G B_0=I_r\). We specify the labels at each
level of \cite[lines 3356--3413]{II}. In this paragraph
\(R_{\rm st}\) and \(J_{\rm st}\) denote the parameters \(R,J\)
of that construction. With centre resolutions \(d_v,d_h\),
marker multiplier \(\kappa\), dyadic vertical multiplier \(c_v\)
and dyadic grid order \(M\mid D_*\), put
\[
 h_*=\frac{nR_{\rm st}}{d_h\kappa^2},\qquad
 B_s^2=\frac{d_h}{R_{\rm st}d_v},\qquad
 \eta_v=d_v(\kappa c_v/M)^2 .
\]
The product \(d_h\kappa^2\) is constant throughout a level, so
the following choice works for all its stages. Round each entry of
\(M\sqrt{h_*}\,B_0\) to a nearest integer, obtaining \(B_M\).
Take division points \(y_i\) satisfying
\begin{equation}\label{fp:point-labels}
             My_i=\sum_{a=1}^r (B_M)_{ai}P_a\in\Lambda .
\end{equation}
They are ordinary points at the master level, so
Lemma~\ref{fp:frames} supplies all of them in the same field.
Different lifts differ by torsion. Since
\(B_M/(M\sqrt{h_*})=B_0+O((M\sqrt{h_*})^{-1})\) entrywise,
quadraticity gives
\begin{equation}\label{fp:gram}
 \frac{1}{h_*}\big(\langle y_i,y_j\rangle_\Theta\big)_{ij}
    =\frac{B_M^{\mathsf T}G B_M}{M^2h_*}
    =I_r+O_{E,F}\big((M\sqrt{h_*})^{-1}\big).
\end{equation}
The error is \(o(n^{-a})\) for every fixed \(a>0\), since
\(\log(M\sqrt{h_*})\sim J_{\rm st}^2/2\) and
\(\log n=o(J_{\rm st}^2)\) on the prescribed levels.

The points actually inserted are multiples of \(z_i=(M/c_v)y_i\).
For any integer \(k\) with \(k/B_s\) bounded, the exact scale
identity \(\eta_v(M/c_v)^2h_*/n=B_s^{-2}\) gives
\[
 \frac{\eta_v}{n}
       \big(\langle kz_i,kz_j\rangle_\Theta\big)_{ij}
     = (k/B_s)^2\big(I_r+o(n^{-a})\big).
\]
Thus the limiting matrix \(P\) of the inserted columns satisfies
\(P^{\mathsf T}P=u^2 I_r\) for \(u=\operatorname{st}(k/B_s)\).
The quadratic term in the insertion formula of
\cite[lines 10471--10488 and 41817--41841]{II} is
\(v_0\Tr(PCP^{\mathsf T})=v_0u^2\Tr C\) for column form \(C\).
The calibration proved in Section~\ref{fp:anchor-transfer}
removes the linear term. Averaging over the spectator coordinate
then gives the anchor height
\begin{equation}\label{fp:calibrated}
               r c v_0\,\operatorname{st}\operatorname{avg}_i u_i^2
                    \qquad(C=cI_r)
\end{equation}
for the table of insertion times \(u_i\). The factor \(r\)
comes from the trace in these normalized directions.

\subsection{A restriction system for the auxiliary field}
\label{fp:restriction}

We first construct the sections and the full slots. Projectors
in this system select the labels \(a\in J\). The same weighted
product of intervals serves all \(d\) labels.

\begin{proposition}\label{fp:restriction-transfer}
For the field \(K'\) of Lemma~\ref{fp:frames} and the lanes of
\cite[lines 3439--3471]{II}, one can choose a single system with
the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The section objects, the action of vertical matrices, the
canonical degrees on full slots, the bar and digit diagrams and
the separation inequality satisfy the restriction rules of
\cite[lines 4676--4887, 9977--10019]{II}. Critical evaluation
allows overlapping bands with disjoint branch sets on the overlap.
\item This system has the register, ray certificate and matching
of \cite[lines 7747--7835]{II}. The length formula for a leaf
holds on each projected slot. The comparison for a computation
on the register is with a section, with the trims specified there.
\item The rule \(Q\) of \cite[lines 8192--8274]{II} holds also
after the fixed separation by \(N_0\), the ratio modifications
at two and three and passage to the summands indexed by \(J\).
In particular one can choose maximizing cuts jointly on allowed
families, with positive coefficients on degrees and either sign
on lengths, including local intersection lengths against fixed
tests.
\end{enumerate}
\end{proposition}

\begin{proof}
Write \(d_0\) for the increasing parameter denoted by \(d\) in
\cite[lines 3225--3302]{II}, so \(d=[F:\Q]\) stays fixed. Put
\(e_j=\exp((\log d_0)^j)\). We take the rank scale \(g_1=e_{.2}\)
and the scales
\[
 P_{\rm sc}=Q_0(1.145),\qquad s_{\rm sc}=Q_0(1.15),\qquad
 F_{\rm sc}=\exp((\log n)^{.0009})
\]
for the two matrix estimates and the degrees and local lengths,
respectively. Here \(Q_0(x)=\exp(\ell_0^x)\),
\(\ell_0=(\log W)^{1000000}\) and \(W\) is the initial infinite
parameter of that construction. Each scale in the list
\(P_{\rm sc},s_{\rm sc},F_{\rm sc},g_1\) exceeds every standard
power of its predecessor. Indeed,
\(\log n\sim(\log d_0)^{100}\),
\(\log\log n\sim\ell_0\sqrt{\log\ell_0}\) and
\(\log F_{\rm sc}\sim(\log d_0)^{.09}\).

\paragraph{Field and place bounds.}
Let \(D=[K':\Q]\), let \(B\) be the matrix of all embeddings of
an integral basis and put
\[
 R_{K'}=D^{-1}\log|\operatorname{disc}K'|,\qquad
 c_{K'}=\log^+\norm{B}_\infty+\log^+\norm{B^{-1}}_\infty ,
\]
using the maximum absolute row sum. Lemma~\ref{fp:frames}
gives \(\log D=O_{E,F}(1+\log M_*)\), since
\(D_*=M_*^{100}\) and \(L_*'\ll D_*^8\). At a ramified prime
the different bound \(e-1+e v_p(e)\) gives a contribution at
most \(\log p+\log D\) to \(R_{K'}\). The support is fixed.
Taking the integral basis of \cite[lines 3163--3216]{II}
and passing from the operator norm to the row norm gives
\[
 R_{K'}\ll_{E,F}1+\log D,\qquad
 c_{K'}\ll 1+R_{K'}+\log^2(2D).
\]
In particular
\[
 \log n+\log D+R_{K'}+c_{K'}
       \le J_{\rm st}^{O(1)}=Q_0(1.047)^{o(1)}
\]
by \(J_{\rm st}=\lceil\exp(\ell_0\log\ell_0)\rceil\) and
\(\log M_*\sim J_{\rm st}^2\). These costs are moderate at
\(P_{\rm sc}\) and are \(d_0^{o(1)}\). The number \(N\) of
visible lanes satisfies \(\log N\le d_0^{.000003+o(1)}\)
by \cite[lines 3460--3471]{II}. Thus \(\log(ND)\) lies in the
index range called Small there.

Retain all places of \(K'\) above \(p\le d_0\), with their
weights \(n_{\mathfrak w}\). Their number is at most
\(d_0D\le\exp(d_0^{.001})\) and their total weight is at most
\(d_0\le e_{14}\). This includes all ramification. We have
\(e_{99}\le n\le e_{101}\), and each field cost is at most
\(d_0^{.0001}\). These are the arithmetic inequalities in
\cite[lines 21931--21966]{Sha}. The factor \(ND\) in the volume
unit is admissible by \cite[lines 5738--5745]{II}.

\paragraph{One choice of the arithmetic data.}
For the finite data take the tensor functional and the fixed
averages at the chosen embeddings given by the arithmetic tensor
product formula \cite[lines 9633--9676]{I}. They are fixed for
all the tests. The finite realization is uniform in the field
and basis \cite[lines 21931--21942]{Sha}. The transfer with the
field as parameter and the selection of the answer predicate are
precisely the construction in \cite[lines 5698--5767]{II}.
In particular feasibility for lists of length at most
\(\exp(d_0^{.001})\) from \cite[lines 20029--20035, 20065--20070]{Sha}
suffices for the length \(\lfloor\exp(d_0^{.0007})\rfloor\)
in \cite[lines 4256--4294]{II}. Its locality range includes the
allowed families with Small logarithmic size. We use the same
predicate in the mesh construction and in optimizing along paths.

The interval construction in \cite[lines 6313--6328]{II} uses
the proof of \cite[Proposition~18.3]{Sha}. Here we use its
\href{\newsha/build/main.tex\#L40447-L40454}{corrected generator bound}.
The station list is moderate at \(S\). For the generators the
bound is a fixed power of \(e_{18}\), so their number has
logarithm \(O((\log d_0)^{18})\), within the Mid bound.
The number of inputs to each added operation is moderate at High.
Passing to the \(ND\) coordinates uses the same addresses and
grid \cite[lines 6188--6195]{II}, with \(\log(ND)\) Small as
verified above.

We can therefore apply the theorem on restrictions and
optimization in one system \cite[lines 9410--9435]{II} to
\(K'\), with \(P_{\rm sc},s_{\rm sc},F_{\rm sc},N\) as above.
Its conclusions at \cite[lines 9037--9064]{II} give the two
degree bounds on full slots, the specialization rules, matching
and \(Q\). The assertion on critical width uses disjointness on
the actual bands even if rounding outwards produces new overlaps
\cite[lines 9186--9193]{II}. The hypotheses on the field in this
theorem concern the field of coefficients, its embeddings and
the chosen basis. The extra conclusion on the permuted probes
of \cite[lines 4892--4947]{II} concerns a specified elliptic
action. We give the argument for our action below.

The product in that construction is taken before choosing any
label. If \(L_i\) is the initial interval length
and \(\pi_i\) its probability in the mixture, both the section
and the tape assign to a tuple of cuts \(U_i\) the length
\(\sum_i\pi_i |U_i|/L_i\) in the same units
\cite[lines 7915--7965]{II}. On the sections the natural leaves
have degree zero. For a vertical matrix of cost \(x\), expansion
in the basis changes the cost by at most \(c_{K'}/n\), since
the change of basis is block diagonal. Thus the same execution
on tape and section is available with integral trims
\(t_q\ge x_q+1\). At a dyadic integer width \(a_0>t_q\) for
all occurrences, the normalized discrepancy of any wire from
the untrimmed register is at most \(\sum_q t_q/a_0\) for
the computations of \cite[lines 7810--7835, 7980--8024]{II}.
For a leaf of mean fraction \(f\), its length on a slot of
thickness \(dt\) restricted to \(a\in J\) is
\[
       f\,dt l\,\frac{\#\{\sigma\in a\}}D=f\mu .
\]
All sums over the \(D\) branches are taken internally before
passing to residues. For the calculation of an arbitrary wire
on a projected slot we will also use \eqref{fp:register}.

\paragraph{Cuts after projection.}
The branch matrices with values \(1\) on \(a\) and \(0\)
elsewhere are orthogonal idempotents summing to one. Each
support is a union of \(N_0\)-blocks. Partial separation by \(N_0\) makes
them integral simultaneously. At a ramified prime of \(N_0\)
the depth is at most \(2dt R_{N_0,p}/u\), with \(R_{N_0,p}\)
the contribution of \(p\) to the logarithmic root discriminant
of \(N_0\). Adjoining the ratio at \(p=2,3\) costs at most
\(dt\log(p)/u\) at that prime \cite[lines 5151--5181]{II}.
The modification thus has moderate windows and bounded total
support weight. The idempotents commute with these ratios.
Evaluation into the enlarged lattice remains integral, and so
does its composite with each projector. Taking summands preserves
the separation inequality by applying it to the included cuts
with zero on the complementary summands.
The restriction and digit diagrams on a summand use the
corresponding image of the idempotent. At an unramified
crossing the projection at the second station uses the
transported label \(\Phi_{\mathfrak w}^j a\), as follows from
\cite[lines 10246--10262]{II}.

To see explicitly that the selection applies to the new labels,
a cut of a summand can be included in the full slot by a fixed
relation, and projection of arbitrary cuts parametrizes all cuts
of that summand. Its degree is the induced degree. In a common
bar window, let \(A\) be a fixed local relation giving the new
reduction, \(U\) the old reduced input, \(K_A\) the inputs
related to zero and \(V_A\) the outputs related to zero.
For a fixed test \(B_0\) write \(D_{B_0}\) for the inputs
related to some element of \(B_0\). Then
\[
 |A(U)\cap B_0|
    = |U\cap D_{B_0}|-|U\cap K_A|+|V_A\cap B_0|.
\]
Indeed the image modulo \(V_A\cap B_0\) is the quotient of
the first intersection by the second. Thus the new local terms
are signed old payments and a constant. The degree correction
is an integral of such payments. The rules for joint rewards
apply since the support has moderate total weight, with a
zero term of weight one adjoined before normalization if
necessary \cite[lines 8301--8341, 9792--9810]{II}. This also
explains why local tests must be held fixed as the competing
global cuts vary. The maximizing choices now follow from
\cite[lines 8154--8173, 8261--8274]{II}.
\end{proof}

\paragraph{Where the elliptic action enters.}
The estimate at two for an additional permutation has to hold
on the intervals used in the construction. We specify the order
in which the calculation below is applied. In the proof of
\cite[lines 7879--7931]{II}, nonnegativity of the critical degree
increments uses the first part of the slicing argument,
\cite[lines 5144--5234]{II}, which only uses masks, ranks and
local modules. The mixture is consequently chosen independently
of the permutation. At this stage the natural pair in the
weighted product has proportion
\[
  f_*=\biggl(\sum_i \pi_i v_i/L_i\biggr)^{-1}
\]
in volume units, with \(v_i\) the stack volumes. The comparison
on \emph{every} interval of positive proportion proved below
applies to this pair. It is uniform in \(f_*\), so restoring
the section units gives the asserted index bound. The probe is
a fixed relation given by the restriction kernels, a binomial
matrix and a branch permutation. Its reductions and the local
indices in the separating lattices pass to constant paths by
\cite[lines 9113--9140]{II}. Finally on the enclosing mesh slot
the old thresholds still satisfy the ramp inequality, since
the thickness has only increased. Restriction identifies the
kernels and indices as in \cite[lines 9370--9382]{II}.
Consequently the calculation can be made on the full modules
and their natural intervals, followed by projection to \(o\)
in the same final system.

\subsubsection{Branch projections, common cuts and the register}

Use partial separation by \(N_0\) and keep the ratio lattices at
two and three of \cite[Chapter~3]{II}.  The cost of this fixed
separation for a whole slot of physical thickness \(dt\) is
\(O_{N_0}(d^2t\nu)\), by the local depth bound of
\cite[lines 5147--5179]{II}. At good unramified primes this
is already a direct sum. For the slot on label \(a\) the degree
at width \(w\) satisfies
\begin{equation}\label{fp:slot}
 \deg S_{I,a}[w]=w\nu+\Delta_{I,a},\qquad
     -\mu\nu\leq\Delta_{I,a}
           \ll_{N_0}t\nu\log(2/l).
\end{equation}
Indeed, on a stable cut \(C\) the length of its projection to the
first \(nb_0\) vertical digits equals \(b_0\log p\,|C|^h\).
The kernel of projection onto a shorter prefix is the translated
remaining part by stability under \(p\)-powers, giving additivity
in \(b_0\). The extreme reciprocal frequencies bound the length
per unit ordinary length up to \(O(dt\log p/u)\). Applying this
to multiples of \(b_0\), dividing back and subdividing radially
removes the error as in \cite[lines 26260--26312]{II}.
This gives the coefficient of \(w\). At width \(\mu\) the
integral evaluation is generically an isomorphism from a
semistable object of degree zero. Thus every quotient has
nonnegative degree there. Sum the degrees of the \(d\) pieces,
use the whole slot estimate \cite[lines 9997--10019]{II} and
subtract the lower bounds for the other pieces. This proves
\eqref{fp:slot}. The same digit comparison gives the lower
slope bound \(\min_{s\in I}(w/s)-O_{N_0}(dt/u)\).

We replace the rationality assumptions on \(E\) and \(My_i\)
in \cite[lines 4892--4908]{II} as follows. On the fixed
vertical equation \(E_{K'}\), let
\(\mathcal Z=\End(E[M])\oplus E[M]^r\), regarded as an additive
group. The moving branch matrices have parameters
\[
 g_\sigma=
 \begin{cases}
 (\sigma^{-1}|_{E[M]},(\sigma^{-1}y_i-y_i)_i),&\sigma\in D_F,\\
 0,&\sigma\notin D_F ,
 \end{cases}
 \qquad My_i\in\Lambda\subset E(F).
\]
Indeed \(\sigma\in D_F\) fixes the equation and each multiple in
\eqref{fp:point-labels}, so every displayed difference is a point
of the same \(E[M]\). The zero parameter gives the identity
permutation on all other labels. Each \(N_0\)-block is contained
in \(D_F\) or disjoint from it, because \(F\subseteq N_0\).
In particular this rule never takes a difference of points lying
on two different conjugate equations.

\smallskip
\noindent\emph{Separation at odd primes.}
For the permutation it suffices to separate according to the
normal field \(K_{\rm sep}\) obtained from \(N_0\) by adjoining
the \(M\)-torsion and the \(y_i\) on all conjugate curves, with
their conjugates. The inverse branch action on these finite sets
is already determined there. The frame roots and the auxiliary
odd torsion of \(K'\) need not be separated. Since all the
two-torsion is defined over \(N_0\), the image on each grid lies
in the kernel of reduction modulo two in
\(\GL_2(\Z/M\Z)\), a group of order a power of two. Over the
grid field each additional automorphism translates the chosen
division points by elements of the grids. This embeds the
remaining Galois group in a product of groups of order a power
of two. Hence \([K_{\rm sep}:N_0]\) is a power of two.
At an odd prime of good reduction outside the ramification of
\(N_0\), the sections \(My_i\) extend by properness and their
inverse images under \([M]\) are finite étale. Only a fixed
finite set of odd primes can ramify in \(K_{\rm sep}\).

At such a prime let \(e_p\) be the ramification index and
\(\delta_p\) the exponent of the local different. The derivative
of an Eisenstein polynomial over the maximal unramified base
gives \(\delta_p\leq e_p-1+e_p v_p(e_p)\). Since \(p\) is odd,
\(v_p(e_p)\leq v_p([N_0:\Q])\). Consequently the odd part of
the logarithmic root discriminant satisfies
\[
  \sum_{p\ne2}\frac{\delta_p}{e_p}\log p
     \leq\sum_{\substack{p\ne2\\p\ {\rm ramified}}}
                      (1+v_p([N_0:\Q]))\log p\ll_{E,N_0}1.
\]
Here and in the dyadic calculation we include the exceptional
primes in the lattice comparison. Write \(t_*=dt\). At a
branch generator \(\beta\), the product of the other generators
modulo \(\beta\) has valuation equal to this local discriminant
contribution. If \(T\) is a Teichm\"uller factor of at least
that valuation, it belongs to the ideal generated by \(\beta\)
and the product. Expanding \(T^{2nt_*}\) separates that branch
to order \(nt_*\). Adding the lifts before passing to lengths
gives total odd depth \(O_{E,N_0}(t_*/u)\), independently of
the number of branches \cite[lines 5075--5096 and 5151--5171]{II}.

\smallskip
\noindent\emph{The dyadic blocks.}
At two first separate only the \(N_0\)-blocks, obtaining the
lattice \(H_0\). On a block let \(\pi_0\) be a local uniformizer
of \(N_0\), \(e\) its ramification index and \(T'\) the
horizontal Teichm\"uller lift of its branch value, of valuation
\((\log 2)/e\). Adjoin \(\beta/T'\), \(\beta=\pi_0-T'\), to
\(H_0\) and to its full separation, obtaining respectively
\(\mathscr J\subset B_*\). Since \(\beta^{nt_*}=0\),
\(\pi_0/T'\) is a unit in both lattices. The adjunction has depth
\(O(t_*/u)\), while the depth of the full separation can involve
\(R_{K'}=[K':\Q]^{-1}\log|\operatorname{disc}K'|\).

Fix a character \(\chi\) of \(\mathcal Z\). In an active block
and a fixed vertical dyadic component choose a reference branch
\(\tau\) inducing that vertical place. For every branch \(\sigma\)
in this block and component, dividing by \(\chi(g_\tau)\) reduces
the calculation to characters on
\(\sigma^{-1}x-\tau^{-1}x\), for the two grid generators and the
labels \(y_i\). Under the branch embedding this compares the
horizontal point \(x\) with the vertical point \(\tau^{-1}x\).
The equations and the \(M\)-multiples agree over the common
local base of \(N_0\), since \(\sigma,\tau\) agree there and
both fix \(F\).

In good reduction these points extend over the corresponding
integer rings, and their difference on the tensor product over
the common base lies in the finite flat kernel of \([M]\).
Pairing with a vertical torsion section of the dual elliptic
scheme extends the character integrally. Lift the horizontal
coefficients through the untilt map. The \(M\)-th power of
the lift minus one belongs to every branch ideal, hence to
their product by the branch factorization, and is nilpotent
to order \(nt_*\). The lift is therefore a unit. In split
multiplicative reduction use a Tate representative \(b\) of
\(\tau^{-1}x\). The ratio \(\tau(b)/\sigma(b)\) has valuation
zero since the vertical place is common. Its \(M\)-th power
is a power of the Tate period and has valuation zero, so is one.
The character on this multiplicative torsion is a power map.
In each integral power of the lifted ratio remove the same power
of \(T'\) and \(\pi_0\) from numerator and denominator to leave
valuations in \([0,(\log 2)/e)\). Their removed ratio is a unit
in \(\mathscr J\), and the remaining denominator divides two.
Restoring the reference character gives an element \(u_\chi\)
of \(\mathscr J[1/2]^\times\) with first layer
\(\chi(g_\sigma)\) and \(2u_\chi^m\in\mathscr J\) for every
integer \(m\). On inactive blocks use \(u_\chi=1\).
This implements \cite[lines 5342--5416]{II} on each block.

In a row with permutation exponent \(ai+b\) multiply the
\(\chi\)-summand by \(u_\chi^{-(ai+b)}\). Clearing the
character projectors and these multipliers costs the single
factor \(2|\mathcal Z|\). The opposite operation composes with
it to the square of this factor, whose depth is negligible
by \(\log|\mathcal Z|=(4+2r)\log M\) and the grid scales.
The remaining factor on branch \(\sigma\) expands as
\[
  \sum_{j=0}^{nt_*-1}\binom{ai+b}{j}
                   \left(\frac{\chi(g_\sigma)}{u_\chi}-1\right)^j.
\]
Its \(j\)-th term has degree at most \(j\) in the row index
and vanishes to order at least \(j\) in the branch ideal. Thus
an input column \(k\) can contribute only through \(k+j\).
For increasing thresholds \(h(k)\) with
\(h(k+j)\leq h(k)+j+b_*\), lowering the output thresholds by
\(b_*\) suffices. The triangular Newton comparison of
\cite[lines 5296--5334 and 5418--5477]{II} bounds the excess of
the permuted index gain over the plain one on the whole slot by
\[
       C(1+R_{K'})\frac{t_*}{u}\,\alpha_0 d\mu\,
                                \frac{b_*}{nt_*},
\]
where \(\alpha_0\) is the fraction of lanes used. The diagonal
blocks preserve the reduced kernels, giving nonnegativity of
this excess on every interval of natural cuts.

For the passage to a cut interval, the projections of the
canonical bar cut must first be summed over \emph{all} the
\(N_0\)-blocks. On a short bar of depth \(h\) the tag projects
to a rectangle of \(n(t_*/e+O(h+1/n))\) digits. Each component
occurs \(e\) times, so the projections detect at least \(e\)
times the rectangle cut length. Subdivision and the prefix
and suffix sequences exhaust the length of the cut. This
gives restriction onto the lower orders at \(H_0\). At order
\(k'\) use \((T')^{-k'}H_0\) as the common reference lattice.
The kernel of its restriction is
\((T')^{-k'}\beta^{k'}H_0\subseteq\mathscr J\), and every term
of the lower ratio expansion lifts. Radial subdivision between
the two extreme horizontal translates gives surjectivity on
the \(\mathscr J\)-cuts as well. Thus the plain restriction
kernel commutes with reduction at \(\mathscr J\). At \(B_*\)
the permutation identifies the two intersection excesses. The
modification inequality applied in opposite directions to the
two probes now bounds the sum of the losses on a subdivision by
the original loss \cite[lines 5490--5606]{II}.
For an interval of fraction \(f_*>0\) take
\(0<b_* /(nt_*)\leq f_* /(1+R_{K'})\) as in
\cite[lines 5608--5639]{II}. Replace \(h(k)\) by
\(\min_{i\leq k}(h(i)+k-i)\) rounded down to a multiple of
\(b_*\). Restoring the original ramp of slack \(nt_* /(1+R_{K'})\)
changes thresholds by at most \(2nt_* /(1+R_{K'})\).
The depth bound times this relative change, and the preceding
whole estimate divided by \(f_*\), both give
\(O(\alpha_0 d\mu\,t_*/u)\). The varying root discriminant
has thus disappeared from the index bound.

Finally project the full bound to \(o\). In the fixed separated
lattice each omitted summand on the used lanes has degree bounded
above at width zero by \(\alpha_0\deg S_{I,a}[\mu]\), using the
quotient bound at \(\mu\). Subtracting these upper bounds from
the full probe bound yields, for the span parameters \(L',B'\) of
\cite[lines 4913--5002]{II},
\[
      -\deg P_o[0]\ll_{E,N_0}\frac{\alpha_0\mu}{u}
                      \big(L'\log(2B')+dt\log(2/l)\big).
\]
Retaining the fraction of lanes allows summation over disjoint
batches. At unramified places the Newton reduction commutes with
the projection. The thresholds in \cite[lines 33212--33244]{II}
use total order \(nt_*\), so the same relative rounding applies.

At a horizontal place \(\mathfrak w\) of \(K'\) over \(p\)
write \(\Phi_{\mathfrak w}\) for arithmetic Frobenius.
Across a shift \(p^j\) the same vertical component has labels
\(\sigma,\Phi_{\mathfrak w}^j\sigma\)
\cite[lines 10246--10262]{II}. Group these places by their
restrictions \(w\) to \(N_0\) and put
\[
 \lambda_w=\frac{[(N_0)_w:\Q_p]}{[N_0:\Q]},\qquad
 \phi_w=\Frob_w\in\Sigma,\qquad
 \rho_p(a,c)=\sum_{w\mid p}\lambda_w\one_{\{\phi_w a=c\}} .
\]
The sum is the conjugacy average of the indicated function on
\(\Sigma\). Transitivity gives mean \(1/d\), hence
\begin{equation}\label{fp:hits}
     d\sum_{p\leq X}\rho_p(a,c)\log p=X+O_{N_0}(X^{3/5})
\end{equation}
by \eqref{fp:pnt}. The field in this estimate is fixed before
the grid varies.

We record the rank comparison needed for operations on the
register.  A register is the common array of lanes on which the
matrices and the natural cuts of \cite[lines 7786--7835]{II}
act. We compare a low slot of label \(a\), band \((u,b)\),
nominal thickness \(w_0\) and length \(\mu=w_0 l\) with an
auxiliary high band starting at \(Xu\), of log length \(l'\)
and actual thickness \(dt\). Take \emph{all} labels in this
auxiliary band. Each has length \(m=tl'\). Put
\[
    \delta_1=l/l'+w_0/t+t/(Xw_0)+X^{-2/5}/l .
\]
At a prime with \(pI\) inside the high band the high label is
\(c=\phi_w a\). The common quotient \(B_{p,w}\) has low depth
\(b_p=d(t-w_0)\log p/(pb)\). The high projection uses digit
thickness \(d(w_0+t/p)\). Its ambient length divided by
\(\mu b_p\) is
\[
       (1+t/(pw_0))(1-w_0/t)^{-1}(e^l-1)/l=1+O(\delta_1).
\]
The depth and thickness follow by the two binomial expansions in
\cite[lines 26336--26370]{II}. For a stable cut \(Q\) split by
labels and frequency in \(k\) copies of the high band, denote
the high projection by \(T^+_{p,w}\). Then
\begin{align}
 \sum_{p,w}\lambda_w |B_{p,w}|
      &=\mu dm\,u^{-1}(1+O_{N_0}(\delta_1)),\notag\\
 \sum_{p,w}\lambda_w |T^+_{p,w} Q|
      &=\mu u^{-1}\big(|Q|+O_{N_0}(kdm\delta_1)\big).
       \label{fp:mass}
\end{align}
Indeed the leading term at a place is
\(dw_0\log p\, |Q_c|^h_{pI}\). At an interior high frequency
\(z\), \eqref{fp:hits} gives
\[
  d\sum_{z/b<p<z/u}\rho_p(a,c)\log p
           =(z/u)(1-e^{-l})+O_{N_0}(X^{3/5}).
\]
Omission of up to \(X^{1/2}\) primes costs
\(O_d(X^{1/2}\log X)\). Subdivide at the endpoints of all
\(pI\). The factor \(z\) removes the horizontal weight, and the
two boundary strips have total ordinary length at most \(2ktl\)
per label. Summing over \(c\) proves \eqref{fp:mass}. If we
retain only the places with one prescribed target label \(c\),
the same argument replaces \(dm,Q\) by \(m,Q_c\).

Here is why \eqref{fp:mass} also controls intersections and
projections of the initial cuts. Consider a calculation using
each output at most once, of total size \(S_0\) counting arities,
with vertical matrix cost at most \(c_0\). A repeated predicate
is computed afresh at each occurrence. The sums of the degree
increments on the low and high sides are respectively bounded by
\begin{align*}
 C S_0\big(dw_0\log(2/l)+c_0\big)\mu/u,\qquad
 C S_0\big(dt\log(2/l')+c_0\big)dm/(Xu).
\end{align*}
For the initial natural cuts use integral critical evaluation
from the section cuts of degree zero and matching lengths on
every label. For a graph use a width increase \(c_0\) and the
digit bound on returning to the original width. Keep unused
outputs until the end. The sum of the degrees of the current
objects is nondecreasing under grading by a projection and its
kernel, and the subdegree bounds from \eqref{fp:slot} bound its
increase. This proves the estimates by the argument of
\cite[lines 27936--28013]{II}.

For a pair of cuts use the distance
\(\Delta(C,D)=|C+D|-|C\cap D|\). Images and kernels of a
grading together do not increase this distance, first for nested
inputs by additivity of length, then for two inputs via their
intersection. At a specialization the excess in the intersection
equals the deficit in projection. Their integrated sum is at most
twice the degree increment by the separation inequality.
For a natural cut the common image of its section cut lies in
both projected cuts. The deficit on the low side is bounded in
sum by its critical degree, and \eqref{fp:mass} bounds the
difference of the two lengths. The vertical graph on the two
sides agrees on the common component. On the high side apply the
separation inequality on the full bar, then project the nested
pair onto the selected radial parts and labels. There is only one
selected label per place. Passing to the common quotient adds
at most the length of the discarded kernel per coordinate.
Consequently the normalized discrepancy between any two
corresponding outputs is
\begin{equation}\label{fp:register}
 \ll_{E,N_0} S_0\left(
    \delta_1+\frac{dw_0\log(2/l)+c_0}{dm}
          +\frac{dt\log(2/l')+c_0}{X\mu}\right).
\end{equation}
This also bounds the difference of the ordinary rank fractions,
using the two statements of \eqref{fp:mass}.

Subdivide the low band until \(S_0 l/l'\) is small, with
\(l'=1/2\). Take \(dt=2a_0\) with \(a_0\) a large power of
two, so \(dm=a_0\). The full high slot agrees at critical width
with the section of width \(a_0\). Trimming width
\(\lceil c_0+1\rceil\) for each graph costs at most
\(O(S_0(1+c_0)/a_0)\) in normalized rank in the matching
comparison \cite[lines 28094--28121]{II}. Increase \(a_0\) and
then \(X\) to make the other terms in \eqref{fp:register}
arbitrarily small at the prescribed precision. This proves
agreement with the register on each label, including for
intersections of upper cuts. The argument required no equality of
rank fractions of the intermediate cuts on different labels.

For the actual return take both low and high labels equal to
\(o\), using the fixed target version of \eqref{fp:mass}.  In
the minimum over sections subject to fixed upper cuts, the
auxiliary octave detecting the first digit must still cover
all branches. On this octave, of total length \(\delta\), take
actual thickness \(\delta/\log q\) for the fixed radix prime
\(q\), as in \cite[lines 26673--26846]{II}. Split each piece
into \(d\) parts before applying the degree inequalities.
If the old conditions have total slot length \(B_0\) and
colength \(C_0\), then \eqref{fp:mass} gives on each low label
the depth \((B_0+O(\delta))/u\) and the loss per unit length
\((C_0+O(\delta))/u\) in the precision convention of those lines.
Impose the additional zero condition on an entire list of
test slots at once, disjoint from the old conditions. Let
\(v_0\) be the sum of their lengths. On overlaps the branch
sets are disjoint, so a fixed low component at a fixed place
is charged at most once. Summing \eqref{fp:hits} for the test
labels subtracts \(v_0+O(\delta)\) from the scaled slopes
for a fixed list.
The first digit is detected on the whole octave, where the
direct sum over labels is the original local lattice. The
joint rank is bounded by the sum of the projected ranks. Thus
the lower rank bound and upper degree budget for the two rank
profiles use the same section space generated by the old cuts.
Use the joint kernel first and then the projections to the
individual labels at the same regular time. The length of the
joint image is computed below, using critical evaluation on the
whole list \cite[lines 10010--10019 and 26640--26671]{II}.

For clarity, the variational estimates in this argument pertain
to three different minima. In the specialization to the aggregate
of common quotients the register minimizer \(X_*\) has
\(\mathcal O(Y)-\mathcal O(X_*)\geq d_2(Y,X_*)^2/2\) throughout
the sector fixed by the signed permutations on the repeats
\cite[Transfer of a proximal minimum, lines 22126--22145]{II}.
The partial product of local rings is allowed in
\cite[lines 22003--22055]{II}.  To compare projected systems of
linear equations, give each occurrence its own variable, intersect
the product with the graph of the copying map and project.
The two separation deficits are bounded in sum by the degrees of
the inputs and outputs, since the intermediate intersection degree
cancels \cite[lines 26402--26440]{II}. The projection formula
\eqref{fp:mass} uses the nominal high length. The fixed factors
\(d\) in the error terms preserve the power gaps. In the
notation of \cite[lines 28177--28184]{II} with small
parameter \(\lambda_0\), one has \(w_0\asymp\lambda_0^2\),
\(m\gtrsim\lambda_0^{1.02}\), \(c_0=O(\lambda_0^{1.4})\),
\(X\geq\lambda_0^{-8}\), so \(c_0/m=O(\lambda_0^{0.38})\).

The second minimum is the cost of a lift,
\[
  D(x)=\min_Z\{u\,\mathcal H(Z)/\lambda_0
                        +d_2(x,\overline Z)^2/2\},
\]
with normalized height \(\mathcal H\) and specialization
\(\overline Z\). To apply the rank comparison to flags of bounded
scaled cost, replace each score interval by a cut of least cost
among the cuts meeting that interval in positive width. This
does not increase the integrated cost and changes scores by at
most one mesh step \cite[lines 28271--28296]{II}. The return
variance bound identifies the minimizing specialization at an
anchor input with the reduction of its return. Comparing the
values at different remote bands uses the auxiliary finer grid
of \cite[lines 28474--28509]{II}. Finally the displacement
minimum for a fixed vertical operator \(T\) is the infimum of
\(\alpha_0 d_1(Z,TZ)+d_2(Y,Z)^2/(2\tau_0)\). Its comparison
uses the projected graph systems just considered. Uniqueness
and commutation with the repeat symmetries place this minimizer
in the sector where the first inequality applies. The following
two subsections carry out these three comparisons and construct
the inputs to Proposition~\ref{fp:arithmetic}.

\subsection{Simultaneous sampling and transfer of minima}
\label{fp:sampling}

The sample in the construction of a return is chosen for a given
input on the anchor. It has to work on every remote tile. The
competitor in the minimization may then depend on the sample.
We prove this assertion and give the precise scope of the
variational argument. We use the arithmetic operations, degree
inequalities and selectors in Proposition~\ref{fp:restriction-transfer},
the projected slot rules \eqref{fp:slot}, \eqref{fp:mass} and
\eqref{fp:register}, and the flag calculus of \cite[Part~I]{II}.
In this argument no metric formula for a translated elliptic flag
is assumed.

\paragraph{Scales and normalization.}
Use the scales of \cite[lines 3233--3303, 3439--3491]{II}. Denote
the restriction scale by \(F_{\rm sc}\), the finer accuracy for
stabilized images by \(f_{\rm sc}\), and the score radius by
\(A_0=m^{12}\). Thus \(A_0\) is unrelated to the mass \(A\).
Write \(a\prec b\) if \(b\) exceeds every standard positive
power of \(a\), and \(=_{a}\) for equality modulo errors smaller
than every standard inverse power of \(a\). The scales used here
satisfy
\[
 A_0\prec c_{\rm acc}\prec g_{\rm sc}\prec P_{\rm sc}
       \prec s_{\rm sc}\prec\lambda_0^{-1}
       \prec f_{\rm sc}\prec F_{\rm sc}.
\]
Writing \(Q_0(t)=\exp(\ell^t)\) for the scale function of
\cite[source lines 3268--3281]{II}, we have
\[
 \begin{aligned}
 c_{\rm acc}&=Q_0(1.13), &g_{\rm sc}&=Q_0(1.14),\\
 P_{\rm sc}&=Q_0(1.145), &s_{\rm sc}&=Q_0(1.15).
 \end{aligned}
\]
Also \(\lambda_0^{-1}=Q_0(2)\). A list moderate at a scale
has size at most some standard power of it. We compute lengths and
degrees on the actual representatives and normalize at \(F_{\rm sc}\)
before lowering the precision. In particular a remote slot can
have length zero at \(s_{\rm sc}\) even though we use its normalized
lengths there.

Use label \(o\) on the anchor and remote tiles. The anchor
starts at \(R_{\rm st}=Q_0(1.2)\) and has
log length \(\lambda_0^{.02}\), split into equal tiles of log length
asymptotic to \(\lambda_0^{.04}\). Put
\[
 k_A=\lceil\lambda_0^{-.005}\rceil,\qquad
 N_A\sim\lambda_0^{-.015}.
\]
Choose \(N_A k_A\) tiles and give them nominal thickness
\(2A_0 k_A\lambda_0^{.98}\). Divide them into \(N_A\) groups
of \(k_A\) tiles. Their total length is \(2A_0 k_A\lambda_0\).
The remote tiles form an internal partition of
\([Q_0(2.4)^{-1},\lambda_0^8]\) into equal log lengths
asymptotic to \(\lambda_0^{.1}\). Take their actual thickness
nearest to \(d\lambda_0^2\) on the \(1/n\) grid
\cite[lines 3488--3491]{II}. We use the common total width
and lengths up to the rounding of the physical orders on the
\(1/n\) mesh. The rounding errors are negligible at \(F_{\rm sc}\).
Every thickness in the local equations is \(d\) times the nominal
one.

For a remote tile \(I\) of left frequency \(u\) and ordinary
length \(\mu\), take the first power crossings into the anchor.
At \(p\) retain the groups \(w\) with \(\phi_w o=o\) and weight
them by \(\lambda_w\). The \emph{pool} is the resulting array of
common quotients with normalized length given by their weighted
sum divided by the weighted total length. Write \(h_{p,w}\) for
the bridge depth, zero on unused groups, and put
\(H_I=\sum_{p,w}\lambda_w h_{p,w}\). The total length is
\(\mu H_I\). Write \(\widehat X\) for high projection of anchor
flags and \(\bar Z\) for reduction of a remote flag. Use the
mean of the product of two scores under their pair law as
\(\langle\cdot,\cdot\rangle\). The norm squared is the mean square
score. For any fixed anchor tile of length \(m_H\), the fixed
target form of \eqref{fp:mass} gives depth sum
\(m_H(1+o(1))/u\), with the relative error negligible even at
\(s_{\rm sc}\). Indeed the four errors in that estimate are
bounded by positive powers of \(\lambda_0\), since the frequency
ratio is at least \(\lambda_0^{-8}\). Consequently
\begin{equation}\label{fp:sample-mass}
 \frac{u H_I}{\lambda_0}=_{s_{\rm sc}}2A_0 k_A,\qquad
 \|\widehat X\|^2=_{s_{\rm sc}}\operatorname{avg}_{H}\|X_H\|^2
\end{equation}
for stable inputs on a grid moderate at \(s_{\rm sc}\).
For the norm assertion one uses the estimate separately on the
upper cuts of each tile, then averages. Low reduction preserves
marginals by the length rule on bars. Each group of anchor tiles
contributes the same total depth to this precision. All these
estimates allow omission of \(s_{\rm sc}\)-moderately many primes,
by the omission bound in \eqref{fp:mass}.

\begin{lemma}[Simultaneous sampling]\label{fp:sample-lemma}
Let \(X\) be a legal family of anchor inputs of scores in
\([-A_0,A_0]\), with stable subbundle cuts at \(F_{\rm sc}\) and
mean normalized height \(H_X\) moderate at \(g_{\rm sc}\).
When spectator invariance is required, impose the same option
on the whole input family. Its cuts in strictification at
\(F_{\rm sc}\) must be invariant under the vertical matrices
of \(F_{\rm sc}\)-moderate cost acting on the joint spectators
alone \cite[lines 10790--10796]{II}.
Use either pair of scales
\[
  (c_*,g_*)=(c_{\rm acc},g_{\rm sc})
       \quad\text{or}\quad (P_{\rm sc},s_{\rm sc}),
\]
and a common uniform grid with spacing \(\sigma\) negligible at
\(c_*\) and reciprocal moderate at \(g_*\). There is a legal
choice, for each input, of one sample giving section flags and
their returns on all the tiles. The stabilized images have the
same score law on each label, and their restrictions to subbands
and smaller orders are compatible. The normalized height of the
section flag is at most \(H_X\) through \(g_*\) at widths and
reciprocal widths moderate there. On each remote tile the return
\(Y\) satisfies, through \(c_*\),
\begin{equation}\label{fp:sample-min}
 \begin{aligned}
 \Phi_I(Z)&=\frac{u}{\lambda_0}\mathcal H(Z)
                +\tfrac12 d_2(\widehat X,\bar Z)^2,\\
 \Phi_I(Z)&\ge\Phi_I(Y)+\tfrac12 d_2(Y,Z)^2,\qquad
 \Phi_I(Y)=\tfrac12\bigl(\|\widehat X\|^2-\|Y\|^2\bigr).
 \end{aligned}
\end{equation}
Here \(\mathcal H\) is negative degree at offset zero divided by
ordinary length, integrated over the flag. The inequality holds
for every subbundle flag \(Z\) with list moderate at \(F_{\rm sc}\)
and scores moderate at \(c_*\). The same choice works after the
permitted omissions in the pool. Inequalities with an unbounded
competitor cost are understood on representatives up to an
additive error negligible at \(c_*\).
\end{lemma}

\begin{proof}
We check the joint choice in \cite[lines 26918--27298]{II},
including the dependence of the test flag on the sample.

\smallskip
\noindent\emph{Stabilization for fixed masks.}
Round the anchor inputs monotonically to the grid. A common
uniform threshold for rounding to one of the adjacent endpoints
preserves each score in expectation. Since the cuts are nested,
integration over the thresholds also preserves expected height.
Choose a threshold giving no increase in mean height. This is
a legal choice among the breakpoints. Each score changes by at
most \(\sigma\), which does not change the conclusion at \(c_*\).
In each group independently choose a tile and a grid gap, both
uniformly. Impose on this tile the upper cut for that gap,
called its mask. Denote the sample by \(\omega\). The selected
tiles have total length \(B_0=2A_0\lambda_0\). Let \(C_0\)
be the sum of the mask colengths, and write \(T(b)\) for the
sections of width \(b\) satisfying these conditions.

We recall how the common digit test above gives the precise
stabilization used here. Write \(r(b)=|T(b)|\). On the radix
mesh with step \(\delta\) of \cite[lines 26579--26621]{II} put
\(x(t)=(r(t)-r(t-\delta))/\delta\). The projection to the
first digit identifies \(x(t)\) with the fraction of that digit
occupied, so it is nondecreasing. The sum \(G_t(b)\) of all
digit shifts of \(T(t)\) in width \(b\ge t\) has length
\[
                   |G_t(b)|=r(t)+(b-t)x(t).
\]
Indeed the overlap on adjoining each new shift is its block of
width \(t-\delta\), by stability of the masks under the radix.
Impose zero simultaneously on a list of test slots away from
the anchor, with disjoint branch sets wherever their bands
overlap. Let \(\mu'=\sum_i\mu'_i\) be their total length, \(v\)
this length rounded up on the mesh, and use primes for the
enlarged list of conditions.

On the auxiliary octave of total length \(\delta\), take the
join of the shifted images of \(T(s)\) and \(T'(s+v)\), separately
on each piece and each label, as in \cite[lines 26740--26810]{II}.
Include the signed digit powers through the width bound \(a_*\),
using their decompositions into cheap coefficients and twists at
two fixed primes. These scalar decompositions commute with the
label projectors. Write \(y(s)\) for the sum of the resulting
lengths divided by \(\delta\). For \(w_*=4a_*\) the two estimates
are
\[
 \begin{aligned}
 y(s)&\ge\max\{x(s),x'(s+v)\}-\delta^9,\\
 w_*-a_*+\delta\sum_{0\le s<a_*}y(s)
        &\le w_*-C_0+O_{f_{\rm sc}}(\delta).
 \end{aligned}
\]
The first follows by detecting the units digit on the full octave
with rank loss at most \(\delta^{10}\). In the second, after
multiplication by the left frequency of an auxiliary piece,
the modified degree per unit length is \(w_*-C_0+O_{f_{\rm sc}}
(\delta)\) on each label by \eqref{fp:mass}. A new zero mask
subtracts \(v+O_{f_{\rm sc}}(\delta)\) per unit length on every
subquotient, cancelling its extra width. Thus each term added
at time \(s\) contributes at least \(w_*-s-O_{f_{\rm sc}}(\delta)\)
per unit increment, less the scaled section height error.
The latter sums to \(O_{f_{\rm sc}}(\delta)\) since the auxiliary
frequencies are of order \(\delta^{100}\), with
\(O((a_*/\delta)^3)\) terms per piece. Adjoin the whole object
at \(a_*\) and sum by parts. Here \(O_{f_{\rm sc}}\) permits a
factor moderate at \(f_{\rm sc}\). The octave was split into a
fixed number \(d\) of labels only for these degree estimates.

Both profiles exhaust this budget up to \(O_{f_{\rm sc}}(\delta)\),
by critical evaluation at the right endpoint and \(r'(v)\le\delta\).
Hence their cumulative differences from \(y\) are negligible at
\(f_{\rm sc}\) on every mesh interval. At a time \(t\) regular
for the old profile, averaging on either side over intervals of
length \(\sqrt\delta/2\) gives
\[
 r'(t+v)=_{f_{\rm sc}}r(t),\qquad
 x'(t+v)=_{f_{\rm sc}}y(t)=_{f_{\rm sc}}x(t).
\]
Here \(y\) is nondecreasing and regularity means negligible variation
of \(x\) within \(\sqrt\delta\) of \(t\). To see the inclusion of
generated spaces, impose a zero first digit on their sum and remove
it successively until only width \(t\) remains. At step \(i\)
each shift \(j\) now contributes with exponent \(j-i\), already
included in the auxiliary join. Thus the next digit image has
length at most \(\delta y(t)+\delta^{10}\), and the last block
lies in \(T(t)\). The height bound for digit detection persists by
separation as in \cite[lines 26848--26875]{II}. This proves
\[
 |G_t(b)+G'_{t+v}(b)|\le r(t)+(b-t)(y(t)+\delta^9).
\]
It follows that \(G'_{t+v}(b)\subset G_t(b)\) through \(f_{\rm sc}\)
for \(b\ge t+v\). The primed space lies in the joint evaluation
kernel on \(G_t(b)\). Subtracting lengths gives the upper bound
\(vx(t)=\mu'x(t)\) for the joint image at this precision.
At \(b=t+v\) the primed space is all of \(T'(t+v)\), the kernel
on \(T(t+v)\). By the inclusion just proved it is the full
kernel on \(G_t(t+v)\) as well. Thus equality holds at this
width and persists by prefix inclusion at every larger width.
The old masks determine \(t\) and \(G_t\) independently of the
test list. Applying the same argument to each singleton at a
common width gives projected lengths \(\mu'_i x(t)\). Their sum
is the joint length already computed, so the inclusion into the
direct sum of the projected images is an equality. This also
proves compatibility under restriction to subbands
\cite[lines 26640--26671 and 26877--26886]{II}.
Expanding a vertical scalar in the same radix moves the generating
time by at most one digit before shifting. Regularity gives
invariance through \(f_{\rm sc}\), also for the prescribed
spectator matrices \cite[lines 26877--26917]{II}.

\smallskip
\noindent\emph{The sampled flags.}
Let \(J_\omega=-\deg T(B_0)\). The critical evaluation onto the
sum of the mask quotients is integral. Thus \(J_\omega\ge0\) and
is bounded above by the sum of their degrees at offset \(B_0\).
The whole degree and its change from offset zero per unit length
are negligible at \(g_*\) on each anchor tile by \eqref{fp:slot}.
Averaging the mask height over the score gaps gives the tile
height divided by \(2A_0\) to that precision. Each tile is selected
with probability \(1/k_A\). Hence
\begin{equation}\label{fp:sample-height}
 \E J_\omega/\lambda_0\le H_X,\qquad
 J_\omega/(k_A\lambda_0)\ \text{is moderate at }g_*.
\end{equation}
The second assertion uses the sum over all tiles and gaps, with
the lower bounds from \eqref{fp:slot} and \(1/\sigma\) moderate
at \(g_*\).

To choose the times, use the clipped height of a section cut \(V\),
the minimum of \(-\deg U+F_{\rm sc}\Delta(U,V)\) over \(U\),
where \(\Delta\) is the length of the sum modulo the intersection.
The selector in Proposition~\ref{fp:restriction-transfer}(iii)
applies since the negative of this expression
uses degree with a positive coefficient and signed lengths.
The minimum is submodular by taking the meet and join of the
optimizers. It separates across radix blocks, by degree separation
in one direction and direct sums in the other. If \(P(t)\) is
the increase in clipped height of \(T(t)\) per digit width, then
\(P(t)\ge0\) and the clipped height of \(G_t(b)\) is at most
\(J_\omega+(b-t)P(t)\), by the overlap of consecutive shifts.

In each grid gap minimize \(P(t)\) subject to \(A_0-t/\lambda_0\)
belonging to the gap and \(t\) regular. For this internal choice
exclude the two end strips of width \(3\sqrt\delta\) and times
where the variation exceeds \(\delta^{1/4}\). Monotonicity of the
profile bounds the total excluded width by \(O(\delta^{1/4})\),
negligible compared with each \(\lambda_0\sigma\) through
\(f_{\rm sc}\). Since \(\sum\delta P(t)\le J_\omega\), averaging
over the allowed times gives
\[
 \sum_{\rm selected}\sigma P(t)
       \le (1+o_{f_{\rm sc}}(1))J_\omega/\lambda_0.
\]
Use clipping optimizers as lifts. Cumulative joins keep them nested
without increasing their objectives, by submodularity and nesting
of the targets at the restriction scale. The penalty gives the
prescribed images through \(f_{\rm sc}\). The integrated normalized
section height at width \(b\) is thus at most
\[
 2A_0J_\omega/b+(1+o_{f_{\rm sc}}(1))J_\omega/\lambda_0.
\]
On a main slot take actual images from the supplying width
\(\mu+(2A_0+1)\lambda_0\). This width exceeds the stabilization
threshold including the mesh error. These choices implement the
construction of \cite[lines 26977--27047, 27311--27349]{II}.

\smallskip
\noindent\emph{A supporting inequality before choosing the sample.}
On a remote tile impose the selected masks on the low bridges
and leave the unused groups unchanged. For a cut \(V\) put
\[
 d_\omega(V)=\frac{u}{\lambda_0}\deg_{\rm modified}(V)+A_0|V|.
\]
Write \(\mathcal D_\omega(Z)\) for this degree integrated over
the upper cuts of \(Z\), including the signed bottom term, divided
by \(\mu\). The active depth and colength sums are
\(B_0/u\) and \(C_0\mu/u\), respectively, up to errors negligible
after scaling by \(u/\lambda_0\) and normalizing by the appropriate
length. Indeed each tile contributes its own projected depth
\eqref{fp:mass}, and for a fixed low tile the disjoint anchor
bands allow only one hit at a given prime. Thus the modified
degree per unit length of the whole tile is \(A_0-C_0/\lambda_0\)
through \(g_*\), and every quotient has slope at least \(-A_0\)
in these units.

For each selected \(t\), evaluate the section lift at width
\(t+\mu\) rounded up, and shift back to offset zero by a dyadic
power. Its image, the seed at \(t\), is the stabilized image
through \(f_{\rm sc}\). A quotient of that seed of length \(l\)
has \(d_\omega\)-degree at least
\[
 (A_0-t/\lambda_0)l-\mu e_I,\qquad
 e_I\ll\frac{\mu+\delta+A_0\lambda_0 l_I+w_0+
                    u\,h_{\rm lift}/\mu}{\lambda_0}.
\]
Here \(l_I,w_0\) are the remote log length and nominal thickness,
and \(h_{\rm lift}\) is the unnormalized height of the section
lift. This follows by evaluating into the modified lattice at the
source width and applying the two prime twist estimate
\cite[lines 26479--26543, 27079--27107]{II}. At every hit the
two evaluations agree on the bridge. A twist at a different
prime preserves the projected mask there by stability and equality
of lengths. The width error uses the actual thickness \(dw_0\)
and is absorbed in the constant. The bound for the selected
times gives \(h_{\rm lift}\le k_A\lambda_0\) times a
\(g_*\)-moderate factor. Since \(\mu\asymp\lambda_0^{2.1}\) and
\(u\le\lambda_0^8\), the term \(u k_A/\mu\) is
\(O(\lambda_0^{5.895})\). Thus \(e_I\) is negligible at \(g_*\).

Take cumulative joins of the seeds with the earlier seeds,
ordered by decreasing score. Their graded quotients give
\(Y_\omega\). Each added layer of score \(b\) satisfies the
quotient bound just proved with coefficient \(b-\sigma\).
The bottom layer uses the whole slot bound. The same bounds
before modification show that the scaled heights of the return
cuts are moderate at \(g_*\). All tiles have the same trace
through \(c_*\), since
\[
 \operatorname{tr}Y_\omega=-A_0+\sum_{\rm selected}\sigma x(t)
              =_{c_*} A_0-C_0/\lambda_0.
\]
Indeed \(\sum_{t\le B_0}\delta x(t)=B_0-C_0\) up to rounding,
and the error of the monotone sums after rescaling is at most
\(\sigma\).

Adjoin the cuts of \(Y_\omega\) from the top to an arbitrary
subbundle cut \(V\). The degree gained dominates the sum of the
degrees of the corresponding layer quotients by supermodularity.
Their lengths are the layer masses outside \(V\) times \(\mu\).
Subtract from the whole degree and use the trace identity.
Starting instead at zero and stopping at any return cut gives
the reverse bound there. Integration over the cuts of \(Z\)
therefore gives, through \(c_*\),
\begin{equation}\label{fp:sample-support}
 \mathcal D_\omega(Z)\le\langle Y_\omega,Z\rangle,\qquad
 \mathcal D_\omega(Y_\omega)=\|Y_\omega\|^2.
\end{equation}
The total mesh loss for an indicator is at most \(\sigma\), and
the additive errors sum over a \(g_*\)-moderate number of return
layers. For integration over the competitor we use the sum of its
score gaps, moderate at \(c_*\). These bounds are uniform in the
competitor, irrespective of the number of its cuts.

For a fixed \(Z\), put \(\mathcal D_*(Z)=\E_\omega\mathcal
D_\omega(Z)\). At a bridge with rounded high score \(x\), the
probability of missing the mask conditional on activation is
\((A_0-x)/(2A_0)\). Activation has probability \(1/k_A\).
Thus \eqref{fp:sample-mass} and the low marginal rule give
\begin{equation}\label{fp:sample-mean}
 \mathcal D_*(Z)=_{c_*}
 -\frac{u}{\lambda_0}\mathcal H(Z)+\langle\widehat X,\bar Z\rangle.
\end{equation}
The factor \(d\) from the physical depth has already cancelled
against the hit weight in \eqref{fp:sample-mass}.

\smallskip
\noindent\emph{Dependence of the return on the draw.}
For scores in \([-A_0,A_0]\), the charge from one group has
absolute value \(O(A_0^2/N_A)\) and Lipschitz constant
\(O(A_0/N_A)\) in \(d_1\). In fact the selected depth in a group
is asymptotic to \(2A_0\lambda_0/(uN_A)\), and the change in
leakage on each bridge is at most depth times the discrepancy
of the cuts. The estimate holds per group before summing.
If two samples differ on a fraction \(h\) of the groups,
apply \eqref{fp:sample-support} in both directions. Through \(c_*\)
we obtain
\[
 \begin{aligned}
 d_2(Y_\omega,Y_{\omega'})^2
 &\le(\mathcal D_\omega-\mathcal D_{\omega'})
                         (Y_\omega)
     -(\mathcal D_\omega-\mathcal D_{\omega'})(Y_{\omega'})\\
 &\ll A_0 h\,d_1(Y_\omega,Y_{\omega'}).
 \end{aligned}
\]
In particular the distance is \(O(A_0 h)\) through \(c_*\).
Both statistics
\[
 U_\omega=(\mathcal D_\omega-\mathcal D_*)(Y_\omega),\qquad
 V_\omega=\|Y_\omega\|^2
\]
therefore vary by \(O(A_0^2h)\) at this precision. To compute
\(\E U_\omega\), center each group's contribution separately.
In the term for group \(j\) resample group \(j\) in the return
only. This term now has expectation zero by independence. The
cost of restoring the original return, multiplied by \(N_A\),
is at most \(O(A_0)d_2(Y_\omega,Y_{\omega^{(j)}})\), negligible
at \(c_*\). We take the maximum of these \emph{scaled} errors
on the legal arrays before summing. Hence \(\E U_\omega=_{c_*}0\).

On internal representatives replace each statistic \(W\) by
\(\inf_{\omega'}(W(\omega')+C A_0^2 h(\omega,\omega'))\), where
\(h\) is normalized Hamming distance and \(C\) is a sufficiently
large standard constant. The uniform estimate just proved
preserves its value through \(c_*\) and now gives a literal bound
\(C A_0^2/N_A\) for changing one draw. The bounded differences
inequality at threshold \(N_A^{-1/4}\) gives exclusion probability
at most \(2\exp(-cN_A^{1/2}/A_0^4)\) for each statistic on each
tile, with a standard constant \(c>0\). The logarithm of the
number of remote tiles is \(o(N_A^{1/3})\). The union of the
excluded events thus has probability negligible even after
multiplication by \(k_A\) and any \(g_*\)-moderate factor.
Choose a sample of least \(J_\omega\) among the survivors. By
\eqref{fp:sample-height} this gives \(J_\omega/\lambda_0\le H_X\)
through \(g_*\), and hence the asserted bound on section heights.
The choices are internal for each input. No union over the input
family or the competitor flags is needed.

Write \(Y\) for the chosen return on any remote tile. We have
\(\mathcal D_*(Y)=_{c_*}\|Y\|^2=_{c_*}\E\|Y_\omega\|^2\).
Taking this \(Y\) as a fixed competitor in the averaged support
bound gives
\[
 \|Y\|^2\le\E\langle Y_\omega,Y\rangle,\qquad
               \E d_2(Y_\omega,Y)^2=_{c_*}0.
\]
The inequality is through \(c_*\). Cauchy--Schwarz for differences
of pairings now yields \(\mathcal D_*(Z)\le\langle Y,Z\rangle\)
for every competitor through \(c_*\), with equality at \(Y\).
By \eqref{fp:sample-mean},
\(\Phi_I(Z)=(\|\widehat X\|^2+\|Z\|^2)/2-\mathcal D_*(Z)\)
at this precision. Completing the square proves
\eqref{fp:sample-min}. Rounding back the input and restricting
the pool by the allowed omissions change the normalized pairings
negligibly by \eqref{fp:sample-mass}.
\end{proof}

\paragraph{Lift costs and the second grid.}
On the pool let \(x\) be a flag point through \(P_{\rm sc}\),
represented by a list moderate at \(F_{\rm sc}\) with scores
moderate at \(P_{\rm sc}\). Write \(C_I(Z)=u\mathcal H(Z)/\lambda_0\)
on the remote tile. A lift is called affordable if it is a flag
with the same size bounds, subbundle cuts and \(P_{\rm sc}\)-moderate
scaled height. Put
\[
 D_I(x)=\min_{Z\ {\rm affordable}}
       \bigl(C_I(Z)+\tfrac12d_2(x,\bar Z)^2\bigr),\qquad
 \Pi_I x=\overline{Z_{\min}}.
\]

\begin{proposition}\label{fp:lift-minima}
The minimum exists and the minimizing reduction is unique through
\(P_{\rm sc}\). At that precision
\begin{align}
 C_I(Z)+\tfrac12d_2(x,\bar Z)^2
   &\ge D_I(x)+\tfrac12 d_2(\Pi_I x,\bar Z)^2,\notag\\
 2D_I(x)&=\|x\|^2-\|\Pi_I x\|^2\ge d_2(x,\Pi_I x)^2.
 \label{fp:lift-variance}
\end{align}
For the projection \(\widehat X_I\) of a fixed anchor input,
\(D_I(\widehat X_I)\) is independent of \(I\) through \(P_{\rm sc}\).
The original return reduces to \(\Pi_I\widehat X_I\) through
\(c_{\rm acc}\).
\end{proposition}

\begin{proof}
The scaled height of the whole slot and the negative parts of
the scaled cut heights vanish at \(s_{\rm sc}\), by
\eqref{fp:slot} and \(w_0/\lambda_0\asymp\lambda_0\).
Thus \(C_I\ge0\) on affordable flags. Clamping to the score range
of \(x\) does not increase it. The upper cut formula for height
gives convexity on segments and positive homogeneity.

The estimate that permits minimization over lifts
is stronger than equality of rank fractions of the initial flags.
For a projected system of linear equations give each occurrence
its own variables, take the product \(A'\) of the predicates,
intersect with the copying graph \(B'\), then project the
intersection \(M'\) by \(\pi\). The image of the transferred
\(M'\) lies inside both candidate solutions. The two colengths
are bounded in sum by the rebates
\[
 \begin{aligned}
 &\deg(\pi M')+\deg(\ker(\pi|_{M'}))-\deg M',\\
 &\deg M'+\deg(A'+B')-\deg A'-\deg B'.
 \end{aligned}
\]
These are the projection deficit and meet excess bounds of
\cite[lines 26402--26449]{II}. The intermediate degree cancels.
For a system of size moderate at \(s_{\rm sc}\) with predicate
heights moderate there after multiplication by
\(u/(\mu\lambda_0)\), the scaled bound is moderate by
\eqref{fp:slot}. Dividing by the pool length leaves the further
divisor \(uH_I/\lambda_0=_{s_{\rm sc}}2A_0k_A\), which exceeds
every standard power of \(s_{\rm sc}\). Thus transfer commutes
with solving the system to this precision. At a prime we use
the rebate only on the retained groups, with the same depth on
each. The total is bounded by the full rebate.

For arbitrary affordable flags, cover their scores by intervals
of length \(1/s_{\rm sc}\), extending the endpoint lists if
necessary. In each interval choose a cut of least scaled height
among the layers meeting it in positive width. The choices are
nested, cost does not increase, and every new cut has scaled
height moderate at \(s_{\rm sc}\) by the lower bound on all
the other layers. Scores move by at most one step. The preceding
transfer for intersections therefore shows that reduction
preserves \(d_1,d_2\) on all affordable flags through \(P_{\rm sc}\).
It preserves segments by uniqueness of geodesics. On this grid
we can use the selector in
Proposition~\ref{fp:restriction-transfer}(iii) for the negative objective.
Indeed the degree coefficients of the variable cuts are positive,
the joint tail terms are signed lengths against fixed pool cuts,
and cumulative joins parametrize all nested lists.
Comparison with a constant flag ensures affordability. This also
proves existence with \(C_I\) multiplied by any positive scalar
in the residue at \(P_{\rm sc}\).

Compare a minimizing lift with a point at fraction \(t>0\)
towards any competitor on their segment. Convexity and the
\(\mathrm{CAT}(0)\) squared distance inequality save
\(t(1-t)d_2(\Pi_I x,\bar Z)^2/2\) in that comparison. Divide by
\(t\) and let \(t\downarrow0\) to obtain the variance bound and
uniqueness. Varying a positive scalar multiple of the minimizer
about one gives
\(C_I(Z_{\min})=\langle x,\Pi_I x\rangle-\|\Pi_I x\|^2\).
This proves \eqref{fp:lift-variance}.

Apply Lemma~\ref{fp:sample-lemma} first on the prescribed grid.
A clamped minimizing lift is a competitor there, and the return
is affordable by its scaled cut bounds. The two minima therefore
agree through \(c_{\rm acc}\), and the variance estimate identifies
their reductions to this accuracy. For the stronger assertion
keep the original input and repeat the construction with
\(\lceil s_{\rm sc}\rceil\) equal gaps, using \(c_*=P_{\rm sc}\).
The spacing is negligible there, and its reciprocal is moderate
at \(s_{\rm sc}\). The probability estimate and the bound
\(u k_A/\mu=O(\lambda_0^{5.895})\) still apply. For this second
choice of sample, call the auxiliary returns \(Y'_I\).
They are affordable at the new precision. Indeed
\eqref{fp:sample-min} and nonnegativity at that precision give
\[
 0\le C_I(Y'_I)\le\Phi_I(Y'_I)
   \le\tfrac12\|\widehat X_I\|^2\le A_0^2/2
\]
through \(P_{\rm sc}\), even though the individual cut bounds
are stated only at \(s_{\rm sc}\)
\cite[lines 28496--28505]{II}. We obtain
\[
 D_I(\widehat X_I)=_{P_{\rm sc}}
 \tfrac12\bigl(\operatorname{avg}_H\|X_H\|^2-\|Y'_I\|^2\bigr).
\]
All \(Y'_I\) have the same norm because the generating times
and the profile \(x(t)\) are common to them. This proves the
independence. The two grids may use different samples. Only the
first grid supplies the translated returns in the subsequent
argument \cite[lines 28463--28510]{II}.
For a pair of inputs we apply the projection loss estimate to
each of the two predicates separately, then intersect them in
the common graph of the repeated variables. The loss on the
intersection is bounded by the sum of the two losses. Thus
different inputs may also use different samples on the first grid.
\end{proof}

\begin{lemma}[Simultaneous widths and sector restrictions]\label{fp:table}
For the rounded parameters of \cite[lines 30168--30184]{II},
suppose the corresponding anchor inputs satisfy the hypotheses
of Lemma~\ref{fp:sample-lemma}, with the spectator option if
the corresponding invariance is used. The selected section cuts are
available by a single table for all the required widths.
On each allowed index set of slots and inputs, critical
evaluation on the main slots and specialization on the remote
tiles preserve the joint lengths at \(g_{\rm sc}\) in the
sense of \cite[lines 10973--11021]{II}, with stable cuts on
the fixed labels \(a\in J\).
\end{lemma}

\begin{proof}
Use the table of rounded \(\log h,\log v\) and upper
triangular entries of \(C\) of \cite[lines 30168--30184]{II},
with spacing \(1/J_{\rm st}\). Its logarithmic size is
\(O_r(\log J_{\rm st}+\log W)\) for the original parameter
bound \(W\). The original score grid has
\(M_g=\lceil Q_0(1.131)\rceil\) gaps on \([-A_0,A_0]\).
Thus each input admits \( (k_A M_g)^{N_A} \) samples.
Even the logarithm \(N_A\log(k_A M_g)\) is bounded by a fixed
power of \(1/\lambda_0\). The width mesh of
Section~\ref{fp:sampling} has
\(\delta^{-1}\sim\exp(\ell_0^5)\) by \cite[lines 26579--26590]{II}. Its list up to
\(2/\lambda_0\), the tiles, the two score grids and the place
lists each have logarithmic size \(d_0^{o(1)}\) in the
notation of Section~\ref{fp:restriction}. Taking a fixed number
of products, also with the table of inputs and the \(d\) labels,
keeps these indices in the cut. More generally the product
of allowed index sets is allowed. For the selections in
Proposition~\ref{fp:restriction-transfer}(iii) this restriction
is on the indices of the tasks. The set of candidates for each
one can be any internally finite option set of the stated type
\cite[lines 8064--8067, 8144--8163 and 8261--8274]{II}.

For each input, sample and score gap choose the regular time
\(t\) in Lemma~\ref{fp:sample-lemma}. At mesh widths from \(t\)
through \(2/\lambda_0\) choose the clipping optimizers and take
the successive joins in increasing order of \(t\). The proof
of that lemma gives the joint height bound and nesting. Use
the chosen sample for each input. At width \(b\le1/\lambda_0\)
look up the lift at \(\delta\lfloor b/\delta\rfloor\) and embed
it as a prefix. Below \(2A_0\lambda_0\) take constant score
\(-A_0\), as in \cite[lines 27025--27047]{II}. This defines
the table by internal lookup followed by the prescribed
restriction operations. One does not intersect events indexed
by distinct inputs. The comparisons at external standard
parameters may use individual witnesses
\cite[lines 29686--29692]{II}.

\paragraph{The two types of frequencies.}
The remote tiles of Lemma~\ref{fp:sample-lemma} lie in
\([Q_0(2.4)^{-1},\lambda_0^8]\). They use representatives
of the stabilized images at \(f_{\rm sc}\). A main slot
instead has band disjoint from the original anchor at
\(R_{\rm st}=Q_0(1.2)\), log length at most \(.54\), with
left endpoint, log length, thickness and their reciprocals
moderate at the specified accuracy. It uses the actual image at
width \(\mu+(2A_0+1)\lambda_0\)
\cite[lines 10624--10637]{II}. At critical width on a disjoint
list, including disjoint labels over a common frequency, the
section cut has fraction \(x(t)\) by the formula for
\(|G_t(b)|\). Its image lies in the sum of the stabilized
cuts by prefix inclusion. Critical evaluation is injective
and their summed length is \(x(t)\sum_i\mu_i\) by the joint
kernel calculation of Lemma~\ref{fp:sample-lemma}. Hence it
identifies the cuts in strictification.

For joint lengths, give the predicates separate variables
as in the proof of Proposition~\ref{fp:lift-minima}. On a
crossing the image of the common section cut lies in both
reductions. Its total high colength is bounded by the separation
loss of the supplying evaluation, and the additional low
colength by the difference of the marginal lengths. The first
bound is moderate at \(g_{\rm sc}\) and the second negligible
relative to the total bridge length by the single label version of \eqref{fp:mass}.
On the aggregate the length is asymptotic to
\(\mu_{\rm low}\mu_{\rm high}/u\), larger than every
\(g_{\rm sc}\)-moderate bound. Thus the normalized discrepancies
are negligible. Intersection with the copying graph and
projection are nonexpanding for this sum.
For a section use critical evaluation with a negligible prefix
collar for each permitted matrix of negligible cost \cite[lines 27343--27427]{II}.
This proves the joint assertion also with spectator matrices.
The normalized comparisons are on parts of fixed positive
proportion or on internal weighted aggregates. The individual
branches \(\sigma\in\Gamma\) are retained as internal data.
Under coarsening their separate weights \(1/[K':\Q]\) can
vanish, so all branch averages are taken before reduction
of the precision \cite[lines 4649--4654]{II}.
\end{proof}

\paragraph{Comparison with all flags on a main slot.}
We give the extra argument needed for an infimum over a varying
space of competitors. Call a vertical test \(T\) admissible here
if its numerator and denominator act by isomorphisms, have costs
negligible at \(s_{\rm sc}\) and moderate after division by
\(\lambda_0\) at \(s_{\rm sc}\), and are units above all retained
crossing primes. This includes the powers of the basic tests with
the bounds of \cite[lines 27714--27717]{II}. We use a positive
coefficient \(\alpha\) moderate at \(P_{\rm sc}\) for
\(J(Z)=\alpha d_1(Z,TZ)\)
and \(\tau>0\) in the residue at \(P_{\rm sc}\).

\begin{lemma}\label{fp:all-competitors}
Write \(Y_{\rm main}\) for the return on a main slot of any
label and \(Y_I\) for the remote return for the same input
on the original grid. Then
\[
 \mathcal M_\tau(x)=\min_Z\{J(Z)+d_2(x,Z)^2/(2\tau)\}
\]
has the same value through \(P_{\rm sc}\) at \(Y_{\rm main}\)
on the main slot and at \(\overline{Y_I}\) on the pool.
The same holds for \(J\) at the two centres. The minima range
over all flag points on the respective spaces.
\end{lemma}

\begin{proof}
First compare the main and remote tiles by all first power
crossings between them. For a main label \(a\) these use
\(\phi_w o=a\). The total weighted length is asymptotic to
\(\mu\mu_{\rm main}/u\) by \eqref{fp:mass}, and exceeds every
standard power of \(s_{\rm sc}\). On both sides the evaluation
of the supplying section cut on a long bar gives a common
subobject on the bridge. On the high side, the weighted sum
of its colengths is bounded by the degree rebate for the
section evaluation graph. Its source, kernel and image have
heights bounded at \(g_{\rm sc}\) by the section height estimate,
grid spacing and \eqref{fp:slot}. For each prime one first
takes the rebate on the entire bar, then projects to the
selected pieces. This cannot increase the total colength.
The low colength differs by the difference of the two image
lengths. This is negligible relative to bridge length by the
common radial fractions and the high lens to bridge ratio.
The same argument with arbitrary powers and disjoint high pieces
at each prime gives the discrepancy bound of
\cite[lines 27363--27391]{II}.

The two rebates in the proof of Proposition~\ref{fp:lift-minima}
apply to the systems on the main and remote tiles. On the high
side, passing from the lens to the quotient adds at most the
kernel length per coordinate. On the low side the degree bound
is \(\mu\lambda_0/u\) times a factor moderate at \(s_{\rm sc}\).
After division by \(\mu\mu_{\rm main}/u\) both errors vanish
at \(s_{\rm sc}\). Each occurrence of a predicate contributes
its own discrepancy, since intersection with a fixed graph and
projection contract the length distance. Thus lengths agree on
the two tiles for every projected system of size moderate at
\(s_{\rm sc}\) formed with the centre cuts and the graph of
\(T\). The graph is expressed using the numerator and denominator
and eliminating the intermediate variable. The low transfer in
Proposition~\ref{fp:lift-minima} now gives the same agreement
with the pool. All comparisons here retain the original returns.
Increasing the size bound on the systems from \(g_{\rm sc}\) to
\(s_{\rm sc}\) uses only the power gaps below \(\lambda_0^{-1}\)
and the already fixed sample \cite[lines 27393--27440]{II}.
In particular the displacement of the centre is preserved.

To pass from these lengths to the minimum, use the binary
optimization of \cite[lines 28572--28780]{II}. We include the
argument to specify why competitors need not correspond across
the two spaces. Clamp to the centre's range and use a grid of
step \(1/s_{\rm sc}\), without changing the flag points through
\(P_{\rm sc}\). Maximizing
\(\langle Z,x\rangle-\tau J(Z)-\|Z\|^2/2\) reduces on each
gap, with midpoint \(b\), to maximizing
\[
 \langle\one_V,x\rangle-\tau J(\one_V)-b|V|
\]
over a single cut \(V\), using normalized lengths. Independent
approximate optimizers with error \(s_{\rm sc}^{-4}\) can be
made nested by cumulative joins from higher to lower thresholds.
Supermodularity and monotonicity of the coefficient \(-b\) bound
the loss by the sum of the optimization errors, negligible at
\(P_{\rm sc}\) since there are at most \(s_{\rm sc}^2\) gaps.

The leakage of \(V\) is
\(|V|-|(V\oplus V)\cap\operatorname{graph}T|\), half the
displacement of its indicator. On the doubled carrier allow
a general cut \(U'\) in place of \(V\oplus V\), halving doubled
lengths in the trace and centre pairing. Average the objective
over signed permutations of the two coordinates. Up to a positive
normalization moderate at \(P_{\rm sc}\), the result is
\[
              L(U')=\gamma |U'|-\E|U'\bmod B'|.
\]
Indeed all intersection coefficients are nonnegative, and after
normalizing them to have sum at most one we can add the zero
test for the remaining weight. The test cuts \(B'\) are built
from the doubled centre cuts, the graph and the signed permutations.
For \(\gamma\notin[0,1]\) a trivial cut is optimal.

For \(0\le\gamma\le1\), put \(n_1=\lceil s_{\rm sc}^{20}\rceil\)
and \(m_1=\lfloor\sqrt{n_1}\rfloor\). Consider polynomials with
coefficients in the doubled carrier of degree below an initial
bound uniform in \(\{1,\ldots,m_1\}\). At step \(i\le n_1\)
increase the bound by a Bernoulli variable \(b_i\) of mean
\(\gamma\), then impose membership at \(i\) in an independent
copy \(B'_i\). Let \(V_i\) be the possible values at \(i\)
just before this condition. The increase in solution length is
at most \(b_i|V_i|-|V_i\bmod B'_i|\). For an increased bound
the kernel of evaluation is the old space multiplied by the
variable minus \(i\). The differences of interpolation nodes
are invertible both on the main slot and on the pool, where
all crossing primes exceed \(n_1\). Averaging the initial bound
conditional on the preceding tests and increments replaces
\(b_i\) by \(\gamma\) with error at most \(2/m_1\), since only
the endpoints change and the doubled length is two. On the
other hand, restricting all final coefficients to any \(U'\)
gives expected final length at least \(n_1L(U')\). The initial
length is at most \(2m_1\). Consequently
\[
 L(U')\le\max_{i,\ {\rm paths}}L(V_i)+2/m_1+2m_1/n_1.
\]
The \(V_i\) are given by projected systems of size moderate at
\(s_{\rm sc}\), using repeated doubling for the integer
coefficients. The logarithm of the path count is moderate there,
so the comparison is uniform on the internal list, including
the two trivial cuts. Restoring the normalization leaves error
at most \(s_{\rm sc}^{-8}\). Take a maximizing candidate and
join its signed permutation orbit. Supermodularity bounds the
additional loss by a fixed multiple of this error. Invariance
now forces the cut to be a double, since twice either coordinate
projection is the identity minus a sign change and two acts
invertibly. We have obtained the required binary optimizers on
each carrier, with equal values through \(P_{\rm sc}\).
The layer calculation proves the assertion for all competitors.
\end{proof}

\paragraph{The remaining input for the translated flags.}
We record how the preceding transfer enters the criterion of
\cite[lines 27725--27770]{II}. Suppress \(I\) in \(D_I,\Pi_I\).
Convexity of the lift cost and the segment inequality give
convexity of \(D\), and testing the same lift at two points shows
that \(\sqrt{2D}\) is \(1\)-Lipschitz. The map \(\Pi\) preserves
order. Indeed, for ordered inputs sort the minimizing lifts by
meet and join. Submodularity bounds the sum of the costs, and
the sum of the squared norms is unchanged. The sum of the two
pairings can only increase by the injection
\[
          (A'\cap V)/(A'\cap U')\longrightarrow
              (B'\cap V)/(B'\cap U')
          \qquad(A'\subset B',\ U'\subset V).
\]
Integrate over the ordered input cuts, using supermodularity for
the smaller input. Uniqueness of the minimizing reduction proves
the assertion. Constant shifts preserve cost, so varying a
constant in the minimum proves preservation of trace and
equivariance under shifts. The mean positive part of a score
difference is the trace of the join minus the trace of the
second score. Hence every shifted positive part contracts,
and so do \(d_1,d_2\).

For a branch automorphism with numerator and denominator costs
negligible at \(P_{\rm sc}\) after division by \(\lambda_0\),
assume both are units over the crossing primes and the array
intertwines the retained components. Passing to full separation
on the remote slot costs
\(O(dw_0\log\operatorname{rd}(K')/\lambda_0)\) per unit score
range in scaled height, negligible at \(P_{\rm sc}\). The graph
of the inverse has the same pole by coordinate exchange.
Thus \(D\) is invariant and \(\Pi\) equivariant under this action.
The tests just considered with costs \(O(\lambda_0^{1.6})\)
satisfy this condition. In particular \(J(\Pi x)\le J(x)\).

We also need the inequality for a minimizing flag in the sector
fixed by the repeat symmetries. The offsets and graph probes of
\cite[lines 28512--28570]{II} have zero lift cost whenever their
register presentations have size moderate at \(s_{\rm sc}\)
and matrix costs \(O(\lambda_0^{1.4})\). Indeed, run the same
presentation on the low slot. The scaled height per cut is at most
an \(s_{\rm sc}\)-moderate factor times
\((dw_0\log(2/l_I)+O(\lambda_0^{1.4}))/\lambda_0\) by the wire
degree bound. Its projected cuts agree by \eqref{fp:register}
and the two rebates above. If \(D(y)=0\), adding a nonnegative
multiple of a minimizing lift of \(y\) to a lift shows
\(D(x+ty)\le D(x)\), by subadditivity on the flag cone and
contraction under addition of a fixed flag.

Let \(X'\) minimize on this sector the sum of half the mean
squared distance to inputs \(A'\) and nonnegative multiples of
tests \(-\langle U'X',G'\rangle\). Here \(U'\) adds an offset,
is isometric on the sector, and is undone there by adding the
opposite offset \(V'\). Assume the two offsets and \(G'\) have
zero lift cost and the sector symmetries satisfy the preceding
invariance. Minimize
\(tD(Y')+d_2(X',Y')^2/2\) for \(t>0\). Existence follows by
first fixing a lift and taking the point at fraction \(t/(1+t)\)
towards its reduction, then minimizing the resulting lift cost
with a positive coefficient. Uniqueness puts \(Y'\) in the
sector. Replacing \(Y'\) by \(V'(U'Y'+zG')\) for \(z>0\)
does not increase \(D\). Thus
\[
 d_2(U'X',U'Y'+zG')\ge d_2(X',Y')=d_2(U'X',U'Y').
\]
Square and use superadditivity of the pairing, divide by \(2z\)
and let \(z\downarrow0\). Each test at \(Y'\) is no larger than
at \(X'\), so the mean squared distance cannot decrease. The
variance bound for the minimum at \(Y'\), averaged over \(A'\),
now gives \(D(Y')\le\E D(A')\). As \(t\downarrow0\),
\(d_2(X',Y')^2\le2tD(X')\), hence
\begin{equation}\label{fp:sector-cost}
                              D(X')\le\E D(A').
\end{equation}

To state exactly what is still needed for the displacement
bound, fix one pool and a standard column form \(C_0>0\).
The following are conditions on tests on this pool, before
comparison with main slots.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For the positive definite column forms \(C\) in a fixed
standard dimension at least two, there are points \(x(C)\)
such that the distances after \(\Pi\) agree in standard part
with the matrix distance of \cite[lines 11083--11091]{II}.
At \(C_0\) the projected point agrees with the reduced return
to \(o(1)\) in \(d_2\) and \(o(\eta_v)\) in \(d_1\), where
\(\eta_v\) is the vertical normalization.
\item For the basic test in direction \(l\) and both signs,
\(J(x(C_0))\le v C_0[l]+o(1)\), with \(C[l]=l^{\mathsf T}Cl\),
\(v>0\) standard and \(J(Z)=d_1(Z,TZ)/(4\eta_v)\).
There are commuting auxiliary markers for arbitrarily small
nonzero standard \(\xi\) with the corresponding bound at \(C_0\),
and their sum with the original marker gives the bound in
direction \(l+\xi\) at every \(C\).
\item For either sign of the combined test, each standard positive
integer power \(k\), and every standard \(\tau>0\), use
\(J(Z)=d_1(Z,T^kZ)/(4k\eta_v)\). For some \(C\) with
\(a=v C[l+\xi]=v C_0[l+\xi]\) there is a point \(x=x(C)\)
with
\[
 \mathcal M_\tau(x)\ge
         \min_{b\in\R}\{ae^{-b}+b^2/(6\tau)\}-o(1).
\]
There is a witness \(z'\) for which \(D(z')\ge D(x)-o(1)\) and
\[
 (1+D(x))\left(J(z')+\frac{d_2(x,z')^2}{2\tau}
                         -\mathcal M_\tau(x)\right)=o(1).
\]
As in that criterion one may perturb the centre and time by
infinitesimals, using the same perturbed data in both tests.
\end{enumerate}

Here is the point of the weighted error in (c). Let \(y\)
minimize the displacement objective at \(x\), and set
\(a_1=d_2(x,y)\), \(b_1=d_2(\Pi x,\Pi y)\).
For \(L(z)=(d_2(x,z)^2-d_2(y,z)^2)/2\) the two variance
inequalities and the four point inequality give
\[
 \tau\mathcal M_\tau(x)\le\tau J(z)+L(z),\qquad
 L(z)\le D(x)-D(y)-b_1^2/2+a_1d_2(\Pi x,z).
\]
The second follows first at \(\Pi x\) by testing the lift at
\(y\) with a minimizing lift at \(x\). Taking \(z=\Pi y\) gives
\(D(x)-D(y)\ge(a_1-b_1)^2/2\). The variance inequality at \(y\)
and (c) give \((1+D(x))d_2(y,z')^2=o(1)\). The Lipschitz bound
for \(\sqrt{2D}\) then yields \(D(x)-D(y)=o(1)\), also when
\(D(x)\) is unbounded. Since \(a_1\) is bounded by (b), completing
the square in \(d_2(\Pi x,z)\) proves
\(\mathcal M_\tau(\Pi x)\ge\mathcal M_\tau(x)-o(1)\).

By (a) and convexity, the standard part of this projected
envelope is constant on each matrix geodesic with fixed first
column in a basis beginning with \(l+\xi\). Indeed (b) bounds
it above along the whole geodesic. Two forms with the same
first column lie on such a line by a common elimination and
simultaneous diagonalization of the complements. With only the
first entry fixed, take both complementary blocks to be \(RI\)
and let \(R\to\infty\). Their distance tends to zero, so the
Lipschitz bound on \(\sqrt{2\tau\mathcal M_\tau}\) gives the
same value at \(C_0\). Lemma~\ref{fp:all-competitors} transfers
this bound to every main slot.

For the last removal of the auxiliary marker one uses the
commuting Weierstrass operators and their scalar invariances
in \cite[lines 28955--29125]{II}. This step is on the common
lanes. At the original minimizer the combined test costs at
most the original cost plus \(O(1/k)+O_k(|\xi|^2)\), because
the numerator and denominator images lie, after the coefficient
restrictions there, in the same sum \(\sum_{j=0}^k T^j V\)
for a cut \(V\). Its successive length increments are bounded
by the first increment. The register relations and scalar
invariance are required for this step. Letting \(\xi\to0\)
first, then \(k\to\infty\), gives the criterion for the original
direction. Thus sampling, comparison of lift costs, and passage
to the full competitor space use the projected estimates above.
Proposition~\ref{fp:register-to-pool} below gives the elliptic
inputs in (a)--(c), including the witness in (c), under the
register comparisons proved in Lemma~\ref{fp:register-field}.

\subsection{Translations on a pool and the cost of projection}
\label{fp:translated-test}

We give a reduction of \textup{(a)}--\textup{(c)} to estimates
on the register, including the precision needed in \textup{(c)}.
There are two choices of scale. First one chooses the level of the
torsion grid from the uninserted flags. Within that level one
chooses a stage by minimizing a cost which already includes the
horizontal translations by the points \eqref{fp:point-labels}.
We make the second choice on a single remote tile, before sampling
the returns.

\paragraph{Inputs on the register.}
We use the register, the tape with its ray certificate and the
uniform choices on internal lists of \cite[lines 6476--6507,
17962--17988, 22903--22959]{II}. In applying the construction to
\(E/F\), the following are the inputs needed from the register
part of that argument.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The sparse evaluation estimates of \cite[lines
11677--11813]{II} hold on the \(K'\)-register for the chosen
equation and the two allowed accuracy scales. These include the
change of subgroup size in a proximal minimum and the estimate
for a multiplier in terms of the degree of its line.
\item Use the stable program solutions and integer frame
matching of \cite[lines 18224--18361, 23004--23043]{II}, with
the calibration at a stationary level of \cite[lines
18368--18450]{II}. Here a program is a finite system of
minimizations on the register. At each node one minimizes the
mean squared distance to its successors, with factor \(1/2\),
plus the specified word costs. A pulse is the additional
minimization in one fresh vertical direction, after which that
direction is retired.
\end{enumerate}
The minimum in the calibration is taken on the register, before
any choice of branches.

\begin{lemma}[Ground field of the register calculation]
\label{fp:register-field}
For the register of Proposition~\ref{fp:restriction-transfer}(ii),
the two register assertions just listed apply to \(E/F\), with
the same errors and with calibration conditional on stationarity.
The integer column matching applies with \(r=\rank E(F)>0\).
\end{lemma}

\begin{proof}
There are three base field conventions in these calculations.
The tape carries an action of rational matrices. The scalar
matrices for the elliptic curve act over \(K'\). The trial
flags used to estimate one minimum are specified at the
archimedean embeddings of \(K'\). We verify the changes in the
proofs of \cite[lines 11851--14945, 18498--21875]{II} in this
order. The curve in their initial data at lines 11566, 17969
and 22903 is over \(\Q\).

\paragraph{The two registers.}
Matching in \cite[lines 7786--7798]{II} includes the tape
hypotheses of \cite[lines 6429--6474]{II} and the ray certificate
on a natural lane, with \(b_{\rm tape}=\lceil n/\log 2\rceil\)
bits per unit width. The register theorem
\cite[lines 6487--6507]{II} takes a number field of the
prescribed hidden dimension. Take this field to be \(K'\)
and write \(D'=[K':\Q]\). The bounds on \(D'\), the integral
basis and its inverse following Lemma~\ref{fp:frames} meet the
logarithmic bounds there, since
\(\log D'=O_{E,F}(\log M_*)\) and
\(\log M_*\sim J_{\rm st}^2\) is smaller than every standard
positive power of \(m\). A \(K'\)-slot consists of \(D'\)
rational slots. A matrix of rank \(j\) over \(K'\) has rank
\(D'j\) after basis expansion, by restriction of scalars.
The volume unit also acquires the factor \(D'\). This proves
the rank convention used for scalar codes and the invariance
of lengths under repetition \cite[lines 6513--6544]{II}.
The Gaussian flags of \cite[lines 15035--15074, 15161--15304]{II}
are constructed on the rational register with the certificate
just specified. Their repetitions are stable on the \(K'\)-register,
since scalar multiplication in an integral basis is a rational
matrix action in the allowed range
\cite[lines 15670--15681]{II}.

\paragraph{Scalar codes in sparse evaluation.}
Use the fixed short Weierstrass equation over \(F\), its
parameter \(-X/Y\), and the fixed nontorsion point \(P_1\).
All the grids \(E[M]\) and the auxiliary point \(b\) are
defined over \(K'\). At either accuracy
\(g'=g_{\rm sc}\) or \(g'=m\), the grid and auxiliary order
have \(g'\)-moderate logarithms. The scheduled resolutions
\(r_0\), including those multiplied by \(\kappa^2\), satisfy
\(\log r_0\sim\log M\sim J_{\rm st}^2\), so both \(r_0\)
and \(M^2/r_0\) exceed every standard power of \(s_{\rm sc}\).
The two odd primary components of \(b\) survive dyadic
multiplication and translation by dyadic torsion. Consequently
the ordinary, formal and jet transfers satisfy the order
condition of \cite[lines 2382--2386]{II}. The isomorphism of
evaluation maps follows by subtracting the sample divisor,
whose residual degree zero class is nontrivial. The transfer
theorem, including its inverse and Fourier formula, is stated
for a curve over a number field \cite[lines 2370--2374,
2395--2425, 2445--2511]{II}.

For the scalar calculations call a count \emph{low} if its
positive logarithm is moderate at \(P_{\rm sc}\), as in
\cite[lines 11906--11912]{II}. The absolute logarithmic
heights of the coefficients of the fixed equation are bounded,
as are the affine heights of torsion points by comparison with
the canonical height. If \(a\in K'\) has height \(h(a)\),
the logarithm of a positive integer clearing its denominators
can be taken at most \(D'h(a)\), by taking the norm of its
denominator ideal. Also \(\log^+\abs{\sigma a}\le D'h(a)\).
Thus when \(h(a)\) is low, the bit lengths of the integral
basis coordinates are low, by the inverse embedding matrix
bound. Minors of matrices of low dimensions with such entries
still have low heights by the product formula and the determinant
expansion. The same bounds apply to the entries of the
transfer matrices by the number field estimates above.

In particular a linear system over \(K'\) of these sizes with
a geometric solution satisfying polynomial nonvanishing
conditions of low total degree has such a solution over \(K'\) of the
same size class. Parametrize by minors and substitute in the
product of the required nonvanishing polynomials. For degree
\(D_0\) a nonzero polynomial cannot vanish on
\(\{0,\ldots,D_0\}^j\), by induction on \(j\). This argument
applies on the internal lists by the same finite assertion.
It applies also to equations over a monomial truncation after
expansion into coefficients, since a unit is detected by
its constant term.

We indicate precisely the geometric choices for which this
observation is needed.
\begin{enumerate}
\item In the ordinary codes the pole basis is \(1,X^i,X^iY\)
with the allowed pole orders, taking \(i>0\) for the middle
family and \(i\ge0\) for the last. Its orders are distinct
and the dimension follows from Riemann--Roch. Changes of line
bundle are implemented by diagonal inclusions in an ordinary
code of degree increased by two. The existence of the diagonal
over the algebraic closure follows from global generation
and avoidance of finitely many points. The inclusion is
linear in the diagonal and in the coordinates of the images
of a basis, with its diagonal entries required to be nonzero.
The same argument gives the rescaling for complementary
codes and the simultaneous inclusions for restriction on
\(E^2\) \cite[lines 12305--12320, 12374--12388,
12441--12469, 13606--13659]{II}. In particular the halves of
the two intercepts used to identify the divisor of a pair
of diagonals need only exist geometrically.
\item For pullback by \([a]\), the geometric character
splitting gives a change of basis on each fibre of size
\(a^2\). Inclusion of the pulled codes, with the same
degree adjustments, is again linear in the entries of these
matrices and their images, with nonzero determinants.
The preceding argument supplies the matrices over \(K'\).
Repeated stable cuts are preserved by these changes of basis,
and the degree and the normalization both acquire \(a^2\)
\cite[lines 12930--12975]{II}.
\item In the surface argument for the Bogomolov inequality
one does need actual crossing points. Put \(a\) equal to
the product of the absolute nonzero determinants of the
distinct primitive charge directions, including the two axes.
There are standard finitely many directions with
\(g'\)-moderate integer coordinates. The adjugate matrix puts
each intersection in \(E[aM]^2\), and Smith normal form gives
the square of the determinant as its cardinality, since the
characteristic is zero. For a basis of \(E[aM]\) the two
images under \([a]\) belong to \(K'\). Each has \(a^2\)
preimages, so adjoining the basis has degree at most \(a^4\).
Choose a basis of the extension from monomials in the point
coordinates of total degree at most the extension degree.
Indeed the spans of successive degrees grow strictly until
stable under the generators. The entries and multiplication
tables have the required heights by the torsion bound and
minors applied to the conjugates. Expanding in this basis and
repeating the carrier preserves stability, distances and
the packed minima \cite[lines 11980--11991, 12023--12043,
14056--14069, 14097--14138]{II}. This temporary extension
is used for the ordinary codes on the surface. The original
tape and the local test primes are fixed throughout.
\end{enumerate}

For the Fourier argument \(K'\) contains the required roots
of unity by the Weil pairing on the full grid. The poles and
degrees in \cite[lines 13190--13283]{II} follow from this
pairing, the Weierstrass addition formula and the character
splitting of \([L]\) for the indicated dyadic \(L\).
In obtaining the ordinate from two translated abscissas the
difference of translations has an odd primary component,
so its ordinate is nonzero. For the quotient of sections,
a section avoiding the sample lifts over the monomial
truncation by \(H^1=0\) in positive degree. Prescribing the
ratio on the grid then gives linear equations on two sets
of coefficients with open unit conditions, just as above.
For the formal transfers the coefficients of the invariant
differential through order \(i\) can be cleared by \(B^{i+1}\)
for a fixed integer \(B\). This follows by rescaling to an
integral equation at the finitely many exceptional places,
and using the formal parameter on that equation. At infinity
take the minimum radius over the finitely many conjugate
equations. Integration and series reversion preserve the
size bounds. The identities for changes of argument are
identities of the rigidified biextension, and the factorization
for jets uses a positive degree difference line after imposing
the samples \cite[lines 14480--14558, 14613--14643,
14690--14745]{II}. All these constructions therefore give
the same scalar maps and degree inequalities in the proof
of sparse evaluation over \(K'\). The remaining estimates
apply to their ranks, packed cuts and proximal objectives.
In particular multiplication by the block size divided by
resolution precedes passage from \(s_{\rm sc}\) to \(g'\)
at either accuracy \cite[lines 11606--11620]{II}.

\paragraph{Matching the integer columns.}
The finite theorem of \cite[lines 17477--17518]{II} is about
real matrices and integer lattices. Use \(H=K_*\), for which
\(\log m\ll\log K_*\ll\sqrt m\) with both ratios tending
to zero, and \(r<m\). The forms \(I/m\) and
\(ee^{\mathsf T}+I/(mJ_{\rm st})\) have size at most
\(m^3\) and are scalar on the prescribed initial block, since
\(e\) is a coordinate in the last quarter. This gives the
decompositions, including the sparsity on the first third.
For the two targets \(U,U'\) and a rotation \(R\) with
\(R^{\mathsf T}(a')^{\mathsf T}U'=a^{\mathsf T}U P_0\)
as in \cite[lines 23019--23043]{II}, use \(A=a'Ra^{-1}\).
Its size is at most \(H^{.01}\), and the target singular
values are \(H^{1+o(1)}\). Thus
\[
 u^{\mathsf T}\Gamma_{f'}(U')=\Gamma_f(U)P_0
\]
outside a fraction at most \(H^{-.3}\). Both this fraction
and the normalized approximation error \(H^{.6}/\kappa\)
are negligible at \(s_{\rm sc}\). On the matched frames,
substitution of \(uy\) for a marker \(y\) gives the exact
signed shift on the row, since its action is
\(x\mapsto x+(z^{\mathsf T}y)q\) for \(q\in E[M]\) and
\(M\mid M_*\). This proves the assertion for the actual
division points even when rounding a column by one would
alter a shift.

\paragraph{The program at the archimedean embeddings.}
We give the compatibility check for the trial flags and
the digit masks, where distinct conjugates of the curve
can give different tori. The field \(K'\) contains
\(\mu_4\) by its full \(4\)-torsion, so its embeddings occur
in pairs. Write \(B_\infty\) for the real embedding matrix
of an integral basis, using one pair of real coordinates
per complex place. If \(C_1\) is a transfer over \(K'\),
its rational matrix in this basis satisfies
\[
 (1\otimes B_\infty)\,\operatorname{Res}_{K'/\Q}(C_1)\,
 (1\otimes B_\infty^{-1})
    =\bigoplus_{\sigma\bmod\text{ conjugation}}
                              \operatorname{Real}(\sigma C_1)
\]
after the permutation grouping the embeddings.
Here \(\operatorname{Real}\) denotes the underlying real
linear map. The same identity works on all repetitions.
The logarithms of the norms of the basis change and its inverse
are bounded by a fixed polynomial in \(\log M_*\), and the
logarithmic denominator and norm bounds of the transfer and
its inverse are \(k_{\rm f}m^{O(1)}\), where
\(k_{\rm f}=\lfloor n\lambda_0^{1.5}\rfloor\). Indeed the jet
and truncation lengths are at most \(16m^{12}k_{\rm f}\),
the order logarithms are moderate at \(m\), and integral
multiplication in the basis adds no denominator. Thus the
identity is preserved by rounding and compression to the
twenty colours in \cite[lines 19430--19484, 19545--19584]{II}.
This implements the separate prescriptions on a single
register. Each complex block has real multiplicity two.
Pair laws are averaged with these multiplicities and total
weight \(D'\).

At each embedding use the torus of area one for
\(\sigma E\). Localization in \cite[lines 2472--2489,
2860--2869]{II} allows independent choices at the embeddings
and conjugate choices at their conjugates. The diameter and
norm constants may be maximized over the finitely many
restrictions of \(\sigma\) to \(F\). In lattice coordinates a
common dyadic mesh of side at least \(1/d_0\), for grid level
\(d_0\), gives the same number of points in each half-open
cell. The localized matrices therefore pack in equal blocks.
With colour step \(B_c\sim k_{\rm f}\exp(W^{.10})\),
\(\epsilon=\exp(-W^{.06})\) and \(\tau=4B_c\), the norm
error rounds to zero and the relative rank of the other
error is at most \(\epsilon\) also after realification and
packing. The diameter \(O_{E,F}(\epsilon^{-1}\sqrt{B_c/N})\)
for interpolation degree \(N\) gives exactly the shear
estimate of \cite[lines 19694--19720]{II}. The logarithm of
the additional constant is bounded, whereas the negative
term in that estimate is \(-W^{.25}/2\).

For a mask band of radix \(R\), fix a single ordered basis
of \(E[R]\) over \(K'\), obtained from the master grid.
At the place \(\sigma\), unit period torus coordinates give
an isomorphism
\[
 d_\sigma:E[R]\longrightarrow(\Z/R\Z)^2,\qquad
 e\longmapsto R\,\operatorname{coord}_\sigma(\sigma e)\bmod R .
\]
Its matrix and inverse cost \(O(\log R)\) bits. Thus the
recoding is short in the sense of \cite[lines 15076--15094]{II}.
For a prefix denominator \(c\) and row reading \(X\) in these
coordinates, use the digit \(\lfloor cRX\rfloor\bmod R\).
A mask term \(l(u-u')e\) in the chosen intrinsic basis is
subtracted as \(l(u-u')d_\sigma(e)\). The resulting change
of basis on the whole band preserves the joint reading
partition with the mask inputs. The temperatures on a band
are constant at this step. In particular, to recover the
omitted digits from the masked readings one applies
\(d_\sigma^{-1}\) to the original digit minus the masked
digit, adds back \(\sum l u'\) in each basis direction, and
then reads the chunks of the two intrinsic coordinates.
This verifies the simultaneous recoding used at
\cite[lines 20065--20122, 20190--20229]{II}.

For the jet comparison choose the shift \(z\in E[M]\)
once with \([ca]z=le\), possible since \(caR\mid M\).
For any source and target positions in the two cosets their
difference \(z_1-z_0\) has this same multiple. Hence with
\(\xi=a(u-u')(z_1-z_0)\) we have
\[
 \lfloor cR(X+\operatorname{coord}_\sigma(\sigma\xi))\rfloor
     -l(u-u')d_\sigma(e)=\lfloor cRX\rfloor\pmod R .
\]
This identity restores the band and the finer digits at
every embedding for the \emph{same} transfer matrix over
\(K'\). The estimate for earlier digits uses a short torus
representative of the actual displacement, whose norm is
\(O_{E,F}(e^{2W^{.66}}/c)\) by localization
\cite[lines 20293--20384]{II}. Thus no bound on the size of
an integral lift of \(d_\sigma\) enters the error. The grid
is uniform in the two torus coordinates at each embedding.
Both the boundary counting estimate and the temperature
norm are therefore uniform. In particular the constant in
the sum for the squared distance in
\cite[lines 19669--19684]{II} depends on the common temperature
profile. Averaging over embeddings preserves it.

These verifications give the inputs for the proof of
\cite[lines 18224--18450]{II}. More explicitly, the commuting
row shifts, the positive decompositions and the sparse
bounds give the stability and penalty estimates in
\cite[lines 18822--18897]{II}. The two calculations at infinity
just checked give the trial and mask comparisons for its
one step minimization. The passage to the coupled program
and the product law in \cite[lines 20397--21408]{II} uses
the metric gap, the slope inequalities and averaging on the
same lists. At a stationary level the clock equation uses
\(r(t+s)/r(t)=e^{-s}\) and the quadratic law. Conjugation
by the lift sends a column \(v\) to \(a^{\mathsf T}v\), so the
axial coefficient is \(h\norm{a^{\mathsf T}v}^2=hC[v]\).
The final regularization adds \(j/J_{\rm st}\) to the unit
axial energy, with \(j\) at the optimizer bounded by its
terminal value by mutuality. Since \(W\prec J_{\rm st}\),
this changes the minimum negligibly at \(W\), as required
for the pulse \cite[lines 21409--21447, 21747--21875]{II}.
This proves the register assertions under the indicated
matching condition.
\end{proof}

\begin{proposition}\label{fp:register-to-pool}
Use the matching of Proposition~\ref{fp:restriction-transfer},
the flag calculus and selectors of Section~\ref{fp:sampling} and
Lemma~\ref{fp:register-field}. For one choice of stage
and one family of anchor inputs, conditions
\textup{(a)}--\textup{(c)} of Section~\ref{fp:sampling} hold
on the designated pool for each coordinate direction, with the
upper bound of \textup{(b)} also for sums and differences of
two distinct coordinate directions. On each compact positive
parameter range the mean input height is at most
\(2^r h\Tr C+o(1)\), and at most \(h\Tr C+o(1)\) for diagonal
\(C\), where \(C\) here is the original \(r\)-dimensional form.
\end{proposition}

\begin{proof}
Here are the field and specialization checks for this reduction.
The formulations at \cite[lines 11566, 17969, 22903]{II} fix a
curve over \(\Q\). One needs the register assertions just listed
for the fixed short equation over \(F\), with the point \(P_1\).
For the scalar estimates the prime divisors of the denominators
of the fixed model and its changes of coordinates may all be
put in \(S\). The transfer on the torsion grid and the
interpolation on a thickening are stated over number fields
\cite[lines 2370--2384, 2445--2470, 23699--23711,
23749--23843]{II}. The bounds for torsion coordinates use
the comparison with the absolute canonical height. The formal
parameter is \(-X/Y\) at all embeddings. Returning from integral
models to this parameter costs at most a fixed power per order
at finitely many places, so a single integer to the same power
clears all denominators \cite[lines 11926--11947, 14480--14511]{II}.
The integral basis and Lemma~\ref{fp:frames} give the bit bounds
over \(K'\). In the packed words the logarithmic cost before
division by \(n\) is at most
\(k_{\rm f}=\lfloor n\lambda_0^{1.5}\rfloor\)
times a factor moderate at \(m\), for both an operator and its
inverse. Indeed the bound for each position matrix is that of
elliptic transfer, and passing to a row sum adds at most half
the logarithm of the number of positions. Repetition and
permutation preserve the maximum row sum. The resulting graph
cost is \(O(\lambda_0^{1.4})\), with a common denominator prime
to the test primes \cite[lines 23259--23281]{II}.

Fix a remote tile of left frequency \(u\), and put
\(Q_*=R_{\rm st}/u\). At a first power crossing with the anchor
the prime \(q\) and the local depth \(e_q\) satisfy
\[
 e^{-l_I}\le q/Q_*\le e^{\lambda_0^{.02}},\qquad
 e_q=\lceil 2ndw_0\rceil,\qquad
 e_q/k_{\rm f}=O_d(\lambda_0^{.5}).
\]
Thus \(q/Q_*=_{s_{\rm sc}}1\) and
\(e_q/k_{\rm f}=_{s_{\rm sc}}0\). The bound for \(\log Q_*\)
is polynomial in \(\log W\), by the remote interval and
\cite[lines 3265--3285]{II}. The logarithm of the crossing
count has the bound of \cite[lines 29710--29713]{II}, since
the selection of components can only decrease the count.

On a retained component let \(\sigma\) be the low branch,
\(\mathfrak w\) the horizontal place and
\(\mathfrak u=\sigma^{-1}\mathfrak w\). The high branch is
\(\gamma=\Phi_{\mathfrak w}\sigma=\sigma\Phi_{\mathfrak u}\).
Both branches belong to \(D_F\), so \(\Phi_{\mathfrak u}\)
fixes \(F\). The place of \(F\) below \(\mathfrak u\) has
completion \(\Q_q\). In particular the \(q\)-power Frobenius
\(\pi\) acts on the same reduced equation at this index.
Writing \(V=\pi^\vee\), we have \(V\pi=[q]\). This suffices
also for the comparison of grids in \cite[lines
25013--25038, 25512--25565]{II}. At each vertical index the
order \(\Z[\pi]\) has negative discriminant by Hasse's bound
and the nonsquareness of \(q\), and its degree form is the
squared complex modulus. The local change of coordinates uses
the phase at that index for the whole parameter list. It may
vary with the index. The uniform degree bounds use \(q/Q_*\).

For clarity, the specialization required in this argument has
the following scope. On the low and anchor slots realize each
register cut by its presentation, restoring the nesting of the
upper cuts by cumulative joins. The lengths of the cuts and
their intersections are the register lengths by
\eqref{fp:register}. Apply the same estimate with fixed target
\(o\) to compare their images in the pool. By the two degree
rebates in Proposition~\ref{fp:lift-minima} this works also
for the projections defining the graph tests. Hence on lists
of the prescribed size one obtains the pair laws, offsets and
bit gradings of \cite[lines 22022--22043]{II}. For the cone
operations one first rounds to a score grid of size moderate
at \(s_{\rm sc}\) and mesh negligible at \(P_{\rm sc}\).
For a local unit used solely to bound leakage one may lift it
separately for each crossing. Complete the omitted factors by
identities and use the product of the rings at the vertical
places modulo \(q^{e_q}\). The same vertical matrix is used for
every branch at a given vertical index. Before reduction its
pair lengths agree with those on the register, allowing the
larger cost moderate at \(F_{\rm sc}\). Reduction preserves the
two marginal lengths and can only increase their intersection.
This proves the one-sided assertion of \cite[lines
22044--22054]{II} on taking the weighted average. It requires
no simultaneous small denominator for these separate lifts.

These checks permit the use of the sector comparison, local
multiplier bound and stationary level argument of
\cite[lines 22126--22176, 23283--23346, 24294--24383,
24875--24942]{II} with the above register inputs. In the
multiplier bound one takes the maximum of the normalized degrees
over the retained vertical indices in each block. For interpolation
on one or two axes the residue field has the required size,
since the auxiliary point \(b\) retains its order at good test
primes and
\[
 2\#k_{\mathfrak u}+1\ \ge\ \#E(k_{\mathfrak u})
       \ge\ \ord(b)>D_*^4,\qquad M\le M_*,\quad D_*=M_*^{100}.
\]
Here \(k_{\mathfrak u}\) denotes the residue field at
\(\mathfrak u\) and \(b\) has the auxiliary order chosen in
\cite[lines 3322--3326]{II}.
In particular the formal depth condition and the scalar bounds
introduce no factor \(d\) in the normalized multiplier estimate.

Here the level is chosen before the pool. For fixed clocks the
total positive variation of the reduced minima along the root
prefix is at most \(Jm^{-.38}\), by the identity comparison.
The endpoint bound then gives total variation at most
\(3Q_{0.05}\) in the notation of \cite[lines 25788--25857]{II}.
Sum over the clock mesh of spacing \(1/Q_{0.44}\) and average
over disjoint intervals of \(\lfloor Q_{0.25}\rceil\) levels.
Continuity in the clocks and the uniform oscillation bound in
the prefix and fresh rows extend the resulting estimate to
all these choices. A step changing clocks can be followed by a
diagonal step restoring them. The drops on interior levels are
therefore small also for the changing clocks, giving stationarity
of the two terminal costs. Repeating the variation argument for
the distances, on the mesh of spacing \(1/Q_{0.20}\), selects
five consecutive interior levels. Calibration applies at all five
and we use the middle one. At that level one designated remote
tile suffices to choose the stage. At each vertical index make
one choice of Frobenius phase for every parameter in the table.
The choices at distinct indices may differ.

\paragraph{The action after inserting the points.}
At the stationary level take two fresh rows, one horizontal
and one vertical. For the centre resolutions \(d_h,d_v\) and coarsening
integers \(c_h,c_v\) write
\[
 \eta_h=d_h(\kappa c_h/M)^2,\qquad
 \eta_v=d_v(\kappa c_v/M)^2 .
\]
Their reciprocals are comparable to \(Q_0(1.134)\) and
\(Q_0(1.10)\), respectively. For the two rows use the commuting
marker actions of \cite[lines 29726--29737]{II}, with target
columns \(\kappa\iota\), where \(\iota\) includes the first
\(r\) axes. Let \(I\) act on the horizontal row by the theta
factors of \cite[lines 3587--3600]{II} with argument \(c_h x\), shift
\((M/c_h)y_i\) and label \(\gamma^{-1}y_i\) on branch \(\gamma\),
followed by the permutation of the horizontal signal by
\(\gamma\). The labels are valid by \eqref{fp:point-labels}.
This is an isometry commuting with the vertical marker shifts
and all common changes of repeat basis. Denote the result of
applying \(I\) to a specialized terminal by \(X\).

For bounded \(\theta\), take
\(j\) nearest to \(\theta B_s\sqrt u\). The raw shear on the
two signals sends \((x_1,y_1)\) to \((x_1,y_1-j\pi x_1)\).
Write \(x,y\) for their character coordinates. Before the last
permutation in \(I\), the two possible orders of insertion and
shearing have the same raw shear. Their factors are the high
gate at \(x+jVy\) on one side, and the high gate at \(x\)
and the low gate at \(y\) on the other. This follows by
adjunction in the character pairing,
\(e(x,t)e(y,j\pi t)=e(x+jVy,t)\). Splitting the first
gate at the two summands cancels the labels and gives an
expression of bounded degree in the basic tests by
\cite[lines 4092--4119, 29817--29846]{II}. The two normalized
degrees are \(2\eta_h\) and \(2\eta_hj^2q d_v/d_h=O(\eta_h)\).
For the remaining quotient the degree on the vertical input
is \(c_h^2 j^2 q+c_v^2\), with normalized cost
\(O(\eta_h)+\eta_v\). Indeed, on reduction
\[
                 \pi(\gamma^{-1}y_i)=\sigma^{-1}y_i .
\]
Thus the two pulled back twists cancel. The rigidified
trivializations agree on reduction by adjunction, and their
\(M\)-th powers agree at full depth by moving \(M\) across the
biextension and using \(My_i\in E(F)\). Uniqueness of a lift
of the prescribed root, since \(q\nmid M\), makes the quotient
independent of the branch at each vertical index. This is the
one-axis case of \cite[lines 23794--23803, 24356--24361]{II}.
The local multiplier estimate makes the resulting movement
negligible at \(m\), also in \(d_2\) by the score bound.
The low action has cost \(O(u/\eta_v)\) up to errors negligible
at \(f_{\rm sc}\), by \eqref{fp:gram} and Fourier inversion
\cite[lines 11343--11366]{II}. It preserves \(D\).
Consequently after insertion the raw distance and midpoint
estimates hold for the forms
\[
 H(h,v,\theta)=
 \begin{pmatrix}h+v\theta^2&v\theta\\v\theta&v\end{pmatrix},
 \qquad C,
\]
with squared relative logarithms weighted by \(1\) for \(H\)
and \(1/2\) for \(C\). The error in distance is \(o(1)\) and
the error in the position of the midpoint is \(O(W^{-.98})\).

\paragraph{Selecting the stage.}
We follow the prefix argument of \cite[lines 29941--30164]{II}
on the projected pool. It will make \(D\) constant up to
\(o(1)\) on the motion, including the pulse outputs used below.
For a prefix \(p\) of vertical moves, write \(T(p,t,Z)\) for
\(D\) of the specialized single horizontal terminal after
insertion with target columns
\(K_*\iota\sqrt Z\). Here \(K_*\) is the multiplier of
\cite[lines 3281--3283]{II}, \(t\) is the logarithm of the horizontal
resolution relative to its base, and \(e^tZ\) ranges in compact
positive sets. Use the tree of depth \(W^3\) and the clock
and pulse meshes of \cite[lines 29978--29994]{II}. One horizontal
row is kept in reserve. For any child \(p'\) we have
\begin{equation}\label{fp:cost-child}
 \sqrt{T(p',t,Z)}\le \sqrt{T(p,t,Z)}+
                         \text{an error negligible at }W .
\end{equation}
Indeed, by the product law of \cite[lines 18344--18359]{II}
we may take the vertical move last. The inserted flags still
minimize the vertical objectives, since \(I\) commutes with
their operators and preserves the offsets and repeat
symmetries. Apply \eqref{fp:sector-cost} at each node and sum
with the expected numbers of visits before absorption. All
terms at interior nodes cancel. The program size and visit
bounds of \cite[lines 23283--23289]{II} allow this sum in the
indicated precision. Passing to square roots also absorbs the
error in interchanging the moves.

At an integral centre clock \(s_0\), put \(h=e^{t-s_0}\),
\(v=e^{b_0}\) with \(b_0\) the new vertical clock. For the
two rows at these clocks and with column form \(C\) on
\(r+1\) coordinates, let \(C_U\) be the restriction to the
active space \(U=\R^r\). Write \(p'\) for the child with
clock \(b_0\). With the same choice of pulse on both sides,
\begin{equation}\label{fp:cost-columns}
           \sqrt{D(X)}=_{W}
           \sqrt{T(p',t,e^{-s_0}C_U)}.
\end{equation}
To see this, extend \(C\) to determinant one on the fixed
compensation axes as in \cite[lines 18379--18387]{II}.
Choose \(a a^{\mathsf T}=C\) on the extended space with
\(a^{\mathsf T}\iota=\iota\sqrt{C_U}\) by orthogonal completion.
We make this choice before applying a pulse. The columns pulled
through the lift then have the specified target, since
\(\kappa=K_*e^{-s_0/2}\). The exact frame matching of
\cite[lines 23019--23043]{II} intertwines the two grid actions
outside a fraction negligible at \(g_{\rm sc}\). Indeed,
the permutation of the lift acts only on frames and markers,
and the placement of the horizontal signal is unchanged.
Disjoint permuted copies of the exceptional frames bound
the rank fraction of their projector by that same negligible
fraction. A difference supported there moves a flag by a
negligible distance, by integration over its score range.
The matching permutation preserves \(D\), and the two orders
of activation agree through \(W\). This proves
\eqref{fp:cost-columns}. For an unpulsed state the choice
of lift is immaterial.

At the root \(p_0\) we have
\(\sqrt{T(p_0,0,I_r)}=O(W^{.978})\). The single terminal is
within \(W^{.978}\) of the one step output, which is within
\(O(W^{.95})\) of the output at resolution \(d_h/Q_*\)
recoded by \(\pi^{-1}\) \cite[lines 18310--18318,
24935--24940]{II}. On that recoded row the gate comparison
above uses \(j=1\) and a dyadic coarsening comparable to
\(c_h\sqrt{Q_*}\). Its normalized degree is \(O(\eta_h)\).
The lower resolution output passes the formal test by its
penalty. After the comparison the low gate costs
\(O(u/\eta_h)\) by \eqref{fp:gram} and preserves the zero
lift cost of the specialization. The estimate follows by the
Lipschitz bound for \(\sqrt{2D}\).

We next bound the increase in \(\sqrt T\) when \(t\) increases
by a bounded nonnegative mesh amount \(\delta\), \(Z\) decreases
in the positive semidefinite order, and the prefix passes to
the child with zero clock and no pulse. Assume \(t-s_0\) is
bounded. Choose \(v=e^\delta\) and \(v\theta^2=h(e^{2\delta}-1)\).
The geometric midpoint of \(H(h,v,\pm\theta)\) is
\(\diag(he^\delta,1)\). In fact, after normalizing the two
diagonal entries to one the matrices commute with product
\(e^{-2\delta}I_2\). Equations \eqref{fp:cost-child}
and \eqref{fp:cost-columns} and invariance under the low shear
bound the endpoint costs by the old cost in square root.
Convexity of \(D\), the midpoint estimate and the Lipschitz
bound for \(\sqrt{2D}\) give an increase of \(O(W^{-.98})\)
in square root for the change of clock.

For the matrix change, diagonalize the two active blocks by
congruence and decrease one diagonal entry at a time from
\(1\) to \(d'\in(0,1]\). On this coordinate and the extra one
take the two matrices with diagonal \(1,1\) and off-diagonal
entries \(\pm\sqrt{1-(d')^2}\), then apply the congruence
\(\diag(1,(d')^{-1/2})\). Their midpoint is
\(\diag(d',1)\), while their old active entries are both
one. Equation \eqref{fp:cost-columns} only sees the active
block, so the same argument works with the zero clock child
held fixed. There are at most \(r\) such steps. The constants
are uniform on each compact positive range.

Minimize on internal representatives at integral \(t\) with
\(\abs{t}\le W^3\) the expression
\[
     T(p,t,e^{-t}I_r)+\frac{\abs{t}+\operatorname{depth}(p)}
                               {\sqrt W}.
\]
The root bound gives \(T=O(W^{1.956})\) and
\(\abs{t}+\operatorname{depth}(p)=O(W^{2.456})\) at a
minimizer. From there make \(\lfloor W^{.0005}\rfloor\)
unit clock advances with \(Z=e^{-t}I_r\) and zero clock
children. The upper error accumulated in square root is
\(O(W^{-.9795})\), which costs \(o(1)\) on squaring.
The reverse bound follows from minimality since the penalty
changes by \(o(1)\). These estimates on the internal list use
the same uniform bounds at every step.

Let \(p,s_0\) be the final prefix and clock. For any bounded
\(t-s_0\) and compact positive range of \(e^tZ\) take a
standard integer \(b_1>\abs{t-s_0}\) so large that
\[
          e^{-(s_0+b_1)}I_r\le Z\le e^{-(s_0-b_1)}I_r .
\]
From \(b_1\) steps back one can reach \(t,Z\) on the first
edge, keep them until \(p\) and pass to any allowed child,
including a pulse. One more zero clock edge reaches the
synchronized parameters \(s_0+b_1,e^{-(s_0+b_1)}I_r\).
Each portion increases the cost by at most \(o(1)\), and at
the last point minimality bounds the decrease by \(o(1)\).
Consequently the cost at the specified child agrees with
the value of \(T\) at the chosen minimizer up to \(o(1)\).
By \eqref{fp:cost-columns}, \(D\) has one
value up to \(o(1)\) throughout the indicated family,
including the admissible pulses, and is \(O(W^{1.956})\).
The choice of \(p,s_0\) precedes the choice of compact set.

\paragraph{The metric after projection.}
For two unpulsed points \(x,y\) let \(m_{xy}\) be their
metric midpoint, and write \(a_1=d_2(x,y)\),
\(b_2=d_2(\Pi x,\Pi y)\). We have
\begin{equation}\label{fp:cost-gap}
 \frac{D(x)+D(y)}2-D(m_{xy})
   \ \ge\ \frac{(a_1-b_2)^2}{8}.
\end{equation}
Indeed, test the cost at \(m_{xy}\) with the midpoint of the
two minimizing lifts. The height is convex, and on affordable
lifts reduction preserves midpoints by isometry. Applying the
squared distance midpoint inequality twice and the four point
inequality bounds the squared distance of the midpoints by
\[
 \tfrac12\bigl(d_2(x,\Pi x)^2+d_2(y,\Pi y)^2\bigr)
                                      -(a_1-b_2)^2/4.
\]
The actual midpoint is within \(O(W^{-.98})\) of the state
at the parameter midpoint. Its cost therefore differs from
the common value by \(O(W^{.978-.98})+o(1)=o(1)\).
Equation \eqref{fp:cost-gap} proves that projection preserves
distances in standard part. In particular at fixed row clocks
the squared distance is
\[
       \frac12\sum_i\log^2\lambda_i(C^{-1/2}C'C^{-1/2}).
\]

\paragraph{The centre used for the return.}
At the chosen stage take the uninserted register terminals at the
rounded clocks and matrices, with an extra unit coordinate. The
mesh \(1/J_{\rm st}\) changes a matrix of size \(r\) by
\(O_r(1/J_{\rm st})=o(W^{-1})\) in operator norm. Take the
presentations invariant on the spectators and realize them on
the anchor. The height per cut, after division by slot length,
is bounded by a factor moderate at \(s_{\rm sc}\) times
\((dt\log(2/l)+O(\lambda_0^{1.4}))/R_{\rm st}\), hence is
negligible at \(P_{\rm sc}\). The register estimate for a
horizontal basic ratio or the ratio of the two pencil members
passes to this flag by \eqref{fp:register}, using the integral
graphs of the two factors before inversion. Their degrees are
\(2c_h^2\) as functions of the character. Thus the leakage for
coordinate \(i\) on compact ranges is at most
\(2\eta_h(h C[e_i]+o(1))\), by sparse evaluation and axial
calibration. On the whole box it is at most \(m\eta_h\), since
the parameter bound is polynomial in \(W\) and the terminal
cost tends to one \cite[lines 30209--30239]{II}.

We spell out why the input of bounded height can be used at
the same centre. On the separated anchor lattice at frequency
\(s\ge R_{\rm st}\), take the pencil \(a_0,a_{2b}\) of
\cite[lines 3607--3624]{II} at \(w=(M/(2c_h))y_i\). By
\eqref{fp:gram} its width cost is
\(B'=R_{\rm st}/(2\eta_h)\) up to negligible errors.
The two members are units on the test grids by the ordinary
point order bound following Lemma~\ref{fp:frames}. The
B\'ezout argument of \cite[lines 3697--3729]{II} works with
the normalized frames there. At every place invert a member
of larger norm, approximate the resulting solution by the
Chinese remainder theorem and round at infinity in the
integral basis divided by a power of two. The loss of \(2B'\)
in width is confined to the places above two and can instead
be placed above three. For the column \((-a_{2b},a_0)\) the
two inverse rows agree on the kernel of \((a_0,a_{2b})\).
The intersection of these two enlargements is the original
lattice, place by place, giving the kernel with its induced
lattice at width \(-B'\) as in \cite[lines 29378--29426]{II}.

For a cut \(V_0\) take the image of \(V_0\oplus V_0\) under
the row and the preimage under the column. Their lengths are
\(\abs{V_0}\pm\epsilon\), where \(\epsilon\) is the defect of
\(a_0^{-1}a_{2b}\) at \(V_0\), and their degrees sum to at
least twice its degree. Returning from widths \(\pm B'\) to
zero changes the degrees by
\(\mp(B'/s)(\abs{V_0}\pm\epsilon)\) up to normalized errors
negligible at \(g_{\rm sc}\), by the suffix bounds of
\cite[lines 29440--29453]{II}. Thus the expected increase in
height for equal probabilities is at most \(B'/s\) times
the normalized leakage. Under these two operations the mean
leakage of each remaining commuting test can only decrease,
by applying the operations to the intersection with its image.
The distance in \(d_1\) to the prescribed signed gate is
\(O_r(m\eta_h)\), by the inclusions for image and preimage
and the coordinate polynomial comparison for the negative sign
\cite[lines 29481--29499]{II}. The cost of full separation in
normalized degree is
\(O(dt(1+\log\operatorname{rd}(K'))/s)\), negligible at
\(g_{\rm sc}\) even after integration over the score range.

Since \(2\eta_h B'/s=R_{\rm st}/s\le1\), iteration gives
mean height at most \(h\Tr C+o(1)\) on compact ranges, and a
height moderate at \(g_{\rm sc}\) on the whole parameter box.
Nonnegativity up to negligible errors bounds the all-positive
choice by \(2^r h\Tr C+o(1)\). For diagonal \(C\), the pulled
active columns are orthogonal. Reversing any chosen signs and,
if necessary, one unused orthogonal direction gives a live
rotation. Exact frame matching therefore restores the signs
of a choice of height at most the mean, with negligible
distance error. Applying the branch permutation on the
separated lattice preserves these bounds. We have constructed
an input agreeing with the inserted flag through \(c_{\rm acc}\)
in both distances, since \(m\eta_h=_{c_{\rm acc}}0\) and
\(d_2^2\le 2A_0d_1\) on the score box.

By \eqref{fp:mass} high projection preserves the averaged
lengths of stable cuts and cannot decrease the corresponding
intersection lengths, to this precision. The projected
input thus agrees with \(X\) through \(c_{\rm acc}\).
Proposition~\ref{fp:lift-minima} identifies \(\Pi X\) with
the reduced return to the same accuracy. In particular the
\(d_1\) error is \(o(\eta_v)\). In the family \(x(C)=X\) use
the actual rounded matrix at its standard part \(C_0\)
(including the extra unit block). This gives \textup{(a)}.
The same cost comparison applies on all remote tiles for
the original family with the extra unit block. Indeed
Proposition~\ref{fp:lift-minima} makes the cost independent
of the tile through the required accuracy, and shear preserves
the cost. The midpoint retains the extra unit block, so
\eqref{fp:cost-gap} gives the metric there as well.

The same comparison transfers the laws of the unsheared
increments. Indeed, for a score difference \(U'\) each of
\(\E(\pm U'-t)_+\), \(t\ge0\), decreases weakly under
\(\Pi\). Reduction preserves these expectations on affordable
flags, by applying the distance formula after a constant shift.
Integrating from a threshold \(K_1\ge0\) to infinity gives
the bound on \(\E(\abs{U'}-K_1)_+^2\) by the corresponding
quantity before projection. Thus uniform integrability of
the squares passes to the return. At \(K_1=0\) the limiting
integrals agree by equality of the distances. The two
nonnegative continuous differences of the limiting hinge
functions have zero total integral, so both vanish. Their
right derivatives determine the laws. This gives in particular
the Gaussian limits of \cite[lines 18413--18420]{II} on the
remote tiles.

\paragraph{Auxiliary directions and the witness.}
The stage and the prefix have already been selected on the
internal grids. We now choose a witness separately for each
fixed set of standard parameters. No selector on an external
family of witnesses is needed \cite[lines 29686--29692]{II}.
Fix a nonzero active direction \(l\) with its prescribed
columns. Write \(e_*\) for the extra coordinate and choose
\(\xi=\epsilon e_*\) with \(\epsilon\ne0\) standard. In each
frame \(f\) round the entries of \(\kappa f^{\mathsf T}\xi\)
to integers. After division by \(\kappa\) the error is negligible
at \(g_{\rm sc}\), since \(\log\kappa\sim\log K_*\) and the
dimension is moderate at \(m\). The new shifts commute with
the old ones and their product uses the sum of the columns.
For any of the directions \(l,\xi,w=l+\xi\) denote the
corresponding vertical multiplier by
\(T_1=X_E(c_v x\pm b)-X_E(2b)\), where \(X_E\) is the
Weierstrass abscissa. Put \(T=T_1^k\), \(k\) standard and
positive, and \(\mathcal L_T(Z)=d_1(Z,TZ)/2\).
The resolution is \(r_0=d_v\kappa^2\). The quotient for \(T\)
has degree \(2kc_v^2\) and both sections are units on the
grid. The terminal and pulse states satisfy the formal test
by the initial penalties and the combination rule
\cite[lines 18236--18254, 30258--30286]{II}. Hence on either
state after insertion,
\begin{equation}\label{fp:axial-test}
        J(Z)=\frac{\mathcal L_T(Z)}{2k\eta_v}
             \le L(Z)+\text{an error negligible at }g_{\rm sc},
\end{equation}
where \(L(Z)\) denotes the mean register energy before
specialization and insertion for the state under consideration.
Indeed \(2kc_v^2r_0/M^2=2k\eta_v\), and the additive error
in the multiplier estimate divided by \(\eta_v\) is still
negligible at \(g_{\rm sc}\). At an unpulsed terminal the
calibration gives \(L=vC[w]+o(1)\) for direction \(w\), and
the same formula for \(l,\xi\). This proves \textup{(b)}
for either sign.

To construct the witness, choose \(C\) by
\[
               C[y+tw]=C_0[y]+t^2 C_0[w],\qquad y\in U .
\]
This is positive definite because \(w\notin U\). It keeps
the active block and the value at \(w\) fixed. The vectors
\(a^{\mathsf T}U\) and \(a^{\mathsf T}w\) are orthogonal, so
in \eqref{fp:cost-columns} one can also require that
\(a^{\mathsf T}w\) be a positive multiple of the next axis
to be retired. Complete the isometry on the live coordinates,
adjusting its orientation on a spare axis. Use this lift for
the centre and pulse alike. The unpulsed centre differs from
the original \(x(C)\) by a distance negligible at \(g_{\rm sc}\).
This change of lift is allowed in \textup{(c)}
\cite[lines 30327--30332]{II}. Put \(x=x(C)\), \(a_*=vC[w]\)
in standard parts, and let \(M_{\rm reg}\) denote the actual
minimum of the mean register energy plus the squared distance
to the lifted terminal divided by \(2\tau\). By
\cite[lines 18438--18449]{II},
\[
    M_{\rm reg}=\min_{z\in\R}
            \{a_*e^{-z}+z^2/(6\tau)\}+o(1).
\]
Taking the pulse coefficient equal to the mesh rounding of
\(\tau v C[w]\) at the actual parameters gives an error
negligible at \(W\) relative to the \emph{actual} minimum in
the objective. For its inserted specialization \(z'\),
isometry, \eqref{fp:axial-test} and the choice of stage give
\begin{align}
 J(z')+d_2(x,z')^2/(2\tau)
       &\le M_{\rm reg}+\text{an error negligible at }W,
       \label{fp:pulse-upper}\\
                        D(z')&=D(x)+o(1).\notag
\end{align}

\paragraph{A lower bound on the pool at the same precision.}
Undo \(I\), which commutes with \(T\), and let \(Y\) minimize
the displacement objective on this pool. Any common change
of repeat basis commutes with \(T\) and fixes the centre.
Uniqueness therefore puts \(Y\) in the sector of
\cite[lines 22069--22079]{II}. More generally, for a commuting
automorphism the \(d_1\) displacement at \(Y\) is at most
that at the centre, by equivariance and contraction of the
minimizer \cite[lines 27676--27685]{II}.

In the energy alone take \(P'=Q_0(1.07)\) and choose a
dyadic \(d_0\) with \(P'r_0\le d_0^2<4P'r_0\).
The minimum changes negligibly at \(m\), by sparse evaluation
at that accuracy \cite[lines 11691--11696]{II}.
Here \(m\prec P'\), and the minimum of the mean over frames
is the mean of the minima by legal selection. With one coset
difference and representative in all frames, the packed word
comparison \cite[lines 22126--22145, 23259--23281,
23337--23346]{II} identifies the new minimum through
\(P_{\rm sc}\) with a sector minimum. Its energy is
\(d_0^2/r_0\) times the mean leakage of the ordinary packed
evaluations. The coefficient \(\tau d_0^2/r_0\) in the
proximal problem is moderate at \(P_{\rm sc}\). We may test
this minimum at \(Y\).

Put
\[
 \beta=\frac{M}{d_0c_v},\qquad
 \frac{d_0^2}{r_0}=\frac1{\eta_v\beta^2},\qquad
 \beta^{-2}\asymp\frac{Q_0(1.07)}{Q_0(1.10)} .
\]
Thus \(\beta\) is a dyadic integer greater than one. We give
the degree calculation for a single packed evaluation to
track the constant. Write \(R_E\) for the theta ratio in
\cite[lines 23714--23747, 30407--30427]{II}. For a coset
representative \(t\), Fourier transformation in the position
variable gives \(R_E(\beta c_v(x+h'),d_0t)\), where \(h'\)
is the position frequency. This change of repeat basis fixes
\(Y\). Divide out \(R_E(c_v x,\beta d_0t)\). Its leakage at
the centre is \(O(\eta_v)\) by the degree \(c_v^2\) bound,
and hence also at \(Y\) by commutation. In the variable
\(p=c_vx\), the remaining quotient is a ratio of sections
of the same line of degree \(\beta^2+1\). Indeed, the
variable twists are both \(\mathcal P_E(p,\beta d_0t)\)
by biadditivity. The twist depending only on \(h'\) is
constant.

Over the good local ring, multiply both sections by a
common section so as to allow the pole
\((\beta^2+3)[\mp b]\), at the pole of \(T_1\). The
difference line has degree two and is generated by global
sections on the special fibre. The grid rules out at most
\(M^2\) proper hyperplanes and \(\#k_{\mathfrak u}>M^2\).
A section outside their union lifts by vanishing of \(H^1\).
The resulting two polynomials in \(T_1\) and
\(Y_E(p\pm b)\), the Weierstrass ordinate, have weighted
degrees at most \(\beta^2+3\), with weights two and three
and ordinate exponent at most one. These monomials form
a basis by their distinct pole orders and Riemann--Roch,
first on the special fibre and then over the local ring.
The ordinate has leakage \(O(\eta_v)\) at \(Y\), again by
the bound at the centre and commutation. Its translated
two-torsion zeros miss the grid. Coefficients can depend on
\(h'\) and the vertical index, but are common to the labels.
As diagonals on the repeats they preserve the cuts through
\(P_{\rm sc}\), since locally every scalar is a sum of two
units and \(Y\) is invariant under the corresponding changes
of repeat basis.

For each cut \(V_0\) write each exponent of \(T_1\) as
\(jk+i\), \(0\le i<k\). Trim \(V_0\) so that the fixed list
of remainder monomials \(T_1^i Y_E(p\pm b)^\delta\),
\(\delta=0,1\), and their coefficient multiples send the
trimmed cut into \(V_0\). The integrated loss is
\(O_k(\eta_v)\), since the coefficient count is moderate at
\(P_{\rm sc}\) and their total defect vanishes there.
Both polynomial images of the trimmed cut lie in
\[
             \sum_{j=0}^{\lfloor(\beta^2+3)/(2k)\rfloor}
                          T^j V_0 .
\]
The successive increments of the length of this sum are at
most the first increment, by applying \(T\) to successive
quotients. The denominator is a unit, so the defect of the
ratio is the excess over \(\abs{V_0}\) of the length of the
sum of the two images. Restoring the trimmed cut costs at most
twice the loss. Thus one counts the increase of the common
span only once. Since \(\mathcal L_T(Y)=O_k(\eta_v)\)
by comparison with the centre, we have for each evaluation
\[
    \mathcal L_{\rm ev}(Y)
        \le \frac{\beta^2}{2k}\mathcal L_T(Y)+O_k(\eta_v).
\]
The estimate holds uniformly on the internal list. Averaging
and multiplying by \(1/(\eta_v\beta^2)\) gives
\(J(Y)+O_k(\beta^{-2})\). The distance term is the same
in both objectives. Consequently
\[
       M_{\rm reg}\le \mathcal M_\tau(x)
                           +\text{an error negligible at }W .
\]
Combining this with \eqref{fp:pulse-upper} proves the first
bound in \textup{(c)} and the weighted assertion, since
\(1+D(x)=O(W^{1.956})\). The coarser \(o(1)\) formula for
the register minimum was used only to identify its standard
part. It is the comparison with its actual value on both
sides which permits the factor \(1+D(x)\).
\end{proof}

We record how the lower bound is used at a coarser precision.
For a coordinate direction, Section~\ref{fp:sampling} gives the
bound on every competing flag at \(g_{\rm sc}\). The scalar
minimum is continuous in the positive time parameter by quadratic
coercivity. Taking its standard part changes the nonnegative
penalty by at most a relative infinitesimal. At any smaller scale
between \(Q_0(1.131)\) and \(g_{\rm sc}\) retaining the length
data, lift the competitor cuts to \(g_{\rm sc}\) and impose
nesting by cumulative joins. Coarsening recovers the original
filtration and its pair lengths with both the fixed return and
its own test image. The same lower bound follows there
\cite[lines 11176--11188 and 29650--29659]{II}.

\begin{corollary}\label{fp:short-formal-test}
Under the hypotheses of Proposition~\ref{fp:register-to-pool}
the smaller vertical tests and the formal test of
\cite[lines 10559--10575]{II} have \(d_1\)-displacement
negligible at \(m\) on the returns, on compact positive
parameter ranges.
\end{corollary}

\begin{proof}
Take the axis of one marker at resolution \(r_0=d_v\kappa^2\).
The terminal is good, passes the formal test and has mean
energy \(L\) bounded on the given range. For a dyadic
\(1\le c'<c_v\) the degree in the proof of
\eqref{fp:axial-test} is \(2(c')^2\). Thus the leakage on
the pool is at most
\(2\eta_v(c'/c_v)^2(L+\epsilon)+\epsilon/P_{\rm sc}\)
for \(\epsilon\) negligible at \(g_{\rm sc}\). This is
negligible at \(m\) uniformly in \(c'\).

For the other test put \(k'=\lfloor n\lambda_0^{1.7}\rfloor\).
On the second spectator use the monomial basis of
\(K'[t]/(t^{k'})\). At character \(x\) the operator is
multiplication by \(R_E(c_vx,M\delta(t))\), where
\(\delta(t)\) has parameter \(-X/Y=t\), and one moves \(M\)
to the torsion input to read the scalar. The constant term
is one. The horizontal insertion acts independently of this
spectator and commutes with the vertical shifts. Before
insertion this is precisely the spectral multiplier for the
shortened formal test of the packed terminal. The bound of
\cite[lines 11787--11794, 14560--14598]{II} gives, after
removing the offsets, leakage at most
\[
  O(\eta_v)(L+\epsilon)+\epsilon/P_{\rm sc}+k'/k_{\rm f}.
\]
Indeed \(k'\le H\), for \(H\) the formal length in the
penalty, and the largest deleted offset is at most
\(k'/k_{\rm f}=O(\lambda_0^{.2})\).
The estimate transfers to the pool. To check the graph
condition, use the bound for a truncation and its inverse
in \cite[lines 2450--2457, 11377--11411]{II}. A single
denominator clears all the coefficients, including the
Fourier projectors, and is supported at exceptional primes.
The normalized cost of each integral graph is bounded by
\[
 O_{E,F}\left(
  \frac{(k'+r)\log(2M\ord(b))+\log(k'+1)}{n}\right)
       \le \lambda_0^{1.69}.
\]
At test primes the matrix and its inverse are integral, so
specialization respects the fraction on the prescribed
spectator. More precisely, pack the \(k'\) identical copies
before taking the graph. Packing first by spectator and then
by frame gives the same cuts by the direct sum rules. One
computes the leakage from the intersection of two copies of
each packed cut with the graph as in
\cite[lines 22033--22054]{II}. This compares one operator on
the existing spectator, for which \(k'\) need not be dyadic.

The two actions and their inverses preserve affordability
and commute with \(\Pi\) by the scaled cost bound. Thus
contraction for \(d_1\) and the agreement of the projected
centre with the reduced return through \(c_{\rm acc}\)
preserve the stated precision. The graph comparison of
Lemma~\ref{fp:all-competitors} transfers this displacement
to the main slots.
\end{proof}

\subsection{Low frequencies and balanced lifts}
\label{fp:anchor-transfer}

We derive the estimates used to compare all embeddings. We first
correct the degrees and compare the heights after insertion on
two narrow slots. We then transfer the minimum to sections and
prove a degree inequality by successively imposing restrictions.
The local lifts of Section~\ref{fp:motion} and the estimates of
Proposition~\ref{fp:motion-transfer} concern the original flags.
Their only use of the gate estimate \eqref{fp:coarse-gate} below
is on these original returns, before minimizing on shifted flags.
For a flag \(Z\),
a comparator \(X\) and
normalized height \(\mathcal H\), we write
\(P_X(Z)=\mathcal H(Z)+\lambda\rho(Z,X)^2/2\).

\paragraph{The normalization of a low slot.}
Use the score cap \(A_0=m^{12}\), the scales \(g,f,\Omega\) of
\cite[lines 41594--41619]{II} and \(a_*=1/Q_0(1.13)\).
Fix the label \(o\).
On a slot with left frequency \(s_0\) and log length \(l\) write
\(d_0\) for corrected flag degree at width zero. Its normalized
height for the insertion calculation is
\[
 H_0=-s_0d_0/\mu
      =\frac{1-e^{-l}}l\,(-d_0/\nu).
\]
This normalization uses the masses of \eqref{fp:lengths}, since
the thickness \(dt\) on the selected fraction \(1/d\) gives \(t\)
in both integrals. On the low slot set \(s_0=a_*\),
\(l=a_*^{1/20}\), \(t=\sqrt{a_*}\), and on the auxiliary thin
slot use \(s_0=1\), \(l=t=a_*\). By \eqref{fp:slot} the absolute
normalized whole degree is
\(O_{E,F}(t\log(2/l))\) on either slot. The upper bound for
normalized subdegrees follows by subtracting the quotient slope
bound, at an additional cost \(O_{E,F}(dt)\). Both bounds remain
infinitesimal after multiplication by any fixed power of \(A_0\).
For an unsheared return with fixed positive row parameters \(h,v\)
and positive column matrix \(C\), critical evaluation contributes
at most
\[
              O_{E,F}\big(A_0 t\log(2/l)\big)
\]
to \(H_0\). Indeed both integral maps, from sections and from the
original slot at width zero to the slot at critical width, have
nonnegative degree increments increasing with the cut. Their
whole increments add to \(O_{E,F}(\mu t\log(2/l)/s_0)\).
Integrate the increments over the score levels and use equality
of corrected and original degrees on the deep image. The section
height bound from Proposition~\ref{fp:register-to-pool} contributes at
most \(s_0 2^r h\Tr C\), with factor \(2^r\) omitted for scalar
\(C\). Hence the unshifted height vanishes on the low slot and
tends to zero with \(h\) on the thin slot, for every fixed \(v,C\).

\paragraph{Lengths at the remote band.}
Choose \(W,T,J',R_0\) in this order, with power gaps between
\(f,W,T,J',R_0\) and the working scale below \(\Omega\), as in
\cite[lines 36581--36596]{II}. Consider a list of slots with
bands disjoint on each label. The normalized lengths are
\(\mu_i,\nu_i\) of \eqref{fp:lengths} for nominal thickness \(t_i\).
The symbol \(W\) in this calculation denotes the remote width
parameter.
At a given prime, group the local array by \(w\) and take images
and kernels before averaging lengths. On a reduced source \(C\)
imposing \(q_w:C|_w\to D_w\) costs
\[
                   \sum_w\lambda_w|\operatorname{im} q_w|_w .
\]
This follows by taking the image in the direct sum of the
components of the local array \cite[lines 36564--36579]{II}.
Unused conditions have \(q_w=0\).
For the distant global band take label \(o\), left endpoint \(R_0\),
log length \(\delta'=1/J'\), nominal thickness \(D'=T/\delta'\).
A remote prime connects slot \(i=(I_i,a_i)\) to this band on
group \(w\) if
\((R_0/p,R_0e^{\delta'}/p)\subset I_i\) in frequency coordinates
and \(\phi_w a_i=o\). There is at most one such \(i\) at fixed
\((p,w)\), even with coinciding radial bands. With
\(\gamma=(\log p)/R_0\), the two bounds for the low depth and
high digit thickness in \cite[lines 36679--36786]{II} become
\[
 b^\pm=dD'\gamma(1\pm4\delta'),\qquad
 t^\pm=dt_i\pm\epsilon_p,\qquad
 \epsilon_p=\lceil ndD'/p\rceil/n .
\]
Take a global cut \(G\) of finite normalized degree with
\(J'\)-negligible leakage under vertical scalars of
\(J'\)-moderate cost. On each hit divide local lengths and
depths by \(\gamma\) before passing to precision \(J'\).
Each group retains the whole high label and has weight at
least \(1/[N_0:\mathbb Q]\), so the resulting subtower is
stable under vertical \(p\)-powers of \(J'\)-moderate cost.
On the ambient tower \(A\) and on its quotient by the reduced
subtower, cokernel length for such a power stabilizes on
sufficiently deep bars by the lower suffix inclusion. On a
longer bar the kernel has the same stabilized length and is
contained in a final segment inside the image of the preceding
power. The cokernel sequence for two successive powers is
therefore short exact. Applying the suffix bounds to a large
\(J'\)-moderate multiple and dividing back eliminates the
additive depth error by this additivity. Finally the image
of the subtower modulo a power has length equal to the
difference of the two cokernel lengths. Applying both bounds
before subtraction charges the error to the ambient length
\(T\) \cite[lines 36622--36628 and 36743--36798]{II}. Hence
\[
   |n_i(G)_{p,w}|_w/\gamma
      =dt_i|G|+O_{N_0}((t_i\delta'+\epsilon_p)T),
\]
where \(n_i\) denotes projection to the node. For \(I_i=(s_0,s_1)\)
the allowed ratios \(p/R_0\) run between \(e^{\delta'}/s_1\)
and \(1/s_0\). By \eqref{fp:hits} the sum of
\(\gamma\rho_p(a_i,o)\) is
\((1/s_0-e^{\delta'}/s_1)/d+
O_{N_0}(R_0^{-2/5}s_0^{-3/5})\). The reciprocal \(s_0^{-1}\)
is moderate at \(g\) even on the low anchor. Thus with
the scale choices of \cite[lines 36581--36798]{II}
the errors vanish at the comparison precision and
\begin{equation}\label{fp:remote}
                      |n_i(G)|=\nu_i|G| .
\end{equation}
On a low radial piece \((s_2,s_3)\) of log length
\(\asymp(\delta')^2\), sum the depths \(b^-\) divided by \(T\)
for \(1/s_2<p/R_0<e^{\delta'}/s_3\) with the same hit weight.
The principal term is
\[
 \frac{1-4\delta'}{\delta'}
             (e^{\delta'}/s_3-1/s_2)=(1+O(\delta'))/s_2 .
\]
The error from \eqref{fp:hits} is
\(O_{N_0}(J'R_0^{-2/5}s_2^{-3/5})\).
The losses in projecting to
these pieces are bounded by the full separation loss, by
nonnegativity. These are the low and high length comparisons
for the balanced lifts.
At each prime lift a common vertical unit modulo \(p^{nT}\)
by bounded representatives in the integral basis of \(K'\).
The cost is \(J'\)-moderate by the bounds in
Section~\ref{fp:restriction} and \cite[lines 37250--37262]{II}.
In the random
subset argument of \cite[lines 37975--37991]{II} change the bit
of \(p\) once for all its groups. The two sums differ by the
same lifted matrix up to sign on each component, so subadditivity
of leakage gives the same bound after summing the weights.

\paragraph{The degree of a balanced lift.}
We first justify the degree rules on a projected slot. This
precedes inserting points. In particular the proof uses the
local lengths of the remote nodes independently of any choice
of reference flags.

\begin{lemma}\label{fp:deep-lift}
The correction by masks on the projected slots gives the
assertions of \cite[lines 36598--36641]{II} on deep lifts,
ordinary reductions, vertical maps and the width changes at
two and three, also on tuples. In particular a deep cut has
a balanced lift of its original degree. Projection onto a
sector of the lanes is integral on the paired object.
\end{lemma}

\begin{proof}
Use the preceding remote scales and put \(m'=T/W\),
\(Q_W=2^{\lfloor nW/\log 2\rfloor}\). A deep cut is invariant
in strictification at \(\Omega\) under radial projections and the
allowed vertical scalars. We work first at raw width \(W+w\)
with \(w\) moderate at \(f\), before pulling the degrees back
by \(Q_W\). Write \(U\) for a raw cut and \(V=n(U)\) for its
remote image before division by \(T\), and put
\(e(V,N)=|V|-|V\cap N|\). For any mask \(N\), the degree
subtracted from the raw degree of \(U\) is
\begin{equation}\label{fp:mask-charge}
 \operatorname{avg}_{0\le b\le nR_0}e(V,2^bN)+|N|/m'
 \ \ge\ |V|/m'.
\end{equation}
Indeed \(e(V,2^bN)\ge (|V|-|N|)_+\). The mask has zero
weight in the metric. Its length and all leakages in this
formula use the full place mixture before strictification.

We explain why the corrected degree, obtained by optimizing
over \(N\), is available to the selectors on the projected
object. At each prime the node is a direct sum of the selected
local pieces. Reduction, the powers of two and the equations
defining a graph act on that sum. Under grading into two
blocks the graded intersection lies in the intersection of
the gradings. In the first block the graded image contains
the image of the first graded piece. In the second, its possible
deficit is paid by the reduction term of the separation inequality
before passage to the node. Averaging over \(b\) uses this
allowance once, leaving the reduction terms at the ordinary
primes. This proves separation for the paired degree.

For attainment we apply the polynomial evaluation argument
of \cite[lines 36837--36990]{II} in these local sums. To specify
its applicability, any additional rewards of the form
\(c|N|+\sum_j b_j|N\cap Z_j|\), \(b_j\ge0\), give, after
rescaling and dropping a constant, a problem of maximizing
\(a|N|-\E e(N,Z)\). The law of \(Z\) includes the translates
\(2^{-b}V\) and possibly the zero cut. Only \(0<a<1\) needs
the polynomial argument. The evaluations at powers of the
nilpotent shift use copies of the whole selected object.
After replication into \(h^6\) copies, the kernel loss at step
\(i\) from division at the \(j\)-th earlier test is at most
\(j/h^6\) times the ambient length, since
\(S^j-S^i=S^j(1-S^{i-j})\). The second factor preserves each
replicated test. Here \(S\) denotes the shift. Thus the error
bound after \(h^2\) steps is \(O(1/h)\) times the ambient
length, with \(h\) of order \(\Omega\). All candidates are
grades of images of linear systems on repeated reductions.
Taking a fixed subset of the branch labels adds only a fixed
number of projections to each operation. The same bound on
the logarithmic size of the list and the same signed length
objectives therefore apply. The scales satisfy
\[
 f\prec W\prec T\prec J'\prec R_0\prec
      \text{working scale}\prec\Omega\prec F_{\rm sc}.
\]
At \(\Omega\) the input cut and the evaluation transcript are
joint options. Each fixed transcript uses only systems on
repeated reductions. Rank bounds on the outputs are uniform
at the working scale. Descend these signed lengths and average
their finite values before adding the raw degree. The selector
of Proposition~\ref{fp:restriction-transfer}(iii) now gives
the maximum over the list at the working precision. Separation
passes to it by using the maximizing masks, and direct sums
use the sum of the two maximizing masks for the reverse bound.

For clarity, the two bounds used in passing to corrected degree
are as follows. For a cut \(U\) of moderate raw degree, grade it
by successive radial projections onto cells of log length
\(\asymp (J')^{-2}\), in increasing order of the left frequencies
\(s_j\), and put \(L(U)=\sum_j|U_j|/s_j\) for the graded pieces.
At precision \(W\),
\[
        |V|/T\ge L(U),\qquad
        d_{\rm raw}(U)\le d_{\rm raw}(\mathrm{whole})
                        -(W+w-\mu)(\nu-L(U)).
\]
For the first bound the projected reductions of the successive
kernels vanish in the earlier coordinates. On a feed containing
a whole cell the image therefore includes its graded length
times the lower bar depth, up to the separation rebate. Sum over
the components at each prime with their weights. The lower
depth sum divided by \(T\) is \(1/s_j\) at the stated precision
by the calculation following \eqref{fp:remote}. Endpoint cells
are bounded by their capacities. The total rebate is
\(W\)-moderate by telescoping from the raw cut to the cell
degrees, so division by \(T\) removes it. The same lower bound
holds on any block, in any grading order. For the second bound,
begin at critical width \(\mu\), where no subdegree exceeds
the degree of the whole. Slice the modification of size
\(W+w-\mu\) at two. At each depth the affected
coordinates form an initial segment. Its projected length is
the sum of the graded lengths in the segment. Integration gives
the second bound by the prefix codimensions of
\cite[lines 37083--37105]{II}. The whole charge is \(W\nu\).
On subtracting the charges the terms in \(W\) cancel and
\[
 d_{\rm pair}(U,N)\le d_{\rm pair}(\mathrm{whole})
                         -(w-\mu)(\nu-L(U)).
\]
For tuples use the total horizontal length in place of \(\nu\),
keeping \(\mu\) for a single copy. This lets the two degrees
descend to \(f\) by \cite[lines 37120--37141]{II}.
For arbitrary corrected subbundles, the excess over \(|V|/m'\)
in \eqref{fp:mask-charge} dominates
\[
 \frac1{m'}\operatorname{avg}_b
        \big(e(V,2^bN)+e(2^bN,V)\big)
\]
since \(m'\ge2\). Hence for paired
subbundles of finite degree both the displayed excess divided
by \(W\) and \(|V|/T-L(U)\) vanish at \(f\). Two exponents
with small discrepancy realize every difference up to half the
range, by discarding at most a tenth of the exponents. Addition
then covers the full range. This identifies the mask with
\(V\) in the comparison space. Grading a block first can only
increase its pieces. The block lower bound and equality of the
total force zero increase, so complementary blocks split.
Taking meets and joins of paired lifts now proves that the
specialization of corrected flags preserves the two operations
and measures increments with weight \(1/s\).

We verify the invariance needed in pulling the width back.
For a vertical power \(U_2\) of two of cost at most \(2W\),
adjoin the translate \(U_2 U\) to \(U\). Separation on the
graph of \((1,U_2)\) restricted to \(U\oplus U\) bounds the
total length missed by the sum of the two reduced images in
the reduction of the join. This bound is \(W\)-moderate by the
pole bound and the subdegree estimates. After division by \(T\)
it vanishes at \(f\). The mask is already invariant under
these powers, so the join adds no length in the comparison
space. The lower bound for \(L\) on the join and equality on
\(U\) show that the graded lengths have zero total increase
at \(f\). They are nested and the frequencies are moderate.
Thus the ordinary length increase vanishes as well. This proves
invariance in strictification and permits pullback by \(Q_W\)
with the main reductions retained \cite[lines 37206--37241]{II}.

Now put \(U=Q_W X\). For the step from width \(w\) to \(W+w\)
the same slicing argument used for the raw upper bound gives
\(d_{\rm raw}(U)-d_{\rm orig}(X)\le W L(U)\).
Since \(|V|/m'\ge W L(U)\) up to negligible error, we have
\(d_{\rm pair}\le d_0\le d_{\rm orig}\) after pullback at width
zero. On the whole slot equality holds, so the inequalities
extend to flags with a possibly negative bottom score.

For deep \(X\), the radial pieces already split. The upper bar
depth sum gives the reverse bound for \(|V|/T\), and the exact
prefix codimensions on the pieces give equality in the width
bound. Each simultaneous unit at a remote prime lifts to a
vertical scalar of \(J'\)-moderate cost. Reduction bounds its
leakage on \(V\) by the bar depth times the leakage of that lift
on \(U\). Taking the maximum of the latter over primes and
summing the depths gives \(J'\)-negligible leakage, since the
cold error is negligible at \(\Omega\). This includes all
translates \(2^b\) modulo the respective prime powers. Thus
\(N=V\) attains the lower bound in \eqref{fp:mask-charge} and
gives original degree. The choice is nested, commutes with
sector projections and also applies to graphs on tuples.

For a vertical operator or a lane projection the graph itself
has the specialized graph for its node image. It is invariant
under the scalar powers, so taking that image for the mask
gives equality in \eqref{fp:mask-charge}. Thus correction
preserves the pole and the integral sector projections.
The ratio option in \cite[lines 37231--37278,
38008--38026]{Sha} allows any fixed partial separation. Apply it
on the \(N_0\)-blocks. At \(q=2,3\) the action of \(q^a\) is the
corresponding Teichm\"uller translation in the local ratio
lattice \cite[lines 9301--9344]{II}. These powers are units at
all remote primes. Their width modifications at the ordinary primes
therefore survive the same correction. On changing width by
\(h\) the suffix depths are between \(h/s_{\max}\) and
\(h/s_0\), on every retained summand. In the normalization
\(s_0/\mu\) the change of the resulting charge on replacing
one cut by another is at most \(h\) times their normalized
rank distance, by contraction under reduction and projection.
On a direct sum the diagonal of two copies reduces to the
diagonal, since both projections of its defining graph are
identities. Modifying the two copies at different primes
changes its raw degree by the sum of the two changes. The
supports are disjoint and neither change affects the masks.
This proves the degree rules used below.
\end{proof}

\subsection{A point and a competing flag varying together}\label{fp:insert-section}
Here is the precise point insertion result needed below. On these
two slots, for both caps \(A_0,20A_0\), use the relaxed point
insertion theorem of \cite[lines 39126--39244]{II} with its
joint estimate for varying increments and competing flags.
The normalization is \(H_0\) above. We use nonnegative lower
semicontinuous convex relaxed costs on the complete metric
components, the isometric insertion actions and quadratic
height law on regular flags, and the invariant recoveries
and contracting proximal steps of \cite[lines 39522--39759]{II}.
Regularity means finite height and finite coordinate energies
for both signs, with a representative invariant under the field
of scalars of moderate normalized height. The character grid is
on the vertical lanes, and its permutations, point multipliers
and divisor frames commute with the projection to \(o\).
In particular the divisor calculation preceding
\eqref{fp:slot} uses all vertical places. Projecting a horizontal
edge before taking a height would change that calculation.

More precisely, write \(H_P\) for the relaxed height after
constant insertion by \(P\), and \(J_b\) for the relaxed
displacement energy in a standard direction \(b\in\Z^r\).
For a standard finite law
of regular flags \(F\) in one component and column increments
\(z\) with symmetric marginal in the free dyadic module put
\(S_z=\E|z|^2\), with norms in the Euclidean height space.
At the regular minimizer \(U\) of
\(J_b(U)+\E\rho^2(F,U)/(2\tau)\), with standard \(\tau>0\),
the comparison to be proved is
\begin{align}
 \E H_{P+zb^\top}(F)
 &\ge H_P(U)+S_zJ_b(U)
     +\frac{\E\big[(|z|^2+S_z)\rho^2(F,U)\big]}{2\tau}
     \notag\\[-2pt]
 &\hspace{15mm}
     -\frac{\E\big[|z-z'|^2\rho^2(F,F')\big]}{4\tau},
 \qquad \tau>0 .\label{fp:insertion-input}
\end{align}
Primes denote an independent copy. The flag may depend on
the increment \cite[lines 39223--39244]{II}. In particular,
the two atoms \(z,-z\) with a common flag only test the
second difference of height. The comparison with all flags
uses the last term in \eqref{fp:insertion-input} when one
atom moves.

\paragraph{Local data for the joint insertion estimate.}
\label{fp:insert-reduction}
We derive \eqref{fp:insertion-input} from the projected degree
and the vertical elliptic data. We use the two
narrow slots on \(o\), one at a time. Write \(V\) for the slot,
\(\ell=|\cdot|/\mu\) for its normalized length and
\(\mathfrak d=s_0d_0/\mu\) for its normalized corrected cut degree. In this
calculation \(B=A_0\) or \(20A_0\), \(\eta=\eta_v\),
\(R=1/\eta\), and \(B\prec R\prec f\). A negligible error without
a subscript is negligible at \(B\). All estimates on arrays are
uniform in the indices before averaging.

\begin{proposition}\label{fp:insert-local}
In the system of Proposition~\ref{fp:restriction-transfer},
with the correction of Lemma~\ref{fp:deep-lift}, the following
rules hold on the common vertical lanes of the two narrow slots.
The operations apply to \(f\)-moderate direct sums. Numerical
degree bounds are stated per copy. For a sum of \(k_1\) copies
the length of the whole object is \(k_1\) in the present units,
and the bounds for an entire copy are multiplied by \(k_1\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item At precision \(f\) the corrected degree admits the flag and
bundle operations of \cite[lines 36598--36641, 39415--39480]{II}.
Specifically we use the degree inequality on induced subobjects
and quotients, integral maps with induced kernels, the direct sum
rule for matrices, and the selectors for degree plus signed
lengths of systems of linear equations with projections. The
selectors apply to internal expectations, reindexings and grids
with the size bounds of \cite[lines 39535--39556]{II}. We use
countable saturation. The upper bound on subdegrees and absolute
whole degree at width zero are negligible at \(B\).
\item Increasing width by \(h\ge0\) makes vertical integral
matrices of cost at most \(h\) integral maps. A prime power
\(q^a\), \(q=2,3\), of normalized logarithm \(h=a\log q/n\)
identifies the source with the corresponding suffix modification
of the target. At common width powers of two
of \(f\)-moderate cost fix each corrected subbundle in
strictification. The depths lie between
\(h/s_{\max}\) and \(h/s_0\). For \(R\)-moderate widths the
modification losses after normalization are \(R\)-moderate and
Lipschitz in the symmetric difference of cuts with
\(R\)-moderate constant. The losses at the two primes add on
the diagonal in two copies. The same rules hold in the presence
of the other modification.
\item The vertical division points with the frames of
Lemma~\ref{fp:frames} satisfy the evaluation and translation
bounds specified below, including the two comparisons of nearby
rows in \cite[lines 3907--3948]{II}. The divisor bounds are
computed with the full set of places of \(K'\).
\end{enumerate}
Consequently the point insertion assertion of
\cite[lines 39212--39244]{II}, in particular
\eqref{fp:insertion-input}, holds with the normalization \(H_0\)
on these slots.
\end{proposition}

\begin{proof}
In (a) the normalization of the upper bounds was checked above.
The operations on paired objects commute with the same
permutation or shear on each of the two components. Separation
and direct sums in Lemma~\ref{fp:deep-lift} therefore give
induced quotients, kernels and the matrix rules by
\cite[source lines 13209--13348 and 13481--13544]{Sha}.
For the choices at each finite stage apply
Proposition~\ref{fp:restriction-transfer}(iii) to the joint
options in the proof of that lemma. Countable saturation is
used only for countably many finitely satisfiable requirements
on the same internal set of options, on the grids of
\cite[lines 8179--8184, 8438--8444 and 39633--39652]{II}. In (b)
the fixed separation is preserved by \(q^a\). The suffix bound
comes from the width windows before maximization over masks.
For example a depth at most \(h/s_0\) can change its normalized
charge by at most \(h\Delta(U,U')\) on changing a cut, where
\(\Delta\) is computed with \(\ell\). The charge itself is at
most \(h\ell(U)\), hence at most \(k_1 h\) on \(k_1\) copies
\cite[source lines 13862--13882]{Sha}. The prime power acts
invertibly at the remote primes and transports the masks.
The diagonal test in (b) concerns the two ordinary prime
modifications on separate summands.

\smallskip
\noindent\emph{Clipping and reductions of good cuts.}
Let \(k\subset K'\) be the field of scalars of \(f\)-moderate
logarithmic height divided by \(n\). For the joint marker group
\(G=E[M]^r\) form the spectral matrix
\(A(a)=\sum_{\chi\in\widehat G}a_\chi e_\chi\) internally,
where \(e_\chi\) are the character projectors. Apply the branch
ring action of \cite[source lines 37036--37043]{Sha} to this
one matrix. The horizontal projector onto \(o\) is central in
that ring and \(A(a)A(b)=A(ab)\) by character orthogonality.
Consequently spectral multiplication commutes with projection.
We have used no bound on the number of characters by a power
of \(f\). The Fourier denominator has negligible cost at \(f\)
\cite[lines 10578--10591 and 39379--39389]{II}.
For one entry \(x\), approximate
\(\operatorname{Arch}(h_{\rm abs}(x)/n)-
(n^{-1}\log^+|x|_w)_w\) by the logarithms of a scalar, where
\(h_{\rm abs}\) denotes ordinary absolute logarithmic
height, and \(\operatorname{Arch}(t)\) has
coefficient \(t\) at infinity and zero elsewhere. The finite
bounds are imposed exactly, with an increase
\((2+\log\operatorname{rd}(K'))/n\) at infinity, by Minkowski's
theorem applied to the fractional ideal. The product formula
bounds the total error. Thus numerator and denominator are
integral with a common moderate upper bound. Taking internal
maxima and assembling the denominators into one everywhere
nonzero spectral array gives the action by localization, as in
\cite[lines 39345--39410]{II}. In particular an array with zero
bound in both directions acts by a bundle isomorphism.

Subtract the value at zero from
\(\max_X\{\mathfrak d(X)-f\Delta(X,U)\}\) to obtain the clipped degree
\(d_f(U)\). Write \(H\) for its negative on flags. The function
\(d_f\) is \(f\)-Lipschitz and supermodular. Nested maximizing
cuts may be chosen by meets and joins. For bounded \(H\)
their integrated penalty bounds the change in \(d_1\) by
\(O(1/f)\), hence the change in squared distance by \(O(B/f)\).
This proves equality of the relaxed heights
\cite[lines 39415--39456]{II}.
Call a cut good if it is \(k\)-invariant and has
\(R\)-moderate clipped degree. These cuts are closed under
meets and joins by supermodularity and the subdegree upper bound.

For a divisor \(D\) of \(R\)-moderate absolute mass, a twist by
\(D\) means changing width by \(t=\deg D\) with a scalar frame
approximating \(\operatorname{Arch}(t)-D\). On a good cut,
\[
                   d_f^D(U)=_R d_f(U)+t\ell(U).
\]
Indeed the normalized suffix depths in (b) differ from \(h\)
by at most \(h(1-s_0/s_{\max})\), negligible at \(R\). The
maximizers in the clipping formula are within
\(O(R^C/f)\) of \(U\) for some standard \(C\), by the raw
upper bound and the penalty. The same holds at zero. Compare
each maximum with the other maximizer and use the Lipschitz
bound in (b). Invariance of a good cut removes the power and
the scalar frame. This also justifies using three on a good cut.
For the diagonal use the direct sum of the two prime power
identifications to express both optimizations in the same
coordinates. The unmodified diagonal is the graph of the identity.
Its degree is obtained from one summand by a shear. The raw
perturbations add there because the two primes are distinct.
The optimizers at the diagonal and at zero are within
\(O(R^C/f)\) of their respective centres, so the Lipschitz
estimate transfers this additivity to the clipped degrees
at precision \(R\) \cite[lines 40194--40219]{II}. It is only
on a \(k\)-invariant good cut that we remove the action of a
power of three. For a general corrected subbundle the invariance
under powers of two in Lemma~\ref{fp:deep-lift} suffices.

We also need a global bound in the inverse direction. Let a
nowhere vanishing spectral multiplier \(g:V\to V(D)\) be integral
and invertible on underlying objects, with \(D\) as above. Apply
the degree inequality to a good cut and to the quotient. The
degree gain of the cut is nonnegative and at most the gain on
the whole copy, so
\[
               0\le d_f^D(gU)-d_f(U)\le t
\]
at precision \(R\). The bounds also apply with \(U\) the
preimage of a good cut, since the multiplier commutes with the
coefficient field and the whole gain is \(R\)-moderate. Thus
goodness is preserved in both directions. Untwisting subtracts
\(t\ell(U)\), with \(0\le\ell(U)\le1\). This bounds the absolute
degree change by \(t\) globally, including for the inverse
\cite[lines 40145--40156]{II}. Local identifications of bars
will only be needed on the collision supports.

For clarity we recall the length used for a reduction here.
In the abelian category of presentations of clipped bundles,
an arrow \(A\to C\) has rank and degree given respectively by
\(c(C)-c(A)+c(\ker(A\to C))\). These quantities are additive
by the length two projective resolution. Quotient by objects
of length zero for \(\deg+(f+1)\operatorname{rank}\), which
dominates rank by the clipping bound. The construction of
\cite[lines 39964--40078]{II} uses precisely induced kernels,
matrix sums and their adjunctions in (a). It preserves kernels
of bundles and induced quotients. For a nonnegative divisor
\(\delta\), the bar \(V(D)/V(D-\delta)\) has rank zero. Its
length is degree, and the reduction of a good cut has length
\((\deg\delta)\ell(U)\) at precision \(R\), by subtraction.

Disjoint bars add at this precision. For the two prime powers
the cokernel of the reduction to both is the quotient by the
sum of the two sublattices. Its length vanishes by the diagonal
calculation. For disjoint \(\delta_1,\delta_2\) and either prime
choose scalars adding to one, the first approximating zero
on the first support and one on the second. A sufficiently deep
power of the chosen prime absorbs the cost of imposing both
approximations. Explicitly allow the error divisor
\(D_q-\delta_1-\delta_2\) of degree at least one, with \(D_q\)
the power divisor. Apply the Chinese remainder theorem at the
finite places and round at infinity in the integral basis after
Minkowski scaling \cite[lines 40221--40246]{II}. The sum of
the two sublattices therefore contains both power sublattices.
Equality of lengths gives the claim, then telescoping gives it
on \(R\)-moderate lists. A local array bounded by the twist
difference lifts on the bar by the same approximation, enlarging
away from its support after splitting between the two primes.
Lifts agreeing through the depth induce the same map. A local
unit equal through that depth to a global multiplier times a
local scalar carries reduced good cuts to the transported
reductions, by scalar invariance, inclusion and equality of
lengths \cite[lines 40273--40310]{II}.

For good cuts \(U,W\) in a common twist this proves, on a
disjoint list of bars of \(R\)-moderate total mass,
\begin{align}
 0&\le\sum_\delta\bigl(
 \ell(\bar U_\delta\cap\bar W_\delta)
             -(\deg\delta)\ell(U\cap W)\bigr)\notag\\
 &\le d_f^D(U+W)+d_f^D(U\cap W)-d_f^D(U)-d_f^D(W)
                  \quad\text{at precision }R .
 \label{fp:insert-excess}
\end{align}
Indeed on the total bar the excess is the colength of the sum
of reductions inside the reduction of the join. It is bounded
by the length of the torsion quotient of the induced bundle
of the join by the sum of the two induced bundles. These
arguments take place on the projected slot itself.

\smallskip
\noindent\emph{The elliptic data in (c).}
All spectral points are on the vertical curve \(E_{K'}\).
Use \(b'\) for the auxiliary torsion point, reserving \(b\)
for the integral direction in \eqref{fp:insertion-input}.
Normalize the local logarithms by \(n\). A bound \(a\) below
means the divisor \(\operatorname{Arch}(a)\) up to a common
error of negligible absolute mass at \(f\). We use the following
estimates of \cite[lines 3602--3634, 3761--3790, 3907--3948,
4092--4113]{II}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At \(p=\sum b_i p_i\) the point multiplier at \(z\)
has bound \(\widehat h(z)/n\), and its inverse has bound zero
for torsion \(z\). The two pencil entries have bound
\(a=\widehat h(z)/(2n)\), with B\'ezout coefficients bounded by
\(-a\) allowing extra depth \(2a\) at either two or three.
Their ratio is a degree two test. The two signed coordinate
tests and \(X(p-2b')-X(4b')\) have zero bounds in both
directions. For products with the same total points and labels,
the ratio is a quotient of polynomials over \(k\) nonvanishing
on the grid. In one elliptic variable with multipliers at most
\(j\) the weighted degrees are \(O(1+j^2)\) for a bounded
number of factors.
\item Take a dyadic \(m\asymp R\) dividing \(D_*\), local to
this proof. Put \(N=m^2,\ w=N/2,\ T=\eta N\). On each complete
fibre over \(z\) the evaluation line is
\[
    w\Theta(t)+P(b',t)+P(p,mt),\qquad mt=z ,
\]
where \(P(\cdot,\cdot)\) denotes the pairing line. Any \(w\)
distinct evaluations among the fibres are coordinates. The
fibre over zero is the core. From one half of the core to a
half of any fibre the evaluation matrix diagonalizes by
changes of basis independent of \(p\) with zero bounds in
both directions. The diagonal entries read the pairing line
at \(z\), and on the other core half they are degree two tests
with zero bounds in both directions. Translation permutes the
core transitively up to scalar units. The row at \(t\) has
bound \(a_t=\widehat h(mt)/(2n)\).
\item For distinct \(s,t\) the collision divisor \(\delta_{st}\)
is the depth of \(t-s\) divided by \(n\), with the exceptional
threshold of \cite[lines 3894--3905]{II}. Its mass is
\(\widehat h(mt-ms)/(nN)\) at precision \(R\). At positive
depth the row at \(t\) agrees with the row at \(s\) multiplied
by a unit of relative bound \(a_t-a_s\), with error bounded by
\(\operatorname{Arch}(a_t)-\delta_{st}\) on the support.
The unit is the gate of \(mt-ms\) with the difference label,
times a local scalar. If \(s\) is on the core one may also
use, through this depth, the ratio of the gates at \(jp\) for
\((m/j)t,(m/j)s\) times a local scalar, for dyadic \(j\mid m\).
The nonscalar factor then has relative bound
\(\widehat h(mt)/(nj^2)\). In both descriptions the local
scalar and its inverse have the complementary opposite bounds.
\end{enumerate}

Here is how the ground field enters these estimates. In (i)
the two pencil sections have no simultaneous zero, with the
exceptional losses controlled by torsion separation. The local
B\'ezout solution uses the larger entry. The correction by
a multiple of the kernel vector can be made over \(K'\)
by rounding in its integral basis with denominator
\(q^{\lceil 2na/\log q\rceil}\), \(q=2,3\), as in
\cite[lines 3696--3728]{II}. The coefficient estimates for
comparison polynomials use fixed Weierstrass coordinates,
the cube identities and the height bounds for the frames.
The finite exceptional set may contain the exceptions for
every conjugate. The constants are uniform because this is
a fixed finite list.

In (ii) the sum of the zeros would be \(-b'-mp\), impossible
for a sum of ordinary points. For diagonalization use
\(\phi=\psi\circ[m/2]\) with \(\psi\) a degree two quotient
defined over \(N_0\). The two cosets of \(\ker\phi\) are the
halves. The sections indexed by \(\hat\phi\alpha=b'\) in
\cite[lines 3817--3882]{II} give the Fourier bases on these
cosets. The pairing with the kernel is perfect, and Fourier
inversion costs only \(\log w/n\) in the exceptional allowance.
By Lemma~\ref{fp:frames} the error of the line \(w\Theta(t)\)
is \(O_F(w/s_*^2)\) before division by \(n\). It is constant
on each fibre because \(m\mid s_*\). The error of \(P(b',t)\)
vanishes since \(s_*b'=0\). Thus the changes along a fibre
retain their exact norms. The same calculation at a single
slot gives the stated row bound.

\smallskip
\noindent\emph{Transport of two evaluation rows on the projected slot.}
We deduce (iii) from the vertical data. We use the bar operations
already proved from (a) and (b) only at the end of the calculation.
Write \(x=\sum_i b_i x_i\in E[M]\), \(p=c_vx\) and
\(z_u=[m]u\) for a sheet \(u\). A label \(y_u\), constant on its
fibre, satisfies \(My_u=c_vz_u\). The core label is zero.
The reading in the pairing line is the isometric trivialization
\[
 P(p,z_u)=P(x,My_u)=P(Mx,y_u)=0.
\]
Here and below the identities of lines use rigidification and the
cube identity. They are isometries by uniqueness under doubling
\cite[lines 2997--3012, 3552--3567]{II}. In particular the quotient
of two readings uses the difference of the labels.

Use \(v\) for a place of \(K'\) (the subscript in the vertical
multiplier \(c_v\) is fixed), \(n_v\) for its normalized local
degree, and \([a]_v=a\) at infinity and zero elsewhere. Let
\(\epsilon_v\) be a common allowance, zero away from the infinite
places and a fixed finite set of rational primes, and bounded there by
\(C_{E,F}(1+\log L_*')^C/n\). It may be increased a fixed number
of times. The exceptional set includes the primes of the fixed
models of \(E,E'\) and \(\psi\), and \(2,3,5,7\). We take maxima
over the fixed conjugate equations. Since the weights over each
rational place sum to one, \(\sum_v n_v\epsilon_v\) is negligible
at \(f\). All inequalities below use one allowance for the entire
array of character labels and columns.

Let \(\sigma_\Theta\) be the rigidified section vanishing at the
origin. For distinct sheets \(s,t\) take
\(\delta_{st,v}=-n^{-1}\log\|\sigma_\Theta(t-s)\|_v\), setting
it to zero at exceptional places below the threshold specified
below. Off the exceptional set a positive depth is exactly
\(-n^{-1}\log|u_0(t-s)|_v\) for the formal parameter \(u_0=-X/Y\).
Addition in the formal group gives the ultrametric inequality
there. At every finite place \(n\delta_{st,v}\) belongs to the
logarithmic value group by Lemma~\ref{fp:frames}. At the exceptional
places the unscaled depth is bounded below by a fixed negative
constant, by comparison with the projective metric. We discard
depths below \(P_0(1+\log L_*')/n\) there for a fixed sufficiently
large polynomial \(P_0\). The product formula and quadraticity give
\begin{equation}\label{fp:row-mass}
 \sum_v n_v\delta_{st,v}
 =\frac{\widehat h(t-s)}n+O\!\left(\sum_v n_v\epsilon_v\right)
 =\frac{\widehat h(z_t-z_s)}{nm^2}
                     +O\!\left(\sum_v n_v\epsilon_v\right).
\end{equation}
For example, if \(z_t-z_s=(M/c_v)\sum_i u_i y_i\) up to
torsion for the directions of \eqref{fp:gram}, then the principal
term in \eqref{fp:row-mass} is
\[
 \frac1T\,\frac{\eta_v\widehat h(z_t-z_s)}n
 =\frac1{T B_s^2}\,
   u^{\mathsf T}\left(\frac{\langle y_i,y_j\rangle_\Theta}{h_*}
             \right)_{ij}u.
\]
This uses the exact scale identity following \eqref{fp:gram}.
A nonzero torsion difference of order dividing
\(D_*L_*'\) has depth zero at the other finite places, bounded
unscaled depth at the exceptional finite places and unscaled
depth \(O_{E,F}(1+\log L_*')\) at infinity. Indeed a sufficiently
small formal disk at a fixed finite place is torsion free by the
linear terms of multiplication, and at infinity use the period
lattice \cite[lines 3538--3550]{II}. Thus for fixed \(s\) the
positive supports for \(t\) in a single fibre are disjoint, also
for any set of sheets differing by \(D_*\)-torsion.

Fix a place of positive depth and abbreviate \(\delta=\delta_{st,v}\).
Use the addition coordinate at \(s\). Outside the exceptional set
take the open formal unit disk. At an exceptional place take radius
\(\exp(-P_1(1+\log L_*'))\) in this coordinate. Choose \(P_1\)
first and then \(P_0\) so that \(t\) is well inside the disk.
The constants can be chosen independently of the place above a
given base place and of the sheets. Indeed multiplication by
integers of size at most \(m\) is nonexpanding on the integral
formal disk. The fixed isogeny has a convergent expansion near
zero with a fixed bound on its linear growth. In the complex
uniformization the growth is \(O_{E,F}(m)\). These bounds and
torsion separation permit one choice of radii since
\(\log m=O(\log L_*')\). Pullbacks of the origin lines by
these maps and their translates have analytic frames with
absolute normalized log norm at most \(\epsilon_v\). Near the
origin use the origin section divided by its parameter. Away
from that chart use the origin section itself. At good places
the image stays in a single residue disk.

In such a frame a scalar analytic coordinate \(A\) of normalized
log norm at most \(\epsilon_v\) on the geometric disk satisfies
\begin{equation}\label{fp:row-disk}
 n^{-1}\log|A(t)-A(s)|_v\le -\delta+O(\epsilon_v).
\end{equation}
At infinity apply the Cauchy estimate on the rescaled disk.
At finite places restrict over the completed algebraic closure
to a smaller closed disk containing both points. Its Gauss norm
bounds the contribution of the positive degree terms by the
supremum times the ratio of the parameter of \(t-s\) to the
radius. Let the radii increase to the chosen one. The coordinate
comparison in \cite[lines 3034--3050, 3996--4011]{II} and the
logarithm of the reciprocal radius cost at most \(O(n\epsilon_v)\)
before normalization. The frames used for the two values are
defined over \(K'_v\).

Write \(H(u)=w\Theta(u)+P(b',u)\). For a solution of
\(\hat\phi\alpha=b'\), use the isometric identity
\[
 H(u)=\Theta'(\alpha+\phi u)-\Theta'(\alpha).
\]
It gives an analytic frame independent of \(x\), of two-sided
bound zero, by the preceding chart construction. In particular
the chart error is independent of \(w\). The cardinal sections
of \(H(u)+P(p,mu)\) have the upper bound zero on the whole
geometric disk. In fact each section used for the Fourier basis
is the quotient of the origin section on \(E'\) at
\(\alpha+\phi u+\psi p\) by its value at \(\alpha+\psi p\).
The latter is separated from zero by its auxiliary torsion
components, and the former has uniformly bounded norm. The
Fourier inverse costs \(O(\log w)\) before normalization, only
at infinity and above two. The input frames on the core have
exact norm one by Lemma~\ref{fp:frames}. This proves the needed
pointwise estimate, including away from the evaluation sheets.

For the variable line \(P(p,m(u-s))\) put \(z=m(u-s)\) and use
\[
 \frac{\sigma_\Theta(p-b'+z)}{\sigma_\Theta(p-b')}
\]
divided by an analytic frame of
\(\Theta(z-b')-\Theta(-b')\) independent of \(x\) and equal to
the identity at \(s\). This gives a frame equal to one at the
centre. The point \(p-b'\) has both auxiliary components, and
the disk was chosen small enough to preserve its separation
from zero throughout. Thus the frame has two-sided bound zero.
Tensor with the preceding frame of \(H\) and the frame of
\(P(p,ms)\) reading as one under \(y_s\). Denote the resulting
analytic frame by \(e(u)\), and write \(e(l)=c_l e_l\) in the
chosen evaluation frame \(e_l\), \(l=s,t\). Then
\[
 \left|n^{-1}\log|c_l|_v-[a_l]_v\right|\ll\epsilon_v,\qquad
 a_l=\widehat h(z_l)/(2n).
\]
Indeed the log norm of \(e_l\) is zero at finite places and
\(-w\widehat h(l)+O_F(w/s_*^2)\) at infinity. The frame error
of \(P(b',l)\) vanishes since \(s_*b'=0\). The remaining error
is absorbed because \(m\mid D_*\) and \(w=m^2/2\).

Let \(\mathscr R_l\) be the evaluation row. Its column for a
cardinal section \(A(u)e(u)\) is \(c_l A(l)\). Subtraction and
\eqref{fp:row-disk} give, entrywise, for \(T_{st}=c_t/c_s\),
\[
 n^{-1}\log|\mathscr R_t-T_{st}\mathscr R_s|_v
        \le [a_t]_v-\delta+O(\epsilon_v).
\]
The multiplier has two-sided local bound \(a_t-a_s\). Reading
the displayed theta quotient at \(t\) uses the label \(y_t-y_s\).
Consequently \(T_{st}\) is the gate for \(z_t-z_s\) with that
label times a scalar independent of \(x\). Only the fixed
\(H\)-frames and the frames of the constant theta line enter
this scalar. On this support the numerator stays separated
from zero, so the gate has two-sided local bound
\(\widehat h(z_t-z_s)/n\) by Lemma~\ref{fp:frames}.
The scalar has the complementary bound by subtraction.

When \(s\) belongs to the core let \(j\mid m\) be dyadic and
set \(u'=(m/j)u\). Now use \(P(jp,u')=P(p,mu)\) and the
theta quotient with arguments \(jp-b'+u'\) and \(jp-b'\).
The reading still uses \(y_l\) since
\((jc_v)(m/j)l=c_vml\). At \(s\) the point \(s'\) is killed
by \(j\), so both auxiliary components of \(jp-b'+s'\)
remain of full order. The quotient after division by a
constant-line frame is therefore another analytic frame with
two-sided bound zero on the disk. Normalize it to agree with
the previous frame at \(s\). The ratio of the two analytic
frames is one there. At \(t\) it is \(T'_{st}/T_{st}\), where
\(T'_{st}\) is the ratio of the two new gates, at \(t'\) and
\(s'\) in that order, times a scalar independent of \(x\).
Applying \eqref{fp:row-disk} to this ratio gives
\[
 n^{-1}\log|T'_{st}-T_{st}|_v
      \le [a_t]_v-\delta+O(\epsilon_v).
\]
Since \(a_s=0\), the same row estimate holds with \(T'_{st}\).
The gate ratio has two-sided local bound
\[
 \frac{\widehat h(t')-\widehat h(s')}{n}
                  =\frac{\widehat h(z_t)}{nj^2}.
\]
The scalar bound is \(a_t-\widehat h(z_t)/(nj^2)\).
Both lower bounds for the gates here concern the collision
support. For the global action it suffices that the gates
are nonzero and their normalized heights are moderate, by
the global upper bounds and the product formula.

Finally the projection to \(o\) acts on coefficient branches,
while the characters and scalar multiplications above act on
the vertical lanes. The maps commute by the vertical action in
Proposition~\ref{fp:restriction-transfer}(i). In branch coordinates the
vertical place is relabelled by \(\sigma^{-1}v\) for
\(\sigma\in D_F\). For every rational place \(v_0\),
\[
 \frac1{|D_F|}\sum_{\sigma\in D_F}\sum_{v\mid v_0}
 n_v\delta_{st,\sigma^{-1}v}
       =\sum_{v\mid v_0} n_v\delta_{st,v}.
\]
Indeed the action permutes the places with their local degrees.
The identity is for vertical divisor weights. It requires no
integral splitting into individual branches at ramified primes.
By the twist and bar calculation above, a row error bounded by
\(\operatorname{Arch}(a_t)-\delta_{st}\) on the support gives
zero on that bar at precision \(R\). The inverse bounds on the
local scalars identify the reductions of good cuts by the two
global transports, using scalar invariance and equality of their
lengths \cite[lines 40273--40310]{II}. This proves (iii) on the
projected slot with the full mass \eqref{fp:row-mass}.

\smallskip
\noindent\emph{Obtaining the invariant representatives.}
We describe the other uses of (a) and (b) to clarify the scope
of the comparison with competitors. A fine energy is integrated
leakage of a test divided by \(2\eta\). For a positive combination
of fine energies, \(H\), or zero, the proximal objectives of
\cite[lines 39519--39629]{II} on score grids are among the
objectives in (a). After clamping to the sum of the Lipschitz
constants, strong convexity makes approximate minimizers Cauchy.
The variance bound and the four point inequality give contraction
in \(\rho\). Joint supermodularity gives order preservation, and
variation by constant shifts gives the input mean trace plus
a fixed constant. Applying this to the meet of two inputs proves
contraction in \(d_1\). Thus a proximal step for commuting tests
does not increase any of their mean costs. For tests with zero
bounds in both directions the height step commutes with the tests.
Applying it at time \(t\) to the test minimizer cannot decrease
the distance penalty to the inputs, by test optimality. The
height variance bound followed by \(t\downarrow0\) therefore
bounds the height at the test minimizer by the mean input height.

For the positive square perturbations here and below, use
\(x^2=\max_b(2bx-b^2)\) on the allowed length interval.
Taking \(b\) on a mesh of size at most \(1/\Omega\) costs at
most \(\Omega^{-2}\) per square, negligible at \(f\).
The mesh indices are joint options and each resulting reward
is affine in the lengths \cite[lines 42147--42151]{II}.
For an invariant centre the actual degree maximizers can be
made invariant as well. Add \(\epsilon\ell^2\) to the grid cut
objective, linearize at its optimal length and then increase the
linear coefficient by \(\delta\). The optimal length increases
by at most \(\delta/\epsilon\). An integral scalar of cost
\(\le\delta/2\) maps the former cut into the new one. Transferring
the escaping part gains \(\delta\) per unit against a suffix loss
of at most \(\delta/2\) by (b). Expansion in the integral basis
with radix a power of two of cost \(\delta/4\) gives the same
inclusion for every integral scalar of moderate cost. Letting
\(\delta\) decrease to zero and clearing denominators proves
invariance \cite[lines 39655--39717]{II}. Saturation on grids,
then successive test steps at sufficiently short times, give
attainment and simultaneous recovery of height and any standard
finite list of tests with zero bounds in both directions. For the latter
use the individual recoveries as competitors, choosing the
inverse times to grow slowly enough that their distance penalties
vanish. Earlier costs cannot increase.

In a given direction all degree two tests finite and nonzero
on the grid have the same relaxed cost on a regular flag.
The proof in \cite[lines 39761--39930]{II} uses only spectral
actions and invariance. Briefly, leakage of any one such test
is bounded by a finite multiple of the basic leakages using
the coordinate polynomials. Two pencils of different classes
give a basis of their product line by the pencil exact sequence.
Consequently the length after both expansions of an invariant
cut depends only on the sum of the classes. The gain for two
successive expansions equals the sum of their relaxed costs
on a simultaneous recovery. Submodularity bounds the combined
second leakage on the first join and meet by twice its original
value, and both still represent the initial flag. Comparing
two decompositions of the same class sum makes each increment
under translation of a class constant. Nonnegativity in both
directions of iteration makes it zero. For a standard finite
list of directions recover the height and three tests of
classes \(2b',-2b',4b'\) in each direction on one representative.
The classes are distinct since the auxiliary torsion order
exceeds six and is prime to six. For any class \(A\), choose
two of the three whose sum differs from \(2A\). The given test
and a test in the complementary class have distinct classes.
Their total gain is already attained, so the first test is
recovered on the same representative. On an internal list of
core letters take an index of maximum discrepancy. It too gives
a test over \(k\), proving uniformity without iterating proximal
steps along this list \cite[lines 39886--39930]{II}.
In particular the fine proximal minimizer
for the mean of these tests represents the unique minimizer of
the relaxed \(J_b\) objective and recovers its energy. For
comparison with all competitors one first tests a recovery of
the relaxed single test minimizer, which is regular by the
proximal bounds. That minimizer is obtained by the same fine
step for one signed test in direction \(b\), comparing with each
competitor's own recovery.

Products of gates of equal total point and label have ratios
moving these representatives negligibly in \(d_1\). For
standard integer forms the bound follows from subadditivity of
leakage under sums and products. For the second transport in
(iii) apply (i) in the single elliptic variable \(p\). The
\(O(j^4)\) monomials of degree \(O(j^2)\) give total leakage
\(O(B^C\eta j^6)\), negligible for \(j\asymp R^{1/10}\).
This is the estimate of \cite[lines 39932--39962]{II}.
The two sections in (i) give the reverse second difference
bound
\[
    H_{zb^\top}(F)+H_{-zb^\top}(F)
                    \le 2H_0^{\rm rel}(F)+2|z|^2J_b(F),
\]
where \(H_0^{\rm rel}\) denotes unshifted relaxed height.
Indeed the row from two copies to the twist of degree \(a\)
has cokernel of negligible length by the two B\'ezout choices
and disjointness. The degree equality now makes the inverse pole
of the opposite twist in the kernel negligible as well. The
identification with that kernel is at precision \(R\)
\cite[lines 40335--40348]{II}.
On a cut the image and inverse image lengths differ from the
initial length by plus and minus the pencil leakage. Untwisting
therefore costs \(2a\) times that leakage. Its integral is
\(2\eta(J_b(F)+o(1))\), and the two flags represent the two
shifts by gate cancellation \cite[lines 40312--40385]{II}.
This proves preservation of regularity and gives the additive
isometric action on regular flags before using the joint bound.

\smallskip
\noindent\emph{From a law of increments to a family of evaluations.}
By this action it suffices to treat \(P=0\). Write
\((z_i,F_i,\pi_i)\) for the atoms with positive weights. Choose
compatible dyadic lifts of the parameters. Define the internal
quantities
\[
 r_i=\eta\widehat h(z_i)/n,\qquad
 r_{ih}=\eta\widehat h(z_i-z_h)/n,\qquad S'=\sum_i\pi_i r_i .
\]
Symmetry in the free module and the parallelogram law give
\(\sum_h\pi_h r_{ih}=r_i+S'\) exactly, before any rounding of
heights. The formula survives torsion translation.

Take one complete fibre for each atom and the core. Translate
the bases independently by uniform \(Q\)-torsion, with \(Q\)
dyadic of order \(D_*^{1/8}\), adjusting the labels by
\(MQ\)-torsion. Lift each base translation through multiplication
by \(m\) to \(E[mQ]\). Subtract the same lifted core translation
on every sheet, so all pairwise differences and depths are
preserved.
The master denominator accommodates the divisions by \(m\)
and the label adjustments \cite[lines 40449--40455]{II}.
Two sheets in distinct noncore fibres \(i,h\) have collision
mass \(r_{ih}/T\) and a core and a noncore sheet have mass
\(r_i/T\), to precision \(R\). Delete the places at which
a third fibre also meets either endpoint. Given the first two
translations, at a fixed place at most \(N\) of the \(Q^2\)
translations of a third fibre can contribute, by torsion
separation. Thus the expected total mass deleted is at most
\(O(N/Q^2)\) times the total mass. This is \(R\)-negligible
even summed over all pairs. We may choose distinct bases with
this bound, since coincidence has probability \(O(N/Q^2)\).
All bars incident to a given sheet are now disjoint.

Recover the height and tests after the insertion of
\(z_i b^\top\) on \(F_i\), transporting also by the torsion
factor. Write the resulting flag as \(g_i U_i\), with \(g_i\)
the gate for the translated point. Then \(U_i\) represents
\(F_i\). We may use good cuts by unbiased rounding to mesh
\(\asymp R^{-6}\), the height bound and the subdegree upper
bound. Set
\[
 W_i=\frac{\pi_i}{\tau}(U_i-B),\qquad A_i=g_i W_i,\qquad
 n_i=\lceil2BT\pi_i/\tau\rceil .
\]
Choose \(n_i\) sheets without replacement on fibre \(i\),
independently over fibres. At each impose the upper cut of
\(A_i\) at an independent uniform threshold in \([-n_i/T,0]\).
Call the flag with scores zero on the cut and \(-1\) on the
quotient \(D_i\). In pairings against any fixed flag and in
flag degrees, integrating \(D_i\) over this interval restores
\(A_i\). The number of records is \(O(BT)=o(w)\).

\smallskip
\noindent\emph{Comparison of the two optimizers.}
Write \(\mathcal U_0,\mathcal U\) for the core code before and
after the conditions. On flags \(Z=\bigoplus_s Z_s\) split over
the \(N\) core sheets, with summed length for the pairing, put
\begin{align*}
 L_{\rm rec}(Z)&=-\|Z\|^2/(2N)
                  +\langle1_{\mathcal U}-1/2,Z\rangle/T,\\
 L_{\rm det}(Z)&=-\|Z\|^2/(2N)
                  +\langle1_{\mathcal U_0}-1/2,Z\rangle/T
                  +\sum_i\operatorname{avg}_s\langle W_i,Z_s\rangle .
\end{align*}
The comparison in \cite[lines 40525--40892]{II} is a calculation
on the underlying strict objects. We give its details to indicate
why competitors may depend on the sampled conditions. Average
under changes of sign on the summands. The maximizers are
barycentres for the resulting positive pairings. Invariant
approximants can be chosen by adding an arbitrarily small
positive sum of squared cut lengths. The meet and join of a
maximizer and its transform would otherwise improve the sum.
Invariance under signs and multiplication by \(1/2\) forces
splitting. The objective gap is at least the squared distance
divided by \(2N\). Core translation makes the deterministic
maximizer a repeated flag \(Y\). In the Fourier bases of (ii)
the trace of a repeated cut on the code is the sum of
\(\ell(U\cap a^{-1}U)\) for the core letters \(a\).
Centering subtracts \(w\ell(U)\) and \(2w\eta=T\).
Consequently \(Y\) maximizes
\[
       -J(Y)+\sum_i\langle W_i,Y\rangle-\|Y\|^2/2,
\]
where \(J\) is the mean fine test cost of the core letters.
To see that the maximum is unrestricted, substitute
\(X_*=\tau Y+B\) in this objective. Up to a constant and a
positive factor this gives the negative of the fine proximal
objective for \(J\) with centres \(U_i\) and weights \(\pi_i\).
Its unrestricted minimizer has \(k\)-invariant approximants by
the fine proximal bounds above. The repeated cut trace formula
applies to these approximants as well as to \(Y\), so comparison
with them gives the full maximum \cite[lines 40615--40627]{II}.
Thus \(X_*=\tau Y+B\) represents the minimizer in
\eqref{fp:insertion-input} and recovers \(J_b\) there.

Let \(Z_{\rm rec}\) denote the random maximizer. With \(k_0\)
conditions its scores lie in \([-k_0/T,0]\). In fact imposing
zero at all the sampled sheets leaves any \(w-k_0\) core
coordinates determining the word. Averaging the resulting
intersection bound over such subsets gives the constant
maximizer \(-k_0/T\). The unrestricted code gives zero and
monotonicity gives the claim. Removing one condition increases
the maximizer, with mean trace increase at most \(1/T\), since
the code length increases by at most one. The same bound holds
for its mean \(d_1\) change.

For a prefix of the conditions and a fresh sheet take the
image filtration there of the prefix code restricted by the
core cuts of \(Z\), where \(Z\) is either maximizer or the
maximizer after removal. The trace of this filtration equals
the mean trace of \(Z_s\) up to negligible error, uniformly in
the sheet. Here is the numerical argument. Twist the evaluation
line by \(a\) times the fresh point for
\(|a|\le d'=\lfloor w/3\rfloor\). Any \(w+a\) other sheets
give coordinates, since the added divisor is ordinary.
The coordinate maps and their inverses act on strict objects.
In a cardinal section the remaining zero is fixed by the
required sum of zeros, and the formula as a product of
translated theta sections has moderate normalized height by
quadraticity and the local logarithm bounds. The extra twist
is divided out at the other sheets
\cite[lines 40710--40752]{II}. Let \(I_a\) integrate the
constrained cut lengths over a common score box with lower
end \(q_-\), and \(t=\operatorname{avg}_s\tr Z_s-q_-\).
Then
\[
        I_a\le(w+a)t,\qquad 0\le wt-I_0\le TB^C .
\]
The first follows by projection and averaging. For the second,
the centred pairing of the full code is nonpositive. At a
maximizer comparison with the zero flag bounds its negative
by \(TB^C\), since each of \(O(BT)\) conditions changes
the pairing by \(O(B)\) and the extra deterministic pairings
are \(B\)-moderate. This bound holds for each prefix.
The increments \(I_a-I_{a-1}\) are ordered whenever their
indices differ by at least two. Multiplication by an elliptic
function with that exact pole order at the fresh point maps
the earlier quotient injectively into the later one, respecting
the other conditions by \(k\)-invariance. Such functions are
monomials of pole order \(2u+3v\) in translated Weierstrass
coordinates. Summing on both sides of zero and allowing one
missing neighbour gives
\[
 |I_0-I_{-1}-t|\ll (T+1)B^C/w .
\]
Evaluation at the fresh point has kernel the preceding code,
so this proves the trace estimate. Simple invariant approximants
suffice by contraction under passage to a subquotient.

The image flags before and after removal are ordered. Hence
the trace estimate and \(1/T\) bound permit removal in their
pairing with the record flag. Conditional on the remaining
sample the deleted sheet is uniform among unused sheets and
its threshold is independent. On either half of a fibre,
the joint image of the filtered prefix code lies in the sum
of its individual images. Its integrated length is \(I_0\).
Summing over the halves, the trace estimate makes the total
deficit \(O(TB^C)\), negligible per sheet, and the same holds
on the core against the split flag \(Z\). The excluded sheets
have negligible proportion. The transition between the two
halves carries repeated \(W_i\) to repeated \(A_i\) up to
negligible mean \(d_1\) by (ii) and gate cancellation. Thus
after restoring the maximizer the expected change of the code
pairing for one record equals
\[
     \frac{T}{n_i}\E\operatorname{avg}_s\langle Z_s,W_i\rangle
\]
up to negligible error. Summing over records and dividing by
\(T\) is allowed since \(\sum n_i/T=O(B)\). The left side
telescopes as the same maximizer is used for every prefix.
It follows that \(L_{\rm rec}-L_{\rm det}\) has negligible
expectation at both maximizers. Adding their gap inequalities
proves
\begin{equation}\label{fp:insert-distance}
      \E\operatorname{avg}_s\rho^2((Z_{\rm rec})_s,Y)
                           =_B0 .
\end{equation}

\smallskip
\noindent\emph{The arithmetic comparison.}
Fix a dyadic \(j\asymp R^{1/10}\) dividing \(m\). For a core
sheet \(s\) and a record \(t\) in fibre \(i\), use the small
gates \(b_s,b_t\) of (iii) at this \(j\). At precision \(f\)
impose on the core bar the actual reduction of the global
pullback \((b_s/b_t)(A_i)_q\), where \(q\) is the sampled
threshold. At precision \(R\) this agrees with the transported
record cut by (iii), including the local scalar correction
\cite[lines 40912--40935]{II}. Subtract from \(d_f\)
the length of the image modulo all these conditions, and call
the resulting degree \(d_{\rm mod}\). In the abelian category
this is the degree of the kernel. Intersecting two kernels
gives the kernel for the meet and their sum lies in that for
the join with torsion quotient. Hence \(d_{\rm mod}\) is
supermodular. Its increments lie between minus \(f\) times the
rank increment and the original degree increment. It is
Lipschitz and invariant under signs on the core summands.

The evaluation from the first core half to a sheet in fibre
\(i\) becomes integral with target twist of degree
\(wr_i/T=\widehat h(z_i)/(2n)\) by (ii). Take the map to the
sum of these twisted record quotients. Interpolation makes its
cokernel torsion. Its kernel identifies with the subcode on
the core, since projection onto the input half and extension
to the core are integral in both directions. It satisfies the
core bar conditions to precision \(R\) by the row congruence
in (iii).

At a collision between two records transport the two reduced
cuts to \(U_1,U_2\) on the same bar \(D\). The difference map
\[
       (D/U_1)\oplus(D/U_2)\longrightarrow D/(U_1+U_2)
\]
is surjective and kills the evaluation image. These quotient
lengths add because the bars incident to each sheet have
disjoint supports. More explicitly, form the image and cokernel
of the evaluation in the abelian category first, and map the
record quotients jointly to the bar quotients. The difference
of the lengths of the two images there is at most the original
cokernel length. At precision \(R\) the whole source fills
the bar quotients and the evaluation image maps to zero by
the row congruences. This justifies summation even when several
conditions involve the same sheet. The reduction of a sum
contains the sum of the reductions. Thus each saving is at
least the generic colength of the sum times the bar mass.

For a record of colength \(c\), subtracting half the modified
whole degree contributes \(Ncr_i/(2T)\), which cancels the
twist \(wcr_i/T\) of its quotient. For two records the generic
colength just found is the pairing of their binary flags
after transport by the difference gate in (iii). The factors
from averaging the thresholds and summing pairs are
\[
          T^{-1} n_i n_h\,\frac{r_{ih}}T
                          \frac T{n_i}\frac T{n_h}=r_{ih}.
\]
Cancelling the transported gates therefore gives, up to
negligible error,
\begin{equation}\label{fp:insert-lower}
 \frac{\E d_{\rm mod}(1_{\mathcal U}-1/2)}T
       \ge -\sum_i H(A_i)+\sum_{i<h} r_{ih}\langle W_i,W_h\rangle .
\end{equation}
This is the lower degree calculation of
\cite[lines 40894--41044]{II}. In particular the mass here is
computed on the entire vertical divisor of a pair of sheets.

Concavity on flags gives
\[
      d_{\rm mod}(Z_{\rm rec})/N
               \ge d_{\rm mod}(1_{\mathcal U}-1/2)/T .
\]
Indeed \(Z_{\rm rec}\) is the barycentre of the sign translates
of \(N(1_{\mathcal U}-1/2)/T\). After \(h\) successive geodesic
averages of independent translates the degree is at least their
common degree and the expected squared error from the barycentre
is at most the orbit variance divided by \(h\). This follows by
the squared distance comparison at fraction \(1/h\) and the
variance inequality. The logarithm of the number of paths
is at most \(hN\log 2\). Thus \(h\) may be taken sufficiently
large at precision \(f\) to use the Lipschitz bound, as in
\cite[lines 41055--41102]{II}.

Round simple invariant approximants to \(Z_{\rm rec}\) in its
nonpositive box on mesh \(\asymp R^{-6}\), preserving degree
up to negligible loss by common unbiased rounding. All the
resulting cuts are good. Indeed the collision mass per core
sheet is \(B\)-moderate, and the unaveraged subcode degree
is bounded below at \(R\) by the kernel calculation. The
preceding inequality bounds ordinary degree from below at
\(R\) as well. The subdegree upper bounds and the mesh give
the individual assertion. Denote the rounded components by
\(Z_s\). Their expected mean \(H\) is \(B\)-moderate by
\eqref{fp:insert-lower} and the per sheet mass bound. By
\eqref{fp:insert-distance} we can fix one component \(Z\)
of one sample negligibly close to \(Y\), with
\(H(Z)\le \E\operatorname{avg}_s H(Z_s)\) up to negligible
error. In fact discarding distances above the fourth root of
the mean square error removes at most its square root in
probability and \(H\) has negligible negative part.

On split flags the correction to ordinary degree is the sum
of the pairings on the core bars with the imposed record flags.
This includes the bottom score times the whole modification.
We may replace \(Z_s\) by \(Z\) in the averaged pairings.
Reduction preserves marginal lengths up to the mass factor,
and reduced intersections contain the reductions of intersections.
Thus the total change is bounded by a \(B\)-moderate multiple
of \(\E\operatorname{avg}_s d_1(Z_s,Z)\). Averaging each
threshold leaves for fibre \(i\) the expression
\[
       \frac TN\operatorname{avg}_{t}\sum_{s}
              \langle\bar Z,\overline{(b_s/b_t)A_i}\rangle_{st},
\]
where \(b_t,b_s\) are the two smaller gates of (iii) and \(s\)
runs over the core. Use the same \(j\) as in the definition
of \(d_{\rm mod}\).
The pulled point and label of \(b_s\) are zero, so gate
cancellation removes \(b_s\) with negligible error. The flags
at fixed \(t\) are now independent of \(s\).

Apply \eqref{fp:insert-excess} at each pair of thresholds on
the disjoint bars indexed by \(s\) for this \(t\). The integrated
upper error is \(O(B^C(1+R/j^2))\). Indeed the join and meet
have negligible degree upper bounds, the integrated negative
degrees for \(Z,A_i\) are \(B\)-moderate, and the inverse pole
of \(b_t\) costs at most \(r_i/(\eta j^2)\) by (iii) and the
global degree bound for the inverse proved above. Integrating in the other threshold costs only
the score range. The prefactor \(T/N\) makes this error
\[
                  O\bigl(B^C(R^{-1}+j^{-2})\bigr)=_B0 .
\]
This is where the second row comparison is needed. The \(N\)
masses \(r_i/T\) leave \(r_i\) after normalization. The total
point and label of \(b_t\) agree with those of \(g_i\). Gate
cancellation and the choice of \(Z\) give the upper bound
\[
 \frac{\E d_{\rm mod}(Z_{\rm rec})}N
              \le -H(Z)+\sum_i r_i\langle Y,W_i\rangle
\]
up to negligible error. The estimates use the good cuts of the
rounded flags, as in \cite[lines 41104--41197]{II}.

\smallskip
\noindent\emph{Cancellation before passage to the limit.}
Combining the two degree bounds gives
\[
  \sum_i H(A_i)\ge H(Z)-\sum_i r_i\langle Y,W_i\rangle
                    +\sum_{i<h}r_{ih}\langle W_i,W_h\rangle
\]
up to negligible error. Set \(V_i=U_i-B,\ V_*=\tau Y\).
Differentiating the deterministic objective along multiples
of \(Y\) gives
\(\E\langle V_i,V_*\rangle-\|V_*\|^2=\tau J(X_*)\).
In the polarization identity for two independent indices
\(i,h\), use \(\E_h r_{ih}=r_i+S'\) to cancel the squared
norms of \(V_i\). The last two terms after multiplication
by \(\tau\) then equal
\[
 S'J(X_*)+
 \frac{\E[(r_i+S')\rho^2(U_i,X_*)]}{2\tau}
             -\frac{\E[r_{ih}\rho^2(U_i,U_h)]}{4\tau}.
\]
All remaining distances have finite standard part. Consequently
\(H(Z)\) is bounded and \(\tau Z+B\), clamped to the cap,
represents the relaxed minimizer with height at most
\(\tau H(Z)\) up to negligible error. By recovery the standard
part of \(\tau\sum_i H(A_i)\) is the expected inserted height.
This proves \eqref{fp:insertion-input} at \(P=0\), and common
insertion gives the general case.

Finally use opposite increments at the same flag and let the
penalty time tend to zero. The last term vanishes and lower
semicontinuity gives the reverse of the pencil inequality.
After subtraction of the diagonal quadratic terms the equalities
give midpoint affinity separately in each column. On the finite
dyadic span the remainder is therefore multiaffine. Any leading
term of degree above two would take both signs by restriction
to the variables of one leading monomial, contradicting
nonnegativity along rays. Along null directions the nonnegative
affine restriction is constant. This gives the asserted quadratic
law on the Euclidean images \cite[lines 41246--41274]{II}.
\end{proof}

To see why regular competitors suffice for the height envelope
at a regular centre, take an invariant recovery at a minimizer.
Apply the proximal step for the sum of the two signed tests in
each coordinate, at time \(\delta>0\), to this recovery and
to a simultaneous recovery at the centre. Comparison with the
latter bounds the test costs at the first output for fixed
\(\delta\). The step preserves invariance and does not increase
height. The centre moves by at most \(\sqrt{2\delta J}\), where
\(J\) is its total test cost. Contraction therefore gives regular
competitors whose distance to the centre exceeds the minimizing
distance by at most \(\sqrt{2\delta J}\). Let \(\delta\) decrease
to zero. The argument also works after a fixed insertion, by
its isometry and preservation of regularity.

For a coordinate direction \(b\), the displacement variational
bound of Section~\ref{fp:sampling} and
Proposition~\ref{fp:register-to-pool} gives the lower
bound for the envelope of its energy at the family member
\(Y(h,v,C)\). With penalty \(\rho^2/(2\tau)\) this bound is
\[
   \min_{q\in\R}\big\{v b^\top C b\,e^{-q}+q^2/(6\tau)\big\}.
\]
For the matching upper bound change \(v\) to \(v e^{-q/3}\) and
\(C\) to \(C^{1/2}\exp(-2q\Pi/3)C^{1/2}\), with \(\Pi\) the
orthogonal projection onto \(\R C^{1/2}b\). The squared matrix
distance is \(q^2/9+2q^2/9\), and the upper displacement estimate
gives the first summand. This comparison uses the lower bound
over all strict representatives before relaxation. It proves
coordinate calibration, including the value at the centre by
letting \(\tau\) decrease to zero. Directions \(b_i\pm b_j\)
need only the upper estimate. The deep representatives are
invariant under the allowed field of scalars by denominator
clearing. These checks give the hypotheses of
\cite[Calibration of shifted height, lines 39283--39303]{II}.
Its proof, lines 41286--41579, takes place on the metric
components and uses the joint insertion inequality to pass
from the coordinate bounds to arbitrary competitors.

Write \(u=k/B_s\) for a constant insertion time. The normalized
canonical Gram matrix of the inserted columns is
\((\operatorname{st}u)^2 I_r\), using the absolute height and
the orthonormalization of \cite[lines 41817--41838]{II}.
Consequently the shifted formula on the family is
\(v(\operatorname{st}u)^2\Tr C\) on the low slot. For
\(C=c I_r\) the infimum over the whole capped space with
penalty \(\lambda'\rho^2/2\), \(\lambda'>0\) standard, is
\begin{equation}\label{fp:scalar-envelope}
 \mathscr L_{\lambda'}(j)=
 \min_{\xi,\zeta\in\R}
 \left\{ j e^{\xi+\zeta}
       +\frac{\lambda'}2\left(\xi^2+\frac r2\zeta^2\right)\right\},
 \qquad j=r c v(\operatorname{st}u)^2 .
\end{equation}
Indeed averaging the logarithmic changes of the \(r\) column
eigenvalues decreases both the trace and their squared norm.
The thin slot has the same boundary value as \(h\downarrow0\).

\subsection{Calibration with unrestricted competitors}\label{fp:calibrate-section}
Write \(D_u\) for the return after insertion of the table
\(u=(u_i)_i\) on the spectator axis. At a fixed arithmetic
index set
\[
 j_i=rcv u_i^2,\qquad p_0=\operatorname{st}\operatorname{avg}_i j_i,
 \qquad
 \sigma_0^2=(1+2/r)\operatorname{st}\operatorname{avg}_i j_i^2.
\]
The averages precede standard parts. Suppose the entries are
uniformly bounded. Let \(H\) be the relaxed low height, defined
by taking the infimum of standard parts of \(H_0\) on subbundle
representatives at infinitesimal distance. We claim that
\begin{align}
 H(D_u)&=p_0,\label{fp:table-height}\\
 -d_0(Z)/\nu&\ge p_0-\sigma_0\rho(Z,D_u)
                       -\text{an infinitesimal} .\label{fp:anchor-support}
\end{align}
The second assertion is for every subbundle flag \(Z\) of cap
\(20A_0\). The first admits recovery already at cap \(A_0\).

To prove this, compute the negative of the minimum of
\(H_0+\lambda'\rho^2(-,D_u)/2\) on a common fine score grid.
Call this maximum \(M(u)\). The step objectives are a positive
multiple of cut degree plus linear lengths and nonnegative
multiples of intersections with comparator cuts. They have
nested maximizers by supermodularity and decreasing increments.
Monotone unbiased rounding with a common threshold preserves
expected degree and changes the penalty infinitesimally, so the
negative standard part of \(M(u)\) is the relaxed envelope.

The integral spectator permutations and sector projections in
the return construction act on the lanes and commute with the
label projection. Given two tables \(u,u'\), swap their entries
on an arbitrary allowed subset of the axis to get \(v,v'\).
On two copies the corresponding integral exchange preserves the
doubled unshifted return in strictification. It intertwines the
shifted centres after clearing their common denominator.
Transport the direct sum of the two maximizing flags and then
grade by the copies. Separation increases the sum of degrees
weakly, and intersections with the split comparator can only
increase in total length. Thus the sum of the two objectives
cannot decrease. Reversing the swap proves
\[
                   M(u)+M(u')=M(v)+M(v').
\]
In particular this argument does not impose sector splitting
on competitors. Take a uniform cyclic index \(i\) and initially
fill every position with \(u_i\). At the step for bit \(b\)
of the position, swap on the subset having that bit set with
the table indexed by \(i+2^b\) at the same stage, retaining
the first output. In the sum over \(i\), the expected value of
the retained output is unchanged: equivalently the swap identity
makes the increment on this subset independent of the entries
on its complement, and the inputs on the subset are permuted.
This last observation follows by comparing each replacement on
the subset with the same replacement against a fixed complement.
After all bits have been processed the table is a cyclic translate
of \(u\). The number of steps is moderate by the spectator size
bound \cite[lines 42348--42399]{II}. Permutation invariance gives
\[
        M(u)=\operatorname{avg}_i M((u_i)_{\rm constant}).
\]
For constant tables \eqref{fp:scalar-envelope} holds uniformly
up to infinitesimal error, by choosing an index of maximum
discrepancy on the internal alphabet. It follows that the
envelope at \(D_u\) equals
\(\operatorname{st}\operatorname{avg}_i\mathscr L_{\lambda'}(j_i)\).

The tangent inequality for the exponential and completion of
the two squares in \eqref{fp:scalar-envelope} place this envelope
in \([p_0-\sigma_0^2/(2\lambda'),p_0]\). Nonnegativity forces
near minimizers to approach \(D_u\) as \(\lambda'\to\infty\).
Lower semicontinuity and attainment give \eqref{fp:table-height}
and its recovery. For \(R=\operatorname{st}\rho(Z,D_u)<\infty\)
the height loss is at most
\(\sigma_0^2/(2\lambda')+\lambda'R^2/2\). Taking the infimum
over standard \(\lambda'>0\) gives \(\sigma_0 R\), including
the cases \(R=0\) or \(\sigma_0=0\). Dividing the lower bound
by \((1-e^{-l})/l\) changes it infinitesimally. For unbounded
distance the lower bound is automatic from the subdegree
estimate, also when \(\sigma_0=0\), since then \(p_0=0\).
This proves \eqref{fp:anchor-support}. For
\(\sup_i|u_i|\le C_1\varepsilon\) the slope is at most
\(rcv\sqrt{1+2/r}\,C_1^2\varepsilon^2\). The estimate holds
at each fixed tangent parameter, before taking its limit.

\paragraph{Balancing the recovery and the references.}
The preceding deep lift need not itself realize a relaxed
height. For the anchor add to \(-d_{\rm pair}/\nu\) a positive
infinite multiple of \(\rho^2(-,D_u)\), growing slowly enough
to be \(g\)-moderate and to cost infinitesimally on a recovery
in \eqref{fp:table-height}. Optimal masks of nested cuts can
be chosen nested by intersecting the smaller mask and joining
the larger one, using submodularity of the charge. Thus the
paired infimum is at most \(p_0\) up to infinitesimals.
The bound \eqref{fp:anchor-support} forces any near minimizer
to recover \(p_0\) at infinitesimal distance. We use cap \(2A_0\)
to allow rounding.

For an ordinary reference the objective is instead
\[
 P_X(F)+g\,\E_{\rm cmp} (|F-O|-t_0)_+,\qquad
 P_X(F)=-d_{\rm pair}(F)/\mu+\lambda\rho(F,X)^2/2 .
\]
Here \(O\) is the specialization of the base response, \(X\)
is the inserted comparator and \(t_0=O(\varepsilon/\beta')\)
is the margin for the full list with activation one. The
expectation uses the horizontal law, the squared distance the
ordinary law. Both problems on a uniform score grid have the
same form of step objective as above, now with positive
intersection terms on the masks too. We spell out how to
obtain balance of the maximizers.

Choose an intermediate precision \(P'\) strictly between
\(J'\) and \(R_0\) with power gaps. The desired precision is
\(P'\) for the anchor and \(J'\) for the ordinary references,
whose opposing masks have the stronger \(P'\) balance. Take
\(S'\) with power gaps above the desired precision and below
\(R_0\), also below \(P'\) for the references. After rescaling
the step objective to have coefficient one on degree, increase
the coefficient of the combined cold and mask length from zero
to \((S')^{-1/4}\) by steps \(\asymp(S')^{-1/2}\).
The maximizing lengths are monotone and the sum of their ranges
over score steps is \(J'\)-moderate. Some adjacent slopes give
negligibly different lengths at the desired precision on every
step. Translating the lower mask by a power of two of
\(S'\)-moderate cost loses negligibly at \(S'\) by the averaging
range in \eqref{fp:mask-charge} and the opposing balance.

For an integral scalar \(a\) of cost at most
\(\kappa=k\log 2/n\asymp1/S'\), transfer the part escaping the
upper maximizer under \(a/2^k\) from the lower to the upper one.
This means taking the inverse image in the source and adjoining
the image in the target. The transferred subquotients are
isomorphic. The width change making the map integral costs
at most \(\kappa/s_{\min}\) per unit of cold length by the
suffix bound. The lost intersections inject into the new ones
modulo comparator leakage, and the length terms cancel apart
from the slope difference. Thus optimality gives
\[
 ((\text{slope difference})-\kappa/s_{\min})
      \,(\text{combined length transferred})
             \le \text{an error negligible at }S'.
\]
This is the twist comparison of \cite[lines 37919--37961]{II}
on each label. The coefficient is \(\gg(S')^{-1/2}\). Using
\(a=2^k\) first identifies the two masks to the desired precision.
Expansion in the integral basis in radix \(2^{\lfloor k/2\rfloor}\)
then gives the same inclusion for every scalar of \(J'\)-moderate
cost. The basis bounds ensure that each digit is allowed,
and its power of two is absorbed by the mask translation.
For the list of lifted units, sum a uniform random subset.
Toggling the bit of a prime changes the sum by its lift up to
sign on every group above that prime. The leakage of the
difference is at most the sum of the two leakages. Taking
expectations and then summing with the place weights proves
simultaneous balance. Grading the recovery by sectors preserves
balance and improves degree weakly, without increasing distance
to the split representative.

Lemma~\ref{fp:sweep-transfer} below supplies the preliminary
comparison of \cite[lines 38310--38326]{II}. Its proof up to
the choice of ordinary references uses only the two anchor
recoveries. Specifically
one needs a paired test of cap \(10A_0\), \(A_0\)-moderate degree
and excess negligible at \(g\), together with the shift estimate
for the base response. These concern the sweep with zero ordinary
scores. Comparing with this test bounds the penalized objective
at \(A_0\). The lower bound for the unpenalized objective therefore
makes the excess negligible at \(A_0\). The cap bounds the second
moment of the excess by \(20A_0\) times its first moment. Since
the base response specializes infinitesimally close to the
inserted centre, conversion from horizontal to ordinary length
gives the claimed \(O(\varepsilon/\beta')\) distance. The
sector grading is allowed here too: take the join of the sign
translates of the base response, which changes the excess
negligibly at \(g\) by the response comparison. It splits by
sectors, so grading can only increase the relevant intersections.

\paragraph{Changing the insertion scale.}
We give two consequences of the estimates for the projected
gates. These are the comparisons in \cite[lines 31275--31323,
31548--31621 and 33719--33795]{II}. They will also be used on
the storage copy. For a dyadic integer \(b\ge1\) moderate at \(f\)
replace the multiplier \(c_v\) by \(bc_v\), keep the label
\(ky_i\) on axis \(i\), and change the inserted point to
\[
      z_{i,k,b}=k\frac{M}{bc_v}y_i .
\]
This is allowed since \(M/c_v\) is a power of two whose logarithm
dominates every standard multiple of \(\log f\). We have
\(b z_{i,k,b}=kz_i\) and \(M(ky_i)=c_v b z_{i,k,b}\).
Thus the sums of the pulled points and of their labels agree for
two products with the same signed sum of shifts. By
\eqref{fp:gram} the individual heights satisfy
\[
 \widehat h(z_{i,k,b})/n
      =\frac{(k/B_s)^2}{\eta_v b^2}(1+o(1)).
\]
The numerator budget is at most \(r\) times the displayed
principal term in the residue, and the denominator has cost zero.

For a bounded number of factors put \(b_*=\max b\) over the
products. On constant tables the ratio on one axis is a quotient
of two nonvanishing Weierstrass polynomials of weighted degree
\(O(b_*^2)\) by the cancellation of points and labels
\cite[lines 11444--11482]{II}. Their coefficients act as vertical
scalars on the selected branches. After using the cubic equation,
each polynomial is a sum of powers of a basic test \(T\), with
coefficients linear in the ordinate. Restrict a cut \(V\) so
that its ordinate and the coefficient multiples lie in \(V\).
The scalar losses vanish by invariance and the ordinate loss is
bounded by the two basic losses \cite[lines 11484--11490]{II}.
Both images now lie in the same sum
\(\sum_{j=0}^{O(b_*^2)}T^j V\). The increment at step \(j\)
is at most the defect of \(TV\) modulo \(V\), by passing to
the quotient by \(T^{j-1}V\). Restoring the trimmed pieces
costs at most twice their length. Integrating and applying the
basic displacement estimates on each axis gives, for a return
with parameters \(v,C\),
\begin{equation}\label{fp:coarse-gate}
       d_1\big(\mathcal M^{(1)}Y,\mathcal M^{(2)}Y\big)
        \ll v\Tr C\,\eta_v\operatorname{avg} b_*^2 .
\end{equation}
Here each \(\mathcal M^{(i)}\) denotes a product of insertions
or their inverses with the indicated signed shift. For variable
tables the average follows by exchanging entries on a spectator
subset of two copies, as for \eqref{fp:table-height}. In this case
the statistic is the intersection length at a pair of thresholds.
The operators respect both summands and so do their inverses.
The exchanges preserve their summed lengths, and the binary
averaging argument passes to the integral of the thresholds.
This argument uses only the spectator permutations. They commute
with selection of the distinguished label.

\subsection{Local lifts and the four shifts}\label{fp:motion}

Use the original return flags of Lemma~\ref{fp:sample-lemma}
and Proposition~\ref{fp:register-to-pool}. These are fixed
before the choice of a layout. The group of horizontal
places above a fixed \(w\mid p\) of \(N_0\) has weight
\(\lambda_w\geq1/[N_0:\Q]\), independently of \(K'\).
We average over its finer places with conditional weights
\(n_{\mathfrak w}/\lambda_w\). At each such place take all vertical
components belonging to the indicated label.

For a simple crossing from \(o\) to \(o\), let \(\sigma\) denote
the low branch and \(\gamma=\Phi_{\mathfrak w}\sigma\) the high
branch. Both lie in \(D_F\). Write
\(\mathfrak u=\sigma^{-1}\mathfrak w\) for the vertical place.
Then
\[
 \gamma=\sigma\Phi_{\mathfrak u},\qquad
 \mathfrak u|_F=\mathfrak w|_F=v,\qquad F_v=\Q_p .
\]
On the special fibre the \(p\)-power Frobenius \(T\) is an
endomorphism of the given equation, and
\(T(\gamma^{-1}y_i)=\sigma^{-1}y_i\) after reduction at
\(\mathfrak u\). Thus in the comparison of the horizontal and
vertical gates the two twists agree on the special fibre.
The \(M\)-th power of the ratio of their rigidified
trivializations is fixed by \(My_i\), independently of the branch.
Two lifts with the same reduction and the same \(M\)-th power
coincide modulo every \(p^e\), since multiplication by \(M\)
is invertible on successive quotients of the principal units.
This verifies the branch independence at a fixed vertical place
required in \cite[lines 29781--29907]{II}.  The local endomorphism
matrices may depend on \(\mathfrak u\). Use the identity at unused
places and lift them together by
\[
     \mathcal O_{K'}/p^e
       =\prod_{\mathfrak u\mid p}\mathcal O_{K'_{\mathfrak u}}/p^e .
\]
For the preceding low and high comparison one may use
\(e=\lceil 2ndw_0\rceil\), since \(t/p<w_0\). Taking bounded
representatives in the integral basis costs \(e\log p/n\) plus
the basis and dimension errors of \cite[lines 27549--27575]{II}.
All the determinant conditions above \(p\) hold simultaneously.

The auxiliary primes for the four shifts split completely in
\(N_0\). By Lemma~\ref{fp:labels} every fixed small angular window
supplies positive weight on every sufficiently large dyadic
interval. In the two lists of \cite[lines 31769--31788]{II}
order primes by \(\max_{v\mid p}\theta_v\). The least upper
cutoff giving twice the required weights is infinitesimal,
since every fixed positive cutoff suffices. Hence the distant
index \(J_0\) of that construction can tend to infinity with
\(J_0\max_{v\mid p}\theta_v=o(1)\), subject to its original
bound on \(p^{J_0/2}\).

Let \(s_0\) be the low endpoint of the high slot, \(B_s\) the
time denominator and \(k_0\in p\Z\) fixed across \(v\mid p\).
Put \(x_0=k_0/(B_s\sqrt{s_0})\), in a bounded range. We choose
\(k_{1,v},k_{2,v},k_{J_0,v}\) at each place so that
\begin{equation}\label{fp:shifts}
   X^2-a_v X+p\ \mid\
          k_0+k_{1,v}X+k_{2,v}X^2+k_{J_0,v}X^{J_0}
                              \quad\text{in }\Z[X].
\end{equation}
Set \(x_{j,v}=p^{j/2}k_{j,v}/(B_s\sqrt{s_0})\).
First solve over the reals with \(x_{2,v}=0\), giving
\[
 x_{J_0,v}=\frac{x_0\sin\theta_v}{\sin((J_0-1)\theta_v)},\qquad
 x_{1,v}=-x_0\cos\theta_v-x_{J_0,v}\cos((J_0-1)\theta_v).
\]
Round \(k_{J_0,v}\) to the nearest integer and solve for the
two remaining coefficients. The change in each normalized
coefficient is \(O(J_0 p^{J_0/2}/(B_s\sqrt{s_0}))=o(1)\) by
\cite[lines 32035--32048]{II}. For
\(\pi=\sqrt p\,e^{i\theta_v}\), divide the relation by \(\pi\).
Both \(k_0/\pi=(k_0/p)(a_v-\pi)\) and \(\pi^{J_0-1}\) lie
in \(\Z+\Z\pi\). Since \(\pi\) is nonreal, both remaining
coefficients are integral and monic division gives
\eqref{fp:shifts}. Thus
\[
  \max_{v\mid p}\bigl(|x_{1,v}+x_0|+|x_{2,v}|+|x_{J_0,v}|\bigr)=o(1).
\]
A single polynomial divisible by the quadratics for \(b\)
distinct traces would have constant term divisible by \(p^b\),
since the quadratics are pairwise coprime over \(\Q\). The
interpolation supplies only \(p\mid k_0\).

In a vertical component of the high slot the successive labels
are \(\gamma_j=\Phi_{\mathfrak w}^{-j}\gamma\), all in \(D_F\).
The sum \(y=\sum_j k_{j,v}\gamma_j^{-1}y_i\) reduces to zero
by \eqref{fp:shifts}, and \(My=(\sum_j k_{j,v})My_i\) depends
only on the vertical place. Hence \(y\) is the unique solution
in the formal group with this multiple. The further division by
the dyadic multiplier and the spectator substitution of
\cite[lines 31949--32009]{II} can therefore be made once at each
vertical place. With the digit count multiplied by \(d\), the
discarded fraction of the auxiliary axis is still
\(O_d(\lambda_0^{0.3})\). The cancellation uses the exact
coefficients in \eqref{fp:shifts}.

We next return to a common reference. On a low tile beginning at
\(u\), the piece at shift \(j\) begins at \(s=p^j u\). Its
normalized time is
\[
       \frac{k_{j,v}}{B_s\sqrt u}=x_{j,v}\sqrt{s_0/s}.
\]
At shift one choose the registered representative of the box
containing \(\operatorname{round}(-k_0/\sqrt p)\). Its low
angle is
\begin{equation}\label{fp:reference}
                  -x_0\sqrt{s_0/(pu)}+o(1).
\end{equation}
At shifts \(2,J_0\) choose zero. These replacements cost \(o(1)\)
in the remote metric uniformly over the tiles, since \(s_0/s\leq1\).
In the first exclusion of \cite[lines 32136--32217]{II} the
projection discrepancy is computed for the unmoved cuts. Applying
a common local unit to the two images preserves it. The second
exclusion bounds the increase of intersections at all registered
angles simultaneously. On restricting to the group over
\(v\mid p\), the nonnegative errors increase by at most \(d\)
and root mean square errors by at most \(\sqrt d\). The ratios
of the thick and thin lenses to the bridge are unchanged, since
both their lengths acquire the same factor.
Thus after cancellation one can replace the first movement by
\eqref{fp:reference} on each group, sum with the original
weights, and use the second exclusion on this common pair.
The relative angle on the high piece is \(k_0/(B_s\sqrt s)+o(1)\),
with measure proportional to \(ds/s^2\), as in
\cite[lines 32070--32087 and 32219--32289]{II}.
The later interpolation between lists still has one common stride
and one set of integer nodes.

\subsection{Interpolation and motion on the distinguished label}\label{fp:motion-section}

We give the transfer of the motion argument to the projected
slots. The part concerning a single flag uses the following inputs
from the preceding constructions.
\begin{itemize}
\item Use the bar and digit diagrams, the degree inequalities and
the integral actions in the restriction system. In particular we use
\eqref{fp:slot} and the estimate for the permuted probe just before
\eqref{fp:hits}, including the ratio lattices at two and three.
\item Use the common section cuts and the stable, compatible returns
of Lemma~\ref{fp:sample-lemma} at the two precisions of
Section~\ref{fp:sampling}, with the supplying image at width
$\mu+(2A_0+1)\lambda_0$ and invariance under the spectator matrices.
\item Use the remote matrix distances and the unsheared laws with
their second moments of Section~\ref{fp:translated-test}. On the
main slots we need the vertical tests there. The two signs of the
basic test have leakage at most $3\eta_v vC_{ii}$ on each fixed
compact positive parameter box. For the smaller tests and the
formal test we use Corollary~\ref{fp:short-formal-test}.
Leakage means half the normalized $d_1$ displacement for an
automorphism.
\end{itemize}
All three inputs precede the change of time on a main slot. For the
last step on paired flags we will use the degree comparison of
Lemma~\ref{fp:deep-lift}.

Write $t_*=dt$ for the actual thickness on label $o$, and
$w_*=dw_0$ for the actual thickness of a remote tile, with
$w_0\sim\lambda_0^2$. We use $\ell$ in $Q_0(x)=\exp(\ell^x)$
and $l$ for the log length of the band. For a stable cut $X$ let
$\mathrm{VL}_{p,e}(X)$ denote its projection to the digit quotient
of thickness $e$, with the full place mixture at $p$. We take $e$
and $1/e$ moderate at $f_{\rm sc}$ and round $ne$ to integral
order. The letter $e$ here denotes a digit thickness,
independent of the slot thickness. By the length rule,
\begin{equation}\label{fp:motion-lens}
 |\mathrm{VL}_{p,e}(X)|=e\log p\,|X|^h,\qquad
 |\mathrm{VL}_{p,e}(\mathrm{slot})|=e\log p\,\nu .
\end{equation}
In particular both directed hinges $\E(\pm(X-Y)-a)_+$ of two
flags contract from horizontal length to the digit quotient.
Indeed, each marginal length is preserved in probability units,
and the image of the intersection is inside the intersection of
the images. This also gives contraction of $d_1$ and $d_2$ by
integration. The same statements hold on a spectator block with
its own normalization. We use the full arithmetic scale for these
comparisons before coarsening.

\begin{proposition}\label{fp:motion-transfer}
On an ordinary slot with fixed band and positive standard thickness,
or a thin slot as in \cite[lines 30748--30756]{II}, there are
isomorphisms $P_z$ with $P_0=1$ on a spectator coordinate separate
from the coordinate used for the common perturbation. On the latter
coordinate the operators commute with the marker insertions.
For any two flags
\[
                 P_zY(h,v,cI_r)
\]
the limiting score difference law, including its second moment, is
the remote law for the two pairs of forms
\[
         \big(hx^2+v(y+zx/\sqrt s)^2,\ cI_r\big)
\]
averaged in $d\log s$ on the slot. On the thin slot one uses the
limiting frequency. The estimates are valid for tables of bounded
times on the remaining spectator coordinates. The two sets of
primes used in defining the comparison can be fixed for all
the slots and parameters on the prescribed internal grids.
\end{proposition}

\begin{proof}
We verify the arithmetic inputs for the gate comparison and then
prove the interpolation assertion.

\paragraph{The scalar actions.}
Write $G(k)=U^k\mathcal M(k)$, with $U$ the permutation defined by
$g_\sigma$ on $o$. The commuting actions of the additive groups
of grid endomorphisms and marker translations commute also with
the theta factors, which are diagonal on the marker characters.
The balanced product estimate \eqref{fp:coarse-gate} is used here
only on the unpaired returns. Its arithmetic hypotheses can be
checked before forming any interpolant. In the variable $p_i=c_v x_i$
the factor at $b p_i$ has point $z_{i,k,b}=k(M/(bc_v))y_i$
and label $ky_i$. The divisor $b$ is dyadic, moderate at
$f_{\rm sc}$ and divides $M/c_v$. The signed sums of $b z_{i,k,b}$
and of the labels agree when the signed sums of $k$ agree. By
\eqref{fp:gram} the heights divided by $n$ are
$(k/B_s)^2(1+o(1))/(\eta_v b^2)$, moderate even for
$f_{\rm sc}$-moderate $k/B_s$.

For clarity, the coordinate polynomial argument of
\cite[lines 4092--4221]{II} works over $K'$ here. On $o$ the
equation and the grid action in the vertical variable are common
to all branches. The label trivializations cancel by additivity,
and cross multiplication gives two sections of the same line
by equality of the pulled points. For the one variable at hand
the degree is the sum of the squares of the argument multipliers
with bounded multiplicities. Two common translated theta factors
move the pole to the auxiliary point $b_{\rm aux}$, increasing
the degree by two. Given the sum prescribed for their translations,
choose the first to be a multiple of $b_{\rm aux}$, avoiding at
most two classes at each of $5,7$ so both translations retain
both full auxiliary components. The order bound following
Lemma~\ref{fp:frames} keeps the factors nonzero on every grid,
also on reduction. Dividing by the corresponding power of theta
leaves polynomials in $X(p_i-b_{\rm aux}),Y(p_i-b_{\rm aux})$,
linear in the ordinate. The coefficient estimates use the two
signs of the ordinate, the Gauss norm at finite places and the
Cauchy estimate at the finitely many types of infinite places.
The constants are uniform over $K'$ because the equation is fixed
over $F$ and the frame errors in Lemma~\ref{fp:frames} are uniform.
After common clearing these are vertical scalars of moderate
cost. The denominator $2Y(2b_{\rm aux})$ in the ordinate formula
\cite[lines 3683--3694]{II} is a test unit by the auxiliary order.
This verifies the hypotheses of \cite[lines 11439--11520]{II} for
\eqref{fp:coarse-gate}. In particular with $b=1$, combining gates
of equal total shift costs negligible RMS at $m$, since
$d_2^2\le 2A_0d_1$.

The same spectator exchange used for \eqref{fp:coarse-gate}
applies to pair laws after any two tables of branch matrices of
the permitted cost, and on a lens when the matrices are local
units. At each exchange the two summands given by a projector
and its complement split the source cuts, and each new summand
depends only on its own table. Apply the exchange to the
intersection at each pair of thresholds, including a bit for
membership in any prescribed spectator subset. Summation over
the score grid gives the average of the constant-table laws on
that subset. This uses only a moderate number of binary digits,
even for a spectator too large for an individual direct sum.

\paragraph{The two exclusions.}
Use the preliminary sets of completely split primes and $J_0$
chosen above. The ranges and the required surviving weights are
\[
 \begin{array}{c|c}
 \lambda_0^{-10}\le p\le2\lambda_0^{-10}&1/\ell\\
 \ell^{2.1}\le\log p\le\ell^{2.2}&\ell^{2.18}.
 \end{array}
\]
The weight is $(\log p)/p$. Set $g_+=Q_0(1.15)$. We use the
original sample on the enlarged range of main slots. Indeed the
regular times and stabilization in Lemma~\ref{fp:sample-lemma}
are fixed through $f_{\rm sc}$. At any width $b$ positive through
$g_+$ its bound for the normalized section height is
\[
   2A_0 J_\omega/b+
                (1+o_{f_{\rm sc}}(1))J_\omega/\lambda_0 .
\]
This is $g_+$-moderate since $J_\omega/\lambda_0$ is already
$g_{\rm sc}$-moderate. The same follows for each cut separately
by nonnegativity and the bound on the reciprocal grid spacing.
For the slot images use integral evaluation, nonpositivity of
kernel degree and the subdegree and width bounds of
\eqref{fp:slot}. Thus the enlarged grid requires no new sample.
Use the inward grid of high bands
and thicknesses of mesh $1/g_+$ and the occupied boxes in
the form parameters and the normalized remote angle of mesh
$1/g_{\rm sc}$, as in \cite[lines 32100--32121]{II}.
In the high slot grid impose a literal bound $g_+$ on the left
frequency, log length, actual thickness and their reciprocals.
This finite internal grid suffices for inward rounding of
every slot in the original $g_{\rm sc}$ range. Its size is
bounded by a fixed power of $g_+$.
The rounding of $t_*$ at order $1/n$ is negligible at these
scales. For a remote tile $(u,b')$ of log length $l'$ with
$p^j(u,b')$ in a grid band, $j=1,2,J_0$, use the common bar of
depth $h_p$ and the thicker digit quotient of thickness $e_p$,
where, up to the prescribed rounding,
\[
       h_p=\frac{(t_*-w_*)\log p}{p^j b'},\qquad
       e_p=w_*+t_*/p^j .
\]
Splitting in $N_0$ ensures that all places give crossings from
$o$ to $o$. With $\mu_{\rm low}=w_0l'$, the ratio of the length
of this digit quotient on the high piece to $h_p\mu_{\rm low}$ is
\[
  \left(1+\frac{t}{p^j w_0}\right)
    (1-w_0/t)^{-1}\frac{e^{l'}-1}{l'}.
\]
The ratio to the digit quotient of thickness $w_*$ is
$1+t/(p^jw_0)$. Thus both fractions discarded by projection are
negligible at $g_+$.

For one listed return cut the two projections contain the image
of the supplying section cut, since the evaluations agree on the
common bar. On any subset of these primes for fixed bands and
$j$, the sum of its colengths on the high side is bounded by
the separation inequality for the supplying evaluation. Its
right side is the sum of the kernel and image degrees less the
source degree, moderate at $g_+$ by the supplying height bounds
and \eqref{fp:slot}. One takes a single depth per prime and sums
the place weights once. Passing to the common quotient cannot
increase this colength. The low colength differs by at most a
$g_+$-negligible fraction of the length of that quotient, by the
common cut fractions and the preceding ratios. This proves the
estimate of \cite[lines 27363--27391]{II} on these components.
Discard the $\lceil\lambda_0^{-4}\rceil$ largest normalized
discrepancies, or all if fewer. In the former case their total
length is at least $\lambda_0^{-1}$, since each length is at least
$\lambda_0^3$ by $l'\sim\lambda_0^{.1}$ and the high grid bounds.
Every surviving discrepancy is therefore negligible at $g_+$.

For $j=1$ also discard primes where the normalized increase $b_p$
of a listed low intersection exceeds $\lambda_0^{.1}$. At critical
width the fully separated low bundle has nonnegative quotient
degrees. Its degree and the two negative cut degrees are bounded by
$\mu_{\rm low}\lambda_0/u$ times a $g_{\rm sc}$-moderate quantity.
Indeed, use the scaled remote height bound, \eqref{fp:slot},
the separation cost per unit length
$O(w_*(1+\log\operatorname{rd}(K'))/u)$ and the gate pole.
For the latter the cost before multiplying by $\nu_{\rm low}$
is $O(u/\eta_v)$ times the square of the angle bound, and
$u\le\lambda_0^8$. The supermodularity rebate now gives
\[
 \sum_p h_p b_p\le \lambda_0^{.95}/u,\qquad
 \sum_{b_p>\lambda_0^{.1}}\frac{\log p}{p}
 \le \frac{e^{l'}\lambda_0^{.85}}{t_*-w_*}\le\lambda_0^{.8}.
\]
Here the denominator has reciprocal moderate at $g_+$.
There are at most $\lambda_0^{-.2}$ remote tiles. All other
choices per tile are moderate at $g_+$, and each prime weighs
at most $\lambda_0^9$. The union of the exclusions therefore
has weight $o(1/\ell)$, leaving the claimed simultaneous sets.

\paragraph{The law on the digit quotient.}
We explain precisely which remote statistics are transferred.
The argument of \cite[lines 31625--31700]{II} uses just the
metric of Section~\ref{fp:translated-test} and the unsheared
laws. On a matrix geodesic the distance inequality for the
interpolant between two endpoints makes each intermediate flag
agree with that interpolant in limiting RMS. Thus increments
scale by signed time. For ordered diagonal logarithms a fixed
upper triangular change of basis keeps the two lines a bounded
distance apart on the positive ray. Divide by the time and let
it increase. The limiting increment laws agree. The negative
ray gives the lower triangular changes, hence the law depends
only on the row and column lists of relative log eigenvalues.
The limiting second moment agrees with that law by comparison
with the diagonal representatives. In particular for row
logarithms $1,-1$ and unchanged columns the law is
$\mathcal N(0,2)$. These laws are continuous on compact positive
ranges by the hinge bound and the metric.

For a difference of shifts $k_0$ divisible by $p$, use
\eqref{fp:shifts} at the appropriate vertical place and then
\eqref{fp:reference}. The cancellation on the quotient can
be seen on the individual marker axes. Write $X$ for a grid
point on one such axis. Ratios for adding the second arguments
in the rigidified theta factor, or exchanging $2X,z$ with
$X,2z$, are regular units on the valid charts. Over the fixed
model these have rational presentations of bounded degree
in the coordinates of $X-b_{\rm aux}$, or those of a dyadic
multiple in place of $X$. At each vertical place take a common
linear combination of the cleared numerators and denominators
so the denominator is a unit at all $M^2$ points. The forbidden
coefficients lie in at most $M^2$ proper hyperplanes over a
residue field larger than $M^2$, by the auxiliary order bound.
This is the calculation of \cite[lines 31880--31947]{II}.
The smaller tests and the ordinate identity give negligible
leakage at $m$. The coefficients depend only on the vertical
place, so the simultaneous lifts above apply.

The total label $y$ in the four shifts is formal, with $My=c_v z$
for the sum $z$ of their shift points. Write
$z=M\alpha+t'$ with $c_v\alpha=y$, $c_vt'=0$. Repeatedly moving
a factor of two kills the torsion part, in a number of steps
moderate at $m$. The formal part translates the parameter of
the formal test by $\alpha$. The substitution is the identity
modulo $p$ and has a unit inverse. Modulo $p^{nw_*}$ its
commutator error from truncating at
$k'=\lfloor n\lambda_0^{1.7}\rfloor$ is confined to the last
$nw_*$ rows, since a discarded power contributing to a lower
row has at least $nw_*$ constant factors. The relative error is
$O_d(\lambda_0^{.3})$, negligible at $m$ even after multiplying
by the score bound. This proves cancellation using the hypotheses
on the unmoved returns.

The first exclusion now compares the two moved cuts by applying
a common unit to each image. The shifts at $2,J_0$ have vanishing
RMS by contraction. Replace the shift at $1$ by the registered
one in \eqref{fp:reference} before using the second exclusion.
Conditioning the errors on any one place of $F$ costs at most
$d$ in length since these primes split completely. Restoring the
mixture gives the remote law at relative shear
$k_0/(B_s\sqrt s)$ with density proportional to $ds/s^2$ on
the digit quotient of thickness $w_*$. The comparison includes
second moments. Indeed the joint tails are computed from the
two marginal lengths and the length of the sum, each changing by
at most the discarded kernel length under projection. The errors
from both exclusions are negligible even after summing on the
score grid with weights bounded by $4A_0^2$.
First remove the form and angle nets on each standard compact
range. The change of parameters costs infinitesimal RMS by
continuity, also after applying a common isometry and specializing
by contraction. Next restrict a main slot to the inward grid slot.
The moved cold cuts map onto their restrictions by equivariance.
Their horizontal lengths cannot increase. After specialization
the missed length of a target cut is thus at most the kernel
length of the lens restriction. The joint tails change by at most
the corresponding normalized losses, negligible at $g_{\rm sc}$
as are the two boundary tiles. This transfers the limiting
statistics while keeping the prime sets chosen on the grid
\cite[lines 32291--32310]{II}. Spectator exchange gives the
assertion for tables. For $e=o(w_*)$, grade the digit quotient
into layers of thickness $e$. Every complete layer has the same
prescribed law, by multiplication by powers of $p$. Dropping the
remainder gives for either hinge
\[
            \frac{e\lfloor w_*/e\rfloor}{w_*}H_e(a)\le H_{w_*}(a).
\]
This yields the upper bounds also for second moments, including
uniform integrability of the squares by integration above a cutoff.

\paragraph{A single interpolation for the two sets of primes.}
Choose dyadic $D_{\rm int}\asymp\lambda_0^{-20}$ and an integral
stride $a>0$ with $anD_{\rm int}/B_s\sim\lambda_0$.
On $b$ consecutive nodes let $E(H)$ interpolate from the list
translated by the integer $H$ to the original list. The binomial
basis starting at the first source node has unit triangular source
evaluation and integral target evaluation. Reversing the lists
proves unimodularity. Uniqueness of interpolation gives
$E(H)E(H')=E(H+H')$. The row sum in the Lagrange formula is
bounded by $(2\,\mathrm{span})^{b-1}/(b-1)!$ for $b>1$, giving
logarithmic cost $O((b/n)\log(2+\mathrm{span}/b))$.
Use the list $1\le i\le nD_{\rm int}$ and set
\[
 P(H)=G(ai)^{-1}E(H)G(ai)G(aH),\qquad
 P_z=P(\operatorname{round}(B_s z/a)).
\]
These are isomorphisms before specialization. The interpolation
acts on a separate coordinate, so it commutes with insertions
independent of $i$. On a digit quotient an integral matrix
divisible by $p^{ne}$ is zero. A common denominator $p^b$ with
$b$ moderate at $f_{\rm sc}$ can be inverted in strictification,
since the missing digit thickness is at most $b/n$, negligible
at this scale. This applies also to the inverse scalar on each
stable cut by equality of lengths. Spectator matrices over
$\Q_p$ of the indicated denominator preserve the initial cuts by
clearing the denominator and lifting the entries through $ne$ digits.
The added cost is at most $e\log p$ plus the negligible basis
and dimension errors. These computations commute with projection
to $o$.

For lists of size $nR$, $D_{\rm int}\lambda_0\le R\le D_{\rm int}$,
put $G(ai)Y$ at node $i$ and compare two lists by interpolation.
If $h$ is a horizontal hinge or squared distance, the corresponding
digit statistics satisfy
\begin{equation}\label{fp:motion-rebate}
   (1-o(1))h\le \E_p h_p+o(1)
\end{equation}
on the large set, with $e_p$ nearest to $R/(6p)$ and probabilities
proportional to $e_p\log p$. To check this for two cuts $X,Y'$,
let $l_h$ be the horizontal length of $EX$ modulo $Y'$ and $l_p$
the length after specialization. Bounded times imply a span ratio
$O(\lambda_0^{-2})$, hence cost $x=O(R\ell^2)$. Round $x$ up
to the logarithmic cost of a power $W$ of two. In the two copies
of widths $0,x$ shear $X\oplus WY'$ by adding $EX$ to the second
coordinate. The shear and its inverse are integral. The rebate for
the second projection bounds
\[
 \sum_p(e_p\log p\,l_h-l_p)
 \le \deg_0(\ker)-\deg_0 X+\deg_x(EX+WY')-\deg_x WY'.
\]
The projections specialize literally and $W$ is a local unit.
On undoing the width change in the last two terms, the error is
$O(xl_h)$, since the two subbundles are nested and only their
length increment is charged. The remaining upper bound is moderate
at $g_{\rm sc}$ by the cut heights, the separated pole bound for
the gates and the subdegree bound from \eqref{fp:slot}.
Divide by $\nu\sum_p e_p\log p\gg\nu R\ell^{2.18}$.
The relative error $O(\ell^{-.18})$ is absorbed on the left and
the additive error is negligible at $g_{\rm sc}$ even after
integration. Inverse interpolation gives the other orientation.
This proves \eqref{fp:motion-rebate} exactly with the projected
lengths, as in \cite[lines 32616--32703]{II}.

For a single return, make the gates constant in each residue class
of nodes modulo $p$, using the same choices on both lists. If
$pe\le R/5$, interpolation on the two lists has RMS discrepancy
at most $1/\sqrt2$ times that for any disjoint pair of lists
of half the size with the same residue gates. Indeed, with
$B(X)=\prod_j(X-j)$ over the source nodes, the matrix away from
common nodes has entries
\[
       \frac{B(i)}{(nR)!}\,\frac1{i-j}\,
                \frac{(nR)!}{B'(j)} .
\]
The two outside factors and their inverses have valuations
bounded in absolute value by $O(\log n)$, by counting multiples
of each prime power on consecutive lists. Between distinct
residues the middle kernel is, modulo $p^{ne}$, a polynomial
of degree $<ne$ in each displacement from the residue
representatives. This follows by the geometric expansion of the
reciprocal. Each half list has at least $ne$ nodes of each
residue, consecutive after division of the displacements by $p$.
Interpolation in the row and column displacements therefore
recovers this kernel by integral matrices within residues.
Absorb the outside factors and their short inverses into these
matrices. The remaining correction, including copies at common
nodes, connects equal residues only. Thus the matrix factors
through one half list up to a sum of maps that preserve the gates
and the original cuts. For thresholds in decreasing order only
the factor through the half list can leak, with length at most
the corresponding short leakage. Each parallel half has the
same length and leakage by spectator symmetry. Integrating in
the thresholds and both hinge offsets gives the factor $1/2$
in squared distance \cite[lines 32718--32796]{II}.

For adjacent halves of a long list the replacement by residue
gates costs $o(1)$ in RMS on the large set. Indeed shifts at
congruent nodes differ by a multiple of $p$ and their times
differ by $O(\lambda_0)$. The preceding digit bound applies
simultaneously throughout the family. If $\rho_i$ is the
horizontal discrepancy between adjacent halves at step $i$,
compare next the two halves of the first half. By contraction,
compression and \eqref{fp:motion-rebate},
$\rho_i\le(3/4)\rho_{i+1}+o(1)$. The error is uniform by taking
an internal maximum on the permitted lists. After
$\sim\ell^2/\log 2$ steps down to $R\asymp D_{\rm int}\lambda_0$
the last bound $2A_0$ contributes $o(1)$ since
$\log A_0=O(\ell^{1.05})$. The errors sum geometrically.

For the translated list $i+H$ and the target list $i$, choose
$k$ divisible by $p$ with $k/B_s-aH/B_s=o(1)$.
Whenever $j+H\equiv i\pmod p$, the shifts $a(j+H)$ and $ai+k$
are congruent and differ in time by $o(1)$. Use the same
compression with the two halves of the source. Combining the
two gates by \eqref{fp:coarse-gate} now gives
\[
 d_2\big(\mathrm{VL}_{p,e}(P(H)Y),
          G(k)\mathrm{VL}_{p,e}(Y)\big)=o(1)
\]
for $e=w_*$ or $e=o(w_*)$ with $pe\le D_{\rm int}/5$.
On the small set $pw_*=O_d(\lambda_0^{-8})$, so the full
digit law gives lower bounds for the horizontal hinges and
squared distance. On the large set use the thin upper bounds
and \eqref{fp:motion-rebate}, cancelling the common $G(ai)^{-1}$
and composing the two interpolation matrices. This gives the
same upper bounds. The horizontal law therefore has the stated
second moment and density proportional to $ds/s^2$ in frequency.
For ordinary length subdivide the band. On a piece of log
length $l'$ the two normalized means of a nonnegative statistic
differ by a factor at most $e^{l'}$. Restriction commutes with
the matrices and returns, so refining the pieces gives the law
for $d\log s$. On thin bands the factor tends to one directly.
This proves the proposition.
\end{proof}

\paragraph{A graph test on projected flags.}
We next derive the comparison used for changing the marker at
frequency one and for sorting the two registers. Work first with
ordinary subbundles. On the large set of primes take
$e_p\sim\ell^{-.04}/p$, rounded on the digit mesh, so
$T=\sum_p e_p\log p\gg\ell^{2.14}$. Take probabilities
$e_p\log p/T$. On the band under consideration $\mu/\nu$
has finite positive standard part. Use the supplying width
$\mu+(2A_0+1)\lambda_0$.

Start with copies of the returns, possibly moved by coarser
markers of pole $O(\mu)$. Apply a standard finite number of
bounded constant shifts, direct sums, gradings by blocks and
additions of $c\one_Q$ for standard $c>0$ and stable subbundles
with $\deg Q\ge-o(\mu T)$. Here $\one_Q$ gives score one on
$Q$ and zero on the quotient. We claim that each operation
commutes with digit projection up to $o(1)$ average horizontal
$d_1$ error, using on the digit side the corresponding normalized
length of \eqref{fp:motion-lens}.

First the total gain of degrees is $O(\mu)$ from above.
After final grading each resulting copy lies between bounded
shifts of its initial flag. For the unmoved return $Y$, if
$Z\le Y$ at the supplying width, pull each $Z$-cut back inside
the supplying section cut. On the resulting quotients the
integral evaluation is generically an isomorphism. The slot
degree difference dominates the section degree difference.
Integration gives $\mathcal H(Y)\le\mathcal H(Z)+H_X+o(1)$,
using the section bound and the ratio of supplying width to
$\mu$. Thus the upper bound follows by shifting down before
comparison, since the whole degree is $O(\mu)$.
Under transport the extra error in the gain is at most twice
the shift bound times the pole, by monotonicity of the degree
increment on nested cuts for the two projections of the graph.
Each individual gain is at least $-o(\mu T)$ by the degree
assumption and the grading rule. The sequence has standard
finite length, so each gain is also at most $o(\mu T)$.

The grading error and the intersection error are bounded in sum
by twice the separation rebate. On adding $c\one_Q$ the cut at
$s$ becomes $X_s+(X_{s-c}\cap Q)$. The degree gain is
$c\deg Q$ plus the integrated supermodularity slack. The latter
is $o(\mu T)$ by the two bounds. The sum of the projected
$X_s$ and the projected $X_{s-c}\cap Q$ is contained in both
candidate cuts. Its integrated colength in the first is bounded
by the slack in packet sum. The other colength has the same
integral since the two trace increments agree. Division by
$\nu T$ proves the claim. Contractions extend it to the closure
in horizontal $d_1$ of the outputs, called reachable flags.
To see that $\mathcal M(k)Y$ is reachable for bounded $k/B_s$,
take $\eta_v b^2\in[\Delta,4\Delta]$ for fixed $\Delta>0$.
The normalized pole is bounded for this $\Delta$ and the error
is $O(\Delta)$ by \eqref{fp:coarse-gate}.

For a unit transport $T_0$ with stable graph specializing to its
graph, start with $(X-c)\oplus Y$, add $c$ times the graph
indicator and project to the second copy. The resulting cut is
$Y_s+(Y_{s-c}\cap T_0X_s)$. Thus the normalized trace gain is
$\E\min(c,(T_0X-Y)_+)$. If a subbundle satisfying the degree
bound approximates the graph with horizontal discrepancy $b$
in units of one copy, replacing the graph costs at most $cb$
on each side by contraction. For reachable inputs the difference
between the original and digit tests is at most $2cb+o(1)$ in
mean absolute value. The inverse graph gives the reverse test.
Taking $Y-r_0$ and $c=2r_0$ also shows reachability of the
clamp of $T_0X$ about $Y$ for $b=o(1)$.

We will use the corresponding assertion for the difference
of the pairings of $X,Y$ with $\one_Q$ when their relative
scores have uniformly integrable squares. For the identity graph
use shifts and increasing caps to recover both hinges and then
the squared distance, by integration and the tail bound.
The same applies after adding $c\one_Q$ to $X$ for fixed $c$,
since the two versions of this addition have squared discrepancy
at most $c$ times their $d_1$ discrepancy. In the squared
distance after addition the quadratic term is
$c^2$ times the fraction of $Q$, the linear term is $2c$
times the pairing difference, and the remainder lies between
zero and $d_2(X,Y)^2$ by the binary pairing inequality of
\cite[lines 33154--33167]{II}. The quadratic terms agree.
Divide by $2c$ and then let $c$ tend to infinity. This proves
the claimed comparison of pairing differences, even when
individual pairings are unbounded.

\paragraph{Graphs of short interpolations.}
Take two disjoint lists of length $nR$ with span at most $W'nR$,
$\log W'=O(\ell^2)$, where $R$ is either a fixed positive dyadic
number or a dyadic number comparable to $\ell^{.04}$. In each
group of the remaining coordinates take a single integral affine
shift $k$ on the union of its two lists, with $k/B_s$ bounded.
After binomial evaluation act by $U^{-k}$ on each value.
Use the same nondecreasing integer thresholds $0\le h(j)\le nt_*$
in all groups, starting the indices at zero. At coefficient $j$
use the kernel of restriction to order $h(j)$. The number of
distinct thresholds and the ratios $nt_*/h(j)$ at positive
entries must be moderate at $c_{\rm acc}$
\cite[lines 33175--33203]{II}. The allowed ramp and its
degree estimate on $o$ are
\[
 \begin{aligned}
 h(j')-h(j)&\le j'-j+nt_* /(1+\log\operatorname{rd}(K'))
                       &&(j'\ge j),\\
 -\deg P/\mu&\ll_{E,F}
            \big(R\log(2W')+t_*\log(2/l)\big)/s_0 ,
 \end{aligned}
\]
where $s_0$ is the left frequency. We use the permuted probe
bound preceding \eqref{fp:hits} and sum over disjoint batches,
retaining the fraction of used lanes. Rounding a nondecreasing
$1$-Lipschitz ramp down in steps of $\lfloor nt_*/c_{\rm acc}\rfloor$,
retaining $nt_*$ at the upper endpoint, is allowed since the
log root discriminant is moderate at $m$. The same rules apply
to individual suffix masks. All these degree costs are
$o(T)$ in normalized units since $R\log(2W')=O(\ell^{2.04})$.
Apply this rounding to $j-nR+1$ clipped to $[0,nt_*]$.
The first $nR$ coefficients are still free and there are at
most $nt_*$ additional nonempty columns, since the top
threshold is retained. Their values on the first list can be prescribed by
Pascal inversion. The probe thus contains the graph of
$T_0=U^{-k_2}EU^{k_1}$ with discrepancy at most $2t_*/R$ in
units of one copy, by the number of additional nonempty columns.

On the digit quotient the mask is the same list of suffixes,
by restriction and equality of lengths. In any order obtained
by permuting finitely many consecutive sectors, replace the
binomial basis by the Newton basis in that order, with factors
$1/j!$. This gives the same code before applying $U^{-k}$.
Indeed the evaluation, inverse and basis changes have valuations
at least $-O(\log n)$ by counting prime powers in the consecutive
blocks against the factorial, using divided differences for
the inverse. The two changes of basis only lower degrees and
thus preserve the suffix constraints. These rational matrices
act on the projected lanes by \eqref{fp:motion-lens} and the
denominator argument above.

A matrix of local units on the other lanes depending only on the
residue of the node within each group moves this code by $o(1)$
in normalized rank. If $D$ denotes forward difference of the
periodic table, $D^p$ makes it divisible by $p$, since translation
by $p$ fixes the table. Iterate after division. Its binomial
expansion through $ne_p$ digits therefore has degree less than
$b=pne_p$. Multiplication raises the index by at most $b$, with
the assertion automatic on the last $b$ columns. The modified
code with threshold $h((j-b)_+)$ contains its image, and the
additional length fraction is at most $b/(2nR)=o(1)$ by
telescoping. This calculation works for the abrupt cutoff at
$nR$ as well. Thus for residue actions $A_1,A_2$ from the same
table on the two lists, $EA_1-A_2E$ has infinitesimal normalized
rank by the graph description. An error of rank fraction $b'$
in an isomorphism preserving a flag costs at most $2cb'$ in
the $d_1$ metric capped at $c$, by the two truncated leakages
of \cite[lines 33390--33407]{II}.

We record why the long interpolation flags are reachable before
using the graph test on them. On lists of size $nR$ with
$R\asymp\ell^{.04}$ and mutually infinitesimally close times,
replace the affine shifts on the digit quotient by one shift
per residue. The differences are divisible by $p$, so the digit
law gives infinitesimal RMS error. The residue calculation and
the two graph tests on the marker images then give infinitesimal
capped discrepancy for transport by $T_0$, since $t_*/R=o(1)$.

For the long list first move $H$ by at most $2nD_{\rm int}$ to
make the lists disjoint, at RMS cost $o(1)$ by
Proposition~\ref{fp:motion-transfer}. Partition them into parallel
lists of the preceding size. We give the detail which avoids
summing an unbounded number of discrepancies. In coefficient
coordinates parallel interpolation is the identity. With source
node polynomials $C_i$, put $B_i=\prod_{j\ne i}C_j$. Long
interpolation first reduces $(B_i^{-1}\bmod C_i)h_i$ modulo
$C_i$ on each input $h_i$, then reduces the sum of these results
times $B_i$ modulo each destination polynomial. The inverse
interchanges the lists. These are matrices of polynomial
multipliers followed by row remainders. For a common modulus
from a nearby disjoint list, replace every source list in parallel
by that list, including the block index in the spectator group.
The previous comparison applies in both directions, since the
times on the source differ by $O(\lambda_0)$. On the copies
of the common list such a matrix only mixes values at the same
node, so has zero leakage by spectator invariance.

For a variable output modulus $C$, choose two coprime common
moduli $A_1,A_2$ of the same degree. For a multiplier $f$ reduced
modulo $C$ and an input $h$ of smaller degree, write brackets
for the polynomial part at infinity and set $g=[A_1 f/C]$.
Then
\[
 \begin{aligned}
 q&=[fh/C]=[gh/A_1]\\
  &=\operatorname{rem}_{A_2}
   \big((A_1^{-1}\bmod A_2)(gh-\operatorname{rem}_{A_1}(gh))\big),\\
 \operatorname{rem}_C(fh)&=\operatorname{rem}_{A_2}(fh-Cq).
 \end{aligned}
\]
The first equality follows because the discarded proper fraction
times $h/A_1$ is proper. Summing in each row expresses the entire
matrix by a fixed number of sums and compositions with the two
common moduli. The coefficient costs are moderate at $f_{\rm sc}$
since the square of the factorial of the total span clears interpolation
denominators, and monic division uses the truncated inverse of the
reversed polynomial \cite[lines 33448--33464]{II}. Truncated
leakage is subadditive under these operations, giving the desired
parallel replacement also for the inverse.

For bounded marker tables $k/B_s$ this identifies
$\mathcal M(k)P(H)Y$, up to infinitesimal capped discrepancy, with
\[
    \mathcal M(ai)^{-1}T_0\mathcal M(k+a(i+H))Y ,
\]
where the affine rule is $k+a\cdot\mathrm{node}$.
The extra normalized pole in transporting the graph approximation
by $\mathcal M(ai)^{-1}$ is $O(\lambda_0^2/(\eta_v s_0))=o(1)$.
Thus the clamps about $\mathcal M(k)Y$ at any fixed radius are
reachable. Removing the clamp costs arbitrarily little in $d_1$
by the second moment bound for $P(H)Y,Y$, proving reachability.
The reasoning here uses the graph tests only on marker images
until after this approximation.

Now take a separate short axis and two flags with the same
return parameters and the same absolute phase
$z=(k+aH)/B_s+o(1)$, where $k$ is affine on the two short
lists. On each digit quotient put $r_0=k\bmod p$ and take $h$
nearest to $B_s z$ among multiples of $p$. Since $h+r_0-k$ is
divisible by $p$ and has time $aH/B_s+o(1)$, the transform
$G(r_0)^{-1}U^k$ sends each flag within infinitesimal RMS of
the common $G(h)\mathrm{VL}_{p,e_p}(Y)$. The conjugated transport
is $A_2^{-1}EA_1$, $A_i=G(k_i\bmod p)$, differing from $E$ by
infinitesimal normalized rank. The common flag is invariant
under $E$. Applying both graph tests gives, for fixed cap $c$,
\begin{equation}\label{fp:motion-short}
        \E\min(c,|T_0 X_1-X_2|)\ll c\,t_*/R+o(1).
\end{equation}
Here the absolute value means absolute score difference in the
pair law. The bounded band ratio permits ordinary length as well.

For the actual graph on a thin slot we also have
\[
 -\deg(\operatorname{graph}T_0)/\mu
       \ll_{E,F} R\log(2W')/s_0+o(1).
\]
Indeed on the fully separated lattice both permutations are
integral in both directions, and the interpolation row sum gives
the indicated pole bound after multiplication by $\nu/\mu$.
The normalized whole degree and the two separation costs are
$O_{E,F}(t_*(\log(2/l)+1+\log\operatorname{rd}(K'))/s_0)=o(1)$.
This uses the thin slot bounds on $t_*,l$ and the discriminant
bound at $m$. This estimate concerns the graph itself. The
containing probe above was used to estimate discrepancies in
length.

\subsection{The minimum on sections}\label{fp:section-minimum}
We record the second use of \eqref{fp:scalar-envelope}. On the thin
slot of left frequency one, the motion family with row form
\(hx^2+v(y+\theta x)^2\) and column form \(cI_r\) has the row
and column matrix metric of Proposition~\ref{fp:motion-transfer}
and \cite[lines 41960--41976]{II}, with
uniformly integrable squared displacements for each fixed pair.
Replacing \(\theta\) by \(\theta-z\) and then inserting a constant
\(z\) gives an identification in strictification, with graph pole
divided by \(\mu\) and mean score discrepancy truncated at one
both less than any prescribed standard \(\delta>0\).

To justify the last assertion take two short blocks on an axis
disjoint from the motion axis, at positions \(0,D_0 nR\), each
of length \(nR\). The target shifts are \(0,z\), the actual
integer insertions \(0,l_2\) with \(l_2/B_s\to z\). For
\(\tau>0\) choose \(D_0\ge2\) with \(|z|/D_0<\tau/2\).
Round the intercept and slope of the affine function interpolating
\(0,B_s z\) at the two starting positions. At fixed \(D_0,R\)
the time error of rounding is \(O((D_0+1)nR/B_s)=o(1)\).
Thus the resulting integer function \(k\), divided by \(B_s\),
is within \(\tau\) of the target on each block.

On block \(j\) insert \(k-l_j\), where \(l_1=0\), with a
coarser multiplier chosen so that
\(\eta_v b^2\in[\Delta,4\Delta]\). By \eqref{fp:coarse-gate}
and the matrix distance for a change of shear, the two errors
in aligning the phases are \(O(vc\Delta)+O_{h,v}(\tau)+o(1)\).
The normalized pole of each change is at most
\(r(\tau+o(1))^2/\Delta\), since \(\nu/\mu\le1\). For the
common affine table the short interpolation estimate
\eqref{fp:motion-short} on the projected gates gives
truncated discrepancy \(O(dt/R)+o(1)\) at cap one.
For the degree use the actual graph on the fully separated
lattice. The two permutations are integral in both directions,
and the interpolation rows cost \(O(R\log(2D_0+2))\).
The normalized cost of full separation in each copy is
\(O_{E,F}(dt(1+\log\operatorname{rd}(K'))/s_0)=o(1)\)
since \(t=1/Q_0(1.13)\) and the logarithm of the root
discriminant is moderate at \(m\). Thus the normalized
graph cost is \(O_{E,F}(R\log(2D_0+2)/s_0)+o(1)\)
\cite[lines 33783--33793]{II}. A rank approximation to the
graph alone would not give this bound on its degree.
Conjugating the graph back adds at most the two inverse poles.
First take \(\Delta=\tau\) small, which fixes \(D_0\), then take
the standard dyadic \(R\) small. At these fixed parameters
\(t/R\) and \(dt\log(2/l)\) are infinitesimal on the thin slot.
All operators commute with the radial and vertical actions, so
the graph is deep and has the same cost in the corrected degree.

Here and below we use the following exchange on two copies,
with an identification given by a graph. Give the two flags
scores \(F-2k,G-k\), add \(2k\) times the graph indicator in
the apartment, grade by the first copy and add \(k\) back to
the first output. The sum of the heights increases by at most
\(2k\) times the graph pole divided by \(\mu\), by the degree
inequality for the sum followed by separation. In strictification
the second output has cuts
\[
             G_{s+k}+(F_s\cap G_{s-k}).
\]
The first output is given by the reverse clamp. Thus both
outputs are literally within \(k\) of their inputs, as also
follows before strictification from the shifts of the scores.
The sum of squared distances to the identified comparator
cannot increase by contraction under addition and grading.
We use the contraction of truncated first moments under a
common clamp \cite[lines 41928--41956]{II}.

To transfer an envelope between the two motion families, take
a near minimizer on the first copy and a return of arbitrarily
small height on the second, obtained at time zero before
insertion by making the column scalar small. Use recoveries,
exchange at fixed standard radius \(k\ge1\) and trim to the cap.
The discarded height is nonnegative in standard part and trimming
costs infinitesimally by the subdegree bound. The excess in the
distance to the second centre is at most
\[
           2k\sqrt\delta+
           \big(\E(|G-C_2|-k)_+^2\big)^{1/2}
\]
up to infinitesimals, where \(G\) is the chosen second return
and \(C_2\) its comparator. Indeed the two clamped comparators
differ by at most \(2k\), with truncated first moment at most
\(\delta\). Choose \(k\) large by uniform integrability and
then \(\delta\) small. Reversing the exchange proves equality
of envelopes.

With \(z=\theta\) this bounds the envelope above by \(rca\),
where \(a=h+v\theta^2\). For fixed first column \((a,b)\)
the forms \(a(x+by/a)^2+ty^2\) trace a full geodesic in
\(\log t\). The envelope is convex on it by joint convexity
of squared distance, hence constant by this bound. Its square
root is \(\sqrt{\lambda/2}\)-Lipschitz by the triangle
inequality for each competitor. Evaluating on the positive
definite representatives with \(t=1\) thus gives continuity
as a function of the first column. For \(b\ne0\) take
\(\theta=a/b,\ v=b^2/a\) and let \(h\downarrow0\), approaching
the desired first column. At each \(h>0\) we can use the
\(t=1\) representative of \((a+h,b)\) to take this limit.
By the thin boundary value in
\eqref{fp:scalar-envelope} the envelope is
\(\mathscr L_\lambda(rca)\), also at \(b=0\) by continuity.
Put
\[
       H_\lambda=e^{r/\lambda},\quad C_\lambda=e^{2/\lambda},
       \quad X_v=Y(H_\lambda,v,C_\lambda I_r),\quad
       Y_v=Y(1,v,I_r).
\]
At \(j=rC_\lambda H_\lambda\) the minimizing logarithmic
changes are \((-r/\lambda,-2/\lambda)\) by differentiation.
Thus the minimum with comparator \(X_v\) equals
\(r+\lambda\rho^2(X_v,Y_v)/2\) and is attained by \(Y_v\).

For use on sections we explain the role of the second, finer
remote station in \cite[lines 42116--42335]{II}. Replace
\(g,f,\Omega\) by three scales with power gaps strictly
between the original \(\Omega\) and \(g_{\rm sc}=Q_0(1.14)\).
Use the corresponding \(W,T,J',R_0\) at this station. We keep
the original \(f\) in the convex perturbation below.

The length comparison \eqref{fp:remote} still holds on subbands
of the thin slot of positive length at the original precision.
Indeed write the endpoints as \(s_0,s_1\), with \(1\le s_0<s_1\le2\).
The reciprocal of the log length is moderate at the original
\(\Omega\). For \(\delta'=1/J'\) the interval of prime ratios
\((e^{\delta'}/s_1,1/s_0)\) is nonempty. By \eqref{fp:hits},
the sum of \((\log p)/R_0\) with the hit weights, multiplied
by \(d\), differs from \(1/s_0-1/s_1\) by
\(O_{N_0}((J')^{-1}+R_0^{-2/5})\). For the high digit error
use \(\epsilon_p\le1/n+O_d(TJ'/R_0)\). Thus the total error in
the high length is bounded, up to errors negligible at \(J'\),
by
\[
 O_{N_0}\!\left(T\left[
     t\big((J')^{-1}+R_0^{-2/5}\big)+1/n+TJ'/R_0\right]\right).
\]
This is negligible at \(T\). On a low cell of log length
comparable to \((J')^{-2}\) the lower and upper depth sums,
divided by \(T\), differ from the reciprocal left frequency
by \(O_{N_0}((J')^{-1}+J'R_0^{-2/5})\). For the upper bound
count all feeds intersecting the cell and for the lower one
only those containing it. The errors are multiplied by the
cell ranks, whose sum is bounded by the total rank. The total
separation loss is paid once, as in Lemma~\ref{fp:deep-lift}.
The power gaps therefore also give the lower node bound at
this station. Prefix inclusion is the original section map
followed by the branch projection, which is integral at the
test primes.

At the finer precision \(G=g_{\rm sc}\) take a uniform score grid with
endpoints \(\pm20A_0\), mesh at most \(1/g\) and a
\(g\)-moderate number of steps. Unbiased rounding with a
common threshold preserves expected height and changes the
squared distance penalty by an infinitesimal
\cite[lines 42116--42144]{II}. On this grid maximize the
negative section objective step by step,
allowing an arbitrary linear term in the cut fraction. The
maximum times width is additive on radix partitions. Grading
gives one inequality by separation and increase of the joint
upper lengths, and the direct sum gives the converse. It is
nonnegative after dropping the fixed bottom term, by the zero
cut. Comparing integral multiples of two widths with a positive
remainder gives equality of normalized maxima by density of
the admissible rational ratios. Perturb each step by adding
\(x^2/f\) for cut fraction \(x\), using affine tangents to
compute the maximum. Linearizing at an optimal fraction
\(\gamma\) for width one gives the same maximum at all widths and a gap
\((x-\gamma)^2/f\). Supermodularity then gives uniqueness in
strictification, since the join of two maximizing cuts also
has fraction \(\gamma\). The perturbations are smaller than
the score mesh, so the cuts remain nested. On two summands the
integral shear \((x,y)\mapsto(x,y+ax)\) for a section scalar
arrow \(a\) preserves the centre. Uniqueness therefore makes
the optimal cuts compatible with the arrow.

At the finer station vertical translation of the optimal cut
loses negligible score by the critical width estimate and
scalar invariance of the centre. The same holds for the join
with the translate, so the quadratic gap implies the required
global leakage bound. For the evaluation image \(U\) of the
optimal section cut on any subband of the thin slot, the high
node bound now gives \(|n(U)|/T\le\gamma\nu\) at precision
\(W\), using the scales of that station. Indeed the projection
of the reduced section cut lies in the high image by prefix
compatibility. The deficit in filling the reduction of \(U\)
is \(W\)-moderate by separation of the evaluation graph and
nonpositive degree of the kernel. The lower node bound gives
\(L(U)\le\gamma\nu\). Conversely the projection to every initial
segment contains the optimal image at its own critical width.
Writing \(E_j=\sum_{k\le j}(|U_k|-\gamma\mu_k)\ge0\) gives
\[
 L(U)-\gamma\sum_j\mu_j/s_j=
      E_{\rm last}/s_{\rm last}
          +\sum_{j<{\rm last}} E_j(1/s_j-1/s_{j+1}) .
\]
Consequently \(|U|=\gamma\mu\) at the original precision.
Applying this to complementary subbands proves radial splitting.
The images at larger widths coincide by inclusion and length,
so the section scalar arrows give vertical invariance, hence
depth. The optimizer at the critical width can thus be tested
on the corrected thin slot with infinitesimal change in its
objective. Width independence transfers the minimum to sections.
Critical evaluation on the remote band transfers it in turn
to the global cut space, since the whole degree error is
negligible there even after multiplication by the cap.
Simultaneous insertion on the global space is a degree preserving
isometry by the vertical return and its inverse.

\subsection{Successive restrictions on projected slots}\label{fp:sweep-section}
We give the comparison needed for the terminal test and for the
joint test. In particular the reference in the two tests can be
chosen in one calculation. Write \(M=A_0,\ b=\beta'\). Use the
order of limits of \cite[lines 37460--37468]{II}, with \(b>0\)
fixed in the inner limits. In this paragraph \(g,f\) are precision
parameters. For the ordinary slots put \(t_i=\varepsilon w_i\),
\(r_i=\varepsilon D_i\) and
\[
 \alpha_i=p_i/(2r_i),\quad
 \varepsilon(H_*,V_*)=\tfrac12\sum_i p_i(\nu_i,\mu_i),\quad
 \mathfrak J=\sum_i p_iw_i(\nu_i/\varepsilon)\log(2/l_i).
\]
Here \(0<p_i\le1\) is the standard activation probability.
The finite list is
fixed before taking the limits, with \(w_i,D_i>0\) standard and
\(0<l_i\le .30\). The frequency endpoints are positive standard
numbers and the bands are disjoint on each label.
Write \(X,Y\) for the images of \(X_1,Y_1\) under the same
insertion, \(X_i,Y_i\) for their representatives, and \(x_a,y_a\)
for the relaxed heights on the anchor. Write \(P_i=P_{X_i}\)
using paired degree divided by \(-\mu_i\).

\begin{lemma}\label{fp:sweep-transfer}
Use the restriction, selection and common section data above,
the specialization of Lemma~\ref{fp:deep-lift}, and the preceding
minimum and recovery estimates for insertions with
\(\sup|u_i|=O(\varepsilon)\). There are balanced paired references
\(R_i\) of cap \(10M\), split by sectors, of \(M\)-moderate
degree and with \(\rho(R_i,Y_i)=O(\varepsilon/b)\). They can be
fixed before choosing a sublist, probabilities and tests.
Use legal flags of paired subbundles at precision \(f\), with
\(f\)-moderate lists of cuts and \(g\)-moderate scores
\cite[lines 37420--37445 and 37470--37474]{II}. For balanced
paired tests \(F_i\) of cap \(12M\) and
\(M\)-moderate degree require literal inequalities
\(R_i-r_i/2\le F_i\le R_i+r_i/2\) on both coordinates. Put
\[
 \mathcal L=\varepsilon^{-2}\sum_i\alpha_i\mu_i
                       \{P_i(R_i)-P_i(F_i)\}.
\]
For one slot,
\begin{equation}\label{fp:sweep-one}
 \mathcal L\le\lambda(x_a-y_a)/\varepsilon^2+
                         O_{E,F}(\mathfrak J)+o(1).
\end{equation}
For the joint test assume the ordinary and horizontal means of
\(F_i-Y_i\) are \(o(\varepsilon)\). Let \(Z\) be the response
defined below and suppose
\(\rho(Z,Y)\le(\varepsilon/b)(\delta_0+o(1))\)
for a finite \(\delta_0\) depending on the layout. Then
\begin{equation}\label{fp:sweep-many}
 \mathcal L\le\lambda(x_a-y_a)/\varepsilon^2+H_*V_*-\mathcal C_*
          +O_{E,F}(\mathfrak J+V_*\delta_0)+o(1).
\end{equation}
Here \(\mathcal C_*\) is the directed sum of
\cite[lines 37536--37564]{II}, using the local weights
\(\lambda_w\). Use standard unramified test primes \(p>3\).
For each \(p,w\), each frequency of each active source slot
may have one active partner, chosen from the other
activations independently of offsets. The choice is constant
on the pieces of a finite subdivision for each activation pattern.
\end{lemma}

\begin{proof}
\emph{Inputs to the comparison.}
We check the three properties of \cite[lines 37723--37745]{II}.
First, the minimum on sections and the isometry of common
insertion give minimality of \(Y\) for
\(h+\lambda\rho^2(-,X)/2\) among global flags of cap \(20M\)
up to infinitesimals. Here \(h\) is negative degree divided by
\(T\) on the remote band. The section height bounds and the
joint law give bounded heights and mutual distance at each index.
Second, take the same unsheared section flags at critical width
on every slot and on the remote band. The common returns are
stable and split along the finite spectator partition. To
compare their reductions, complete a slot to a shell of log
length \(\log p\), filling all labels at the same actual
thickness \(t_*\). At width \(t_*\log p\) the matched digit
map on a bar of depth \(h'\) gives rank at least
\(u h'\log p\) for every \(u<t_*\), by slicing into sufficiently
thin prefixes. The limit gives the full rank. The common cut
fractions and the inclusions under evaluation therefore give
surjectivity on the cuts, also from every larger width by prefix
inclusion. Applied to both slots from one sufficiently large
width this identifies their images on every common quotient
\cite[lines 35282--35336, 41696--41718]{II}. At place
\(\mathfrak w\) both projections use the same vertical components
since the second label is \(\Phi_{\mathfrak w}^j\) times the first.
The same argument works on the remote hits. Passage to the
mixture and removal of \(Q_W\) preserve the images by
Lemma~\ref{fp:deep-lift}.

The common insertion acts vertically on these components. Its
numerator and denominator are units at the test primes, and its
graph and inverse have pole at most \(\nu_i\) times the width
increase covering their costs, by returning through the scalar
twist and exchanging the two graph factors
\cite[lines 41720--41744]{II}. Thus the images still agree and
the inserted flags are deep, with the same cap \(M\).
On ordinary slots the placement error per unit length is
\(O_{E,F}(Mt_i\log(2/l_i)/s_{\min})\) by \eqref{fp:slot}.
The extra degree cost is \(O(M\nu_i/\eta_v)\) by the gate
bound. Since \(M,1/\eta_v\) grow more slowly than every
positive power of \(1/a_*\), the absolute degrees are at most
\(a_*^{-1/10}\). Finally \eqref{fp:table-height} and
\eqref{fp:anchor-support} give recovery and the lower support
bound with slope \(O(\varepsilon^2)\). Use the balanced
recoveries of cap \(2M\) constructed above. This verifies the
inputs before any ordinary references have been chosen.

\smallskip
\noindent\emph{Response to prescribed targets.}
Activate the anchor with radius \(r_a=50M\) and probability
\(p_a=2r_a(b+\lambda)/\nu_a\le1\). Conditional on activation
use the recoveries of \(X,Y\) with probabilities proportional
to \(\lambda,b\), respectively. Each ordinary slot has one
independent draw for its entire array. An active slot uses
the upper cut of the target shifted by a uniform offset in
\([-r_i,r_i]\), and an inactive one uses the whole cut.
For the base response use only the anchor. In a preliminary
comparison use all ordinary slots with probability one, score
zero and radius \(r_a\). There are no ordinary tests to choose
in either operation.

At threshold \(z\), for the current node masks \(N_i\), including
the anchor, maximize on global cuts \(G\) the expectation of
\[
 v(G)=\deg G+c|G|-\sum_i e(n_i(G),N_i),\qquad
 c=\varepsilon H_*+(b+\lambda)r_a ,
\]
where \(e(U,N)=|U|-|U\cap N|\), and \(n_i\) uses lengths before
division by \(T\). For the base response set \(H_*=0\).
At \((p,w)\) the feed of the remote band on \(o\) can meet
only the label \(\phi_w^{-1}o\), hence at most one slot.
Thus the displayed sum is exactly the degree loss of a
single modification, by the local array rule
\cite[lines 36564--36579]{II}. In particular different labels
over one radial interval never charge the same local condition.
The estimates of \eqref{fp:remote} and its proof apply here to
the global cuts of finite normalized degree and \(J'\)-negligible
vertical leakage specified there, also on radial subintervals.

Here are the precision details of the maximization. Divide \(M\)
into equal steps of size \(\xi\), with \(f\)-moderate reciprocal.
Choose \(\xi\) so that its product with one plus the sum of
the absolute cut degrees on the original chains is negligible
at \(g\). Round the radii upwards and allow an extra step
\(\xi\) so that rounding preserves the pointwise clamp about
the reference. Subdivide each cell into an integral number of
steps of size \(s_0\asymp W^{-3}\) and use the
left endpoints for offsets. In the actual comparison only,
give each active ordinary slot probability \(1/f\) of using
radius \(r_a\) instead. Add \(|G|^2/J'\) to the objective,
interpolated on a mesh at most \(1/R_0\). This is a maximum
of affine rewards allowed by the selectors. The modified
degree is supermodular and the increments decrease as the
threshold rises, so maximizers can be taken nested.
For a vertical scalar translate, the width return costs at
most the width increase times the horizontal length of the
remote band. The remaining loss is bounded by the leakage of
the masks, by equivariance. Taking the meet and join with
the translate increases the summed quadratic rewards by
twice the squared leakage divided by \(J'\), up to the mesh
error. Optimality gives \(J'\)-negligible leakage for scalars
of \(J'\)-moderate cost. In the base calculation the stronger
balance of the anchor targets gives this argument at \(P'\).
Lifting the units as above gives the required balance of
the base images. These comparisons use the same scalar on
all the groups, as in \cite[lines 38078--38114]{II}.

The upper and lower extreme cuts may be imposed beyond
\(\pm10M\). Indeed at the upper end the empty anchor masks
alone charge at least \((b+\lambda)(r_a+7M)\) times length.
At the lower end the bound for nonfull anchor masks is
\((b+\lambda)(r_a-7M)\) and the ordinary charge per added
length is at most \(2\varepsilon H_*\). The whole band
maximizes raw degree to the required precision. On each
coarse cell take the global cut just before any one fine step.
After division by \(T\) this gives a response \(Z\), maximizing
the unperturbed expected objective to precision \(g\) at every
threshold. Indeed the perturbation is negligible there, and
coupling offsets by their percentiles bounds the change of
the expected mask length by \(O(\xi/r_i)\) times the ambient
length, besides the negligible wide option
\cite[lines 38116--38147]{II}. We shall choose the fine steps
below.

Integrating the objective cancels its linear term since
\(\sum_i p_i\nu_i/2=c\), including the anchor. The remaining
functional to minimize is \(h\) plus
\(\sum_i\alpha_i\nu_i\E_{\rm cmp} H_{r_i}(Z-F_i)\), with
\(H_r(t)=(t^2-(|t|-r)_+^2)/2\), averaging over the anchor
choices. Denote the base response by \(Z_0\).
For nested cuts the ordinary contribution to the increment
of the maximized objective per added length lies between
\(-\varepsilon H_*\) and \(\varepsilon H_*\). Lowering the
threshold by \(u\) increases the anchor increment by
\((b+\lambda)u\) per added length, by the two extreme ends
of the offset interval. Compare one response with the other
at a threshold lowered by \(t+u\), where
\(t=\varepsilon H_* /(b+\lambda)\) and \(u\) is an arbitrary
inverse power of \(g\). Meet on the first cut and join on
the second give a gain at least \((b+\lambda)u\) times
directed leakage. Integrating both orders proves
\[
       \E (|Z-Z_0|-t)_+=0\quad\text{at precision }g.
\]
For ordered ordinary targets this comparison between their
responses works with \(t=0\) in the ordered direction.
Constant shifts of \(Z\) leave \(h\) unchanged. Differentiation
of the integrated objective, with difference quotient error
bounded by the shift times the sum of coefficients, gives
\begin{equation}\label{fp:sweep-trace}
 0=\sum_i\alpha_i\nu_i
      \E_{\rm cmp}\bigl(\operatorname{clamp}_{[F_i-r_i,F_i+r_i]}Z-F_i\bigr)
\end{equation}
to precision \(g\), including the anchor. The anchor clamp is
the identity. For ordered targets all the clamp means move in
the same direction. Retaining the anchor change and comparing
arbitrary targets through their meet proves
\[
 (b+\lambda)d_1(Z,Z')\le
       \sum_{i\ {\rm ordinary}}\alpha_i\nu_i d_{1,\rm cmp}(F_i,F_i').
\]

In fact \(Z_0\) is infinitesimally close to \(Y\) in RMS.
Comparison with \(Y\) first bounds the height of \(Z_0\)
by contraction on specialization. For two global cuts the
increase in joint upper mass on the anchor, multiplied by
\(\nu_a\), is the deficit of the join of their images inside
the image of their join. Modify by the join of the images.
Both cuts pay zero and their join pays this deficit, so
supermodularity bounds it by the sum of the two cut heights.
Integration over both scores gives pairing error
\(O(M/\nu_a)\) for bounded flag heights. The anchor penalties
therefore agree at \(Z_0,Y\) with
\(\lambda\rho^2(-,X)/2+b\rho^2(-,Y)/2\) up to infinitesimals.
Minimality of \(Y\) proves the assertion. For any fixed list
the shift bound and the Lipschitz constants of the ordinary
penalties also bound the height of \(Z\) by comparison with
\(Z_0\), so this quadratic substitution holds there as well
\cite[lines 38223--38272]{II}.

\smallskip
\noindent\emph{Degree comparison and choice of steps.}
The following argument applies both to the preliminary
comparison and to the actual one. In the former all the
ordinary input degrees are zero. At each fine step tighten
the slot conditions successively and then the global cut.
Let \(K_s\) consist of the sections of width \(W\) satisfying
the global and all the cold conditions. Impose the remote
masks on its reductions and write \(v\) for modified degree
plus \(c\) times length. The changes of
\(v(K_s)-v(G)/m'\), \(m'=T/W\), sum to zero to precision
\(T\). At the lower end the lengths are \(W,T\) and the
degrees vanish to this precision. At the upper end evaluation
to the remote band is injective by prefix restriction.
Simultaneous surjectivity onto the ordinary slots and anchor
at the bottom follows from critical evaluation on the union
of their disjoint branches followed by prefix inclusion.

When \(G_-\) drops to \(G_+\), the two expected differences
of global values with old and new masks have opposite signs
by optimality up to negligible errors. Sliding the offsets
by one step bounds their difference by a \(g\)-moderate
multiple of \(s_0|G_-/G_+|\) by \eqref{fp:remote}. After
division by \(m'\) the sum costs at most such a multiple
of \(s_0W\). On sections the quotient maps integrally onto
its image \(U/G_+\subset G_-/G_+\). The change is the
nonnegative inverse pole plus \(v(G_+)-v(U)\).
To bound the advantage of choosing \(U\) after the draw,
subtract from \(\E v(U)\) the allowance
\[
  \sum_i\nu_i\E\bigl[\one_{\{i\ {\rm active}\}}
                           e(U^{(i)},U)\bigr]
\]
where \(U^{(i)}\) resamples the entire draw at \(i\).
Maximize this penalized expression over arrays with the
same quadratic perturbation. The negative allowance is
supermodular and invariant under simultaneous nonzero scalar
translation. The preceding argument gives stable entries,
since the discrete probabilities have \(J'\)-moderate
reciprocals. Now \eqref{fp:remote} on each entry and its
intersection with its resampling bounds the extra charge
on replacing the entry by the resampling by the corresponding
allowance. The new entry in each charge is independent of
that mask and has the same marginal law. Summing gives at
most \(\E v(G_+)\) for the penalized expression, hence also
for the original family after subtraction of its allowance.
For this original family the kernels of evaluation at \(i\)
coincide before and after resampling. Their common quotient
lies in the intersection of the two images modulo \(G_+\).
Keeping one resampling throughout bounds the sum of directed
lengths by the telescoping drops of the resampled evaluation
image at \(i\), at most \(\mu_i\). These drops are independent
of the original activation. The total allowance is therefore
at most \(\sum_i p_i\mu_i\nu_i\) including the anchor
\cite[lines 38442--38523]{II}.

At a slot, summing over the offsets leaves the change from
\(+r_i\) to \(-r_i\) with weight \(s_0\alpha_i\) for each
radius option. Write \(L'\subset L''\) for the two endpoint
pairs in increasing order. Let \(D_0\) be the evaluation
image subject to the other conditions, paired with the node
image of the old global cut. The returned pair is
\(C=L'+(D_0\cap L'')\). It is balanced by closure under
meet and join. Addition of evaluation and inclusion maps
\(K_{\rm before}\oplus L'\) onto its cold coordinate. The
kernel is the graph of negative evaluation on
\(K_{\rm after}\), with its induced lattice since the two
conditions on the graph impose exactly the lower endpoint.
The drop of global value is the difference of the return
and lower mask lengths by modularity. After division by
\(m'\) this cancels the mask correction in paired degrees.
Thus the change is
\[
 d_{\rm pair}(L')-d_{\rm pair}(C)-c(|C|-|L'|)
               +\text{local charge}+\text{inverse pole}.
\]
In the preliminary comparison the local charge is zero.
In the actual one we impose the crossing conditions described
below on the return. Matching evaluations satisfy them, so
the map remains integral and the inverse pole is nonnegative
\cite[lines 38525--38619]{II}.

For fixed other draws the returns are nested. Their degrees
are bounded above by
\(d_{\rm pair}(\mathrm{whole})+\mu_i\nu_i\) up to negligible
errors, by the width estimate in Lemma~\ref{fp:deep-lift}.
The endpoint identity bounds their total integrated expected
weighted degree below at \(M\), using the input degrees,
traces and allowance, with nonnegative charges and poles.
At the anchor use the bound after multiplication by
\(\alpha_a=(b+\lambda)/\nu_a\). Choose in each coarse cell
one fine step maximizing the expected weighted sum of return
degrees. Subtracting the upper bounds on the other cells and
dividing by the mesh gives an \(f\)-moderate lower bound.
Every needed combination of the other rounded cuts in the
central cells has probability with \(f\)-moderate inverse.
Indeed the wide radius gives at least \(\xi/(2r_a)\) for
each cut conditional on target and activation, and its
probability on an ordinary slot is at least \(1/f\). The
list is standard finite. Thus every selected return has
\(f\)-moderate degree. Outside the central cells the extreme
global cut gives an endpoint return.

For the wide option the selected pair before clamping has
cap \(10M\) and its mask represents the response. The
horizontal lower bound of Lemma~\ref{fp:deep-lift} detects
equality of the cold cuts from equality of masks, by taking
the join. Thus in strictification this pair is independent
of the other draws and coincides with the canonical image
obtained by imposing only the global cut, as seen by setting
all other masks full in the central cells. In the preliminary
comparison every ordinary return is of this form. The total
lower bound and individual upper bounds give, for each
ordinary slot, some realization of \(M\)-moderate flag degree.
Its excess over the full list margin relative to \(Z_0\)
vanishes at \(g\) by the shift bound. This supplies the
competitor in the reference minimization above, proving the
claimed reference bounds before any actual tests are used.

In the actual comparison the selected return is the clamp of
the same canonical image between the endpoint cuts. The
interval contains \(R_i\), so the excess of this clamp over
the full list margin is at most the reference excess plus
an error negligible at \(g\), by the directed inequalities
on meets and joins. Multiplying this difference by \(g\)
and using reference optimality gives \(P_i(C_i)\ge P_i(R_i)\)
to precision \(g\). The reference and the response both lie
within the full list margin of \(Z_0\) up to excess negligible
at \(M\). Twice this margin is eventually less than \(r_i/2\).
The literal test bound and the score cap therefore make the
RMS change under clamping negligible at \(M\).
The unclamped ordinary mean equals the global response mean
by \eqref{fp:remote} on radial subintervals and inversion of
the horizontal weight. Selection increases the summed return
degrees. For the wide option at the tightened slot the
weighted difference \(d_{\rm pair}(L')-d_{\rm pair}(C)\)
is bounded below by a negligible negative quantity, by the
upper bound on return degrees and the factor \(1/f\).
We may therefore omit this option in the lower estimate.
The conditional expected return degree on the remaining option
is then moderate at \(M\) with the indicated weights. Restoring
its full probability and choosing the largest return degree over
the other draws preserves the lower estimate for the changes
up to negligible error \cite[lines 38718--38737]{II}.

\smallskip
\noindent\emph{Crossings and traces.}
At one ordinary prime and group \(w\), subdivide by the
translated endpoints of all possible partners. On each
selected source piece prescribe \((L')^*+U\), where a star
is projection of the reduction onto the common quotient and
\(U\) is the partner condition there. For an anchor source
intersect \(U\) also with the canonical partner image, even
when that partner is inactive. For an ordinary source use the
anchor edges when the anchor is active. Each condition holds
on both summands of the map onto the return. Radial splitting
gives the direct sum of the projected images on distinct
source pieces. At an anchor frequency the ordinary label is
uniquely \(\phi_w o\), so the simple anchor edges also satisfy
this rule. Distinct groups are separate entries of the place
array. Consequently a single modification at each prime costs
the sum with weights \(\lambda_w\) of
\[
 e(C^*,(L')^*+U)=e(C^*,U)-e((L')^*,U).
\]
The independence just proved passes to stars by the bound
of bar depth times cold leakage. For integrated lengths and
charges, replacing fine steps by selected ones costs at most
the mesh times the summed variations of the nested input
cuts times a \(g\)-moderate depth. Coupling by percentiles
gives the same bound on restoring continuous offsets, using
the two neighboring cells as well. The wide option may now
be removed from lengths and charges
\cite[lines 38739--38787]{II}.

On ordinary edges this gives \(\varepsilon^2\mathcal C_*
+o(\varepsilon^2)\) in the joint case. Indeed the response
estimate gives \(\rho(C_i,Y_i)=o(\varepsilon)\) in the full
limit by contraction and the density ratio at most \(e^{.30}\).
The bar depth and slot length are both \(O(\varepsilon)\),
so the integrated error before weighting is \(o(\varepsilon^3)\)
on each fixed edge. The partner offset remains uniform given
the selected edge.

For the simple edges joining \(i\) to the anchor, the two
weighted prime sums in Section~\ref{fp:compare} give total
mass \(\mu_i\nu_a\) and the original cut proportions on both
sides to precision \(M\). On the high side one uses that
vertical powers of this prime act by units at every remote
hit. Balance, equivariance and detection of equality give
invariance of the cold cut, allowing the tower calculation
on the ambient object and on its quotient by the reduced
cut \cite[lines 38821--38853]{II}. On the low side the two
prefix depths use \(dt_i\pm d\sqrt{a_*}\). The relative
error is negligible at \(M\). Thus the combined stars preserve
means and contract RMS. For ordinary flags of degrees at
least \(-a_*^{-1/10}\) they preserve RMS to this precision.
Indeed the deficit in the join of the images is bounded by
the separation rebate before projection. The integrated
rebate is bounded by the cap times the degree bounds for
the meet and join and the negatives of the two flag degrees.
Division by \(\mu_i\nu_a\), with \(\nu_a\asymp a_*^{-9/20}\),
makes this negligible at \(M\). This applies to the selected
returns of moderate degree as well as to \(X_i,Y_i,F_i\).

Write \(L_i=F_i-r_i,\ L_a=F_a-r_a\) for the lower flags.
When the anchor is tightened its lower star contributes zero
since the ordinary and canonical cuts are then full whenever
the lower cut is nonzero. Use
\(e(C_a^*,U)=|C_a^*|-|U|+e(U,C_a^*)\)
and drop the last nonnegative term. The integrated length
of \(C_a^*\) equals that of the canonical partner star to
the stated precision, since both represent the response.
The remaining charge is the leakage of that canonical star
modulo the ordinary condition. Replace it by the clamped
return using contraction. For \(|z|\le r\) the weighted
offset integral is \(p(z+r)^2/(4r)\). The bound holds by
clamping against an ordinary target and by the cap against
an anchor target. Hence the two directions give together,
with weight \(\alpha_i\mu_i(b+\lambda)\) and averaging the
anchor choice,
\[
 \tfrac12\{D(C_i,L_i)+D(C_i,L_a)-D(L_i,L_a)\},
\]
where \(D\) denotes squared distance on the combined stars.
Expanding the shifts leaves the same expression with
\(F_i,F_a\) in place of \(L_i,L_a\), plus
\(r_a\tr(C_i-L_i)+r_i\tr(C_i-F_a)\), with \(\tr\) denoting
the mean score. The first trace cancels the anchor part of
\(-c\tr(C_i-L_i)\) after applying the respective weights.
Summing the second and using \eqref{fp:sweep-trace}, the
total remaining trace terms are
\[
 -\varepsilon^2H_*V_*
 -\varepsilon H_*\sum_i\alpha_i\mu_i\tr_i(C_i-F_i)
 -\varepsilon V_*\sum_i\alpha_i\nu_i\tr_i^h(C_i-F_i).
\]
The last two are \(o(\varepsilon^2)\) in the joint case.
For one slot each has absolute value at most
\(\varepsilon^2H_*V_*\le\varepsilon^2\mathfrak J\) by clamping.

In the unshifted squares substitute \(X_i,Y_i\) for the two
anchor targets by the agreement of stars and contraction
on the recoveries. The distances involved are bounded at
each index by the common laws and the response comparison.
The \(X_i\) terms combine with the ordinary degrees to give
\(\alpha_i\mu_i(P_i(C_i)-P_i(F_i))\) and a nonnegative square.
The \(Y_i\) terms are bounded in absolute value by
\(b\alpha_i\mu_i r_i\rho(C_i,Y_i)\) by the triangle inequality.
Their sum is \(O(\varepsilon^2V_*\delta_0)+o(\varepsilon^2)\)
in the joint case and at most \(2\varepsilon^2H_*V_*\) up
to infinitesimals for one slot, by the shift bound. The
anchor degrees give
\[
 (b+\lambda)\E[-d_{\rm pair}(C_a)/\nu_a-y_a]
                            -\lambda(x_a-y_a).
\]
The first term is bounded below by \(-o(\varepsilon^2)\)
by \eqref{fp:anchor-support} and the shift bound. The anchor
trace, whole degree shift and allowance are negligible by
the sizes of \(\mu_a,\nu_a\). On ordinary slots the allowance
and the change from \(d_{\rm pair}(L_i)\) to
\(d_{\rm pair}(F_i)\) together cost
\[
  \sum_i p_i\bigl(\mu_i\nu_i+
               |d_{\rm pair}(\mathrm{whole}_i)|/2\bigr)
       \ll_{E,F}\varepsilon^2\mathfrak J
\]
by \eqref{fp:slot}. Combining the estimates in the telescoping
identity and using \(P_i(C_i)\ge P_i(R_i)\) gives
\eqref{fp:sweep-one} and \eqref{fp:sweep-many}.
\end{proof}

\subsubsection{Terminal shear.}
We finish with the cost on a single storage register on \(o\).
Write \(\varepsilon w\) for nominal thickness, \(S\) for
midpoint frequency, \(l\le0.3\) for log length, \(B\ge1\),
\(D=B/\sqrt S,\ v_0=\varepsilon/\sqrt S\) and
\(k=\varepsilon D/4\). Put \(X=X_1,\ Y=Y_1\) and let \(T_1\)
be \(X\) moved to time \(\varepsilon\). For a balanced paired
flag \(Z\) literally within \(k\) of the deep lift of \(Y\),
\begin{equation}\label{fp:bare-shear}
 P_{T_1}(Z)-P_X(Y)\ \ge\
 r\operatorname{avg}_{\log s}\log(1+\varepsilon^2/(sH_\lambda))
       -O_{E,F}\big(k\varepsilon w\log(2/l)/S\big)
\end{equation}
up to infinitesimals. Indeed, projecting to the original
degree only decreases the left side, with equality at the
reference \(Y\). Each integral width increment is monotone
on cuts. Its value on \(Z\) is therefore bracketed by those
on \(Y\pm k\). This gives the displayed width error by
\eqref{fp:slot} and allows us to work on critical sections.
The minimum for \(X_v\) there is independent of \(v\).
Strong convexity gives excess at least
\(\lambda\rho^2(Z,Y_v)/2\). Changing comparator to \(T_1\)
produces a mixed term bounded by
\(\lambda\rho(T_1,X_v)\rho(Z,Y_v)\). Completing the square
leaves the lower bound
\[
 \frac\lambda2\big(\rho^2(T_1,Y_v)-\rho^2(X_v,Y_v)
                                    -\rho^2(T_1,X_v)\big).
\]
In the motion law the column terms cancel. Relative to
\(\operatorname{diag}(h,v)\), \(h=1,H_\lambda\), the sheared
form \(H_\lambda x^2+(y+\varepsilon x/\sqrt s)^2\) has
eigenvalues \(a'/h,\ H_\lambda/(va')\) up to relative
\(O(1/v)\), where \(a'=H_\lambda+\varepsilon^2/s\). This
follows by trace and determinant. The small eigenvalue cancels
in the difference up to \(O((\log v)/v)\). Letting \(v\) grow
leaves \(\lambda\log H_\lambda\log(a'/H_\lambda)\) in the
integrand, proving \eqref{fp:bare-shear}.

Denote insertion by a tilde, and suppose
\(\sup_i |u_i|\le4\zeta\varepsilon,\ 0<\zeta\le1\).
Let \(I\) be the inserted reference. The only sweep bound
needed here concerns an unchanged comparator. For any balanced
paired test \(F'\) literally within \(2k\) of \(I\) on both
coordinates, the single slot comparison at activation one gives
\begin{equation}\label{fp:fixed-test}
 \frac{P_{\widetilde X}(I)-P_{\widetilde X}(F')}{\varepsilon^2}
 \le O_{E,F,\lambda}\left(
 D\left(\frac{\zeta^2}{wl}+\frac wS\log(2/l)\right)\right)+o(1).
\end{equation}
Indeed the coefficient on the left in the sweep is \(wl/(2D)\),
the anchor term is \(O_\lambda(\zeta^2)\) by
\eqref{fp:table-height}, and the slot error is
\(O_{E,F,\lambda}(w^2l\log(2/l)/S)\). This uses the sweep
before the change of comparator, with no stability assumption
on a pair of slots. The reference has cap \(10A_0\), so the
literal bound on both coordinates gives cap \(12A_0\).
To justify the degree condition, suppose the inequality fails
on a set belonging to the limiting filter. On this set the test
objective is bounded above by the reference objective plus a
bounded multiple of \(\varepsilon^2\). Its distance term is
nonnegative, so the height bound gives a lower bound on the
degree. Together with the upper subdegree estimate this gives
\(A_0\)-moderate degree there. The single slot comparison
therefore applies on that very set, a contradiction
\cite[lines 37497--37514 and 42531--42534]{II}.

Take a test \(F_1\) literally within \(k\) of \(I\).
For the exchange of \(Y,F_1\) use the graph of the coarser
insertion in \cite[lines 42543--42562]{II}. Explicitly, with
\(R=1/\eta_v\) choose a dyadic multiplier \(b''\) with
\((b'')^2/R\in[\zeta v_0,4\zeta v_0]\). The numerator cost is
bounded by \(r\sup_i u_i^2/(\zeta v_0)\le16r\zeta v_0 S\),
and the denominator has cost zero. The graph is deep by
commutation. Its pole divided by \(\mu\) is \(O(\zeta v_0)\)
since \(\nu/\mu\ll 1/S\).
For the \(d_1\) discrepancy from the exact insertion on
\(Y,T_1\), apply \eqref{fp:coarse-gate} first on \(Y,X\).
Since \(\eta_v(b'')^2\le4\zeta v_0\), the bound is
\(O_\lambda(\zeta v_0)\). The motion commutes with insertion
on the spectator axis, giving the same bound on \(T_1\).

The outputs \(Z,F'\) at radius \(k\) are balanced because the
unit actions commute with grading, meets and joins. They
satisfy the literal bounds for \eqref{fp:bare-shear} and
\eqref{fp:fixed-test}, respectively. Exchange and contraction
give
\[
 P_{T_1}(Z)-P_{T_1}(Y)\le
 P_{\widetilde T_1}(F_1)-P_{\widetilde T_1}(F')
                              +O_\lambda(k\zeta v_0).
\]
For the replacement of the coarse comparator here, expand the
mixed difference of squared distances as a difference of
pairings. The increment against ordered comparators increases
with the flag by the intersection formula. Bracket \(F'\) by
\(F_1\pm k\) and pass through the meet for unordered comparators.
This costs at most \(\lambda k\) times their \(d_1\) distance.

The clamp about \(F_1\) fixes \(I\), so
\(d_1(F',I)=O_\lambda(\zeta v_0)+o(\varepsilon)\) by the
reference estimate in the full limit. Since
\(\rho^2(F',I)\le2k\,d_1(F',I)\), we get
\(\rho(F',\widetilde Y)=O_\lambda(v_0\sqrt{B\zeta})+o(\varepsilon)\).
In changing comparator back to time zero at \(Y,F'\) the
terms at \(Y,\widetilde Y\) cancel by isometry. The remaining
mixed difference is \(O_\lambda(v_0^2\sqrt{B\zeta})+
o(\varepsilon^2)\) by the four point inequality and
\(\rho(T_1,X)=O_\lambda(v_0)\). Combining the preceding bounds
and expanding the logarithm at fixed \(S\) proves
\begin{align}
 \frac{P_{\widetilde X}(I)-P_{\widetilde T_1}(F_1)}
      {\varepsilon^2}
 &\le -r e^{-r/\lambda}\operatorname{avg}_{\log s}(1/s)
             \notag\\
 &\quad+O_{E,F,\lambda}\left(
 D\left(\frac{\zeta^2}{wl}+\frac wS\log(2/l)\right)
                    +\frac{B\sqrt{\zeta}}S\right)+o(1).
 \label{fp:terminal-bound}
\end{align}
Here \(k\zeta v_0+v_0^2\sqrt{B\zeta}\ll
\varepsilon^2 B\sqrt\zeta/S\). In particular no extra factor
of \(d\) occurs in the logarithmic term. The physical thickness
enters the width error, whereas the logarithm is averaged with
the normalized frequency law on the selected label.

\subsection{Local updates on the moving slots}\label{fp:updates}

\begin{proposition}\label{fp:motion-update}
Fix a band of log length $0<l\le .10$ and geometric midpoint $S$.
Fix $w>0$, $\lambda\ge1$ and a positive integer $N$. Take
$\varepsilon\downarrow0$ through powers of two. Use nominal
thickness $\varepsilon w$ and put
$\Delta=\varepsilon/(N\sqrt S)$. Take the $N$ main copies with
phases $\alpha=j+2$ and the storage copy with phase $0$. Insert
the common table of \cite[lines 30945--30971]{II}. For $C_0>0$
and dyadic $0<\eta<.1$, take $K_1\in[N^2,2N^2)$ with $dwK_1$
a power of two. On sector-split flags there are finite updates
contracting aggregate RMS, with threshold slack at most
$8 C_0\Delta$ on each participating copy in each round.
At the ideal input the change of score on main copy $j$, in
units of $\Delta$, has label
\begin{equation}\label{fp:motion-value}
        -[V]_{C_0}-\eta u[V]_{C_0/\eta}
                   +(2C_0j/K_1)(\xi-\tfrac12),\qquad
        V=\sqrt{S/s}\,U(\log s).
\end{equation}
The label is read after the arithmetic, tangent and sector limits
in this order. Here $s$ is log-uniform, $U(\log s)$ has law
$\mathcal N(0,2)$ conditionally on $s$, and $u,\xi$ are independent
uniform variables on $[-1,1]$ and $[0,1]$ independent of $(s,V)$.

For the comparators of \cite[lines 30942--30971]{II}, with
$P_{\varepsilon}$ on storage only at the end, put
$C_+=\max(1,C_0)$ and $\tau=\|V-[V]_{C_0}\|_2$. If the aggregate
input distance from the ideal divided by $\Delta$ is $\beta_{\rm in}$,
the increase in the sum of squared distances to the comparators is
at most
\begin{equation}\label{fp:motion-dist}
 \Delta^2\left\{O_\lambda\big(N C_+(C_++N\tau+\beta_{\rm in})\big)
                            +o(1)\right\}.
\end{equation}
For subbundle inputs the total loss of degree divided by $\mu$ is
at most
\begin{equation}\label{fp:motion-cost}
       O_{E,F}\left(C_0 N\Delta\,
              \frac{N^2\varepsilon dw}{S}\log\frac{2N}{\eta l}\right).
\end{equation}
This holds for the original bundles and for the paired bundles
with the lifts of Lemma~\ref{fp:deep-lift}. At fixed positive
slack in \eqref{fp:motion-dist} the same choices work for all
inputs.
\end{proposition}

\begin{proof}
Work first on the original slots. In units of $\Delta$,
the motion $P_{x\varepsilon/N}Y(1,1,I_r)$ gives the line $xV$.
Indeed the two relative row logarithms divided by $\Delta$
tend to $\pm(x'-x)\sqrt{S/s}$, so the assertion including
second moments follows from Proposition~\ref{fp:motion-transfer}.
The line is a flat with the score representation of
\cite[lines 34168--34211, 34347--34404]{II}. The operators
preserve the kernels of restriction to any fixed fraction of
the orders. On the quotient they give the same line with the
same probability law, by restriction of the returns and of the
matrices. Thus the pairing with a suffix starting at fraction
$b$ is $(1-b)$ times the relative trace for every label on the
line, by the projection argument of \cite[lines 34450--34518]{II}.
The factor is unchanged on $o$ since the fraction is computed
from $nt_*$. Splicing the suffixes as in
\cite[lines 34525--34671]{II} gives the independent layer $\xi$
and allows all square integrable labels nondecreasing in $\xi$.
The spectator splitting gives the independent uniform coordinate
$u$, common to all copies. In the copy of phase $\alpha$ measure
labels from the origin in which the inserted ideal has label
$(\alpha+\eta u)V$. A common label $xV$ then corresponds to
absolute phase $x\varepsilon/N$ by the rounding of the marker
table and Proposition~\ref{fp:motion-transfer}.

\paragraph{The probe and its pairing.}
Put $R=\varepsilon dwK_1$, dyadic and less than one for small
$\varepsilon$. In each residue class of the spectator index $i$
modulo $1/R$ use the nodes
\[
               \lfloor i R\rfloor+nR\alpha/(2\eta).
\]
There are $nR$ consecutive nodes in each of the two copies. The
marker is a single integral affine function of the node on
both lists, since for $i_0=i\bmod(1/R)$ and node $J_0'$,
\[
      n\alpha/(2\eta)+i+(1-n)/2
               = J_0'/R+i_0+(1-n)/2
\]
and the multiplier in \cite[lines 30949--30952]{II} is even.
We may take $W'=5N/\eta$. At coefficient $j'$ clip
$j'-b nR$ to $[0,nt_*]$, $-1/K_1\le b\le2$, and take its
integer part. Round down in steps of $\lfloor nt_*/c_{\rm acc}\rfloor$
with $nt_*$ retained. Use this same table in each group.
The relative layer error is $O(1/c_{\rm acc})$.
Since $nt_*/(nR)\to1/K_1$, the limiting mask at layer $\xi$
selects the initial interval of length
\[
 q(\xi)=\min(2,\max(0,b+\xi/K_1)),\qquad
 p_0=\tfrac12\int_0^1q(\xi)\,d\xi .
\]
The probe estimate and \eqref{fp:slot} give
\[
  -\deg(\one_P-p_0)/\mu
        \ll_{E,F}\frac{N^2\varepsilon dw}{S}
                          \log\frac{2N}{\eta l}.
\]
The whole degree covers centering and the same bound holds
for a single suffix on one copy.

Here are the details permitting this mask to be read in sorted
order. Stack two flags of the same absolute phase and the same
parameters. Order their sectors and add a bounded array $D$
nondecreasing in the order and in the layer, constant on a finite
partition. For variations of phase, parameters or staircase,
the change of the pairing with $\one_P$ equals the change in
\[
 \operatorname{avg}_{j',\xi}
     \one_{\{j'/(nR)\le q(\xi)\}}\big(\operatorname{trace}(Y)
                                             +D(j',\xi)\big)
\]
up to an infinitesimal at each fixed $\varepsilon$, in original
score units. For the sorted suffix mask itself this follows by
the common prefix fractions and spectator splitting. For the
probe, use the graph test comparison of pairing differences
above. All the flags are reachable, since the staircase uses
nested suffix masks, and their squared differences are uniformly
integrable for fixed insertion by the motion law. On a digit
quotient the transform $G(r_0)^{-1}U^k$ fixes the suffixes and
takes the probe to the code before permutation up to infinitesimal
rank. The resulting error in a pairing difference is infinitesimal
by the four point inequality. The Newton matrix in the chosen
order takes the sorted mask to this code and fixes the common
replica and the staircase cuts, by spectator invariance and
triangularity. For two different orders subtract the same
reference with zero staircase. Permuting the masks fixes its
replica, so the reference contributions cancel. This proves the
formula in horizontal length. Radial subdivision gives it in
ordinary length, since on each piece the error in reweighting
pairing differences is bounded by the excess of the band ratio
over one times the $d_1$ distance. This is the use of
\cite[lines 33638--33717]{II} requiring the common projection.

On the resulting chart the pairing is affine along the common
$V$ direction. The affine directions form a closed vector
sublattice by the concavity and sorting argument of
\cite[lines 34429--34448]{II}. Thus common indicators of
velocity intervals are also affine directions by approximation
with ramps. Exchanging two bounded arrays on one such interval
preserves the sum of their pairings. To see this, shift the second far up
on the interval and far down off it, sort by join and meet and
use supermodularity. The affine increments cancel and reversing
the exchange proves equality. Consequently one may use a
different sector ordering in each of finitely many velocity
intervals, with the same probe.

\paragraph{One update and the path.}
Temporarily shift the participating sectors, add
$a\Delta(\one_P-p_0)$ on their direct sum, grade back to sectors
and undo the shifts. Allow convex interpolation of alternatives
with the same duration $a$. Integral projections split the
bundles, so the temporary shifts cancel in degree. Grading
cannot decrease total degree and interpolation is concave for
degree. Thus the cost is at most $a\Delta$ times the displayed
probe bound. Addition and grading contract the aggregate RMS.
The added scores have absolute value at most $a\Delta$, giving
literal threshold slack $a\Delta$ before strictification, also
after interpolation. In units of $\Delta$ and with the temporary
shifts applied to both flags $F,G$, the increase of squared
distance to the split competitor $G$ is at most
\begin{equation}\label{fp:motion-gate}
      2a\big(D_P(F)-D_P(G)\big)+a^2\|\one_P-p_0\|_2^2 ,
\end{equation}
where $D_P$ denotes pairing with $\one_P-p_0$.
Expand the square in the apartment of $F,\one_P$ and use
concavity and homogeneity of the pairing with $G$. The final
grading fixes the split competitor. The four point inequality
makes $D_P$ Lipschitz with constant one in normalized RMS.

Take a fixed standard power of two $m'$ as the number of
sectors per copy, so $m'$ divides $nR$. If the gaps in sorted order are at
least $a$, increasing the fully selected sectors by $a$
preserves order and layer monotonicity. Write $W_1$ for the
indicator that the right endpoint of the sector is at most
$q(\xi)$. In the limiting chart the proposed addition
$a(W_1-p_0)$ changes the centered pairing by
$a(1-p_0)\E W_1$. This holds in each velocity interval, since
the uncentered increase is bounded by the mean increment there
and equality holds in the sum for a single order. Using the
proposed flag as competitor in \eqref{fp:motion-gate}, the
squared error divided by $a^2$ is at most
\[
 \E(W_1-p_0)^2-2(1-p_0)\E W_1+p_0(1-p_0)
             =p_0-\E W_1\le1/(2m').
\]
Only one sector at a given layer may be selected in part.
The sum over two copies is bounded by $1/m'$.

For completeness let $v$ be a finite interval quantization
of $V$ to RMS error $1/m'$ and $z$ the sector midpoint in
$[-1,1]$. Put $B(v)=\min(1,C_0/|v|)$, with $B(0)=1$.
At time $t'\in[0,1]$ in round $j$ put $s'=j-1+t'$.
Give both copies the term $(2C_0/K_1)s'(\xi-1/2)$ and add
respectively
\[
 \begin{aligned}
 f(v,z)&=v\{j+2-t'B(v)+(\eta-t'B(v))_+z\},\\
 g(v,z)&=v\{s'B(v)+(\eta-s'B(v))_+z\}.
 \end{aligned}
\]
Initialize the main layer term by centered suffix steps of total
duration at most $2C_0$. For a uniform $x\in(-C_0,C_0)$ the
temporary shifts are $(j-1)x-f(x,z)$ and $(j-1)x-g(x,z)$.
The main sectors lie above storage for $v>x$ and below for $v<x$
because the principal difference has slope at least one and the two
sector terms are each $\eta$-Lipschitz. Within either copy
the order follows the sign of $v-x$ when the positive part is
active. Resolve ties by a common random permutation.
If $q_1$ is the right endpoint in sorted order, then
\[
 \int_{-1/K_1}^2(W_1-p_0)\,db=1-q_1+(\xi-\tfrac12)/K_1,\qquad
 2C_0\E(1-q_1)=-vB(v)(\pm1+z\one_{\rm active})-C_0/m'.
\]
Here the plus sign is for the main copy. The second identity
uses $\E_x\operatorname{sign}(v-x)=vB(v)/C_0$ and the half
sector beyond the midpoint. These are precisely the two
velocities off the breakpoints, with common error $C_0/m'$.

A finite distribution of $x$ preserves the sign probabilities
at all the quantized values and avoids equality there. Use
sufficiently small perturbations for the tie orders and omit
arbitrarily short intervals about the finitely many breakpoints.
Elsewhere the gaps have a positive minimum. Monotonicity gives
finite quadrature in $b$. Choose each time step so that its
duration $2C_0(2+1/K_1)$ times the step size is below the
minimum gap. Interpolation and contraction sum the errors along
the prescribed path, so the resulting error tends to zero as
$m'\to\infty$ after the tangent limit. Each round has total
duration at most $2C_0+2C_0(2+1/K_1)\le8C_0$.
The endpoint formula for $f$ gives \eqref{fp:motion-value}.
The degree and threshold bounds follow by summing the durations.

\paragraph{Uniform comparison and passage to paired flags.}
At round $j$ use the ideal main reference and the ideal storage
reference at time $\varepsilon j/N$, with the corresponding
comparator parameters $h=e^{r/\lambda}$ and $c=e^{2/\lambda}$.
For a suffix probe the reference and comparator centered
pairings agree by the prefix law. For a paired probe both pairs
are within $O_\lambda(1)$ in rescaled RMS of aligned flags of
phase $(j+2)\varepsilon/N$, since the time changes are at most
$4\varepsilon/N$. The sorted formula gives zero centered
difference for the aligned pairs, so the original difference
is $O_\lambda(1)$. Replacing the fraction by its standard part
here costs an infinitesimal at fixed $\varepsilon$.

Moving the storage comparator by one time step changes its
squared distance to the old reference by $O_\lambda(1)$ in
rescaled units. Indeed the squared distance of the two row
forms is smooth and even in their relative shear, which changes
from zero to $\Delta\sqrt{S/s}$. For the ideal path, the
distance from the references is $O(C_++N\tau)$ by the storage
label and the clipping error. Within a round the same bound
follows from its duration. For arbitrary inputs add
$\beta_{\rm in}$ by contraction. By the four point inequality
each comparator switch thus costs $O_\lambda(C_++N\tau+
\beta_{\rm in})$ in squared distance. The temporary shifts
are $O(C_0)$ and the pairing is Lipschitz, so
\eqref{fp:motion-gate} gives the same bound times the duration
for every substep. Summing gives \eqref{fp:motion-dist}.
All approximations concern only the fixed references, probes
and ideal path. The estimates for arbitrary inputs use the
literal contractions and four point inequalities. This gives
the same filter set for all inputs at each fixed slack.

Finally the probes are invariant at $Q_0(1.134)$ under radial
projectors and allowed vertical scalars. Indeed the suffixes
are restriction kernels and the permitted matrices commute
with both actions. Thus they are deep. Use the nested lifts of
Lemma~\ref{fp:deep-lift} with unchanged degrees and the lifted
integral sector projections. The degree argument applies on
the paired objects and the distance argument on their first
coordinates. The shift inclusions hold on both coordinates by
the operations just described. This proves the paired assertion
without requiring a paired lift of a long interpolation graph.
\end{proof}

\subsection{The order of the common choices}\label{fp:one-choice}

\begin{proof}[Proof of Proposition~\ref{fp:arithmetic}]
There are two different uses of distant frequencies in the
construction. We specify which flags occur in each one.

\paragraph{A table chosen before evaluation.}
Use Proposition~\ref{fp:restriction-transfer} with the single
partial separation by \(N_0\). The stationary level in the proof
of Proposition~\ref{fp:register-to-pool} works for all permitted
prefixes and fresh rows. Choose the stage on one designated
remote tile. The costs on its tree have joint representatives
by the tagged selection of \cite[lines 28309--28331]{II}.
The pulse witnesses are needed only on this pool, separately
for each fixed standard request.

The register programs on simultaneous requests and their
specializations to the permitted pools use the joint tables
of \cite[lines 22933--22959, 22993--23002, 23071--23079,
23302--23308 and 27539--27543]{II}. For the sign choice after
horizontal insertion take a minimum on representatives of the
\(2^r\) heights, retaining the designated symmetry at diagonal
rounded matrices \cite[lines 29280--29289 and 30186--30196]{II}.
Lemma~\ref{fp:table} now gives a single table on the original
score grid for the anchor inputs just constructed. Use the
spectator option throughout. The initial representatives have
this symmetry, and the pencil and branch operations act on
other coordinates. For these actual inputs the second grid in
Proposition~\ref{fp:lift-minima} makes \(D\) independent of the
remote tile through \(P_{\rm sc}\). The actual high projection
agrees with its ideal model in \(d_2\) through \(c_{\rm acc}\)
by projection of the intersections of the input cuts. Since
\(\Pi\) is nonexpanding and \(\sqrt{2D}\le A_0\) is
\(1\)-Lipschitz, the comparison passes to the ideal model
through \(c_{\rm acc}\). Cheap shears preserve \(D\), so the
constancy along the motion on the designated tile holds on each
tile \cite[lines 29538--29575]{II}.

\paragraph{The global bands and the exclusions.}
At the two global bands
of Sections~\ref{fp:anchor-transfer} and~\ref{fp:section-minimum}
the parameters are \(R_0,1/J',T J'\), at their respective
scales. They and their reciprocals lie below the corresponding
\(\Omega\) in the scale ordering. Even the second \(\Omega\)
is below \(g_{\rm sc}=Q_0(1.14)\), with power gaps.
Both bands are therefore main slots in this construction. We
use critical evaluation at their own widths \(T\), keeping the
original section flags in both cases
\cite[lines 41681--41694 and 42225--42253]{II}.

The extension to the grid of Section~\ref{fp:motion-section}
keeps the same choices. The stabilization was through
\(f_{\rm sc}\) and the powers of \(\lambda_0\) in the errors
remain negligible through \(Q_0(1.15)\). The estimate
for the enlarged range uses the original representatives and
only requires a moderate height there
\cite[lines 27428--27441]{II}.
Proposition~\ref{fp:motion-transfer} removes the two exceptional
sets on that one grid. A prescribed standard slot is obtained
by rounding the endpoints inward and the thickness down.
The missing horizontal fraction tends to zero, as do the
parameter errors by continuity of the matrix metric. This
is sufficient for each fixed standard layout. Fix the spectator
axes and the filters for the tangent and sector limits at this
stage.

\paragraph{References and tests.}
The estimate \eqref{fp:coarse-gate} for original flags uses the
two signed vertical tests and spectator permutations. Thus
Proposition~\ref{fp:motion-transfer} and \eqref{fp:motion-short}
are available for the minimum on sections. The comparison
\eqref{fp:insertion-input} for varying competitors was derived
in Proposition~\ref{fp:insert-local}. In
Lemma~\ref{fp:sweep-transfer} the preliminary comparison with
zero ordinary scores uses the two anchor recoveries. It supplies
competitors for the reference minimization. With the column and
stabilizer fixed we then choose the references once, before
subsets, probabilities or tests. The updates of
Proposition~\ref{fp:motion-update} can be chosen at fixed slack
uniformly in their input flags. They act on the ideal sector
grades independently of the stabilizer, and on the selected
references for the actual tests. This proves the assertion.
\end{proof}

\subsection{The first return at a fixed place}\label{fp:returns-section}

\begin{lemma}\label{fp:velocity}
For the choices of Proposition~\ref{fp:arithmetic}, the velocities on the
distinguished branch over \(w\mid v\mid p\) have a common
measurable law on each orbit modulo \(f_v\log p\). For almost
every starting point, simultaneously over the stations,
\begin{equation}\label{fp:recurrence}
 \begin{gathered}
 U(x)\sim\mathcal N(0,2),\\
 U(x-j\log p)+U(x+j\log p)
       =2\cos((j/f_v)\theta_v)\,U(x)\qquad (f_v\mid j).
 \end{gathered}
\end{equation}
The laws may be chosen before any of the layouts used below.
\end{lemma}

\begin{proof}
Set \(f=f_v\), \(q=p^f\) and \(s_j=p^{-j}\rho_0\) for
\(1<\rho_0<p\). In a fixed vertical component the label at
station \(j\) is \(\Phi_{\mathfrak w}^{-j}\gamma\).
The distinguished part thus occurs on the components
\(\Phi_{\mathfrak w}^{j}D_F\). These components agree precisely
for indices in one class \(j_0\bmod f\), since the decomposition
group acts on the initial embedding with orbit length \(f\).

To compare the base cuts, complete each band to a shell of log
length \(\log p\), filling all labels on each arc with actual
thickness \(t_*\). The critical width is \(t_*\log p\).
Slice a bar of depth \(h\) into thin horizontal pieces. On each
piece the target maps to the full rectangle of digit thickness
\(b<t_*\) as soon as
\(t_*-b>h_{\rm piece}\sup s_j/\log p\). The composite is
the digit map at matching width. Adding the lower bounds for
the ranks on the successive pieces gives at least \(bh\log p\).
Letting \(b\uparrow t_*\) proves simultaneous surjectivity in
the category with zero length objects removed. The equal cut
fractions give the same assertion on the base cuts.
Conversely, for a rectangle of thickness \(b\) use slots of
thickness \(b+\epsilon\) at sufficiently low frequencies
to bound the image on each arc and vertical coset. For a cut
of fraction \(z\) the bound on an arc of length \(l\) is
\(z(b+\epsilon)hl/d\). We choose at station \(j\) the label
\(\Phi_{\mathfrak w}^{-j}C\) for a prescribed component coset
\(C\). Letting \(\epsilon\downarrow0\) and adding over the full
shell gives equality, because the image contains the cut at
matching width. It therefore splits along these arcs and cosets.
As in \cite[lines 35282--35380]{II}, the same comparison for
prefixes gives the vertical grading. The digit base is still \(p\).

Let \(\pi\) be a root of \(X^2-a_vX+q\). Write
\(\gamma=\Phi_{\mathfrak w}^{j_0}\delta\), \(\delta\in D_F\).
At station \(j_0+fk\) the inverse label is
\(\delta^{-1}\Phi_{\mathfrak w}^{fk}\).
For a finite integral relation
\[
               \sum_k n_k\pi^k=0,\qquad\sum_k n_k=0,
\]
apply \(\delta\) before reducing at \(\mathfrak w\).
The first relation kills the grid variable by the \(q\)-power
Frobenius \(T\). Indeed when \(\pi\) is nonreal shift to
nonnegative powers and divide by the monic quadratic. If \(\pi\)
is real, then \(f\) is even, \(\pi=\pm p^{f/2}\), and
\((T-[\pi])^2=0\) implies \(T=[\pi]\) since every nonzero
elliptic endomorphism is an isogeny. Frobenius is bijective on
geometric points, so we may undo the shift. The marker correction
becomes \(\Phi_{\mathfrak w}^{fk}y_i-\delta y_i\). The first
terms cancel on reduction by the polynomial and the second by
\(\sum n_k=0\). The corrections lie in \(E[M]\), on which
reduction is injective.

After these cancellations the remaining matrices in the product
are conjugates of translations of interpolation lists. For
a common time parameter \(H_0\) their product \(A(H_0)\) is
additive in the sense \(A(t+u)=A(t)A(u)\), with polynomial
entries of degree \(O(nD_{\rm int})\) for a fixed relation,
where \(nD_{\rm int}\) is the length of an interpolation list.
On an extra axis of length \(B'nD_{\rm int}\) conjugate the
array \(A(i)\) by translation from \(i\) to \(i+H_0\).
On polynomial columns of degree below
\(B'nD_{\rm int}-\deg A\) this gives \(A(H_0)A(i)\) exactly.
The remaining columns have relative rank \(O(1/B')\). The
array \(A(i)\) acts at infinitesimal times for fixed \(B'\).
The spectator invariance and square integrability estimates
of \cite[lines 35439--35546]{II} give zero limiting displacement
as \(B'\to\infty\). Thus the limiting distance factors through
\((\sum z_k\pi^k,\sum z_k)\). Integral relations span the real
kernel because the powers have rational coordinates in the
basis \(1,\pi\), or in \(1\) in the real case. To represent
\((0,t)\) use time \(t\) at \(k=-m\) and correct the first
coordinate on the fixed basis of pairs at \(k=0,1,2\) (at
\(0,1\) in the real case). The correction is
\(O_q(|t|q^{-m/2})\), and so is the displacement at station
\(-m\) by the reciprocal square root of its frequency.
Let \(m\to\infty\). This leaves the single phase
\(\sum z_k\pi^k\) with a Lipschitz bound independent of the
rectangle dimensions.

It remains to identify the marginal law on a fixed group of
places. For a score difference \(D\) write \(H=\E(D-c)_+\)
and denote by \(H_w\) the corresponding value after reduction on an
initial slot bar over \(w\). Each reduction preserves the lengths
of single cuts and sends a joint intersection into the intersection
of the images. Thus for every threshold \(c\)
\begin{equation}\label{fp:hinge}
   0\leq H-H_w\leq
        \big(H-\sum_{w'}\lambda_{w'}H_{w'}\big)/\lambda_w .
\end{equation}
The common flag before reduction is essential here.  On bands
with left frequency \(s_0\), log length \(l\to0\) and
\((t_*/s_0)\log(2/l)\to0\), the full mixture has limiting equality.
In fact by \eqref{fp:slot} the normalized degree of the canonical
lattice at critical width tends to zero. Here each ordinary slot
is taken through its arithmetic limit before varying the band.
For fixed row parameters and fixed accuracy \(\tau\) in the
affine shifts, fix the span ratio \(W'\). Use the probe
containing the graph from Section~\ref{fp:motion-section}, of relative
rank excess \(O(t_*/R)\) and normalized cost
\[
          O_{E,F}\big((R\log(2W')+t_*\log(2/l))/s_0\big).
\]
On each slot take a standard dyadic \(R\) comparable to
\(\sqrt{s_0\operatorname{st}(t_*)}\). Both errors tend to
zero along the outer sequence, leaving only the poles of the
two changes of markers in the graph approximation
\cite[lines 33912--33928]{II}. This argument does not require
a uniform bound for the root discriminant in the inner limit.
In the penalized height argument of \cite[Specialization on low
bands, lines 33806--34049]{II} the bar depth times the hinge
deficit is bounded by the sum of the two endpoint heights minus
twice the midpoint height. This gap tends to zero with the
approximation of the centres there. Both directed hinges
contract, so integration over offsets above a cutoff gives the
same control of the squared tails. Equation~\eqref{fp:hinge}
then gives the assertion over every fixed \(w\).

For the passage from slot bars to rectangles one can now use
the argument of \cite[lines 35414--35448 and 35569--35708]{II}
within a single group. Stacking \(m\) copies of a rectangle gives
\(mbH_{\rm rect}\leq(mb+c_0)H\), since both lengths have the
factor \(1/d\). This gives the upper bound as \(m\to\infty\).
For the reverse bound, a fixed positive deficit would persist
on arbitrarily short subarcs by radial splitting. At fixed
horizontal depth the unnormalized hinge is superadditive in
vertical thickness by the prefix and suffix rule. Its normalized
limit at zero is therefore its infimum. Use returns by \(fm\)
stations with \((\pi/\sqrt q)^m\to1\) and rescale time by
\(q^{-m/2}\). The preceding Lipschitz bound makes the phase
error tend to zero. On an arc of log length \(l\) starting at
the returning frequency \(s\), take \(t_*=ls\) and a rectangle
of thickness \(b=(1+l)t_*\). Take a wider rectangle of thickness
\(b'\) sufficient for projection on the whole bar, with \(b'/t_*\)
bounded for fixed \(l\). On each horizontal slice the deficit
from projecting an intersection is bounded by
\(e_{b'}-e_b-e_{b'-b}\), where \(e_a\) is the length of the
first cut modulo its intersection with the second on the given
suffix at thickness \(a\). This follows by projecting the actual
intersection on the larger rectangle and using the vertical
kernel on its remainder. After integration the three normalized
hinges tend to the same infimum for this suffix. Their lengths
add. The number of slices is bounded for fixed \(l\), so the
slot hinge is at most \(1+l\) times the infimum plus \(o(1)\).
Letting \(l\to0\) contradicts the preceding low band equality,
since \(l\log(2/l)\to0\).

The criterion for a flat and the representation of scores in
\cite[lines 34168--34249, 35710--35774]{II} now give a random
real linear functional \(W\) on the phase space \(\C\), or
\(\R\) in the real case, with
\[
      U(\log s_{j_0+fk})=\sqrt{s_{j_0+fk}}\,W(\pi^k).
\]
The unnormalized laws add over radial subdivisions and over the
grades of a rectangle. Additivity in each dimension makes the
normalized law independent of the rectangle dimensions.
To specify the common version, fix \(w,j_0\) and write \(\sigma_I\)
for the law of \(W\) on an arc \(I\) of the \(t=\log\rho_0\) axis.
On the one-point compactification of the space of functionals
take a countable dense rational vector space of continuous real
tests containing \(1\). For each such test \(\phi\), the quantity
\(|I|\sigma_I(\phi)\) is additive in \(I\) and bounded in absolute
value by \(|I|\|\phi\|_\infty\). Its density with respect to \(dt\)
thus exists. Off one null set these densities are linear over the
rationals, positive on nonnegative tests, bounded by the same
supremum norms and equal to one on \(1\). Extension by continuity
and the Riesz representation theorem give a probability kernel
in \(t\). Its mass at infinity integrates to zero, as is seen by
recovering \(\sigma_I\) on every arc. The marginal laws on arcs
give \(\mathcal N(0,2)\)
at every station off one null set, by testing rational intervals
at countably many stations.

Use this same \(W\) for the entire orbit. Increasing \(\log s\)
by \(f\log p\) replaces \(k\) by \(k-1\) in the display above.
The normalized powers satisfy the same recurrence in either
direction, giving \eqref{fp:recurrence}. Subdividing the bands
for a layout now restricts the position variable of the joint
measure. The base flag and tangent limit have already been fixed.
\end{proof}

For later use we distinguish two kinds of joint observations.
On an ordinary common quotient the two layer coordinates of the
moving slots are independent uniforms, independent also of the
velocities and the common perturbation. On two matched bands
with frequencies and thicknesses both in the ratio \(P^2\),
we instead grade the same digit rectangle on the two sides.
There is a single layer coordinate and interpolation in the
common \(L^2\) representation preserves the squared distance
formula to the base. To see the effect of the projection on
the layer arguments of \cite[lines 35851--36035 and
36096--36204]{II}, first take the two tag ideals on precisely
the components on which the two labels meet. The product cut
maps onto the fibre product of the two bar cuts by the same
length comparison, since the cut on the large rectangle splits
on those components and every length is multiplied by \(1/d\).
This holds after either tag power is decreased. Sandwich a layer
between the two resulting bars. Its law is the single axis law
weighted by the reciprocal of the high frequency. Doing this on
both sides gives independent layer coordinates. With only one
moving end one uses just its marginal and the other tag ideal.
For matched bands a common rectangle of digit width \(\beta\)
has on an arc of length \(l\) and depth \(b\) the length
\(\beta b l/(d\log P)\).  As the mesh and the ratio of digit
width to thickness tend to zero, \(b\) approaches
\(dt\log P/s\) in relative terms on both sides. Thus the ratio
of rectangle length to the corresponding \(\beta\nu\) tends
to one. To identify the order of the layers, take a station
suffix starting at fraction \(a\). It vanishes on the prefix
of depth \(b'\) whenever \(b'\sup s<a\,dt\log P-\beta\)
by the digit expansion. Choose a rational fraction just below
the positive part of
\(\min(a,(a\,dt\log P-\beta)/(b\sup s))\), using zero when
necessary. It tends uniformly to \(a\). The suffix starting
there contains both the projected suffix and the horizontal
suffix at \(a\). The length lost is at most the projection
kernel length, so their normalized discrepancy tends to zero.
For projection \(q\) the RMS cost of interchanging projection
and addition of a suffix step of height \(c\ge0\) is at most
\(c\sqrt{|\ker q|/|\operatorname{im}q|}\). Indeed the two
outputs are ordered, have score difference at most \(c\)
and trace difference at most \(c|\ker q|\). The staircase
jumps have bounded sum, so the same grading works on both
sides. In transferring the motion error we fix the rectangle
parameters first, for which the RMS projection bound is finite
\cite[lines 36123--36204]{II}.

\subsection{One comparison on all embeddings}\label{fp:compare}

For a fixed integer \(\lambda\geq1\), choose \(L\) large and \(P\)
as in \eqref{fp:near}. Take a real origin \(b_0\), the interval
\(I=[b_0,b_0+L)\), and its copy \(I'=I-2\log P\). Divide \(I\)
into equal cells of length \(\delta\in[1/20,1/10]\), and divide
each cell at an interior cut \(\xi\) into two slots. Copy the
cuts to \(I'\). At position \(x\) put \(z=(x-\xi)\bmod\delta\)
in \([0,\delta)\). Choose
\[
 R=L^{1/200},\qquad B=10^4R,\qquad
 \tfrac12e^{-L^{1/20}}\leq\eta\leq e^{-L^{1/20}},\quad \eta\in2^\Z .
\]
For each main cell take \(C\in[R,2R]\) and on that cell set
\[
 f(x)=\frac{2\delta e^{-z}}{L(1-e^{-\delta})},\qquad
 b(x)=Be^{z/2},\qquad c(x)=Ce^{z/2},\qquad g(x)=f(x)b(x).
\]
On the copy keep \(b,c\) and divide \(f,g\) by \(P\). Extend
\(f,g\) by zero elsewhere.  These choices form a layout.
The quantities \(fs,\ g\sqrt s,\ b/\sqrt s\) are constant within
each slot, and \(\int_I f\,dx=2\).

For the law over \(w\mid v\)
of Lemma~\ref{fp:velocity} set
\[
 \mathcal Y_w(x)=f(x)\big([U(x)]_{c(x)}+
                        \eta u[U(x)]_{c(x)/\eta}\big),
             \qquad u\sim\operatorname{Unif}[-1,1].
\]
The perturbation \(u\) is independent of the velocities and common
to the two observations. Set \(\mathcal Y_w=0\) outside the bands.
For \(v\mid p\) let \(\E_v\) include the mixture over \(w\mid v\)
with relative weights \(\lambda_w/\sum_{w'\mid v}\lambda_{w'}\).
Use \(\mathcal Y\) for this observation.
A prime on the sum omits \(P\) as well as \(S\).
Define the score by
\begin{equation}\label{fp:score}
\begin{aligned}
 -2\mathcal Q_F={}&d^2\left\{
       \sum_{p,j}'w_{p,j}\int g(x)g(x+y_{p,j})\,dx
              -\int g(x)e^{x/2}\,dx\int g(x)e^{-x/2}\,dx\right\}\\
 &+\sum_{p,j}'w_{p,j}\sum_{\substack{v\mid p\\ f_v\mid j}} f_v
              \int\E_v\big[\mathcal Y(x)\mathcal Y(x+y_{p,j})\big]\,dx .
\end{aligned}
\end{equation}

\begin{proposition}\label{fp:score-bound}
For the same choices the laws of Lemma~\ref{fp:velocity} satisfy
\begin{equation}\label{fp:lower-score}
    \liminf_{L\to\infty}\inf_{\rm layouts}\mathcal Q_F
       \geq 2r e^{-r/\lambda}-r A_\lambda,\qquad
    A_\lambda=\tfrac{\lambda}{2}(e^{2/\lambda}-1).
\end{equation}
\end{proposition}

\begin{proof}
Use \(N\in2^\Z\cap[L^{3/200},2L^{3/200})\),
\(h_j=(j+2)/N\) for \(1\leq j\leq N\), and \(\alpha=L^{-1/10}\).
In this proof \(j\) indexes rounds, and \(k\) indexes powers of
a prime. Let \(i\) index both a slot and its label. Denote its
log length by \(l_i\) and geometric midpoint frequency by \(S_i\).
The slots of a fixed label are disjoint. Give each of the \(d\)
labels the same parameters
\[
    w_i=2g(x)\sqrt s/\alpha,\qquad D_i=b(x)/(N\sqrt s),\qquad
    t_i=\varepsilon w_i,\qquad r_i=\varepsilon D_i .
\]
The order uses \(dt_i\). The activation probability for one
column is \(p_i=h_j\alpha\). Use the same insertion table on the
global band, the anchor and all ordinary slots. Only \(o\) has
a moving test. At every other label take the reference itself
as test and the inserted centre as ideal target. Such a label
has zero gain, adds a nonnegative penalty vanishing at the centre
and satisfies the required proximity by the reference bound.
For fixed layout and \(\lambda\), take the arithmetic limits of
\cite[lines 37460--37468]{II}, then the tangent and sector limits.
For the comparison on digit rectangles take the auxiliary limit
at fixed \(\beta'\) after these inner limits. Its conclusion
bounds the same objective, independent of the rectangles
\cite[lines 42636--42641]{II}. Finally let \(\beta'\to\infty\).
For each fixed layout use the same iterated ultrafilter for
the entire finite array of scaled gains, including storage.
The filter for \(\beta'\) is outermost. The preceding arithmetic,
tangent and sector filters and the laws of Lemma~\ref{fp:velocity}
are kept fixed \cite[lines 37460--37465 and 43521--43522]{II}.
All occurrences of \(o(1)\) in the comparison of flags refer to
these limits, before the layout parameters vary.

\smallskip
\noindent\emph{The row computation.}
Fix the updates of Proposition~\ref{fp:motion-update} before
varying \(\beta'\). For each column \(j\) and each fixed \(\beta'\)
take the references \(R_{ij}\) of Lemma~\ref{fp:sweep-transfer}
for the insertion in that column. Use that very reference in
the single slot and joint comparisons. The actual output
\(F_{ij}\) depends on the references. The ideal output
\(I_{ij}\) uses the same updates on the sector grades of
\(Y_{ij}\), independently of \(\beta'\)
\cite[lines 43494--43522]{II}. We suppress the column index
when it is fixed.
For a flag \(Z\) and comparator \(X\) write
\(P_X(Z)=\mathcal H(Z)+\lambda\rho(Z,X)^2/2\).
Let \(G_{ij}\) be the limit of the decrease of this objective
from reference to test divided by \(\varepsilon^2\). For \(j>0\)
the comparator is the same at both ends. On storage only the
output changes comparator. In the notation of
Section~\ref{fp:anchor-transfer} we use
\[
 \widehat G_{i0}
   =\varepsilon^{-2}\big(P_{\widetilde X}(I)
                        -P_{\widetilde T_1}(F_1)\big),\qquad
 G_{i0}=\lim\widehat G_{i0}
\]
as in \cite[lines 43508--43523]{II}. Put
\[
 W_j=\sum_i l_i(fs)_iG_{ij},\qquad
 H_i^*=\log(2N/(\eta l_i)),\qquad C_{0i}=c(\log S_i).
\]
On \(o\) the update at round \(j\) has ideal score change, in
units of \(\varepsilon\),
\begin{equation}\label{fp:label}
 \frac{a_i^{\rm sc}}{D_i}
    =-\frac{\mathcal Y_w(x)}{g(x)}
        +\frac{2C_{0i}j}{K_i b(\log S_i)}(\xi_i-\tfrac12).
\end{equation}
Here \(\xi_i\) is the layer coordinate, and \(K_i\in[N^2,2N^2)\)
is chosen with \(dw_iK_i\) a power of two.
This follows by substituting
\(V_i=\sqrt{S_i/s}\,U(x)\) and
\([V_i]_{C_{0i}}=\sqrt{S_i/s}[U(x)]_{c(x)}\)
in \cite[Local motion, lines 31020--31036]{II}.
On the other labels \(a_i^{\rm sc}=0\).
The change has mean zero conditionally on frequency, hence for
both lengths in \eqref{fp:lengths}. The actual outputs agree
with these means to \(o(\varepsilon)\) by contraction and the
reference bound \(O(\varepsilon/\beta')\).

Here are the two bounds before summing a row, with constants
depending on \(E,F,\lambda\). Put
\(\tau_i=\|V_i-[V_i]_{C_{0i}}\|_2\) for log-uniform \(s\).
The loss of degree per unit length in
\eqref{fp:motion-cost} is
\(O(C_{0i}N\Delta_i N^2\varepsilon dw_iH_i^*/S_i)\),
where \(\Delta_i=\varepsilon/(N\sqrt{S_i})\).
The increase of the sum of squared distances in
\eqref{fp:motion-dist} is
\(O_\lambda(\Delta_i^2NB(B+N\tau_i))+o(\varepsilon^2)\).
The aggregate input error in units of \(\Delta_i\) vanishes
as \(\beta'\to\infty\) with the layout fixed. Thus, including
storage, the limiting gain on an active label is bounded below by
\[
 \sum_{j=0}^N G_{ij}\geq
 -O_{E,F,\lambda}\left(\frac{B}{S_i}
       \left(\frac{N^2H_i^*w_i}{\sqrt{S_i}}+\frac{B}{N}+\tau_i\right)\right).
\]
Here are the checks for using individual outputs as tests.
Grading, joins and meets preserve balance. On both coordinates
before strictification the literal score change is bounded by
\(8C_{0i}\Delta_i\le\varepsilon D_i/4\) on a main register and by
\(8NC_{0i}\Delta_i<\varepsilon B/(4\sqrt{S_i})\) on storage, since
\(8C_{0i}\le16R e^{0.05}<B/4\) and \(b(\log S_i)\ge B\).
Thus the references of cap \(10A_0\) give outputs of cap \(12A_0\).
The total degree estimate and the reference bounds give a lower
bound on the sum of the output degrees. Subtracting the upper
bounds for the remaining subdegrees gives a lower bound on each
output separately. Each therefore has \(A_0\)-moderate degree
\cite[lines 43525--43544 and 43591--43599]{II}.
The storage insertion has size at most \(4\eta\varepsilon\).
Thus \eqref{fp:terminal-bound} applies
with \(\zeta=\eta,\ D=B/\sqrt{S_i}\). By \eqref{fp:lengths}
this gives
\begin{align*}
 G_{i0}\leq{}&-\frac{r e^{-r/\lambda}}{l_i}\int_i \frac{dx}{s}\\
    &+O_{E,F,\lambda}\left(
       \frac{B}{S_i}\left(\frac{H_i^*w_i}{\sqrt{S_i}}+\sqrt\eta\right)
          +\frac{B\eta^2}{w_i l_i\sqrt{S_i}}\right).
\end{align*}
The estimates first hold for the scaled decreases before taking
limits, up to \(o(1)\). For each individual main output the
one slot bound \eqref{fp:sweep-one} gives a finite
upper bound, since the coefficient \(w_i l_i/(2D_i)\) is
positive. The lower bound for the sum then bounds every gain
from below. The array therefore has a finite limit along the
chosen ultrafilter by compactness of a bounded closed box.
The same limit vector is used in the row and column estimates.

Subtract the storage estimate, multiply by \(l_i(fs)_i\) and
sum over the slots on \(o\). The factor \(s\) removes \(1/s\)
in the leading term. Since \((fs)_i/S_i\ll 1/L\),
\(w_i/\sqrt{S_i}\ll B/(\alpha L)\) and
\(l_i H_i^*\ll L^{1/20}\) even near a cell endpoint, the total
error is
\[
 \ll_{E,F,\lambda}
 \frac{B^2 N^2 L^{1/20}}{\alpha L}
       +\frac{B^2}{N}+B\big(\max_i\tau_i+\sqrt\eta\big)+\alpha L\eta^2 .
\]
The reciprocal \(w_i\) cancels against \(f\sqrt s\) in the last
term using the exact formula for \(w_i\). The Gaussian marginal
gives \(\tau_i\ll e^{-c_1 R^2}\) with \(c_1>0\), since
\(S_i/s\leq e^{0.05}\). The two masses of \(f\) are \(2,2/P\).
Consequently
\begin{equation}\label{fp:row}
           \sum_{j=1}^N W_j\geq
            2r e^{-r/\lambda}-O_{E,F,\lambda}(L^{-1/200}).
\end{equation}

\smallskip
\noindent\emph{Local choices in one global comparison.}
Fix a round \(j\). Define the horizontal and
ordinary totals \(H_*,V_*\) and the error parameter \(\mathfrak J\) by
\[
 \alpha_i=\frac{p_i}{2r_i},\qquad
 (H_*,V_*)=\frac{1}{2\varepsilon}\sum_i p_i(\nu_i,\mu_i),\qquad
 \mathfrak J=\sum_i p_i w_i\frac{\nu_i}{\varepsilon}\log(2/l_i).
\]
They are the quantities of \cite[lines 37427--37435]{II} on the
full list. The analytic sum requires different partners at
different \(w\mid p\). We explain why the degree comparison uses
one resampling per slot and can nevertheless impose these local
conditions.

Use the node images of \eqref{fp:remote} and the convention
there of grouping by \(w\) before averaging. All the associated
length comparisons hold for the ordinary slots and the anchor.

Let \(\omega_i\) record a single activation and offset for slot
\(i\), used at all its places. These variables are independent
over slots. For cuts write \(\ell(C\mid D)=|C|-|C\cap D|\)
in this calculation only. With \(M_{i,p,w}(\omega_i)\) the
allowed cut at the corresponding remote node, the modification
cost is
\begin{align*}
 L(G,\omega)&=\sum_i L_i(G,\omega_i),\\
 L_i(G,\omega_i)&=
 \sum_{p,w\ {\rm hitting}\ i}\lambda_w
       \ell(n_i(G)_{p,w}\mid M_{i,p,w}(\omega_i)).
\end{align*}
This identity uses disjoint components and holds before imposing
stability on \(G\). For the optimizing cut \(U_0\), replace the
entire variable \(\omega_i\) by an independent copy and write
\(U_0^{(i)}\) for the new cut. At an active slot,
\begin{align*}
 L_i(U_0^{(i)},\omega_i)-L_i(U_0,\omega_i)
   &\leq |n_i(U_0^{(i)})|-|n_i(U_0^{(i)}\cap U_0)|\\
   &=\nu_i \ell(U_0^{(i)}\mid U_0)
\end{align*}
by \eqref{fp:remote} on the stable optimizing cuts and their
intersection. At an inactive slot the difference is zero.
Write \(\mathcal A_{\rm res}(U)\) for the sum over slots of
the expectations of these directed length bounds for an array
\(U\), with the activity indicators included. Independence
of each resampled entry from the original draw at that slot
bounds the penalized optimum by \(\E v(G_+)\) in the notation
of Section~\ref{fp:sweep-section}. By optimality, for every
array \(U\) one has
\[
             \E v(U)-\mathcal A_{\rm res}(U)\le \E v(G_+)
\]
up to negligible errors. Now take \(U\) to be the array of
images of the section quotients. We spell out the kernel
comparison of \cite[lines 38503--38523]{II} for this array.
At a global step \(G_-\supset G_+\), write \(e\) for evaluation
on the global band and \(e_i\) for evaluation at slot \(i\).
Let \(X,Y\) be the spaces of sections before this step for the
original and resampled draws, respectively. On the generic fibre
the only condition that changes is the cut imposed on the value
of \(e_i\). Both cuts contain zero, so
\[
             X\cap\ker e_i=Y\cap\ker e_i .
\]
Put \(H=e^{-1}G_+\), \(U_X=G_++eX\) and \(U_Y=G_++eY\).
The map from \(Y\) to \(U_Y/(U_X\cap U_Y)\) kills both
\(Y\cap H\) and \(Y\cap\ker e_i\). It thus induces a surjection
\[
       e_iY/e_i(Y\cap H)\ \longrightarrow\ U_Y/(U_X\cap U_Y).
\]
In particular the two lengths bounding
\(\ell(U^{(i)}\mid U)\le |e_iY|-|e_i(Y\cap H)|\)
both use the resampled draw. Keep that draw throughout the
decreasing sequence. At the next global step the resampled
space lies in \(Y\cap H\), since intervening slot conditions
only tighten. The drops therefore sum to at most \(\mu_i\)
for each pair of draws. Multiplying by the original activity
indicator and taking expectations gives a total ordinary cost
at most \(\sum_i p_i\mu_i\nu_i\leq\varepsilon^2\mathfrak J\).

On tightening a slot, let \(N_-\subset N_+\) be its endpoint
masks and \(C\) the old global image on a component. The identity
\[
      \ell(C\mid N_-)-\ell(C\mid N_+)
             =|N_-+(C\cap N_+)|-|N_-|
\]
cancels the change of mask length in the endpoint comparison.
Thus the returning cut is determined before any ordinary partners
are chosen. At each ordinary prime, refine the source by all
translated endpoints of the finitely many groups. On a source
piece \(B_1\) in group \(w\) use at most one partner. Denote its
allowed image by \(U_{w,B_1}\). For nested returning cuts
\(L'\subset C\) the additional charge is
\[
 \sum_{w,B_1}\lambda_w
   \big(\ell(C^*_{w,B_1}\mid U_{w,B_1})
          -\ell((L')^*_{w,B_1}\mid U_{w,B_1})\big),
\]
where a star denotes the projection. Indeed the cuts split
radially at the precision of \cite[lines 38750--38776]{II}.
Within one component use
\(|C^*|-|(L')^*+(C^*\cap U)|=\ell(C^*\mid U)-\ell((L')^*\mid U)\).
Different groups use disjoint local coordinates even over the
same source piece. The choice depends only on the other
activations, the frequency and \(w\), so the partner offset
retains its uniform law. There is no extra random choice per
group.

For the low anchor of label \(o\), starting at \(a_*\) with
log length \(a_*^{1/20}\) and nominal thickness \(\sqrt{a_*}\),
the high partner of a fixed anchor frequency \(s\) has the
unique label \(\phi_w o\). In the two directions
\eqref{fp:hits} gives the respective multipliers
\begin{align*}
  \frac{dt_i}{s}\sum_{s_0/s<p<s_1/s}\rho_p(o,a_i)\frac{\log p}{p}
       &=\frac{t_i}{s}\big(l_i+O_{N_0}(a_*^{1/3})\big),\\
  \frac{d\sqrt{a_*}}s
       \sum_{se^{-a_*^{1/20}}/a_*<p<s/a_*}\rho_p(o,a_i)\log p
       &=\nu_a+O_{N_0}(a_*^{-1/6}),
\end{align*}
where in the second line \(s\) belongs to the ordinary slot and
\(\nu_a\) is the horizontal length of the anchor. These errors
are negligible relative to the respective leading terms for
each fixed layout. Thus the combined mass is \(\mu_i\nu_a\).
The trace calculation of \cite[lines 38967--39017]{II} uses
\(\sum_i\alpha_i\mu_i r_i=\varepsilon V_*\),
\(\sum_i\alpha_i\nu_i r_i=\varepsilon H_*\).
There is one anchor height difference in this calculation.

\smallskip
\noindent\emph{Stability at a nearly right angle.}
We first apply the updates to deep representatives of \(Y_i\),
calling the ideal outputs \(I_i\). The sector projections, the
interpolation maps and the probes commute with the radial and
vertical actions in strictification at \(\Omega\). Sums,
intersections and grading preserve these actions. Thus the
\(I_i\) are deep, and we take their canonical balanced lifts.
The threshold slack gives cap \(4A_0\) and the two shifted
inclusions \(|I_i-Y_i|\le\varepsilon D_i\) of
\cite[lines 42643--42653]{II}. Contraction and the reference
estimate give \(o(\varepsilon)\) distance to the actual outputs
in the full limit. On each group over \(P\) the uniform layer
law, with total rectangle mass \(m_i/(\beta\nu_i)\to1\) in the notation
of \cite[lines 42655--42715]{II}, gives the same first two
moments of the scaled ideal displacement in the bins and the
comparison space. Here \(p_i=h_j\alpha\le1/2\) for large \(L\).
The two bands have matching horizontal masses, and
\(L<\log P\) separates the main slots modulo \(P^\Z\).
We apply the paired comparison on \(o\) only. Each further
label contributes a nonnegative penalty zero at the centre.

At \(P\) the recurrence gives
\[
       U(x-2\log P)+U(x)=2\cos\theta_v\,U(x-\log P).
\]
Its left side has root mean square at most \(\sqrt2e^{-2L}\)
on every group. On matched slots the map in parentheses in
\(\mathcal Y_w\) is the same odd function of Lipschitz constant
at most two. Subtract the layer term of \eqref{fp:label} at
each bin midpoint. The two resulting labels divided by their
respective \(D_i\) have sum of root mean square at most
\(\xi_*=4e^{-2L}/B+o(1)\), since \(b(x)\geq B\).
Write \(\xi_0=4e^{-2L}/B\).

The step using squared distances requires a common representation
of the two observations and the base.  On the graded rectangles
described after Lemma~\ref{fp:velocity}, put \(u_\pm=1/D_\pm\)
and \(U_*=u_++u_-\). Interpolate with weights \(u_\pm/U_*\).
In this representation the distance of the interpolant to the
base is bounded in root mean square by \(\xi_0/U_*+o(1)\).
The squared distance inequality at the base is an equality up
to \(o(1)\) by the joint interpolation law of \cite[lines
31057--31073 and 36182--36204]{II}. Translating the two scores
by constants on each bin translates the interpolant by their
weighted average and leaves the difference in this equality
unchanged. The two \(K_i\) can be chosen separately.
For the fraction of a global competitor in a bin, use the zero
mask on a test slot of actual thickness
\((Mhr'+\beta+1)/\log P\) in the notation of
\cite[lines 42880--42935]{II}, where \(h\) is the test depth,
\(r'\) the right frequency and \(M\) the depth multiplier.
The upper bound from the slot acquires \(1/d\), exactly as
does the rectangle length. Complete the shell with all labels.
Their upper bounds add to the known whole length times the
global fraction, so equality holds on each part and by
subtraction on each bin. This proves the mean cancellation for
the bin shifts used in \cite[lines 43085--43092]{II}.

The stability criterion \cite[lines 42697--42720 and
43094--43114]{II} now bounds the possible improvement at
a competitor \(Z\) over the centre \(Y\) by
\[
               O_d(\varepsilon H_*\xi_0)\rho(Z,Y)+o(\varepsilon^2).
\]
For a fixed stabilizer \(\beta'\), the comparison with the
penalized response gives
\(\beta'\rho^2/2\leq O_d(\varepsilon H_*\xi_0)\rho+
o(\varepsilon^2)\). Hence
\(\rho\leq O_d(\varepsilon H_*\xi_0/\beta')+
o(\varepsilon/\beta')\).
To restore the actual tests, let \(Z,Z'\) be the responses to
targets \(F_i,F_i'\). For ordered targets the changes of the
mean clamped scores have a common sign. Retaining the anchor
term in their difference and comparing arbitrary targets with
their meet gives, at the comparison precision,
\[
 (\beta'+\lambda)d_1(Z,Z')\le
       \sum_i\alpha_i\nu_i\,d_{1,\mathrm{cmp}}(F_i,F_i')
\]
by \eqref{fp:sweep-trace} and \cite[lines 38207--38221]{II}.
For a fixed layout the
coefficients \(\alpha_i\nu_i\) are bounded and the tests are
within \(o(\varepsilon)\) of the targets in the full limit.
Thus \(d_1(Z,Z')=o(\varepsilon/\beta')\). Relative to the base
response the clamp radius is \(t_0=O(\varepsilon/\beta')\).
The directed triangle inequality makes the mean excess over
\(2t_0\) negligible at the comparison precision. The score cap
then gives \(\rho^2(Z,Z')\le2t_0d_1(Z,Z')\) up to negligible
error, hence \(\rho(Z,Z')=o(\varepsilon/\beta')\)
\cite[lines 38284--38291]{II}. The bound involving \(\xi_0\)
above is retained throughout this change of target.
The ordinary term with coefficient \(\beta'\) in
\cite[lines 39029--39035]{II} is bounded by
\(\sum_i\alpha_i\mu_i\beta' r_i\rho(C_i,Y_i)\), where \(C_i\)
is the response on slot \(i\). The ordinary and horizontal
normalized distances differ by at most \(e^{0.30/2}\) on
a slot. The additional cost divided by \(\varepsilon^2\) is
therefore \(O_d(H_*V_*\xi_0)\). The negative anchor error is
\(O((\beta'+\lambda)\varepsilon^2\rho)\), negligible for fixed
\(\beta'\) before increasing it. The score means and other
ordinary terms require only \(o(\varepsilon)\) proximity in
the full limit.

By the definitions,
\[
 H_*=d h_j\!\int g(x)e^{-x/2}\,dx,\qquad
 V_*=d h_j\!\int g(x)e^{x/2}\,dx.
\]
The factors due to \(b_0\) cancel in the product. The translated
copy multiplies the respective main integrals by \(1\) and
\(P^{-2}\) when added as separate contributions. Consequently
\begin{equation}\label{fp:stability}
       H_*V_*\xi_0/h_j^2
          \ll_d B^2 e^{L/2}\xi_0\ll_d B e^{-3L/2}.
\end{equation}

\smallskip
\noindent\emph{The crossing term and the column bound.}
For a pair of consecutive labels on a shift \(s'=p^k s\),
the matching rule is \(a'=\phi_w^k a\). The density of the
common quotient in \(dx\) is
\[
                 d\,t_i t_{i'}\frac{\log p}{s'} .
\]
Both thicknesses acquire \(d\), and the components used have
fraction \(1/d\). Put \(m_i=D_i-a_i^{\rm sc}\). The displacement
bound \eqref{fp:label} gives \(0\leq m_i\leq2D_i\).
Write the partner offset as \(\varepsilon(v-D_{i'})\), where
\(v\) is uniform on \([0,2D_{i'}]\). The difference of the two
directed charges in units of \(\varepsilon\) is the average of
\[
        (m_{i'}-v)_+-(m_{i'}-v-m_i)_+ .
\]
Its integral is \(M(m_i,m_{i'})\) for
\(M(a,b)=\int_0^b\min(a,z)\,dz\).
Thus \(M(a,b)+M(b,a)=ab\). Multiplication by the two activation
and offset factors gives in direction \(i\to i'\) the density
\[
    d h_j^2 g(x)g(x+y_{p,k})\, w_{p,k}
                   \frac{\E_w M(m_i,m_{i'})}{D_iD_{i'}}.
\]
The independent centred layers on the ordinary quotient remove
all layer terms in the product. Each velocity is symmetric, so
a term involving a single moving end has mean zero.
Summing both directions and all low labels therefore gives
\begin{equation}\label{fp:density}
 h_j^2 w_{p,k}
 \left(d^2g(x)g(x+y_{p,k})
   +d\one_{\{\phi_w^k o=o\}}\E_w
          [\mathcal Y_w(x)\mathcal Y_w(x+y_{p,k})]\right).
\end{equation}
There are \(d\) matching pairs but just one possible pair
with both labels \(o\). If \(w\mid v\) then
\(\phi_w^k o=o\) is equivalent to \(f_v\mid k\), and
\[
          d\sum_{w\mid v}\lambda_w=[F_v:\Q_p]=f_v .
\]
Thus the scalar term has coefficient \(d^2\) and each returning
velocity term has the coefficient in \eqref{loc:euler}.

We quantify the loss caused by the restriction to one active
partner per group and source frequency. Measure the loss in units
of \((h_jB)^2\). Powers \(k\geq3\) cost \(O_d(1/L)\) by absolute
convergence. First and second powers within \(I'\) cost
\(O_d((e^{L/2}+L)/(LP^2))\). Squares between \(I'\) and \(I\)
have \(Pe^{-L/2}\leq p\leq Pe^{L/2}\), costing \(O_d(1/P)\)
by partial summation of the Chebyshev bound. First powers between
the intervals have \(\log p\geq2\log P-L>L\), so their partner
is unique and both directions can be retained. Within \(I\) the
four possible frequencies \(sp^{\pm1},sp^{\pm2}\) have distinct
slots and each has just one possible label. Give priority to
\(s/p\). Conditional on the active pair, a conflict has probability
at most \(3h_j\alpha\). For a lost direction of a first power
the target is the higher frequency, and
\[
 \frac{M(m_{\rm low},m_{\rm high})}{D_{\rm low}D_{\rm high}}
       \leq 2D_{\rm high}/D_{\rm low}\ll p^{-1/2}.
\]
Thus first and second powers both cost at most a constant times
\((\log p)/p\) before the integral \(O(1/L)\) and the conflict
probability. Summing over \(p\leq e^L\) gives loss \(O_d(\alpha)\).
These choices can be made after subdivision at translated
endpoints. If \(\mathcal C_*\) is the actual sum of directed
terms, \eqref{fp:density} gives
\begin{equation}\label{fp:counted}
 H_*V_*-\mathcal C_*
     =2h_j^2\mathcal Q_F+
             O_d\big((h_jB)^2(L^{-1}+\alpha)\big).
\end{equation}

In the degree comparison by successive tightening,
the modified length and trace terms above give \(H_*V_*\),
and the directed charges enter with a minus sign. All the
remaining degree costs are nonnegative apart from the resampling
and slot bounds \(O_{E,F}(\mathfrak J)\) and the error in
\eqref{fp:stability}. This is \eqref{fp:sweep-many} with
\(\delta_0\ll_d H_*\xi_0\). The decrease of the ordinary
objective has coefficient
\(\alpha_i\mu_i=h_jN l_i(fs)_i\), and the anchor comparison gives
\[
  \lambda(x_a-y_a)/\varepsilon^2
       =2r A_\lambda\big(h_j^2+\eta^2/(3N^2)\big)
\]
by the common insertion times
\(\varepsilon(h_j+\eta u/N)\) and \eqref{fp:calibrated}.
After division by \(\varepsilon^2\) the inequality becomes
\begin{align*}
 0\leq {}&2r A_\lambda\big(h_j^2+\eta^2/(3N^2)\big)-h_j N W_j
       +H_*V_*-\mathcal C_*\\
   &\hspace{15mm}+O_{E,F,\lambda}(\mathfrak J+H_*V_*\xi_0).
\end{align*}
Here the substitution of the ideal targets on a common quotient
is valid since its length times the change in normalized
\(d_1\) is at most the bar depth times \(\mu_i\) times
\(o(\varepsilon)\), hence \(o(\varepsilon^3)\), before applying
the factor \(\alpha_i/\varepsilon^2\).
Finally
\(\mathfrak J\ll_d h_jB^2/(\alpha L)\) by
\(l_i\log(2/l_i)=O(1)\) and the number \(O_d(L)\) of slots.
Since \(h_j\gg L^{-3/200}\) and \(B^2\alpha=O(L^{-9/100})\),
\eqref{fp:stability} and \eqref{fp:counted} give
\[
         N W_j\leq 2h_j\big(r A_\lambda+\mathcal Q_F+
                                     O_{E,F,\lambda}(L^{-2/25})\big).
\]
Sum this inequality over rounds.  Equation~\eqref{fp:row} and
\(2\sum_{j=1}^N h_j=N+5\) imply
\[
    \mathcal Q_F\geq
      \frac{2N}{N+5}r e^{-r/\lambda}-r A_\lambda
                                     -O_{E,F,\lambda}(L^{-1/200}).
\]
All bounds are uniform in the layout. Taking the lower limit
proves \eqref{fp:lower-score}.
\end{proof}

\subsection{A common random origin and removal of clipping}\label{fp:average}

The local recurrence alone does not give the joint normal law at
every place.  We first identify the precise possible exception,
then bound its total weight.  Throughout this argument the laws
of Lemma~\ref{fp:velocity} are fixed on the absolute frequency
axis.

\begin{lemma}\label{fp:origin}
Let \(D_0=\operatorname{lcm}(1,\ldots,d)\).  For each
\(p\notin S\cup\{P\},\ p\leq P^2e^L\) with some \(a_v=0\) above \(p\),
take independent \(b_p\) uniform on \(\{0,\ldots,2D_0-1\}\).
Use the common origin \(b_0=\sum_p b_p\log p\).
For a bounded Borel odd function \(\psi\) use the notation
\(C_\psi\) of Section~\ref{fp:gaussian}.
For each \(p\notin S\cup\{P\}\), \(v\mid p\) and \(j\ge1\)
with \(f_v\mid j\) and \(y_{p,j}\leq2\log P+L\), set \(m=j/f_v\).
Then for almost every relative position \(x\),
\begin{equation}\label{fp:joint}
 \E_{b_0}\E_v[\psi(U(b_0+x))\psi(U(b_0+x+y_{p,j}))]
                        = C_\psi(m\theta_v)
\end{equation}
except possibly when
\begin{equation}\label{fp:exception}
             2\mid f_v,\qquad a_v=\pm p^{f_v/2},\qquad 3\nmid m .
\end{equation}
For \(\psi(t)=t\) the identity holds in all cases.
\end{lemma}

\begin{proof}
On one orbit write \(U_n=U(x+nf_v\log p)\).
For irrational \(\theta_v/\pi\), \eqref{fp:recurrence} gives
\(U_n=X_0\cos(n\theta_v)+Y_0\sin(n\theta_v)\).
The marginal characteristic functions give
\(\exp(-|\zeta|^2)\) for the joint characteristic function of
\((X_0,Y_0)\) along a dense family of lines. Continuity gives the
joint normal law. For every angle with \(c_m=\cos(m\theta_v)\ne0\),
taking second moments of \(U_{2m}=2c_m U_m-U_0\) yields
\[
         2=8c_m^2+2-4c_m\E_v(U_0 U_m),\qquad
                    \E_v(U_0U_m)=2c_m.
\]
In particular \(U_m=c_mU_0\) almost surely when \(c_m=\pm1\).

If \(\theta_v/\pi\) is rational, then
\(a_v^2/p^{f_v}=4\cos^2\theta_v\) is a rational algebraic integer
between zero and four.  If nonzero, it is prime to \(p\) since
\(p\geq5\). Taking the \(p\)-adic valuation gives \(2\mid f_v\).
It is then an integer square, hence one or four. This leaves
only \eqref{fp:exception} and the case \(a_v=0\).
In the latter case \(U_{n+2}=-U_n\). For odd \(m\) the product
of the two identical odd tests changes sign on shifting one
station. Conditional on the other \(b_q\), divide the \(2D_0\)
possible \(b_p\)'s into blocks of length \(2f_v\), and pair
the two halves of each block. Their average vanishes as does
the Gaussian correlation. For even \(m\) use \(c_m=\pm1\).
This pairs the same uniform distribution separately for each
\(f_v\). There are only finitely many origins and lags, so
translating the exceptional null sets is harmless.
\end{proof}

Choose the cuts independently and uniformly in the main cells,
independently of the origin. Set \(C=R\) in all cells and use
the same cuts on the copy. For fixed \(L,P\) the score in
\eqref{fp:score} is measurable in these choices. Indeed, the
origin has finite support, only finitely many lags meet the
bands, and the clipped observations are bounded Borel functions
integrated against the fixed kernels of Lemma~\ref{fp:velocity}.
We average the score after the bound \eqref{fp:lower-score} has
been established for the infimum over layouts. This requires
no measurable choice of the optimizing flags.
Relative to the random origin set
\[
 J_L(x)=\frac{\one_{[0,L)}(x)+P^{-1}\one_{[-2\log P,L-2\log P)}(x)}{L},
 \qquad
 K_L(y)=\int J_L(x)J_L(x+y)\,dx.
\]
For \(k=1,\eta^{-1}\), let
\[
   \psi_k(t)=\frac{1}{1-e^{-\delta}}
       \int_0^\delta e^{-z}[t]_{k R e^{z/2}}\,dz .
\]
At a fixed relative \(x\) the mean of \(g(b_0+x)\) is
\(\beta_0 J_L(x)\) with
\(\beta_0=2B\int_0^\delta e^{-z/2}dz/(1-e^{-\delta})\).
The mean of \(f(b_0+x)[t]_{k c(b_0+x)}\) is
\(2J_L(x)\psi_k(t)\). For endpoints corresponding to distinct
main cells, condition first on the origin and the two velocities.
The cut averages then factor. Averaging the common \(u\) leaves
two correlations with coefficients \(1,\eta^2/3\). In each
correlation the two tests are now identical, so the subsequent
origin average is precisely the one in \eqref{fp:joint}, subject
to \eqref{fp:exception}.

The independence rule for distinct main cells can be used
throughout at cost \(O_d((1+B^2)/L)\). Indeed two endpoints
of a positive prime lag can share a cut only if
\(|y_{p,j}-2\log P|\leq\delta\). The sum of their weights is
\(O(P)\) by the Chebyshev estimate for prime powers. The product
integral at such a lag is \(O((1+B^2)/(PL))\) by the marginals.
In the product of exponential integrals in \eqref{fp:score},
pairs sharing a cut have area \(O(L)\), and the larger exponential
factor across the bands is cancelled by \(1/P\).
For the resulting scalar term use
\cite[(11.7)--(11.8), lines 47119--47147]{I} on the four
rectangles. The bound is \(O(1+L)\) per rectangle before the
coefficients of \(J_L\) are included, uniformly in the additional
omission of \(P\). Thus the scalar contribution is \(O_d(B^2/L)\).

For the possible exceptional correlations in
\eqref{fp:exception} we have \(j\geq2\). If \(X\sim\mathcal N(0,2)\),
then \(|\psi_k(t)|\leq|t|\) and
\(\|X-\psi_k(X)\|_2\ll e^{-c_2R^2}\) uniformly in \(k\).
Replacing the two tests by the identity, both for the actual
law and for the Gaussian law, costs \(O(e^{-c_2 R^2})\) by
Cauchy--Schwarz. The resulting two covariances coincide.
For \(y>0\),
\[
 K_L(y)=\frac{(1+P^{-2})(L-y)_+
                +P^{-1}(L-|y-2\log P|)_+}{L^2}.
\]
Consequently
\begin{equation}\label{fp:squares}
                   \sum_{p,j\geq2}w_{p,j}K_L(y_{p,j})\ll1 .
\end{equation}
The sum over \(j\geq3\) is \(O(1/L)\) by absolute convergence.
For squares the two contributions are bounded respectively by
\[
  O\left(\frac1L\sum_{p\leq e^{L/2}}\frac{\log p}{p}\right),
  \qquad
  O\left(\frac1{PL}\sum_{Pe^{-L/2}\leq p\leq Pe^{L/2}}
                                      \frac{\log p}{p}\right)
\]
and partial summation gives \(O(1)\) and \(O(1/P)\).
As \(\sum_{v\mid p}f_v=d\), the total cost of the exceptions
is \(O_d(e^{-c_2 R^2})\).

It remains to remove the Gaussian clipping in a signed prime
sum. Both \(\psi_k\) are averages of clippings with radii at
least \(R\). By bilinearity apply Lemma~\ref{fp:projection} to
the four pairs of intervals in \(J_L\). The coefficients sum
in absolute value to \((1+P^{-1})^2/L^2\) and each interval has
length \(L\). For some absolute \(c_3>0\) this gives
\begin{equation}\label{fp:long}
 \sum_{p,j}'w_{p,j}K_L(y_{p,j})
 \bigg(\sum_{\substack{v\mid p\\ f_v\mid j}}f_v
            C_{\psi_k}\big((j/f_v)\theta_v\big)-a(p^j)\bigg)
                    = O_{E,F,N_0}(e^{-c_3R^2}).
\end{equation}
In particular we have summed over the first powers before
estimating the clipping error. By the first bound of
\eqref{fp:rectangle} the surviving linear terms with a copied
interval contribute \(O_{E,F,N_0}(P^{-1})\). The common
perturbation contributes \(O_{E,F,N_0}(\eta^2)\).
Together with the scalar and shared cut estimates, the total
error is
\[
 O_{E,F,N_0}\left((1+B^2)/L+P^{-1}+\eta^2+e^{-c_4R^2}\right)
\]
for some \(c_4>0\).

\begin{theorem}\label{fp:upper}
In the phase and section constructions of
Sections~\ref{sec:phases}--\ref{sec:boundary}, using the
projected restriction system of
Proposition~\ref{fp:restriction-transfer} if \(r_E>0\), one has
\[
                           \rank E(F)\leq A .
\]
\end{theorem}

\begin{proof}
The assertion for \(r_E=0\) follows from nonnegativity of the
atom. Otherwise the two factors \(2J_L\) from averaging the cuts
and the coefficient \(-1/2\) in \eqref{fp:score} give
\begin{equation}\label{fp:triangle}
 \begin{aligned}
  \E_{\rm layouts}\mathcal Q_F
    &=-\frac{2}{L^2}
       \sum_{\substack{p\notin S,\ j\geq1\\ j\log p<L}}
           \frac{(\log p)a(p^j)}{p^{j/2}}(L-j\log p)+o(1)\\
    &=\int_\R\left|\frac1L\int_0^L e^{it\gamma}\,dt\right|^2
                                          dZ_V(\gamma)+o(1)
         \ \longrightarrow\ A .
 \end{aligned}
\end{equation}
The prime \(P\) has no lag below \(L\). To justify the second
line, mollify the normalized interval indicator, apply the
Fourier pairing to its autocorrelation and let the mollifier
shrink. Only finitely many lags occur on its compact support.
For \(L\geq1\) the squared transform is bounded by
\(\min(1,4/\gamma^2)\) away from zero and equals one at zero.
The same bound holds after convolution with a probability
mollifier. Equation~\eqref{bd:measure} makes this bound integrable
against \(|Z_V|\), so both limiting operations are justified.

For comparison with point counts, set \(j=f_v n\) on the
summand for \(v\mid p\). Its coefficient is
\[
 \frac{\log p}{p^{j/2}}\,2 f_v\cos(n\theta_v)
   =\frac{\log q_v}{q_v^n}
                  \big(q_v^n+1-\#E_v(\F_{q_v^n})\big).
\]
Thus the triangle in \eqref{fp:triangle} is the one for the
curve over its given field. A fixed finite change of the local
factors contributes \(O_{E,F}(1/L)\) by geometric summation.
Finally the mean bounds the infimum in \eqref{fp:lower-score}
from above. Hence \(A\geq2r_E e^{-r_E/\lambda}-r_E A_\lambda\)
for every positive integer \(\lambda\). Letting
\(\lambda\to\infty\) proves the theorem.
\end{proof}

\section{Simultaneous marks and recurrence}\label{sec:markers}

Assume \(A>0\).  We will construct an auxiliary bundle for each
of \(A\) directions, all in the same arithmetic system.  Two issues
are particular to the ground field.  The stabilizer \(U\) can have
a nontrivial kernel on the distinguished curve, and its image can be
a circle.  Also, one needs a single comparison at a rational prime,
although the places above that prime can have different Frobenius
actions.  We treat the first issue by keeping the joint Gram matrix
of the marks and the second by using the full rational prime for the
first modification of a lattice.

We use the convention of \cite[Chapters~10--15]{II}.  A mark is a
coordinate of an elliptic family, so at this stage it is specified
by its actions on lines and their sections.  On a family with
neutral base, the value of a quadratic form in the vectors of the
marks will give the degree divided by the rank.  The construction
of algebraic points from the resulting subbundles comes in
Section~\ref{sec:descent}.

\subsection{The arithmetic system for the marks}

We work in the construction of Sections~\ref{sec:phases}
and~\ref{sec:sections}, retaining its coordinates, separating
flags, permutations and rational places. The simultaneous nature
of these data matters even when \(A=1\).

\begin{lemma}[The marked restrictions]\label{mk:input}
For the coordinated families of \cite[\S\S\,3--5]{Joint} used
in Proposition~\ref{ph:realization}, the following constructions
can be made in the indicated order.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The arithmetic system admits the neutral factors, separating
flags and permutation tests of \cite[Chapters~4--7]{I}, the
extensions and closure for finite measurements used in
\cite[\S\S\,8.7, 12.1--12.9]{II}, and the interval realizations of
\cite[\S\,10.1]{II}.  In these extensions the same cuts, their
translations, sections, tilted degrees and designated reductions
are preserved. The estimate for thin profiles in
\cite[(10.12)]{I} is uniform in the preceding profile.
\item On this system the ordinary section and pencil constructions
of \cite[\S\,6.6 and Chapters~8--9]{I} are available for the
distinguished curve and \(M:y^2=x^3-x\), as separate types.
This includes the quaternionic tests for ordered pairs of types,
the operation of completing the domain of a pencil module and
the ordinary multiplier maps of \cite[(9.19)]{I}. For a finite
diagram with common mixed and auxiliary blocks, the reduction
rule for lengths holds in every sector of a good prime where the
multiplier budgets are trivial. The Taylor estimates of
\cite[(6.20)--(6.21)]{I} hold at the conjugate archimedean
places. Widths and variables in an
ordinary calculation are fixed before taking the limit on the
division tower.
\item For each finite number of copies of the distinguished vertical
type, their packets and the ordinary horizontal packets satisfy
the grid and paired restriction rules of \cite[\S\S\,9.1--9.2]{I}.
The horizontal curve on colour \(C_g\) is \(E_{go}\).
On the part indexed by \(U\) the matching is on \(E_o\) and the
mixed coordinate in the paired cut is \(e^{x/2}h(k)\) in the
orientation of \cite[(9.3)]{I}.  These rules hold jointly with the
masks of Section~\ref{sec:phases}, with specialization, restriction
to subbands, passage to initial ages and all allowed crossings.
For the untranslated grids the bound of
\cite[(6.7)]{I} holds in each fixed colour with a constant independent
of the number of repeated axes.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) use the realization before taking masks in
\cite[\S\S\,5.1--5.4]{Joint}. The coordinate arrows, separating
flags with common thresholds, binary permutations and the place paths for
every fixed field pass through reversal and the trimmed limits
by \cite[source lines 37525--37536]{I}. We can trim to the
visible cuts as in Lemma~\ref{int:transfer}. Adjoin invertible
neutral objects of every positive rank and take the trimmed
limit for the meshes of \cite[\S\,8.7]{II} along a free
ultrafilter on the positive integers. This is the order in
\cite[source lines 55132--55136]{II}. Exact tensor transport
preserves the pencil sequences and their rank polynomials.
Proposition~\ref{sec:transport} supplies the thin profile estimate,
and the strong extension rule following that proposition transports
the sections and their translates. The interval diagrams are
therefore available by \cite[Lemma~10.1]{II}, using the iterated
limit convention there. Use a whole rational place of weight one
for the shifts in \cite[\S\,10.3]{II}. We take the further extension with
existential closure immediately before splitting the relative
isometries. We verify the prefix comparison at that step in the
proof of Proposition~\ref{mk:families}.

For (ii) take the list of conjugate models in
\cite[Lemma~3.1 and Proposition~3.2]{Joint}. The construction
uses the extra type \(M\) even when its equation already appears
on the list. The rigidified metrics are the ones at the separate
embeddings, and the bounded constants can be maximized over this
finite list. Addition of the local weights in a tower leaves these
bounds fixed. The ordinary polynomial, jet and torsion formulas
therefore apply with these models. On split forms use ordinary
dual multiplication on the marker variables. The extension from
split forms in \cite[Theorem~8.7 and source lines 44580--44596]{I}
applies one type at a time. Uniqueness preserves commutation with
the other actions. For a finite diagram as in (ii) the common
blocks \(B,C\) in \cite[(9.18)]{I} may be set to zero in the
rank calculation, and also in the local length calculation under
the budget condition. The ordinary answer is multiplied by the
auxiliary rank at zero. This argument applies first to maps of
the full bundles.

For (iii) the torsion labels of order a power of two lie in an
unramified extension at the retained primes, and distinct labels
on one axis remain distinct there. Complete the selected packets
to a partition on each axis. Their generic intersections specialize
into the intersections of the local parts. The latter have product
fractions at diagonal widths, and the generic pieces already
exhaust their total length. This proves equality on every part,
including after passage to initial ages. On a colour \(C_g\) with
\(go=o\) both members of a trial use \(E_o\). By
\cite[\S\S\,5.3--5.5]{Joint}, on a band of length \(\ell\),
thickness \(H\) and least frequency \(\nu_-\), the dual cost
of any union of the grid cells at dyadic level \(k_0\ge2\)
satisfies, at width \(H\ell\),
\[
 \frac{f(\bigvee\mathrm{cells})}{|C_g|}
 \ll_{E,F}\nu_-\log k_0
         \left(\frac H\ell+\sum_\alpha\frac{a_\alpha}{k_0^2}\right)
\]
for marker widths \(a_\alpha\). A single division field for the
finite list of curves serves all repeated axes. In the paired
rectangle calculation distinct disjoint trials give independent
uniform depth coordinates conditionally on the cell, while a
repeated test of one trial uses its original coordinate. The
local and generic formulas agree after restricting to invariant
parts \cite[source lines 44320--44334 and 44426--44438]{I}.
The projectors in Proposition~\ref{ph:realization} can be read
on axes disjoint from the active trials. Thus the same calculation
applies to their parts, and \eqref{ph:transport} gives the
compatibility at crossings.

In (ii) the actions on \(E\) use rational symmetric widths.
The extra Gaussian integer actions used below belong to \(M\).
The calibrated coordinate in (iii) requires a change of the
vertical section actions along with the choice of phase.  In the
coset adjustment of Section~\ref{sec:phases} let \(a\) be the unit
by which the distinguished row is multiplied on the left.  For
rational unit quaternions the substitution \(y_i\mapsto ay_i\)
preserves the effective widths and multiplies the mixed entries
with passive horizontal marks on the left by \(a\).  This is the
single type construction of \cite[\S\,9.4, \emph{Changing marker
coordinates}]{I}.  Only the copies of the distinguished vertical
type are active.  The remaining tests act on external factors.
For simple choices of \(a\) one combines the actions by the integral
coset projections.  Uniform approximation on the sphere by rational
points and interpolation of the mixed coefficients then give the
same statement in a trimmed extension, as in
\cite[source lines 45410--45416]{I}.  This explains the orientation
of (iii). A distribution of the traces alone would not specify it.
\end{proof}

\subsection{From volumes to the two realizations}\label{mk:volume}

Write
\[
 G=h(U),\qquad U_+=h^{-1}(G^\circ),\qquad
 D_+=\operatorname{span}_{\R}G^\circ,\qquad
 s(x,u)=e^{x/2}h(u).
\]
The scalar algebra of \eqref{int:types} is
\(\mathbb D=\operatorname{span}_{\R}G\).  For the normalizer of a
circle one has \(\mathbb D=\HH\) and \(D_+=\C\).
Put \(m_0=r_0\) in this subsection.  By
Theorem~\ref{int:order} it is a positive integer.
The role of this integrality is visible in the following elimination.
Denote the centred volume with ordinary background \(\mathscr B\)
by \(\mathcal V_{\mathscr B}\), and put \([p]=pp^*\).

\begin{lemma}\label{mk:spread}
The elimination and spreading formulas of \cite[(8.48), (8.49),
(8.6)]{II} apply with scalar algebra \(\mathbb D\) and exponent
\(m_0\).  In particular, for a positive definite block \(C\) of
fixed size and an isometry \(J_0\) whose columns have disjoint
supports and whose largest entry in absolute value tends to zero,
\begin{equation}\label{mk:spreadform}
 \mathcal V_{\mathscr B}\!
 \begin{pmatrix}D&BJ_0^*\\
 J_0B^*&I/m_0+J_0(C-I)J_0^*\end{pmatrix}
 \longrightarrow
 \det(C)^{m_0}\mathcal V_{\mathscr B}(D-BC^{-1}B^*).
\end{equation}
Here the new coordinates have no background constraints. The
convergence is uniform for \(C\) in a compact subset of the
positive cone, with \(\|B\|_{\rm Frob}\) and
\(|B_0|\exp(\sum_i(m_0D_{ii}-1))\) bounded, where \(B_0\)
is the spectator object in the background.
\end{lemma}

\begin{proof}
For zero background repeat a pivot \(u>0\) with column \(p\)
exactly \(m_0\) times, with every entry of the new square block
equal to \(u\).  With \(T\) the diagonal of the old variables,
the determinant in \eqref{int:det} becomes
\[
  \det(1+TD)\left(1+b\sum_j v_j\right),\qquad
  b=u-p^*(1+TD)^{-1}Tp.
\]
The scalar \(b\) is real, and the determinant for \(D-[p]/u\)
is \(\det(1+TD)b/u\).  Extracting the product of the \(v_j\)
after raising to \(m_0\) gives the factor \(m_0!u^{m_0}\)
and leaves the volume for \(D-[p]/u\).  These identities use
the positive real determinant near the identity with the root
specified in Section~\ref{sec:integrality}.

We spell out which comparison is needed when \(D\) can be
indefinite.  For \(p'\) equal to \(1\) at each of \(m_0\) new
indices and arbitrary elsewhere, put
\(X=\diag(D,0)+u[p']\). The repeated pivot argument of
\cite[source lines 47818--48012]{II} gives
\[
       \mathcal V_{\mathscr B}(X)
          =m_0!u^{m_0}\mathcal V_{\mathscr B}(D).
\]
The internal indices are centred first.  The zero volume at the
internal probe of effective width \(m_0/u\) was proved above
with zero background.  Increasing the original diagonal entries
to absorb the costs of the background controls the comparison
with this internal kernel.  The argument uses the section and
deletion formulas of Section~\ref{sec:sections} and the variation
of Section~\ref{sec:integrality} with the original constraints
fixed.  Thus the calculation on the positive cone is used only
for the internal comparison.

For clarity, the uniform estimate used next is obtained by coupling
a probe supported on just the \(m_0\) new indices.  Adjoin those
indices to \(D+[p]\) with coupling \(p\) to each, and new entries
all \(u\). The resulting volume is
\(m_0! u^{m_0}\mathcal V_{\mathscr B}(D+(1-1/u)[p])\).
At \(u=1\) a column with entries \(-1\) on these indices and zero
elsewhere, of effective width \(t+m_0\), gives after elimination
the old probe of width \(t\).  Hence the fixed support estimate
of \cite[(8.4)]{II} applies with constants independent of the
size of \(D\).  The secant comparison in
\cite[source lines 48013--48160]{II} gives, on deleting an entry
of squared modulus \(a\) from a spread unit column, an integrated
error at most \(a\omega(\eta)\) for \(\eta=\max a\), with
\(\omega(\eta)\to0\).  The sum is at most \(\omega(\eta)\).
The common Lipschitz bound passes from the integrated estimate
to the value at zero.  Successive Schur complements in \(C\)
preserve the bounds and multiply the pivot factors to
\(\det(C)^{m_0}\).  All these steps use the real trace, adjoint
and real scalar pivots, which apply in both algebras.
\end{proof}

For use in passing to the mark spaces, we give the translation and
variation arguments more explicitly.  In the following paragraphs
a cut means a generic subobject, with its saturated representative
when a degree is taken.  A clear cut comes from a subobject of the
neutral category.  A register is a neutral object of positive rank.
A word uses distinct tensor factors, and repeated occurrences of
one construction use the same data on fresh factors.  These are the
conventions of \cite[\S\S\,8.1--8.3, 9.1]{II}.

\begin{lemma}\label{mk:probe}
In the construction of \cite[Chapters~9--10]{II}, take the
two placements of a query on \(M\) using the algebra
\(\mathbb D\) and exponent \(r_0\).  The connected scalar
parameters can be realized by arbitrary lifts in
\(\R\times U_+\).  The resulting real multiplicity space has
dimension \(4r_0\). Its two diagram presentations on common
filters have the joint projectors and naturality of
\cite[Theorem~10.4(1)--(3)]{II} and the degree law
\cite[(10.2)]{II} with right scalars in \(D_+\).
The comparison of strict prefixes \cite[(10.3)]{II} applies
to the two distinguished realizations at the identity at common
nonatoms, when the common prefix has a neutral representative
on the outer filter.
\end{lemma}

\begin{proof}
We use the construction of the degree charts in
\cite[\S\S\,8.7, 9.2--9.23]{II}. We check the ingredients which
depend on the phase, the scalar algebra, and the dimension count.

\emph{Fixed tests.}
For a cut \(Y\) in the coefficient object the rank with prescribed
targets \(C_j\) on disjoint portions of lengths \(\ell_j\) is the
pressure
\[
  \max_{X\subset Y}
  \left\{\deg X+w|X|-\sum_j\ell_j(|X|-|X\cap C_j|)\right\}.
\]
Here \(Y\) includes the incident wave kernels and the clear
coefficient condition.  To recall the argument for choosing the masks
before the targets, use the focus profiles in
Section~\ref{sec:sections}. At mesh \(a\), by decreasing the mass
and translating in the real variable one obtains a kernel \(J\)
at width one with
\[
  1-|J|\le a^2,\qquad \lambda_{\max}(J)\le-a,\qquad
  |\deg J+a|\le a^2
\]
in rescaled units.  Replace the penalty of weight \(a\) at \(C\)
by the corresponding diagonal on a new factor. The candidate
\(X\otimes J+(X\cap C)\otimes T'\), for \(T'\) that factor,
bounds the decrease of pressure by \(O(a^2)\). Projection modulo
\(J\) bounds the increase by
\(a(|X_t|-|X_{t-a}|)+O(a^2)\), where \(X_t\) is the greatest
optimizer at width \(t\) with this penalty omitted. Integration
over a fixed width interval costs \(O(a^2)\) per cell by monotonicity,
and only \(O(1/a)\) cells occur. Uniform Lipschitz continuity
gives convergence at a fixed positive width.  The comparison with a
second fixed mesh and passage to clear copies
\cite[source lines 46145--46282]{II} use the identities
\((vz)(uz)^{-1}=vu^{-1}\) and \(R(vz)=R(v)R(z)\) for
\(R(x,k)=e^x\).  These hold on the entire label group.  Thus one
may install the same masks before choosing the coefficient data
or a translated query, including when applying
\eqref{mk:spreadform} with a fixed ordinary background.

\emph{The two placements.}
For \(q\in\mathbb D\) the wave with angular function \(b_q\)
from Section~\ref{sec:integrality} has the form
\[
  F_P(t,k)=|I|^{-1}\one_I(t)(b+b_q(k)),\qquad b=8d|q|.
\]
Under translation by \(z=(v,u)\in\R\times U\) the three entries
\((q,b,I)\) become \((q s(z),b e^{v/2},I+v)\).
Indeed \(ku^{-1}\in U\) exactly when \(k\in U\), and on
that set \(h(ku^{-1})=h(k)h(u)^{-1}\).
The constant is on the whole group, so the costs at the two ends
are computed from \(b\) with no further factor of \(d\).
The changes in actual widths and first moments use the same wave
as the query itself.  Reversal takes the adjoint.

In \cite[\S\S\,9.2--9.11]{II} use two disjoint lists of auxiliary
coordinates, sending the queries towards the lists.  For window
length \(w\) the two starts are \(w\) and \(w+j\), respectively.
The index \(j\) tends to infinity first.  At fixed finite spread
size the mass to be subtracted at such a coordinate is
\(O(d|q|e^{-w/2}/w)\), uniformly for translations in a prescribed
compact set.  The variance estimate for a wave is
\eqref{int:waves}. The common shift of \cite[(9.44)]{II} is the
actual query comass plus \(r_0 b_*|x s(z)|^2\) for probe \(x\) and
the common diagonal parameter \(b_*\) of the auxiliary lists.
Both terms scale by \(R(z)\). The Schur complement in
\eqref{mk:spreadform} eliminates the hidden columns, with fixed
linear tests retained by the pressure identity.  The comparison
of the positive and negative first moments in
\cite[source lines 48566--48594]{II} uses the forward and backward
secants of that same formula.  The fixed positive shift of the
diagonal is removed before passing to the spreading limit, as in
\cite[source lines 48187--48208]{II}.

These observations give the hypotheses for the recovery of the
two charts and the comparison of their prefixes in
\cite[\S\S\,9.11--9.14]{II}.  For a varying lift one can take
limits of its actual parameters in the compact set. The lower
bounds for recovered degrees on a fixed quadrature follow from
the rank derivatives at the limiting probe.  A failure of a uniform
bound on that compact set would give a sequence violating the bound
at its limit, by the lower semicontinuity and continuous integrated
forms in \cite[source lines 49300--49310]{II}.  The comparison of
prefixes only uses the two untranslated realizations.

\emph{Scalar restriction.}
In the circle case use complex Hermitian matrices already in the
variation argument.  A real quadratic form invariant under
simultaneous right multiplication by unit complex numbers has
self-adjoint operator commuting with multiplication by \(i\), and
therefore is Hermitian. Applying the same fact in each variable
polarizes the biquadratic tests. With \(q_Q(x)=x^*Qx\) the correction is
\begin{equation}\label{mk:biform}
 q_Q(x)q_Q(y)-r_0^{-1}|x^*Qy|^2.
\end{equation}
Indeed this is \eqref{int:det} with \(D\) equal to the two by two Gram matrix for
\(x,y\) divided by \(r_0\). For the variation in
\cite[(9.5)]{II} the direction at \(y\) is
\((y(y^*v),-r_0|y^*v|^2)\). Differentiation and averaging use
the real coordinates of the columns. The rank one decompositions,
positivity tests, and Schur complements of
\cite[\S\S\,9.15--9.23]{II} use only the cyclic real trace and
the Hermitian spectral theorem.  The derivative of the quadratic
term in direction \(yc\) is \(2\Re(\bar c\, y^*Qx)\), with this
same order of factors.

For the graded comparison of \cite[\S\S\,10.4--10.7]{II}, write
\(Y=\lambda xx^*+\sum_i y_i y_i^*\) for a positive definite
test and \(x\ne0\), where \(\lambda=(x^*Y^{-1}x)^{-1}\).
Applying \(Y^{1/2}\) to an orthonormal basis starting with the
normalization of \(Y^{-1/2}x\) gives such a decomposition and shows
that \(x^*,y_i^*\) form a row basis. Hence the simultaneous
prescriptions of \cite[(10.8)]{II} for \(y_i^*v\) and \(x^*v\)
can be met over \(\C\). The graded correction is the sum of
\(r_0^{-1}|y^*g_Ix|^2\) weighted by the masses of the grades,
which bounds the correction with real parts squared.  In the
additivity argument of \cite[(10.16)--(10.19)]{II} take the
underlying real tensors \(x_i\otimes_{\R} y_i\). The error on
disjoint pairs is nonpositive, and its spherical average vanishes
since each real coordinate direction differs from a coordinate
probe by \(1\) or \(i\). It therefore vanishes there. On one
or two pairs the same averaging and equivalence of norms give
the coefficient estimate. The cancellation on adjoining independent
spectators uses the sum of these tensors. Finally, the rotation
\(\bar q_{12}/|q_{12}|\) in \cite[\S\,10.8]{II} is a unit
complex number. It makes the polarization on the real input
plane real, so \eqref{mk:biform} gives the same real comparison.

For \(G=\T\cup\T j\) one uses quaternionic probes up to this point.
On passing to \(D_+=\C\) a quaternionic coordinate has two
complex coordinates, and both terms in
\[
 |x^*Qy|^2=|\operatorname{pr}_{\C}(x^*Qy)|^2
      +|\operatorname{pr}_{\C}((xj)^*Qy)|^2
\]
are retained.  For \(G=\Sp(1)\) the scalar algebra stays \(\HH\).
In each case \(\R\times U_+\to D_+^\times\) is surjective, and
a compact set of nonzero scalars has compact inverse image.
The modulus determines the real parameter. Each lift in the
finite operations of \cite[\S\,10.9]{II} is used in the original
action on diagrams. Composing lifts gives a lift of the product
and the scalar map commutes with the iterated compact limits.
The right linear reparametrizations, restriction to one real line
per row and auxiliary curve interpolation of
\cite[\S\S\,10.10--10.24]{II} thus apply with the same inner
filter. The independent right rotations used there have all
their lifts available. The Gaussian integers used for the pencils
act on \(M\) in all three cases.

\emph{Counting real directions.}
Here are details of the dimension calculation, especially for
the circle. In \cite[(10.80) and the proof of \emph{Complex rank
bound}]{II}, write \(H\) for the resulting Hermitian form and put
\(\beta=1/r_0\). Polarization of the two column tests on the
Gaussian integers gives a real quadratic form \(Q_0\) on complex
matrices and the complex linear functional
\(\lambda(a\otimes\bar b)=H(a,b)\), with the first variable
linear. The identities needed are
\[
 Q_0(B)\ge\beta(\Re\lambda(B))^2,\qquad
 Q_0(a\otimes\bar b)=H(a,a)H(b,b).
\]
They follow from the second difference on a pure tensor, as in
\cite[source lines 52518--52536]{II}.  In particular the use of
\(iB\) comes from the endomorphism of \(M\).
The Hermitian form \((Q_0(B)+Q_0(iB))/2\) agrees with
\(H\otimes\bar H\) on pure tensors, hence everywhere by successive
complex polarization.  With a maximal \(H\)-orthonormal family
\(u_1,\ldots,u_a\), let \(B=\sum u_j\otimes\bar u_j\).
Then \(2a\ge\beta a^2\), so the complex rank is at most \(2r_0\).
The real Gram matrix obtained by choosing one direction in each
row has rank at most \(b_0=4r_0\).

For \(n\) such rows in a word of length \(m\ge n\) let \(G_n\)
be this real Gram matrix, let
\(\tau=\tr G_n/n\) and let \(\lambda_j\) be the eigenvalues of
\(G_n/n\), padded by zeros to \(b_0\) terms.  The moment comparison
of \cite[(10.81), (10.93)]{II} gives
\begin{equation}\label{mk:moment}
 \E\left\{(\tau-r_0)^2+
  2\sum_{j=1}^{b_0}(\lambda_j-1/4)^2\right\}\ll n^{-1}.
\end{equation}
Indeed averaging the square of the form on independent signs
gives \((\tr G_n)^2+2\tr(G_n^2)-2\sum_j(G_n)_{jj}^2\).
The cross moments of the two grade labels in coordinates \(11,22,12\)
are \(r_0,r_0,r_0/2\) on the diagonal, by polarization on the real
plane.  In the right side of \cite[(10.93)]{II} the two terms are
therefore \(r_0(2r_0+1)\) and \(r_0^2+r_0/2\), up to \(O(1/n)\).
For the first term one uses the conditional mean identity of
\cite[source lines 52927--52943]{II}.  Holding a given row fixed
and embedding the other rows in disjoint sets of a longer word
makes their average converge in mean square, while the fixed
diagonal entry has bounded second moment.  Thus the conditional
mean of that entry depends only on its own grade label.  The
second term uses independence of different grade labels. Since
\(\E\tau=r_0\), the difference gives \eqref{mk:moment} with a
constant independent of \(m\) and the choice of the \(n\) rows.

\emph{Compatibility on overlapping lists.}
The Gram forms on the full words must first be made compatible
with restriction. Write \(H_m\) for the nonnegative real form on
\(D_+^m\) whose value at \((t_i z_i)_i\) is the score of the
first column with integer channel \(t\) and phases \(z_i\), as in
\cite[(10.90)]{II}. For one inclusion of words \(m\le m'\)
we have the identity
\begin{equation}\label{mk:conditional}
 \E\bigl(H_{m'}|_{D_+^m}\mid\text{events of the smaller word}\bigr)
     =H_m .
\end{equation}
Indeed extending an event to a cylinder preserves both endpoint
degrees of its line interval. The image and kernel of its
projector are invariant flats for the added chart operators,
which act on separate factors, and for the original ones by
the external product identification. Thus the larger event
projectors preserve both and commute with this projector.
The maximizing slope prefix on the larger word maximizes on
each of the two pieces, since a strict improvement on either
would increase the total. At differentiability points of the
positive part integral its negative derivative gives the tail
rank on the piece. Integrating the resulting law identifies the
score integral on the cylinder with the original degree.
Polarization gives \eqref{mk:conditional}, as in
\cite[\S\,10.29, (10.91)]{II}.

For corresponding real entries \(X_m,X_{m'}\) the squared
\(L^2\) distance in this joint law is
\(\E X_{m'}^2-\E X_m^2\). The diagonal second moments are
uniformly bounded by the one row case of \cite[(10.81)]{II},
and positivity gives the same bound for mixed entries by
Cauchy--Schwarz. Permutations and their inverses preserve these
moments. For each entry type the moments thus increase to a
finite limit, and the distance tends to zero uniformly over
the inclusion as \(m\to\infty\). This comparison uses one
inclusion at a time.

For a fixed list of \(n\) rows take \(n\) blocks of length
\(l\), activating the first row of each block. Use a common
free ultrafilter on \(l\) for all lists. The uniform second
moments give tightness and uniform integrability of each entry.
Truncating and rounding on finite grids with boundaries of
limiting measure zero realizes the weak limiting form
\(H^{(n)}\) in the completed event algebra. For any inclusion
of lists embed the entire blocks. The preceding \(L^2\)
estimate then applies even to the shorter list. For a continuity
box the rank of the symmetric difference between its cylinder
and the event read from the larger matrix tends to zero.
Approximation in rank extends this equality to all Borel events.
Thus submatrix events for overlapping lists belong to the one
commuting algebra of the larger limiting word. Disjoint lists
are independent since the corresponding cylinder ranks multiply.

The stabilized form still computes degrees on these events.
For a first column line \(L\ne0\) use the grade
\(-2L+3L=L\) of the product of the pencils for \(2L,3L\)
and split this grade at the event. The zero channel uses the
trivial line. On a fixed active list all these scores have
bounded second moments. Grading a competing boundary lift
can only raise its degree, and a rank discrepancy \(\delta\)
on a grade changes the upper bound for its trace by at most
\(O(\sqrt\delta)\) by Cauchy--Schwarz. The traces of the
boundary degrees therefore recover their limits. Domination
of the limiting degree matrices and equality of traces give
matrix equality. This proves the integral formula
\cite[(10.92)]{II} also for a sequence of event pieces.

Now apply \eqref{mk:moment} to the active rows, and denote the
real restriction of \(H^{(n)}\) by \(G_n^\infty\). Positivity,
unit invariance and the one direction per row rank bound pass
to the limit as closed conditions. Lower semicontinuity passes
the moment bound to \(G_n^\infty\), and uniform integrability
preserves the mean trace. A missing positive eigenvalue costs
at least \(1/8\), so the probability of rank below \(b_0\)
is at most \(8C/n\). For \(n>8C\) some fixed principal
submatrix of size \(b_0\) is positive definite with positive
probability. By the cylinder identity its law is that of
\(G_{b_0}^\infty\). Choose \(0<c_-<c_+\) so that
\(c_-^2 I\preceq G_{b_0}^\infty\preceq c_+^2 I\)
has probability \(p_*>0\).

On \(q\) disjoint groups of \(b_0\) rows these events hold
together with probability \(p_*^q\). In the real Hilbert
quotient by the kernel of \(H^{(qb_0)}\), any two groups
span the same real space by the rank bound. Rotating one
vector of one group on the right and adjoining the other
group still uses only one direction per row. The rotated
vector therefore lies in that space. A real basis of unit
scalars of \(D_+\) shows that this span exhausts the quotient.
For a single group any failure to span would persist on
adjoining a second group and would coexist with its basis
event with positive probability. This proves the assertion
for one group as well. The measurable bases, their transition
maps and the cocycle on three groups are now read from the
same form on every common larger word
\cite[source lines 52953--52986]{II}.
The lifting of these two presentations in
\cite[\S\,10.31]{II} uses the same outer choices in both, with
\(j\) the innermost index only for the horizontal presentation.
On an interval where the strict prefixes agree and descend to a
clear cut, the distance estimate \cite[(9.6)]{II} makes this
cut visible. The comparison of the suprema then gives
\cite[(10.3)]{II}. This proves the asserted form of the real
multiplicity construction.
\end{proof}

\subsection{Common coordinates and the action of the stabilizer}

\begin{proposition}\label{mk:families}
In a common extension there are \(A\) horizontal families of rank
one, neutral at width zero.  The four marks of family \(a\) are
represented by \(e_j\xi_a\), where
\((e_1,e_2,e_3,e_4)=(1,i,j,ij)\) and the \(\xi_a\) are
orthonormal over \(\R\).  For all external products, including
repetitions, the slope at every rational symmetric width is the
value of the width on the indicated vectors, and the output is
semistable. The four marks within each family have quaternionic
Gram entries \(e_j\bar e_l\), with the first argument linear.

The vertical mark on each axis has squared norm \(e^x\) at a label
\((x,k)\).  Its pairing with each horizontal reference is continuous
on \(\R\times K\), and on the distinguished part it is
\begin{equation}\label{mk:pair}
 \langle \xi_a s(x,k),e_j\xi_a\rangle_{\R}
       =e^{x/2}\Re(h(k)\bar e_j),\qquad k\in U.
\end{equation}
The assertion about orthogonality between distinct axes concerns
their first marks.
\end{proposition}

\begin{proof}
\emph{A single metric for the two realizations.}
Write \(V_0\) for the real space of Lemma~\ref{mk:probe}.
The bases on two factors have a relative isometry \(R_{12}\),
linear over \(D_+\), with \(R_{12}R_{23}=R_{13}\).
Before splitting this cocycle use \cite[Theorem~8.21]{I}.
Choose a strong limit cardinal larger than the system with
cofinality greater than the continuum and than the size of the
specified parameter set. The resulting full trimmed system has the required
closure property and retains infinitely many pairwise coprime
rational places. The two interval realizations are transported
term by term. Ranks, tilted slope laws, extremal prefixes and
the recovering representatives persist by strong extension
\cite[source lines 55158--55160]{II}.

There is one possible extra test in the enlarged system. Two
strict prefixes may have a common neutral representative there.
Their equality as generic cuts already holds in the source by
rank preservation. Write \(X_{ij}\) for the common generic cut
in the original neutral bundles, with \(i\) the outer index.
If clear cuts \(Y_i\) represent it in the extension, then
\(\lim_i\lim_j\Delta(X_{ij},Y_i)=0\), where \(\Delta\) is rank
distance. Countable incompleteness allows us to choose \(j(i)\)
with \(\lim_i\Delta(X_{i,j(i)},Y_i)=0\).
By \cite[Lemma~12.4]{II} the distance to clear cuts is attained
and preserved by strong extension. Taking a nearest clear cut
\(Y_i^0\) in the source gives
\[
       \Delta(Y_i^0,Y_i)\le 2\Delta(X_{i,j(i)},Y_i).
\]
Thus \(\lim_i\lim_j\Delta(X_{ij},Y_i^0)=0\). We can use the
prefix comparison of Lemma~\ref{mk:probe} in the source, and
it persists in the extension since the two slope laws and the
label law are unchanged. This is the descent argument of
\cite[source lines 55162--55167]{II}.

Apply the compact group splitting theorem
\cite[Theorem~12.2]{II} to the group of \(D_+\)-linear
isometries of \(V_0\). It supplies a label \(B\) on one copy with
\(R_{12}=B_1^{-1}B_2\). This label commutes with the basis label
\(Y\). Indeed \(B_1=B_2R_{12}^{-1}\) on two copies, and both factors
on the right commute with \(Y_1\). The extra factor has positive
rank, so tensoring detects commutation.

We check the descent of the event projectors as in
\cite[source lines 55181--55189 and 55284--55288]{II}. Tensor
each realization with the neutral base of a fresh copy.
The projectors of \(Y_1,R_{12}\) at identity are diagram arrows
by Lemma~\ref{mk:probe}. Those of \(B_2\) act on the trivial
intervals. Thus the formula for \(B_1\) gives natural transformations
on the product, first on finite partitions and then on joint
Borel events by closure in rank distance. For this closure the
vertical diagram uses the outer ring of countable cofinality
with nonzero maximal ideal. The horizontal one uses the ring
of inner boundedness \cite[source lines 49924--49939, 50101--50108
and 53014]{II}. The underlying unary projectors on the neutral
base preserve the defining subobjects already on the first
factor, since the generic functor and tensoring with the extra
neutral base are faithful and exact. Thus they act in the common
neutral presentation on the outer filter. Tensoring with this
base also preserves the slope prefixes and multiplies rank
distances by a positive constant, so it detects equality of
prefixes before the extra factor was adjoined.

For a finite list of nonzero translation scalars \(z_l\) in
\(D_+\) form the real matrix \(C\) with successive blocks
\(C_l=(B_lY_l)z_l\).  In the notation of
\cite[\S\,12.10]{II}, let \(D_\theta\) be the matrix of degree
densities on the separate labels.  Here the degree on an event
is divided by the rank of the whole base before taking a density.
Existence follows from additivity, integrability of the slope
law and polarization of the countable integer tests. The resulting
matrix is positive semidefinite. For two factors the conditional
expectation given \(Y_1,Y_2,R_{12}\) is \(C^{\mathsf T}C\) by
the pair test. The orthogonal projection onto \(\ker C\) is
measurable in these conditioning variables, so taking its trace
pairing with \(D_\theta\) shows that \(D_\theta\) kills \(\ker C\).
Consequently
\[
            D_\theta=C^{\mathsf T}Q C
\]
for a positive semidefinite form \(Q\) on \(V_0\).
Each \(C_l\) is surjective, so either diagonal block determines
\(Q\).  These blocks with their respective \(C_l\) depend on
independent labels. Hence \(Q\) is constant almost surely.
Pairing each realization with a fixed further realization gives
the same constant for all pairs and thus for all finite lists.

The slope law lemma of \cite[source lines 55240--55280]{II}
applies to the lists \(Q^{1/2}C_l\). Its condition on all external
powers holds by the preceding finite list argument.  At identity
translation in the two realizations the strict prefixes for an
integer vector \(t\) are thus the same event summands, defined
by \(Z>u\), where \(Z=Q(BYt,BYt)\). They descend to the common
neutral presentation by the unary projectors.  At every common
nonatom the comparison of Lemma~\ref{mk:probe} gives
\[
   \E(Z-u)_+\le \E(Z_0-u)_+,\qquad Z_0=\|Yt\|^2.
\]
Continuity gives this at every threshold.  Since
\(\E(Z\mid Y)=Z_0\), conditional Jensen gives equality.
Integrating in \(u\ge0\) and using boundedness gives
\(\E(Z-Z_0)^2=0\). Polarization for all integer \(t\) and
invertibility of \(BY\) identify \(Q\) with the original metric.

Choose one spanning point \((Y_*,B_*)\) in the support and write
\(v=B_*Y_*\), with columns \(v_l\).  At division level \(n!{}\)
condition on the ball of radius \(1/n\) about this point and
normalize the common base by a neutral factor of reciprocal rank.
Do so at fixed \(n\) before the last limit.  For each of the
finitely many translations in a product, the column on that
event differs from its prescribed column \(v_lz_l\) by \(O(1/n)\)
at the inner limit, uniformly on compact sets of multipliers.
The conditional slope law therefore has this support estimate
without any factor equal to the reciprocal probability of the event.
With \(n\) outermost, \cite[(12.16)]{II} now holds for all these
products. In particular it holds when each translation varies
independently in a compact subset of \(\R\times U_+\).  Each such
identity is for a fixed finite list. The support point and the
filters have been chosen once.

\emph{Right cosets.}
A parameter \(p_*\) specifies one of the two diagram coordinates
and a compactly ranging sequence of translations, now allowed in
\(\R\times K\), with limit \((x,k)\). Denote the corresponding
mark provisionally by \(u_{l,p_*}\).
Write \(K=\coprod_\alpha U_+g_\alpha\) with \(g_1=1\).
For any list whose limits lie in the same right coset, simultaneous
right translation by \(g_\alpha^{-1}\) places all the sequences
in \(\R\times U_+\) on a set in the filter. Such a translation
is an exact equivalence on the common interval diagrams,
fixes all constant quaternionic tests and preserves ranks and
degrees.  Here we use \cite[\S\,10.1, \emph{Interval realizations}]{II}
and the action of Section~\ref{sec:sections}.  Thus it also
preserves the contraction
\[
  -2\Re(q H(y,z))=(w_q(y,z)P_{\mathcal E})(0)
\]
of \cite[(12.17)]{II}, with the degree polynomial normalized
by the base rank.  Applying this to two copies of any one mark
gives the diagonal condition since the degree at the square of
their difference vanishes.  The lemma on the diagonal condition
in \cite[\S\,12.12]{II} therefore puts \emph{all} these marks
in one left quaternionic inner product space, with semistability
at every symmetric width. It is enough to move the two identical
copies into \(U_+\) for this argument.

Simultaneous right multiplication by \(g\in K\) preserves the
quaternionic Gram matrix. Hence it preserves the zero norm of
each relation and induces a right isometric action, commuting
with the left action on the span \(W_K\) of the marks.
The order is \(T_gT_b=T_{bg}\) for pretranslation by \(b\)
followed by \(g\). Identifying the identity real span with \(V_0\),
we have
\begin{equation}\label{mk:coset}
 u_{l,p_*}=\big(v_l e^{x/2} h(kg_\alpha^{-1})\big)\cdot g_\alpha,
          \qquad k\in U_+g_\alpha.
\end{equation}
Indeed, after the common translation the squared norm and all
real pairings with the spanning list agree with those of the
vector in parentheses.  Subtracting its expression in that list
gives a vector of squared norm zero.  Formula \eqref{mk:coset}
implies finite dimensionality and continuity on each open and
closed coset, hence on \(K\). It gives
\(u_{l,p_*}=e^{x/2}(v_l\cdot k)\) also for the moving sequences.

Let \(W\) be the left quaternionic span of
\(V_0\cdot U\).  For \(a\in U\) and \(n\in\ker h\),
\[
       (v_l\cdot a)\cdot n=(v_l\cdot(ana^{-1}))\cdot a
                          =v_l\cdot a.
\]
Thus the right action on \(W\) factors through \(G\). Every real
linear relation in \(G^\circ\) is an operator relation on \(V_0\),
and also on \(V_0\cdot a\), since conjugation by \(h(a)\) is
real linear and preserves \(G^\circ\). Commutation with left
multiplication extends this action to \(D_+\) on \(W\).
For the normalizer, define \(w(zj)=(wz)\cdot j\) on the
complementary plane \(\C j\). The product law holds on the
spanning group and hence by bilinearity. This makes \(W\) a
right \(\mathbb D\)-space. We have used normality of
\(\ker h\) only inside \(U\).

\emph{Selecting the axes.}
In the quaternionic case the projection onto the subspace where
the two actions agree is
\[
         P(w)=\tfrac14(w-iwi-jwj-(ij)w(ij)).
\]
Indeed \(w\mapsto e_aP(\bar e_b w)\) are the matrix units for
\(\HH\otimes_\R \HH^{\rm op}\simeq\End_\R(\HH)\), first on
\(\HH\) and hence on \(W\).  Transposition acts by adjunction.
The four diagonal images have the same real dimension, so
\(\dim_\R PW\ge\dim_\R V_0/4=r_0=A\).

For the circle let \(L_i,R_i\) denote the two multiplications by
\(i\). These commuting skew adjoint isometries have square \(-1\).
The required space is the image of \((1-L_iR_i)/2\), and left
multiplication by \(j\) exchanges its image and kernel. Hence
its real dimension is at least \(2r_0=A\).  Choose the real
orthonormal list in pairs \(\xi,i\xi\), using invariance of the
orthogonal complement under \(L_i\). The quartets for this pair are
\[
    (\xi,i\xi,j\xi,(ij)\xi),\qquad
    (i\xi,-\xi,-(ij)\xi,j\xi).
\]
Thus the use of orthogonality in \cite[source lines 55890--55897]{II}
must be localized.  The test of \cite[(13.9)]{II} and the
conservation of degree use one quartet, repeated on a single axis.
The recurrence below also uses only one axis at a time.  The
joint comparison in Section~\ref{sec:descent} uses the real Gram
matrix of the first marks. It allows the displayed overlap of
the two quartets.

Finally each desired vector is a finite sum of terms
\(e_j(v_l\cdot a)\) with \(a\in U\). Indeed any real coefficient
is a finite sum of elements of the unit circle, by
\(2\cos t=e^{it}+e^{-it}\). Each term can be realized by a
pretranslation followed by the change of curve of
\cite[\S\,12.12, \emph{Changing the curve}]{II}. For this use
of the lemma, the identity realizations already jointly reflect
admissible monomorphisms, and each test is a constant diagram.
Take external products, substitute sums of marks, and normalize
each base by a common neutral factor of reciprocal rank.
At a parameter \((x,k)\) the resulting vector for \(w\in W\)
is \(e^{x/2}(w\cdot k)\). Its pairings are continuous by
\eqref{mk:coset}.  On \(U\) the chosen first marks satisfy
\(\xi_a h(k)=h(k)\xi_a\), proving \eqref{mk:pair}.

For the passage to actual bundles the order of limits is
\(\lim_n\lim_i\lim_j\), with \(i\) the outer index of the two
original realizations. Use \(j\) as the extension of the arithmetic
system. Vertical intervals have a common shift which scales by
\(e^x\) on translation. For the horizontal lines of widths \(0,4\)
take the middle slope intervals as in
\cite[source lines 55536--55560]{II}. The discarded parts of graph
degrees are bounded by the absolute first moments of the tails,
which tend to zero. Relaxing first inside and then outside bounds
the recovered degree above by the degree of the same graph in
the joint limit, so both relaxations give equality. These
representatives verify the three translation requirements of
\cite[source lines 53392--53421]{II} on the full label group.
\end{proof}

\subsection{Replacement on the full group}\label{mk:full}

We now pass from families on lines to families on the slots of a
restriction system.  We need the original neutral bundle on the
entire interval.  Indeed a period of thickness \(a\) at \(p\) has
mass \(a\log p\), whereas its part over \(U\) has only
\(a(\log p)/d\).  We make the replacement with all the labels
present, then pass to a saturated quotient and take its dual.

Write \(S^\circ(w;P)\) for a primal slot.  We restore the
multiplier \(\rho\) in this subsection.  A stable cut in a sum of
slots on a common box, with fixed tensor factors and fixed offsets
in the widths, is rational, splits generically on the masks and
is carried to itself at the corresponding widths by every radix.
If \(L\) is such a cut, put \(M(L)=\int e^x\,d|L|_{x,k}\), using
the rank measure on the masks.

\begin{lemma}\label{mk:replace}
For each axis of Proposition~\ref{mk:families} the replacement of
\cite[Theorem~11.1]{II} is available on \(K\), simultaneously for
the specified restrictions. There is one common rank one neutral
elliptic family in the generic and local identifications. At zero
twist in its variable \(\lambda\) the test slots keep their degrees,
masks, radices and crossing diagrams. Restriction for nested
profiles is onto on each line, with the family on the intervening
grade as kernel. An original morphism of restriction families
commuting with the masks acts integrally on the new families.
On a grade of positive rank with
rank measure \(\sigma\), the squared norm and the real pairing with
a horizontal reference \(y\) are
\begin{equation}\label{mk:averages}
 \frac{\int e^x\,d\sigma}{\int d\sigma},\qquad
 \frac{\int p_y(x,k)\,d\sigma}{\int d\sigma}.
\end{equation}
Here \(p_y\) is the continuous pairing in
Proposition~\ref{mk:families}. The cost (negative degree)
of a stable dual cut on a test quotient or a grade cannot increase
on transfer. This holds also in finite sums with fixed tensor factors.
\end{lemma}

\begin{proof}
We detail where the group and the test quotients enter the argument
of \cite[Chapter~11]{II}. On the full space the properties used in
the section calculations are right translation of the masks,
multiplicativity of \(R(x,k)=e^x\), and the uniform thin profile
estimate in Lemma~\ref{mk:input}(i). At a crossing the inverse
image of a fixed mask can depend on the evaluation. To see that
the crossing image of a stable cut splits on the target masks,
apply the target projection to that image and map to its quotient.
At each evaluation the map is zero by \eqref{ph:transport} and
stability on the source. Integration gives zero length for its
image. Finite Borel partitions of arbitrarily small diameter
therefore suffice in the following computation.

\emph{A cut induced by sections.}
Take a code \(Y\) in a neutral bundle \(C\) as in
\cite[\S\,11.2]{II}. At restriction width \(w\) let \(\widehat Y\)
be the join of the images of the sections at larger widths pulled
back along the radices.  For a full slot \(S^\circ\) we have
\begin{equation}\label{mk:induced}
 \begin{aligned}
 |\widehat Y|&=|Y|\,|S^\circ|,\\
 \deg\widehat Y&=|Y|\deg S^\circ+(\deg Y)M(S^\circ),\\
 \Delta(\widehat Y_D,Y_z\otimes D)&\le\epsilon_Y(\eta)|D|,
                \qquad \epsilon_Y(\eta)\longrightarrow0.
 \end{aligned}
\end{equation}
Here \(\Delta\) is rank of the sum less rank of the intersection,
\(Y_z\) denotes translation, and \(D\) in the last line is a test
grade of thickness at most \(\eta\) within distance \(\eta\)
of \(z\).  The bound is uniform in the frequency. Indeed at
evaluation width \(u\) the image rank is
\(\rho\{H(Y,u)-H(Y,u-\mu P)\}\), where \(H(Y,\cdot)\) is the
section transform of the code in \cite[(11.6)]{II}.
The section preimage rule and the thin estimate applied after
the preceding profile give the last line as in
\cite[(11.7)]{II}. Refining the profiles and convolving the
tilted slopes gives the upper bound in the second line, using
\(\deg Y_z=R(z)\deg Y\). For the lower bound the kernel degree
formula \cite[(10.16)]{I}, integrated against the slope law of
\(Y\), gives for the pullback of the saturated image
\[
 \deg(\text{pullback})
 \ \ge\ |Y|\deg S^\circ+(\deg Y)M(S^\circ)+g_u+o(1),
\]
where \(g_u\ge0\) is the degree loss of the image map.  In this
calculation the radix on the induced cut contributes at most
\((u-w)|Y|M(S^\circ)\), cancelling the width increment of the
slot.  The integrated error tends to zero by fullness, with a
bound \(O_P(1+|\lambda|)\) at slope \(\lambda\), as in
\cite[source lines 53989--54018]{II}. Upper semicontinuity
now gives equality and \(g_u\to0\). The upper bounds on the
pieces of a filtration add to this equality, so the formulas
hold on each piece, with saturated restriction maps.
At each fixed place the discrepancy between the evaluation
image and the induced cut tends to zero in length by the image
loss bound. A radix at a different prime identifies the
crossing diagrams at the two widths. Thus the image of the
reduced induced cut under a crossing is the entire induced
cut on the higher slot. These assertions pass to code intervals
by subtraction and to sums with tensor factors by additivity.

\emph{Intersection with a stable cut.}
For \(X=\widehat Y\cap(C\otimes L)\) we claim
\begin{equation}\label{mk:intersect}
 |X|=|Y||L|,\qquad
 \deg X=|Y|\deg L+(\deg Y)M(L).
\end{equation}
The potential excess in the rank of an intersection after
grading requires an estimate before taking grades.  Subdivide
into bands of length at most \(\delta<1/2\). For one such
band of thickness \(a\) and frequencies \([v,v_+]\), cross
to the band shifted up by \(\log p\), of thickness \(\delta a\),
on duration \(D=v(1-\delta)a\log p\). Write \(N(L)\) for
the image of a reduced cut. On the whole rational interval
the image of \(S^\circ\) has length \(\delta D|S^\circ|\).
For stable cuts \(L'\subset L\) we have
\[
 \frac{|N(L)/N(L')|_p}{\delta D}
 \le e^\delta\,\frac{1+1/(\delta p)}{1-\delta}|L/L'|.
\]
Indeed the incoming radix of exponent
\(b=(\delta+1/p)a\log p\) vanishes in the high slot
through depth \(pv(b-\delta a\log p)\ge D\). Its cokernel
on the original interval has length at most \(bM(L/L')\)
by the degree increment \cite[(11.3)]{II}. Comparing with the
ambient image bounds the error in the normalized image length
by \(O(\delta)|S^\circ|\) for \(p\ge\delta^{-2}\).
Apply this to the two cuts defining \(X\) and their sum in
\(C\otimes S^\circ\).  The colength of the sum of their
reductions in the reduction of their sum is bounded by
\[
 \deg(\widehat Y+C\otimes L)+\deg X
              -\deg\widehat Y-\deg(C\otimes L).
\]
This bound is independent of \(p\) at fixed subdivision and
width. Thus the intersection of the two images has normalized
length \(|X|+O(\delta)|C||S^\circ|+o_p(1)\).

On the high slot subdivide the masks into pieces of diameter
at most \(\delta\).  By \eqref{mk:induced} the first image
on each piece may be replaced by the cylinder of \(Y_z\),
with total error \(o_\delta(1)\delta D|S^\circ|\) at fixed
\(a,C,Y\).  The other image is \(C\otimes N(L)\) and splits
on this partition. The intersection with a cylinder of a
saturated cut in the first factor is the tensor product by
exactness. Its length summed over the pieces is
\(|Y|\,|N(L)|_p\). Let \(p\to\infty\), sum the subbands and
let \(\delta\downarrow0\). This gives the first equality of
\eqref{mk:intersect}. On each test filtration the rank upper
bounds \(|Y||L_D|\) for the graded intersections now sum to
the full rank. Hence grading commutes with these intersections
and with projection to \(C\otimes(S^\circ/L)\).
The refinement upper bounds for the degrees of \(X\) and
the projected image sum to \(\deg\widehat Y\).  The opposite
inequality follows from the filtration inequality, proving
the degree assertion.  This argument used every sector of
the crossing, including those which move \(U\).

\emph{Periods and degrees.}
Use the auxiliary intervals \(B_1\subset A_1\subset C\) of
\cite[source lines 54244--54250, 54512--54538]{II}, with
compensating width \(b\to\infty\). They have rank difference
tending to one, slope law on the interval satisfying
\(\int|\lambda+b|\,d\sigma_{A_1/B_1}\to0\), and
\(N(B_1,b+w)\to0\) for each fixed \(w\ge0\). Here
\(N(Y,u)=H(Y,u)-u|Y|-\deg Y\).  The last property holds
for \(A_1\) too, by subadditivity and the moment bound.
Take the sections and induced slots at \(W=w+b\), passing
on each to the quotient for the two endpoints. The endpoints
admit neutral approximants in rank distance. Undoing the
compensation with one sequence of primes tending to infinity
therefore identifies the new slot at the generic point and on
each fixed reduction with the old one times the common neutral
rank one factor \cite[(11.16)]{II}. Its degree before passage
to the limit is
\[
 |A_1/B_1|\deg S^\circ(w)
 +\{\deg(A_1/B_1)+b|A_1/B_1|\}M(S^\circ).
\]
The section rank tends to \(\rho w\). For distinct primes
\(p,q\) and \(s+t=w\), the two incoming images in width
\(W\) intersect in the image of \(p^sq^t\) from \(b\),
by the original two prime rule and subtraction of ranks.
The section preimage rule gives the intersection on \(A_1\).
Its two images span up to codimension \(o(1)\), by the
section rank formula at \(W,W-s,W-t,b\). Taking the quotient
and comparing ranks gives the two prime isomorphism.

For a whole period at \(p\), let \(w=a\log p\).  On any
finite subdivision joint evaluation at \(W\) is surjective
on the reduction at \(p\), with kernel of length \(\rho b\)
per unit duration.  For \(0<\epsilon<b\) the image of
\(p^{w+\epsilon}\) lies in the kernel on short enough
intervals.  Thus the kernel outside the image of \(p^w\)
has normalized length at most \(\rho\epsilon\). Intersecting
after tensoring with \(C\), the part of the kernel in the
latter image is bounded by the sections of \(A_1\) at \(b\).
Consequently the normalized cokernel has length at most
\[
 \rho\{w|A_1|-H(A_1,W)+H(A_1,b)+\epsilon|C|\}
 \le \rho\{N(A_1,b)+\epsilon|C|\}.
\]
Subdivide, add the lengths, and let \(\epsilon\downarrow0\)
at the fixed index, since \(|C|\) may grow.  After taking the
quotient the bound tends to zero. Equality of lengths gives
the period isomorphism.

For a full box of mass \(m>0\) start at \(w\ge m\).
The negative slope mass is at most
\(\rho\{N(A_1,W-m)-N(A_1,W)\}\), the upper bound for the
codimension of the image from the neutral tape. At each
increment \(m\) the slope quantiles increase by at most a
fixed \(D_m\) by sharpness of the width change. A negative
quantile of size \(t\) therefore stays negative for at least
\(t/D_m\) steps, counting the initial step. Summing the mass
bounds and telescoping gives a negative first moment at most
\(D_m\rho N(A_1,W-m)\to0\). For each \(0\le w<m\), comparison
with width \(m\) in a single bounded shift gives uniform
integrability of the negative tails
\cite[source lines 54413--54432]{II}.
Any discarded positive degree \(e_0\)
is independent of the width, since the width maps have bounded
slope displacements for fixed increments. The truncated system
has the period and sharpness rules just proved. Temporarily
forget the phase. By \cite[Proposition~10.14 and
Theorem~10.19(iii)]{I} its full box kernel costs coincide with
the original ones. Hence for \(w>m\)
\[
 0\le e_0\le\deg S^\circ(w)+\deg K_w(\text{box}).
\]
The right side tends to zero by fullness in the original system.
Restoring the masks gives the original localization bound, since
the degree of a test quotient can only decrease by relaxation.
The endpoint comparison respects generic quotients by Borel
profiles, by rank approximation. For a profile \(P\) of mass
\(m=\mu(P)\) and \(w\ge m\), the codimension of evaluation
is again bounded by \(\rho\{N(A_1,W-m)-N(A_1,W)\}\to0\)
by \cite[(10.12)]{I}. For \(w<m\) restrict further to a
subprofile of mass \(w\), for instance \((w/m)P\). Full rank
there gives injectivity on \(P\). Thus the rank is
\(\rho\min(w,m)\) in both cases \cite[source lines 54463--54465]{II}.
The section comparison with phases now applies. The kernel
costs determine the test quotient degrees by \eqref{sec:slot},
so the latter are preserved, with recovery on nested quotients.
This is the order of the two applications of the kernel theorem
in \cite[\S\,11.7]{II}.

On a stable \(L\), project the upper endpoint intersection in
\eqref{mk:intersect} modulo the lower endpoint. Supermodularity
of degree gives the lower bound
\[
 |A_1/B_1|\deg L+
  \{\deg(A_1/B_1)+b|A_1/B_1|\}M(L)\longrightarrow\deg L.
\]
For a quotient \(\pi:S^\circ\to Q\) and \(V'\subset Q^\vee\)
stable, use \(L=\pi^{-1}((V')^\perp)\). Its rationality follows
from saturation and rationality of the profile kernel. It
is stable by the mask and radix diagrams. The generic
identifications preserve this annihilator, and
\(f(V')=\deg S^\circ-\deg L\), where \(f=-\deg\).
For \(V'\) on the dual of \(\ker(Q_1\to Q_0)\) one takes the
annihilator in this kernel and pulls it back from \(Q_1\).
Then \(f(V')=\deg S^\circ-\deg L-\deg Q_0\).
This proves the cost assertion, including sums.

Finally, take a common shift for the line intervals and their
graphs, compensating a line of width \(t\) by \(b=c-t\) at
restriction width \(w+t\). The new degree is
\(\deg S^\circ(w)+tM(S^\circ)\).
The graph comparisons of \cite[\S\S\,11.8--11.9]{II} use the
same escaping sequence of primes. Finite sums, compositions
and kernels of the recovered arrows give the two tests at
\(-2(X\pm y)^2\). Translation of sections and continuity of
\(p_y\) on compact sets identify their mixed terms by
\cite[source lines 54575--54624]{II}, giving
\eqref{mk:averages}. All the required intervals and relations
were obtained together in Proposition~\ref{mk:families}.

We detail the exactness used in this identification. A morphism
commuting with the masks preserves the profile kernels, their
sections and the induced cuts at both endpoints. It acts on the
quotients by an integral map. The same comparison and radix
undoing the shift intertwine this map at the two endpoints
\cite[source line 54496]{II}. For a graph on a line, the
induced degree of a relation of rank \(u\) and degree \(v\)
after the common twist is
\(u\deg S^\circ(w)+v M(S^\circ)\). Recovery at identity makes
this tend to the source degree. Relaxation and projection to
the source give the two opposite bounds for the limiting graph.

For a basic pencil in \(\lambda\), include the interval for the
saturated first image and the interval for its quotient in the
same finite diagram. Recover their degrees individually by the
strict graph calculation of \cite[source lines 54510--54518,
54548--54558]{II}. Namely, for a strict limiting graph the
intersection with its source and the projection to its target
have degrees whose sum is the degree of the graph. Before passage
to the limit the two degrees sum to at least the degree of the
relation, and relaxation bounds each upper limit. Thus both
degrees are recovered. The maps from the first line onto its
saturated image and from the corresponding quotient to the last
line are integral and generically invertible, each between bundles
of equal degree. Both are isomorphisms. Restriction to the smaller
of two nested profiles is onto on each line by the endpoint
construction. Taking kernels of these surjections gives the
pencil on the grade. Under the neutral identification, tensoring
the original marker arrow with the identity gives the generic
natural extension \cite[source lines 54560--54564]{II}.
\end{proof}

\subsection{Exactness on a profile and on its grades}\label{mk:pencils}

In this subsection we use primal bundles. There are two different
widths for the marker calculation. We first set the twist in the
extra elliptic variable \(\lambda\) to zero. The width of the
ordinary marker on the grid is positive and varies. The additional
variable will be restored after passing to the profile quotient.

Suppose a complex of bundles \(A\xrightarrow u B\xrightarrow v C\)
is short exact on the generic fibre, with the zero terms understood.
Let \(D=\ker v/uA\), \(T=C/vB\). Both objects are torsion, and
\begin{equation}\label{mk:torsion-difference}
       \deg B-\deg A-\deg C=\deg D-\deg T.
\end{equation}
Consequently degree additivity alone allows two equal positive
losses. For example, at a place of weight \(n_v>0\), take the
successive inclusions \(\mathbf1[-t]\to\mathbf1\to\mathbf1[t]\)
with \(t>0\), as in \cite[source lines 31445--31453]{I}.
Map \(\mathbf1[-t]\) into the first summand of
\(\mathbf1\oplus\mathbf1\) and map the second summand to
\(\mathbf1[t]\), killing the first. Both losses have degree
\(n_vt\). To exclude this possibility we first identify an
integral kernel in the full slot.

\begin{lemma}\label{mk:saturated}
Let \(0\to A\xrightarrow u B\xrightarrow v C\to0\) be an
exact sequence of bundles. Take rational cuts \(L_0,L_1,L_2\)
in the three terms, preserved by the two arrows. Write
\(\widetilde L_i\) for their saturated representatives. Suppose
\[
 u_\eta^{-1}L_1=L_0,\quad |L_1|=|L_0|+|L_2|,\quad
 \deg\widetilde L_1=\deg\widetilde L_0+\deg\widetilde L_2 .
\]
Then the sequences on the saturated representatives and on the
termwise quotients are exact. For two nested triples satisfying
these conditions the sequence on their difference is exact as
well. The assertions persist on the interval at a fixed place
and on every common sector of that interval.
\end{lemma}

\begin{proof}
The composites into the respective quotient bundles vanish
generically, hence integrally. The preimage of \(\widetilde L_1\)
in \(A\) is saturated, as it is a kernel with torsion free
target. By uniqueness of saturation it is \(\widetilde L_0\).
Exactness of the ambient sequence therefore gives
\[
  \ker(v|_{\widetilde L_1})
     =\widetilde L_1\cap uA=u\widetilde L_0.
\]
Thus the first loss in \eqref{mk:torsion-difference} vanishes
for the subcomplex. The rank identity makes its last cokernel
torsion, and the degree identity makes its degree zero. Positivity
of degree on nonzero torsion gives surjectivity. Quotienting the
two exact complexes gives the assertion for the quotient bundles.
The same argument on two nested subcomplexes gives the difference.
The interval functor is exact on sequences of bundles by
\cite[source lines 31453 and 31463--31470]{I}. A common sector
is an exact direct summand. The conclusion persists in the
Serre quotient by objects of zero evaluated length.
\end{proof}

\begin{proposition}\label{mk:graded-pencil}
In the construction of Lemma~\ref{mk:replace} the regular profile
quotients and their successive grades carry the marker pencil
sequences as exact sequences of bundles. These sequences extend
to the families in the extra elliptic variable.
\end{proposition}

\begin{proof}
Fix a full box, restriction width \(w\) and all but one of the
positive rational marker widths. Let \(S(a)\) be the full primal
slot at remaining width \(a>0\). For a basic pencil \((s,t)\)
of step \(b>0\) there is an exact sequence
\begin{equation}\label{mk:ambient-pencil}
 0\longrightarrow S(a)\xrightarrow{(s,t)}
 S(a+b)^{\oplus2}\xrightarrow{(-t,s)}S(a+2b)\longrightarrow0 .
\end{equation}
Use the common bandwidth and the cofinite set of good primes
of the construction. The designated rational places are pairwise
coprime and have weight one. The scalar field \(\Qbar\) acts on
the unit. Thus the assumptions of \cite[Theorem~6.58]{I} hold
in the unrestricted limit \cite[Theorem~5.62]{I}.
The arrows are morphisms of the full restriction
families. They preserve the masks, and on a generic box they
are the original marker maps tensored with the common neutral
factor by Lemma~\ref{mk:replace}. In the abelian rank category
of restriction families, evaluation on this box is exact and
detects zero objects. Its generic rank is the multiplier times
the positive box mass. Thus generic exactness detects exactness
in that category, and evaluation gives \eqref{mk:ambient-pencil}
integrally \cite[source lines 35340--35348]{I},
\cite[source lines 57926--57947]{II}. This use of the restriction
category precedes taking any quotient by a profile.

For a regular test profile \(P\) let \(L_a(P)\) be its generic
slot kernel and \(Q_a(P)=S(a)/\widetilde L_a(P)\). For simple
profiles the kernel is the intersection of the kernels of the
subbox restrictions followed by the indicated phase projections.
The pencil column on each subbox is injective generically and
commutes with its projection. Taking the preimages of these
kernels therefore gives
\begin{equation}\label{mk:profile-pullback}
       (s,t)_\eta^{-1}\!\big(L_{a+b}(P)^{\oplus2}\big)=L_a(P).
\end{equation}
The row also preserves the kernels. Common simple approximations
to the subgraph converge in rank distance at the three fixed
widths. A direct sum of two copies doubles that distance and
taking preimages contracts it. Both assertions pass to the
limit. Only the final regular cuts need saturated representatives.

At \(\lambda=0\) the ranks and degrees of the full slots and of
their profile quotients are proportional to the same multiplier
\(\rho(a)=c a\). For ranks this is the common measure. For
degrees use \eqref{sec:slot}, independence of the normalized
kernel cost in Proposition~\ref{sec:transport} and preservation of
the profile slot degree in Lemma~\ref{mk:replace}. Subtraction
gives the two proportionalities for the saturated kernels.
Since \(2(a+b)=a+(a+2b)\), Lemma~\ref{mk:saturated} applies to
\eqref{mk:ambient-pencil} with middle cut
\(L_{a+b}(P)^{\oplus2}\). This proves integral exactness for
\(Q_a(P)\) and, when \(P\le P'\), for
\[
   \ker\big(Q_a(P')\to Q_a(P)\big)
            =\widetilde L_a(P)/\widetilde L_a(P').
\]
For \(P=h\mathbf1_{I\times U}\) rationality follows from the
cost on its finitely many colours at the end of
Section~\ref{sec:phases}. Taking the minimum with this profile
also restricts any regular test to that part. The integral
argument uses saturation, so it does not need phase projectors
to split the integral lattices at ramified places.

To restore \(\lambda\), use the families on lines in
Lemma~\ref{mk:replace} and the kernels of the surjections for
nested profiles. Each marker arrow extends generically by
tensoring with the identity of the neutral family. We recall
the recognition argument of \cite[source lines 56129--56213]{II}.
A generic transformation is determined by the map at twist
zero. Present a bundle by a sum of sufficiently negative lines,
each embedded in a sum of trivial lines by dual generation.
The restriction is integral by saturation. The composite on the
kernel of the presentation vanishes integrally because it does
so generically with target a bundle. Thus the map descends.
If the map at zero is invertible, the generic kernel rank is
convex and bounded along each unrestricted grid line, hence
constant. The cokernel rank is then constant as well. Both
are zero, and the same integrality argument applies to the
inverse.

At zero twist the generic left exact extension on the marker
grid has value zero at marker width zero. A pencil embeds that
value into two copies at arbitrarily small positive width.
For the value \(F\) of a quotient or grade, the row
\[
 (s^{n-1},s^{n-2}t,\ldots,t^{n-1})\colon
           F(b)^{\oplus n}\longrightarrow F(nb)
\]
is therefore generically injective, since its adjacent relations
come from \(n-1\) copies at width zero. This single map has equal
ranks and degrees at both ends. Its torsion cokernel has degree
zero, so it is a bundle isomorphism. It remains one at every
unrestricted twist by the preceding argument. In these coordinates
the basic sequence is the split sequence on homogeneous binary
forms tensored with \(F(b)\). A common division level and
\cite[Theorem~8.7]{I} give the result for each finite list of
pencils.
\end{proof}

\subsection{Translation on the distinguished bands}\label{mk:translate}

Let \(I\) be an admissible log frequency band of length \(\ell\),
with frequency \(\nu=e^x\) between \(v\) and \(v_+\), and take
\(0<u<a\) as the age interval. Write \(S_t\) for the dual of
the quotient on \(I\times U\) at restriction width \(t\).
Normalize by the full multiplier, including any fixed marker
widths and registers. A register is a fixed auxiliary factor
carrying the flags or permutations under consideration.
We obtain
\begin{equation}\label{mk:bandmass}
 S_t\longrightarrow\mathscr T_t,\qquad
 |S_t|=m=\frac{a\ell}{d},\qquad |\mathscr T_t|=t,
\end{equation}
where \(\mathscr T_t\) is the dual neutral bundle.  In particular
\(a\) is the physical thickness. For a horizontal coordinate \(z\)
on the same axis, with divided variable \(Z\), width \(b\) and
centre \(c\), write \(L_b(c)\) for the dual bundle of class
\(b(Z-c\xi)^2\), where \(\xi\) is its first mark. It is neutral
by the slope formula and minimization in \(Z\). Here and below a
vector in a line class stands for the corresponding mark.

\begin{proposition}\label{mk:bands}
All axes admit the following constructions in one extension,
with the same neutral bundles and good primes.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Evaluations from disjoint bands have joint rank equal
to the lesser of \(t\) and the sum of their masses. The radix
rules hold with the original thickness \(a\). For cuts stable
under two fixed distinct good primes and subdivision, the cost
at width \(t\) is
\begin{equation}\label{mk:affine}
 f_t(C)=f_0(C)+t\,r(C),\qquad
 r(C)=\int_I e^x\,d|C|_x.
\end{equation}
\item Fix any number of copies on one axis, positive rational
vertical widths \(a_i\), rational centres and \(\epsilon>0\).
There are translated vertical packets in the original bundles,
independent of the horizontal data to be appended. They have
the ranks, specialization on all good intervals and diagrams
of \cite[Theorem~13.1(2)--(3)]{II}, with crossings on the
sectors carrying \(U\) back to \(U\). A single packet of depth
less than its width has finite cost, tending to zero at \(t=m\)
as \(v\downarrow0\) with the other data fixed.
\item Match the vertical labels \(g\) to \(g+\tau_i\) on
horizontal coordinates of widths \(b_i\), for dyadic torsion
offsets \(\tau_i\). A cone is the join of the rectangles of
depths \(h_i,k_i\) on subbands and age prefixes on which
\[
  L u+\sum_i(\nu h_i+k_i)\le e,\qquad
  L\ge v_+,\quad
  0<e<\tfrac14\min_i(1/(va_i)+1/b_i)^{-1}.
\]
For equal centres within pairs the change of cost per ambient
rank is at most \(\epsilon v_+\) at almost every \(e\). This
holds for the join with fixed spectator cuts of finite cost
as in \cite[Theorem~13.1(5)]{II}, whenever the untranslated cost
is finite. The width comparison there holds at \(t=m\) with
neutral spectator. At zero centres the averaged estimate
\cite[(9.14)]{I} holds with a constant depending also on \(E,F\)
and independent of the number of repeated axes.
\item For a cut of constant fraction \(\sigma\) on these boxes,
stable for \(p,p'\), compatible with subboxes and crossings
as specified below and of cost tending to zero at width zero
as \(v\downarrow0\), there is a least neutral cut of
\(\mathscr T_s\) receiving all the specialized \(p^s\)-kernels.
Its rank is \(s\sigma\). The prefix ranks and the conditions
on all subintervals satisfy \cite[(14.11)]{II}. The comparison
flags and lifting estimate \cite[(14.15)]{II} hold with mass
\(m\) as in \eqref{mk:bandmass}.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Width maps and crossings.}
The first rank assertion follows by applying the kernel rule to
the sum of the profiles \(a\one_{I\times U}\).
For \(p\ne p'\), identify widths on the slots by the radix at
\(p'\), which is a local isomorphism at \(p\).
For a finite rational filtration, on a long interval the
graded pieces of the kernel of \(p^s\) inject into the kernels
on the grades. Their lengths already sum to the total degree
loss by sharpness. The losses on the grades sum to the same
number and bound these kernel lengths individually. Consequently
there is equality on every grade.  The lower and upper depths
are \(v(s-a\log p)_+\) and \(v_+(s+a\log p)\), also on
grades. For a stable cut the increment in cost equals its long
kernel length at \(p\), independent of the starting width by
the \(p'\) identification. It is additive in \(s\). Let \(s\)
grow and subdivide the band to obtain \eqref{mk:affine}.
For an arbitrary rational interval transported by \(p'\), cost
is nondecreasing and the increment is at most
\(v_+(s+a\log p')\) times the rank. At \(t=m\) every subcut
has nonnegative cost by the generic injection into the neutral
bundle. This also holds after tensoring by a neutral factor.

A change of band by \(-\log q\) is a different operation.
At a place above a good \(q\) it takes a high dual packet
over \(U\) back to \(U\) when the Frobenius fixes \(o\).  This
is precisely a place of \(F\) of degree one. The labels on
the low band are obtained by applying that Frobenius to the
high labels, by \eqref{ph:transport} and the packet diagrams.
If the translated high band lies inside the low band and
\(a_1<a_0\) are the two thicknesses, the duration on each
such sector is
\begin{equation}\label{mk:duration}
               v_1(a_0-a_1)\frac{\log q}{q}
\end{equation}
by \eqref{ph:packets}. Here \(v_1\) is the high lower frequency.
Write \(g_q(F)\) for the number of these places in \(F\).
They have combined weight \(g_q(F)/d\).
The class function counting fixed points of the transitive
permutation representation on \(J\) has mean one. Thus
\eqref{fp:pnt} and partial summation give, for fixed lengths
\(\ell_0>\ell_1\) and thicknesses,
\begin{equation}\label{mk:remote}
 \sum_q (a_0-a_1)\frac{\log q}{q}\frac{g_q(F)}{d}
     =\frac{(a_0-a_1)(\ell_0-\ell_1)}d+o(1)
\end{equation}
as the bands separate, summing over the primes giving this
containment. Indeed their range has endpoint ratio
\(\exp(\ell_0-\ell_1)\). This works in either direction of
separation. On any saturated grade the kernel length supplied by
the vanishing of a map on those sectors is the duration times
the grade rank times the sector weight. Distinct sectors at one
prime are disjoint. We can sum their contributions and then
sum over primes.

\emph{Cost and the module on a quotient.}
For the original grid estimates first work at width \(a\ell\)
with the separate colours in \(U\). They all use \(E_o\) on the
horizontal axis. Take their union by submodularity and then
decrease the width to \(m\). For a union of grid cells or its
complement, use the cost estimate on the whole saturated
source in \cite[source lines 44441--44535]{I}. The integral
shortenings in individual coordinates preserve the colours
and restrict to saturated cuts. The source and target ranks
both include \(1/d\). Thus the enlargement factor in the
averaged cost estimate is still
\(\prod_i(1+b_i/(va_i))\). The cost of a binary digit is paid
once for a union and its complement. Adjoining the division
points of a fixed order \(k_0\) on the finitely many conjugates
once suffices for any number of repeated coordinates. The log
root discriminant cost is \(O_{E,F}(\log(2k_0))\) by the same
division field estimate as in \cite[\S\,9.2]{I}.  The finite
sum over the colours consequently changes only the constant
outside the product. These cuts are stable under every radix,
so Lemma~\ref{mk:replace} carries the upper bounds to the new
slots. The later cuts stable just at \(p,p'\) will be made
directly on these slots.

Proposition~\ref{mk:graded-pencil} gives the pencil module on
each regular quotient and grade. For a single jet packet there
is a further column test. On each colour \(C_g\) with \(go=o\)
the packet belongs to the ordinary curve \(E_{go}=E_o\). The
two dual entries map the pair of packets of width \(a+b\)
jointly onto the packet of width \(a\)
\cite[source lines 34665--34675 and 44414--44424]{I}.
This includes the widths at or below the depth, when the
target packet is full. Take the sum over the indicated colours
and then annihilators. This gives the preimage identity for
the vanishing cut of the packet. The generic extension in
\(\lambda\) is by the common neutral factor. Apply the cut
criterion of \cite[source lines 56215--56252 and
58024--58034]{II}. Intersections of the resulting kernels
give the cone conditions on the open range of widths in
\cite[source lines 58285--58314]{II}. The rank of a single
packet changes slope at its own depth. Only the column test
was used across that transition.

\emph{Calibration.}
For each \(j=1,\ldots,4\) choose the two mark test \(P_j\)
of \cite[Proposition~8.39]{I} for the ordered pair \(E,E\),
with label \(\bar e_j\) and both widths equal to one. Write
\(c_{\rm rk},c_{\rm deg}\) for the contractions in rank and
degree, respectively. For ordered pairs \(p,q\) and \(p',q'\)
these apply \(-\tfrac12\partial_{2pp'}\partial_{2qq'}\)
to the corresponding polynomial of the external product,
with \(2pp'=(p+p')^2-p^2-(p')^2\). For a family \(\mathscr P\)
with ordered marks \(p,q\), at auxiliary widths zero
\cite[(8.8)]{I} gives
\[
 c_{\rm rk}(\mathscr P[p,q],P_j)=\Re(\bar e_j H_{\rm rk}(p,q)).
\]
The two bracket signs in \cite[(13.8)]{II}
cancel. Increasing either auxiliary width to one preserves this
value, since the derivative in the square of an auxiliary mark
and that in a bracket containing the same mark vanish jointly
by polarization of affinity along squares. The same calculation
holds for degree by neutrality of the tests and the product
formula. Denote by \(\mathscr H\) the external product of the
reference quartets on the chosen axis, by \(\mu_{ik}\) the
\(k\)-th mark in copy \(i\), and put \(\mu_i=\mu_{i1}\).
Reversing the order in the second test in \cite[(8.4)]{I}
and using \(H_{\rm deg}(\mu_{ik},\mu_i)=e_k\) give
\begin{equation}\label{mk:orthogonal}
 c_{\rm rk}(P_j,P_k)=\delta_{jk},\qquad
 c_{\rm deg}(P_j,\mathscr H[\mu_{ik},\mu_i])=\delta_{jk}.
\end{equation}
Indeed the other copies at zero are neutral of rank one.
This is \cite[(13.9), source lines 58081--58115]{II} with
reference rank one. The order of the pair fixes the sign of
the three imaginary coordinates.

Use \(d\theta=\rho_0\one_U(k)\,dx\,dk\,du\), where
\(\rho_0\) omits all variable widths. For each matched pair
the normal depth is uniform on
\([0,(1/(\nu a_i)+1/b_i)^{-1}]\) and different pairs are
conditionally independent by the grid rule. The simplex of
admitted depths lies below the upper faces. For \(j\) pairs
the contribution to the primal cone quotient rank on a
cell \(D\) is therefore
\begin{equation}\label{mk:normal}
 \left(\prod_{\rm free}\text{width}\right)
 \int_D\frac{(e-Lu)_+^j}{j!}
            \prod_{\rm paired}(a_i+b_i/\nu)\,d\theta.
\end{equation}
Dividing the \(i\)-th factor by \(\nu a_i+b_i\) gives \(1/\nu\).
For the one pair quotient with the other pairs free the
resulting measure is
\[
 d\kappa_i=
   \left(\prod_{l\ne i}a_l b_l\right)
                     (e-Lu)_+\,d\theta/\nu.
\]
By \eqref{ph:form} the contraction with the \(j\)-th reference
test is \(\int s_j\,d\kappa_i\), where
\(s_j=\Re(e^{x/2}h(k)\bar e_j)\). For a torsion offset the
translation of the horizontal coordinate identifies the jets
and commutes with every fixed finite diagram of divided section
actions, since the division levels eventually kill the offset.
Thus it preserves the contraction. The unrestricted square and
the mixed term on the very same cell in \eqref{mk:averages}
are the conditional averages of \(\nu\) and \(s_j\).
The factor \(1/d\) in the mass has already entered the measure.

For nested regular profiles, approximate both in measure by
simple profiles and take their minimum and maximum. The rank
of an induced kernel between two quotients is
\(|B_1\cap f^{-1}A_2|-|A_1|\) for a map
\(f:B_1/A_1\to B_2/A_2\) represented on the ambient objects.
This is continuous in the cuts. For contractions away from the
grid, interpolate the rank polynomial on a small box of rational
square directions. Each vertex is computed as a kernel between
finite sums of grid lines by two successive ample embeddings,
as in \cite[source lines 58396--58437]{II}. This proves the
measure identities on all the required grades.

For clarity, the flatness condition of
\cite[source lines 56606--56629]{II} consists of the pencil
column test, generic exactness through the last row and finite
degree. For the paired quotient the column test holds on the
rectangles and the rank \eqref{mk:normal} is affine in each
marker width separately. This gives exactness of the row by
subtraction of ranks. A grid value of finite cost exists at
almost every threshold by the averaged estimate. Moving by
small rational square steps inside the strict width bounds
propagates finite degree by the kernel and image rules. The
extension and intersection argument of \cite[\S\,13.10]{II}
therefore applies.

\emph{A bound independent of the centres.}
Write \(\mathscr B_t\) for the primal ambient bundle at
\[
 Q_t=\sum_i\{a_i(y_i-t_i\lambda)^2+
                  b_i(z_i-t_i\mu_i)^2\},
\]
where \(\lambda\) is the vertical mark. At zero centres the rank
and degree are proportional to the width product by the pencil
isomorphism. By \cite[Theorem~13.2]{II}, applied to both groups
of variables, \(|\mathscr B_t|=|\mathscr B_0|\) and
\(\deg\mathscr B_t=\deg\mathscr B_0\), since the residual
unrestricted twist is zero. Write \(C(B)=\sup_{X\subset B}\deg X\)
for the integral of the positive part of the slopes, taking
the supremum over rational cuts. On the whole box the slope
coefficient of \(\lambda^2\) is
\(E_v=\ell^{-1}\int_I e^x\,dx\le v_+\) by
\eqref{mk:averages}, and that of each \(\mu_i^2\) is one.
For fixed rational centres \(t\), take the comparison \(S_n\)
of that theorem in both groups of variables, from zero to
\(t\). If \(X\subset\mathscr B_t\) is rational, intersect it
with the integral domain of the inverse and saturate its
image in \(\mathscr B_0\). The loss of degree is at most
the pole degree of the inverse. Thus \cite[(13.5)]{II} gives
\[
 \deg X\le C(\mathscr B_0)+
       \frac{|\mathscr B_0|}{4n}
            \sum_i(a_i E_v+b_i)t_i^2 .
\]
Let \(n\to\infty\) for this \(t\) and then take the supremum
over \(X\). The resulting bound \(C(\mathscr B_t)\le C(\mathscr B_0)\)
is uniform over the centres, as required in
\cite[source lines 56601--56604, 58232--58239]{II}.

Together with \eqref{mk:orthogonal} and the measure calculations
for \cite[(13.10)--(13.11)]{II} this proves the hypotheses of
the conservation of degree in \cite[Theorem~13.3]{II}.
For the actual return in the vertical variables choose one
fixed integer \(N\ge2\) with \(\sum_i a_i t_i^2\le4N\epsilon\)
and apply \(S_N^{-1}\). Use it for all boxes and all appended
horizontal factors. This gives the assertions on diagrams by
\cite[Theorem~13.2 and source lines 58168--58189]{II}.
For any join the degree comparison uses its annihilator and
just one return, so the normalized error is at most
\(\epsilon v_+\) for the whole join. For a single packet
the cost bound at \(m\) is
\[
 2^j\left(B_{\rm raw}(2a_1,\ldots,2a_j)
                  +2v_+\sum_i a_i t_i^2\right)+\epsilon v_+ ,
\]
where \(j\) is now the number of vertical copies and \(B_{\rm raw}\)
the untranslated bound at the given depth. This tends to zero
for fixed data as \(v\downarrow0\). For the width comparison,
the monomial isomorphism gives proportionality of the ambient
positive slope integral to the product of widths. The argument
of \cite[source lines 58445--58495]{II} gives the comparison
of deficits and hence of costs at \(t=m\), where the negative
part for the primal ambient bundle is zero.

\emph{The receiving cut on the neutral bundle.}
Fix \(p,p'\). Use the isomorphism
\[
 ((p')^b,p^a):\mathscr T_{a+b}\simeq
                         \mathscr T_a\oplus\mathscr T_b
\]
to delete suffixes and prefixes. The \(p\)-interval has weight
one, including all the places above \(p\). The crossings in
\eqref{mk:duration} will only be used at other primes.

We spell out the compatibility in (iv). A system \(C\) of cuts
with fixed rank fraction \(\sigma\) is respected by the subbox
inclusions. For exact compatibility each crossing on an
allowed sector must carry the specialized high cut into the
low cut. For weak compatibility, fix a high box, a width and
strictly larger low band length and thickness. The sum of
lengths of the high images modulo the low cut on the allowed
sectors of \eqref{mk:duration} must tend to zero as the low
frequency goes to zero. A finite generic sum of exactly
compatible systems, with fixed neutral factors, satisfies the
weak condition.  The discrepancy is bounded by the specialized
colength of the summation map into the saturated sum on the
fixed high box. These lengths are summable over primes,
uniformly over the durations, by \cite[Lemma~5.24]{I}.
The set of primes in question goes to infinity.

At width \(s\) take the intersection \(W(s,C)\) of the neutral
cuts receiving the images of all \(\ker(p^s|_{\bar C})\).
It is neutral and receives all the kernels by exactness on
neutral objects and continuity in rank. It increases with \(C\)
and with \(s\) under padding by zero on the right. Deleting a
prefix of width \(u\) from \(W(s+u,C)\) takes it into \(W(s,C)\),
since the remaining kernel condition is that for \(p^s\).
To bound the rank above, fix finitely many tests. Subdivide
their high bands finely, then take a large multiple \(w\) of
\(s\).  Take a low box of fixed length \(\ell_0\), thickness
\(d(1+\epsilon)w/\ell_0\), and let its frequency tend to zero.
The saturated image \(I_0\) of its cut in \(\mathscr T_w\)
has cost tending to zero. Indeed \eqref{mk:affine} and the
hypothesis at width zero give this bound for the source.
For the kernel use the lower bound on all subcut costs
\(-O_{\ell_0,F,p'}(v a^2)\) from the increment estimate
and nonnegativity at \(m\).

For the rank \(k_0\) of the image of a fixed high cut modulo
\(I_0\), the loss inequality and \eqref{mk:remote} give
\[
 (1+\epsilon/2)w v_+ k_0-o(1)
                 \le w v_+ k_0+O(1).
\]
In fact the high band is short enough that \(v_+/v\) is close
to one and \(w\) is large enough to neglect its thickness in
the difference in \eqref{mk:remote}. The allowed duration then
gives the left side, less the leakage in the weak condition.
The right side uses the cost of a quotient of the fixed cut,
at most \(wv_+\) times its rank plus a constant independent of
\(w\) and of the quotient. This follows by subtracting the
subcut lower bound at zero and using the increment bound.
Every subcut modulo \(I_0\) costs at least \(-f(I_0)\).
Thus \(k_0\) can be made arbitrarily small in all tests.

Intersect \(I_0\) with support on the prefix of width \(s\).
The further specialization error is at most \(f(I_0)\).
Its rank is at most \(s(1+\epsilon)\sigma\), since each block
of width \(s\) can realize this same rank with zero suffix
by stability and the total image rank is at most
\(w(1+\epsilon)\sigma\). Let the tests increase and the
tolerances decrease. Cuts approaching the infimal admissible
ranks form a Cauchy net. Indeed the intersections of two late
cuts meet each earlier test up to small error, by the same
specialization bound, and have small cost by submodularity.
Their ranks therefore approach the same limit. Completeness
and lower semicontinuity give a neutral solution of rank at
most \(s\sigma\) on letting \(\epsilon\downarrow0\).

For the reverse inequality use a nonnegative step flag \(F_0\)
of mean \(f_1\) on the boxes. Suppose neutral cuts \(H_t\)
receive the kernels at all thresholds on the corresponding
levels, are compatible with restriction to subintervals and
project onto shorter prefixes, and are obtained by padding
after some width \(N_0'\). Write \(l_0(t)=|H_t|\) and
\(r_*(t)=l'_{0,-}(t)\), with \(r_*(0)=1\). The increment
\(l_0(t)-l_0(t-u)\) counts extensions with zero prefix, so is
between \(0\) and \(u\) and decreases with \(t\).
For \(w\ge t\) let \(G(t,w)\) impose membership in \(H_t\)
on all subintervals of width \(t\). Then
\[
        |G(t,w)|=l_0(t)+(w-t)r_*(t).
\]
For a finite mesh of starting positions each gap \(u<t\)
adds exactly \(l_0(t)-l_0(t-u)\), since the overlap extends by
prefix surjectivity. Pass to the rank limit, refining past
any fixed finite mesh. The same proof applies with a superscript
\(+\) after adjoining the image of a fixed slot of mass \(m\)
to each \(H_t\).

For \(C_0>N_0'+m+2\) and \(w>C_0+m\), we claim
\begin{equation}\label{mk:lower}
 \int_0^{C_0}|G(t,w)\cap G^+(t+m,w)|\,dt\ \ge\ f_1 w.
\end{equation}
Use a finite increasing list of subinterval tests of the two
kinds, ending with the prefix at \(C_0\). On disjoint high
boxes of total mass \(w\), let the lengths and thicknesses
tend to zero and then the frequencies tend to infinity.
For each box, of lower frequency \(v'\) and mass \(m'\), arrange
\(v'm'\to\infty\) and cost at width \(w\) at most
\(v'm'(w+o(1))\), uniformly. Here we first fix the small band
length, then decrease the thickness using the degree bound
for empty boxes and \eqref{mk:affine}. Filter this box by the
successive tests, writing \(d_j\) for the rank lost at time
\(t_j\). The final kernel is zero by injection on an interval
of width \(m'\) past the support. The lost grades inject
generically into the corresponding test quotients, in which
the costs of subcuts are bounded below independently of
\(v'\). Their total local kernel length is thus at most
\(v'm'(w+o(1))\).

A test of width \(t_j\) receives the two deleted ends at
\(p,p'\) with total duration at least \(v'(w-t_j-o(1))\).
For a test of width \(t_j+m\) the two ends give \(m\) less
in units of \(v'\).  By \eqref{mk:remote} the crossings into
the fixed slot supply \(v'(m-o(1))\) on this grade, since
their images vanish modulo the added slot.  At \(p\) the
flag contributes in addition at least \(v'm'(f_1-o(1))\). To see this,
for each score \(s'\) use the initial segment of duration
\(u_{s'}=v'(s'-a'\log p)_+\) of that level, where \(a'\)
is the high thickness.  If the deleted prefix has width \(b\),
prepend duration \(u_b\).  Since \(u_b+u_{s'}\le u_{b+s'}\)
the preimage maps into the received kernel. The preimage
calculation commutes with grading by exact restriction of
the specialized filtration. Summing therefore gives
\[
 v'm'(f_1-o(1))+v'\sum_j(w-t_j-o(1))d_j
                      \le v'm'(w+o(1)).
\]
Since \(\sum_jd_j=m'\), the integral of the surviving rank
is at least \(m'(f_1-o(1))\). Joint maximal rank permits
summation over the high boxes. Approximate the integrand from
above by finite tests to get \eqref{mk:lower}.

Division by \(w\) and passage to the limit shows that the
eventual value of \(l_0\) is at least \(f_1\). Applying this
to the projections and paddings of \(W(s,C)\) with score \(s\)
on \(C\) gives equality with \(s\sigma\).  For a step flag
take the sum of the \(W(s,[F_0\ge s])\) over the positive
scores, padding or projecting to each width. Adding in
increasing order gives increments bounded by the score gap
times the fraction at the new level, by the two monotonicities.
Thus the eventual rank is \(f_1\) in this case too.

In the equality case the functions \(r_*(t)\) and
\(r_*^+(t+m)\) have the same integral \(f_1\), since
\(l_0^+(m)=m\) and the eventual enlarged rank is \(f_1+m\).
By \eqref{mk:lower} their minimum has the same integral.
Left continuity gives equality, and
\begin{equation}\label{mk:substring}
 \begin{aligned}
 l_0^+(t+m)&=l_0(t)+m,\\
 G^+(t+m,w)&=G(t,w)+\operatorname{im}(S_w\to\mathscr T_w),
                  && w\ge t+m.
 \end{aligned}
\end{equation}
For the second line, the integral of the distance between
the two \(G\)'s is \(o(w)\). Nesting and left continuity of
the limiting rank fractions give the same bound at each fixed
\(t\). A failure of inclusion at width \(t+m\) would give a
positive rank modulo \(H_{t+m}^+\) even after clearing the
prefix of width \(t\) by \(H_{t+m}\). Such words can be
preceded by zeros and extended to the right. Testing successive
disjoint blocks would then give distance growing linearly
in \(w\). This proves inclusion at \(t+m\), hence on every
subinterval. The rank difference is \(m(1-r_*(t))\),
independent of \(w\). Prefix projections give isomorphisms on
the quotients, which are generated by the slot at \(w=t+m\).
This proves \eqref{mk:substring}.

\emph{Lifting on the entire interval.}
At a threshold \(t\) take the last blocks of width \(\Delta>0\)
extending zero in \(G(t,t+\Delta)\). These are the levels of
a neutral flag \(\lambda\). Take the inverse image of \(G(t,w)\)
in the slot for \(w\ge t+m\). By \eqref{mk:substring} this
gives the levels of a stable flag \(\Lambda\) independent of
\(w\). Both level fractions are \(r_*(t)\). Common score
translations prepend a free prefix to the receiving cut, so
these constructions apply after shifting the scores of \(F_0\)
to be nonnegative. They are monotone, preserve the mean and
commute with isomorphisms, tensor extension and addition of
a split neutral flag on an external factor.

For a local cut \(Y\) on the reduction of a neutral register
\(B_0\) write
\begin{equation}\label{mk:liftcost}
 \mathcal C_T(Y)=
 \inf_{C\subset B_0}
 \frac{2f(C)+\sum_{\mathfrak p\mid p}
  \operatorname{dist}_{\mathfrak p}(Y_{\mathfrak p},\bar C_{\mathfrak p})}
 {T|B_0|}.
\end{equation}
The infimum is over rational cuts, the distance is length
of the sum less length of the intersection, and each length
includes the local weight. For a flag integrate over its levels.
For two flags write \(d_i\), \(i=1,2\), for the \(L^i\) distance
of their scores in the joint law defined by intersections
of upper levels.

Let \(X\) be a rational cut of fraction \(\theta\) on an
independent register. On another register let a splitting
remain direct on the whole \(p\)-interval, and let \(g\)
act on its components by integral register automorphisms
preserving the input flags on the first register. For a
stable cut \(V'\) of the extended slot put
\(J'=g(F_0+B X-B)\), with \(B\ge T/v+a\log p\). Then
\begin{equation}\label{mk:lift}
 \begin{aligned}
 \mathcal C_T(g(\lambda/m+X))
 &\le\frac{2\{b(V')+\Delta r(V')\}}{Tm}
              +\theta-\frac{|V'|}{m}+\frac\Delta m,\\
 b(V')&=f_m(V')+
      \langle\Lambda,V'\rangle_r-\langle J',V'\rangle_r.
 \end{aligned}
\end{equation}
Here a rate pairing sums the scores times the rates of the
induced grades. We give the estimates in the proof of
\cite[Proposition~14.7]{II} to specify the normalization.
Shift so that \(F_0,J'\) are nonnegative. At \(t=i\Delta\),
\(i\ge1\), let \(L_i\) be the possible last blocks of width
\(\Delta\) in \(H_t\) after a zero prefix, and \(Y_i\) the
corresponding cut after adding the image of \(V'\).
The quotient isomorphisms in \eqref{mk:substring} give
\[
 L_i\subset[\lambda\ge t-\Delta],\qquad
 L_i\subset Y_i\subset[\lambda\ge t-\Delta-m].
\]
Filter \(V'\) by the tests modulo \(H_{i\Delta}\), writing
\(V_i\) for the survivors through test \(i\), \(V_0=V'\)
in this calculation. Each eliminated grade maps integrally
and generically isomorphically to \(Y_i/L_i\) by clearing
its prefix. Testing at width \(i\Delta\) implies all the
substring conditions of width \(i\Delta-m\) when this is
nonnegative. Thus
\[
 V_i\subset W_i:=V'\cap[\Lambda\ge i\Delta-m],
\]
with the whole level understood for nonpositive thresholds.
The cut \(W_i\) is stable, since both factors of the intersection
are stable. The rational interval \(W_i/V_i\) has nondecreasing
cost as the width increases under the \(p'\) identification.
Subtract its increment from that of \(W_i\), obtaining
\[
 (f_{(i+1)\Delta}-f_{i\Delta})(V_i)
 \le (f_{(i+1)\Delta}-f_{i\Delta})(W_i)
 =\Delta r(W_i)
\]
by \eqref{mk:affine} on \(W_i\). The function
\(t\mapsto r(V'\cap[\Lambda\ge t-m])\) decreases on \(t\ge0\).
Its integral is \(m r(V')+\langle\Lambda,V'\rangle_r\)
by summing the rates of the levels, and its left Riemann sum
exceeds the integral by at most \(\Delta r(V')\).
The filtration terminates once the tests extend past the
support by at least one slot mass, since the slot injects
on that last interval. Telescoping the costs of the eliminated
grades at their elimination widths therefore gives
\[
 f_0(V')+\sum_{i\ge0}
       (f_{(i+1)\Delta}-f_{i\Delta})(V_i)
 \le f_m(V')+\langle\Lambda,V'\rangle_r+\Delta r(V')
\]
using \eqref{mk:affine} on \(V'\) for the change from zero
to \(m\), as in \cite[(14.17)]{II}.

At \(p\) take on each \(V'\cap[J'\ge s]\) the preimage of
the \(p^s\)-kernel on a long interval after an initial piece
of duration \(T\). Their sum has length at least
\(T|V'|+\langle J',V'\rangle_r\) by sharpness on grades.
Reception puts the test images in the initial piece.
Undoing \(g\) and projecting modulo \(X\) kills them there
also, since \(p^B\) kills this piece and the surviving score
on the quotient requires \(F_0\ge s+B\).
Thus in \(Y_i/L_i\) the image lies in the specialization of
the level of \(g(\lambda+mX)\) at \(t-\Delta\), modulo \(L_i\).
If \(b_i\) is the length of \(Y_i\) outside this level,
the loss bound gives
\(\sum_i(f(Y_i)+b_i)\le b(V')+\Delta r(V')\).
Use \(Y_i\) on the score interval
\(((i-2)\Delta,(i-1)\Delta]\), and the whole register up to
\(-\Delta\). Its mean is \(-\Delta+f_1+|V'|\) by telescoping.
Its specialized \(d_1\) distance to \(g(\lambda+mX)\) is
bounded by \(2\sum_i b_i/T+m\theta-|V'|+\Delta\), from the
one sided leakage and the mean difference. Divide all scores
by \(m\) to obtain \eqref{mk:lift}. There is a single infimum
in \eqref{mk:liftcost} for all places of \(p\).
\end{proof}

\subsection{The first return}\label{mk:first}

For a local cut \(C\) of positive length and a packet \(J\), the
relative gap is \(|C/(C\cap J)|/|C|\). Write \(J_P(h)\) for
the dual jet packet at \(P\) of depth \(h\), as in
\cite[\S\,9.3]{I}. At an ordinary division level with inner
scale \(K_{\rm in}\) the corresponding divisor has multiplicity
\(K_{\rm in}h\). We always take the inner limit with the finite
data fixed.

\begin{proposition}\label{mk:return}
Fix a rational \(0<\delta<1\). There are a rational \(W>0\)
and a sequence of good rational primes \(p\to\infty\) and
rates \(R\to\infty\) such that, simultaneously for the \(A\)
axes, there are integers \(c_i\) and saturated positive rank
subbundles of \(L_W(c_i)\) with slope at least \(-o(RW)\)
and relative gap \(o(1)\) to \(J_O(\delta W)\) on the
\(p\)-interval of duration \(RW\). Moreover
\(\min_i c_i^2/R\to\infty\).
\end{proposition}

\begin{proof}
Take \(p\) completely split in the fixed normal field of
Section~\ref{fp:primes}, which is possible by \eqref{fp:pnt}.
Fix the other good prime \(p'\). Our choices of \(p\) precede
the choice of torsion points. All places over \(p\) in every
subsequent extension enter \eqref{mk:liftcost}.

For this proof use the parameters of \cite[(14.4)]{II},
writing \(n\) for the number of centres, \(A_*\) for the
horizontal width and \(D_*\) for the torsion order. We set
\begin{equation}\label{mk:outer}
 \begin{gathered}
 P=2^{100j}\asymp\log p,\quad n=P^{100},\quad
 T=P^{3/10},\quad L=\log P,\quad\alpha=TL,\\
 M=P^{C_0},\qquad A_*=P^{C_1},\qquad D_*=P^{C_2}.
 \end{gathered}
\end{equation}
Here \(j\) is a positive integer. Choose fixed positive integers
\(C_0,C_1,C_2\) in this order, with \(C_0\ge40000\),
\(M,n\le A_*^{0.01}\), \(D_*\ge A_*\) and
\(2C_2>C_1+201\). In particular \(Pn^2A_*/D_*^2=o(1)\).
The number \(D_*\) is fixed while taking the inner division
limit. Let \(\Lambda_* = E[D_*](\Qbar)\),
\([a]=\{0,\ldots,a-1\}\) for the digit sets in this proof.
A uniform word \(u\) represents an element of \(\Lambda_*\).
Write \(S(t)\) for pullback under \(u\mapsto u+t\) and
\(X[t]=S(t)X\). The shift may be specified by a reading of
fresh words, or on the components of a rational splitting
which stays direct on the whole \(p\)-interval.

\emph{Separation at the archimedean places.}
We need the following three conclusions of
\cite[Proposition~14.3]{II} on the given curve. There are
fixed \(s\in\N\) and rational \(f_0>2h_0>0\), and a rational
cut \(X\) of fraction \(\theta\) on the register of \(u\)
with auxiliary factors. For a balanced reading \(\psi\) of
fresh words, let \(f_\psi\) be its centred reading flag of
\cite[Proposition~4.23, source lines 26673--26715]{I}. A shift determined by \(\psi\) moves
\(f_\psi+(2/L)X\) by \(o(1/L)\) in \(d_1\), uniformly.
For a uniform fresh \(b\in[2^s]\), some \(t\in\Lambda_*\)
satisfies
\[
  |X[bt]/(X[bt]\cap X)|\ge0.001\,|\text{register}|.
\]
Nevertheless the join on a literal factor of width \(f_0\)
\begin{equation}\label{mk:smalljoin}
            L_X=\sum_{t\in\Lambda_*}J_t(2h_0)\otimes X[bt]
\end{equation}
has fraction at most \(\theta+0.0005\). On \(n\) literal
factors of widths in \([A_*/2,2A_*]\) and a fresh uniform
word \(x\in[M]^n\), the cut
\[
 \sum_{g\in\Lambda_*^n}J_g(a')\otimes X[x\cdot g],
 \qquad x\cdot g=\sum_jx_jg_j,\qquad
 J_g(a')=\sum_{\sum h_j\le a'}\bigotimes_jJ_{g_j}(h_j)
\]
has fraction at most \(\theta+P^{-1/10}\) for
\(0<a'\le P^{-1/5}\), also after a common translation of
the labels. All three cuts have minimum slope at least \(-3\).

Here are details of the estimates which make this construction
uniform in the auxiliary field. Take a totally imaginary
extension containing \(F\) and \(E[D_*]\). Choose a period
basis on the area one torus for each embedding of \(F\) and
extend it to the larger field. Thus the constants comparing
period coordinates with the flat metric range over a fixed
finite set. The normalized logarithmic Taylor bound at a
point \(R_0\), width \(w\), depth \(a'\), and archimedean
block centred at \(z\) is
\[
 C_{E,F}a'\log(2w/a')-\tfrac\pi2w\,\operatorname{dist}(z,R_0)^2
\]
by Lemma~\ref{mk:input}(ii). At the fixed bad places
use the first term alone. The weights of their extensions
sum to the original weights. For \(n'\) factors of widths
in \([A'/2,2A']\) and total depth \(a'<0.1\), concavity
bounds the total positive allowance by
\(C_{E,F}a'\log(4n'A'/a')\). A distance greater than
\(10/\sqrt{A'}\) in one factor saves at least \(25\pi\).
This dominates the range of the corrections below. The
nearby block joins therefore give the jet estimates of
\cite[(14.7)--(14.8)]{II}, with the same lower slope bound
once the allowance is at most one.

For flags \(G_v\) at the archimedean places write
\(\mathscr A(G_v)\) for the slope flag after the local
modifications. It is monotone, commutes with common score
translations and has the weighted mean. Integrating the
positive parts of score differences in the two directions
as in \cite[source lines 58691--58713]{II} gives
\[
 d_i(\mathscr A(G_v),\mathscr A(H_v))^i
       \le\sum_{v\mid\infty}n_v\,d_i(G_v,H_v)^i,\qquad i=1,2,
\]
with the usual normalized weights \(n_v\). For a fixed large
\(m_\circ=2^s\), divide each period coordinate into \(H\)
equal bins, \(H\) a power of two of size
\(m_\circ/(\log m_\circ)^{100}\). The complete reading of
a uniform \(E[m_\circ]\)-letter gives the same partition at
all places. Replacing it by the bins loses conditional
entropy at most \(2\log(m_\circ/H)\).
Divide by \(\beta_\circ=\sqrt{2\log m_\circ}\), clip to
\([-1,1]\) and round by an odd monotone rule. The entropy
bound for reading flags \cite[Proposition~4.23]{I} gives
\(o_{m_\circ}(1)\) in \(d_2\) relative to the clipped full
reading. Since adding an independent uniform letter gives
an independent uniform reading, the averaging argument of
\cite[source lines 59075--59110]{II} gives a shift by
\(bt\) with \(d_1\) displacement at least \(0.15\).
For the passage from order \(n_0\) to \(2n_0\) use two
extensions of index two and literal width
\(n_0^2/l_0^4\), \(l_0=\log_2 n_0\). The near part has
\(O_{E,F}(l_0^4)\) points. The probability of a change of
bins in a near comparison is
\(O_{E,F}(H l_0^2/n_0)=O_{E,F}(l_0^{-98})\).
The jet bound at depth \(l_0^{-4}\) and the comparison of
\cite[source lines 59110--59152]{II} give displacement error
\(O_{E,F}(l_0^{-3})\). The sum over the grid changes is
\(O_{E,F}(s^{-2})\).

It is necessary to control the effect of correcting these
flags simultaneously. Whenever a local flag with a fresh
reading added in units of \(\beta_\circ\) is displaced in
\(d_2\) by more than \(L^{-2}\) by a shift determined by
that reading, take a finite approximation \(Q_j\) preserving
the strict inequality. At every place take the midpoint with
the translate, grade by \(Q_j\) and subtract its score, as in
\cite[source lines 59154--59254]{II}. The squared norms do
not increase and at the failing place the decrease is at
least \(L^{-4}/4\). The unweighted sum of squared norms is
finite at each outer index, giving termination.

The number of steps can grow with the field. To bound their
combined effect fix a place, write its successive flags as
\(A_j'\), put \(R_j=\sum_{l>j}Q_l\), and for any product \(U'\)
of later inverse shifts put
\[
 D_j(U')=d_2(A_j'+R_j,\ U'(A_0'+R_j)).
\]
Grading and subtracting a score contracts distance. The second
term can be extended by \(Q_j\) on both sides of this comparison,
as it uses no letter of that step. The midpoint inequality gives
\[
 D_j(U')\le\max\{D_{j-1}(U'),D_{j-1}(S_j^{-1}U')\},
\]
where \(S_j\) is the \(j\)-th shift. Thus the final displacement
is bounded by the displacement for a single joint reading of
all the added letters. Conditional on those readings the
translation is fixed, and a translated bin meets at most two
bins in either coordinate. Both conditional entropies are at
most \(\log4\). With discretization errors summable by
\(2^{-j}/m_\circ\), this bounds the displacement at every
place by
\[
   2\sqrt{\log4}/\beta_\circ+2/m_\circ+O(e^{-D_*^2}).
\]
Weighted contraction gives the same bound after combination.
Choosing \(m_\circ\) large leaves displacement at least \(0.1\).

For the combined flag \(F'\) select a level \(s'\) which loses
at least \(0.001\) of the ambient rank under this shift and
satisfies \(\Pr(|F'-s'|\le t)\le10^4t\) for all \(t>0\).
Indeed the integral of the one sided loss is at least \(0.05\),
and the exceptional centres have measure at most \(0.001\)
by the disjoint interval covering argument. Trimming
\(f_\psi+\beta_\circ(F'-s')\) between \(f_\psi\) and
\(f_\psi+2/L\) gives the claimed bound for \(X=[F'\ge s']\),
since the \(d_1\) error at the cut is \(O_{m_\circ}(L^{-2})\).
For the joins one must estimate all nearby points together.
Bisect in the \(2n'\) period coordinates as in
\cite[source lines 59299--59365]{II}. Adjacent parent and
child readings at depth \(k\) disagree with probability
\(O_{E,F,m_\circ}(2^{-k}(A')^{-0.48})\). The expected positive
part of their score difference above \(2^{-k/8}(A')^{-0.08}\)
is at most \(\exp(-2^{k/4}(A')^{0.2})\), by the Gaussian
pair estimate, preserved under the corrections. There are
at most \(2^{2n'(k+1)}\) edges at this depth. As
\(n'\le(A')^{0.01}\), summing these bounds and the thresholds
gives \(O((A')^{-0.08})\) for the excess mean of the join.
The level estimate and the Taylor allowance above give the
two rank bounds, first taking \(A'=f_0\) large and \(h_0\)
small, and then \(A'=A_*\). This proves the asserted separation
with constants uniform in the places.

\emph{One comparison flag for a list of weights.}
Choose any \(n\) rational centres \(b_j\) on the same axis.
Let \(Z_*=\bigotimes_j L_{A_*}(b_j)\). It splits generically
and on the entire interval at \(p\) into products \(Z_\sigma\)
of packets of depths \(A_*/D_*^2\) for
\(\sigma\in\Lambda_*^n\).  Over a field containing the torsion,
on each place \(\mathfrak p\) the lengths are
\begin{equation}\label{mk:weights}
 |\bar Z_\sigma|_{\mathfrak p,T}
   = n_{\mathfrak p}T|Z_*|/D_*^{2n}.
\end{equation}
Indeed \(p\) is odd of good reduction, so the dyadic torsion
sections stay distinct on every geometric fibre. The jet
restriction is onto for total depth strictly below the width
by vanishing of \(H^1\) on the special fibre. An invertible
minor gives the local assertion, and taking the depth limit
gives the full grid. Proposition~\ref{mk:bands}(ii) preserves
these data under translation. In particular the construction
does not require splitting of \(p\) in the growing torsion fields.
Indeed, if \(B'/B\) is a further extension and \(\mathfrak p\mid p\)
in \(B\), then
\[
 \sum_{\mathfrak P\mid\mathfrak p}
 \frac{[B'_{\mathfrak P}:\Q_p]}{[B':\Q]}
 =\frac{[B_{\mathfrak p}:\Q_p]}{[B:\Q]}.
\]
Thus summing \eqref{mk:weights} over the finer sectors recovers
the original length. The uniform law of the horizontal labels
\(\sigma\) holds within each place. The uniform law of the
vertical labels \(r\) used below comes from generic ranks.

For \(r\in\Lambda_*^n\), balance the reading \(x\mapsto x\cdot r\)
on the uniform digit word \(x\). Its law \(p_r\) satisfies
\[
 \E_r\sum_y(p_r(y)-D_*^{-2})^2\le2^{-n},
\]
since a difference of two digit words has an odd entry except
with probability \(2^{-n}\). By Cauchy--Schwarz the mean total
variation distance from the uniform law is at most
\(D_*2^{-n/2}/2\). The distance is constant on each orbit of the
diagonal action of \(\Aut(\Lambda_*)\). On orbits where it exceeds
\(e^{-n/100}\) use a zero flag. Their total probability is at most
\(e^{-n/100}\) for large \(P\), by Markov's inequality.
For each remaining orbit fix a representative and move words from
the excess fibres to the deficient ones until each fibre has
\(M^n/D_*^2=P^{nC_0-2C_2}\) words. This is an integer for all
sufficiently large \(P\) by \eqref{mk:outer}. Transport the balanced reading along the orbit.
Two choices of transporting automorphism merely permute its output
labels, so they give the same partition. Write \(f_r\) for the resulting
centred reading flag clipped to \([-L^2,L^2]\) and rounded
to accuracy \(e^{-n}\) by an odd monotone rule. The crossings
on each allowed sector use one automorphism on all \(n\)
torsion labels, because every vertical coordinate has the
same type. The orbit cuts and their upper depth sets therefore
have exact crossing compatibility.

Fix an admissible \(0<b_*\le0.2\). For any finite nonempty
list of positive rational weights \((c_j')\), with independent
words \(x_j\), we claim that a common neutral flag \(\lambda\)
can be chosen so that for every entry \(i\)
\begin{equation}\label{mk:uniform}
 \mathcal C_T\left(S(x_i\cdot\sigma)
       \left(\frac{P\alpha}{b_*c_i'}\lambda+X\right)\right)
       \le a_P,\qquad a_P=o(1),
\end{equation}
uniformly in the list and centres.  The flag is the comparison
on \(\mathscr T_\Delta\) for the inputs
\(\alpha\sum_jc_j'f_r(x_j)\) with the depth scores below,
divided by \(\alpha\).  Only the test slot will vary with \(i\).
Put \(c=c_i'\), \(x=x_i\), \(\Delta=P^{-2}\min_jc_j'\).
Use the box
\begin{equation}\label{mk:active}
 1/c<\nu<e^{b_*}/c,\qquad a=dc/P,\qquad m=b_*c/P.
\end{equation}
The enlargement of the physical thickness by \(d\) makes the
mass equal to the one in \cite[(14.19)]{II}.

Take a common large rational vertical width \(W_0\) and
translation tolerance at most \(\tfrac12\min_jc_j'\).
For \(s_0=P^{-1/2}\), \(s_0\le e\le2s_0\), use the test
\[
 V'=\sum_{g\in\Lambda_*^n}\Gamma_g(e)\otimes X[x\cdot g].
\]
In \(\Gamma_g\) the labels \(r\) pair with \(r+g\), the age
coefficient is \(2/c\), and both centres of pair \(j\) are
\(b_j\). To bound the cost choose rational \(v_0\) between
\(10cnA_*\) and \(20cnA_*\), and write \(W_0=v_0+j_0 h'\)
with \(j_0\ge2\) integral and \(5nv_0\le h'\le10nv_0\).
This is possible for all entries once \(W_0\) is sufficiently
large. Put \(a_0=v_0+h'\) and \(A'=A_*(1+1/(4n))\). The
width comparison of Proposition~\ref{mk:bands}(iii) applies since
\[
 1/v_0<(1/A_*-1/A')/c,\qquad
 v_0/h',\ A'/A_*-1\le0.3/n.
\]
The comparison factor is at most \(e^{0.6}<2\), the translation
error at most \(e^{b_*}/2<1\). At widths \((a_0,A')\) use
the horizontal join estimate and the average cost bound, with
\[
 (1+cA'/a_0)^n=O(1),\qquad
 \left(\frac d{Pb_*}+s_0\right)
       \log^2\!\left(\frac{n(a_0/c+A')}{s_0}\right)=o(1).
\]
Indeed \(a_0/c\asymp n^2 A_*\). For each entry one can thus
choose \(e\) with \(f_m(V')\le C_{E,F,b_*}m\).

For this estimate to apply to a common flag, split the vertical
packets at the grid points of \(\Lambda_*\), with depth
\(W_0/D_*^2\) each, and subdivide each depth by the same uniform
mesh. For a prefix at one point a complement consists of the
other packets together with the remaining depth at an auxiliary
point outside the grid. These complements are nested in reverse
order, giving commuting prefix projections. On different axes
commutation follows from the product rank formula. Upper levels
of the centred score
\[
 z_0=-P\sum_{j=1}^n(\text{upper endpoint of depth bin }j)
            -\text{mean of the preceding expression}
\]
are downward closed in the depths. Hence they are generated by
the packet rectangles independently of the auxiliary points,
also on subboxes and on reduction. Their law is the same on
each label and age grade. Together with the orbit conditions
they give exact systems in Proposition~\ref{mk:bands}(iv).
The zero frequency cost condition follows first for single
packets, then for finite sums and intersections by submodularity
and nonnegativity at \(m\), and finally at zero width by
\eqref{mk:affine}. Here all the outer parameters are fixed.

We verify the errors in using this common depth score for
the different boxes. Put
\[
 \eta_c=nA_*c/W_0,\qquad
 H_*=\max|z_0|+\alpha L^2\sum_jc_j'.
\]
Take \(W_0\) so large that \(6\eta_c H_*\le c\) throughout
the list, using
\[
 \eta_c H_*/c
 \le Pn^2A_*/D_*^2+nA_*\alpha L^2\sum_jc_j'/W_0.
\]
In the current box take \(n'\) equal age bins with
\(1/n'\le\eta_c\), and put \(\tau=2a/(cn')\). Choose the
common vertical mesh with \(n\) times its size smaller than
every \(c\tau/8\). Then \(n'\tau=2d/P=o(s_0)\). At age bin
\(l\) and label \(r\) use the horizontal cut
\[
 B_r(t)=\sum_{g\in\Lambda_*^n}
          J_{r+g}(t)\otimes X[x\cdot g],\qquad
 B=B_r(e-l\tau-\tau).
\]
Its fraction \(k_l\) is independent of \(r\). Since
\(nA_*/D_*^2=o(s_0)\), this cut contains
\(I_r=X[x\cdot(\sigma-r)]\) and
\(0\le k_l-\theta\le P^{-1/10}\le L^{-5}\).

Filter first by age, then by label, then by decreasing
\(z_0\). If \(V_s^r\) denotes the upper set of vertical
rectangles through age bin \(l\) at label \(r\), threshold
\(s\), the depth estimate \cite[Lemma~9.8(3)]{I} gives
\[
 \begin{aligned}
 V_s^r\otimes B&\subset V'+V_{s+}^r\otimes\mathscr U,\\
 V_s^r\otimes I_r&\subset V'+V_{s+cTL^5}^r\otimes\mathscr U ,
 \end{aligned}
\]
where \(\mathscr U\) comprises the three external factors
and \(s+\) denotes strict inequality. Indeed a depth decrease
\(c\tau/2\) costs at most \(\tau\) in the cone and gives a
strict score increase after rounding. For the second line use
horizontal depth \(nA_*/D_*^2\) and decrease by \(cs_0/3\).
The increase is at least \(cPs_0/4\ge cTL^5\).
Conversely use the grid cover of \cite[Lemma~9.8(2)]{I} with
\(W_0+cA_*<W'<W_0+2cA_*\) rational. This replaces the last
argument of \(B_r\) by \(e-l\tau+2\tau\). The change in the
average is at most \(3/n'\), and \((W'/W_0)^n\le1+3\eta_c\).
Thus the relative rank of \(V'\) is between the average of
\(k_l\) and this average plus \(6\eta_c\).

Apply \eqref{mk:lift} with
\(F_0=z_0+\alpha\sum_jc_j'f_r(x_j)\),
\(B_1=2cT\) in place of \(B\) there, and
\(g=S(x\cdot\sigma)\). We have
\(B_1\ge T/v+a\log p\) since \(d\log p/P=O_F(1)\).
Write \(A_1=c\alpha L^2\). The two rate pairings can be
compared before frequency weighting, on each subband.
For the upper bound on the \(\Lambda\) pairing, grade before
intersecting its levels with \(V'\). This can only increase
the pairing. Replacing the graded cut by \(B\) costs at most
\(\epsilon'H_*\), where \(\epsilon'\) is its average excess
fraction over \(k_l\) on the subband. Pairing on \(I_r\)
gives \(\theta\) times the cell mean, by invariance under
the register shift. On \(B/I_r\) omit the active word to
make the flag external to all three factors. Restoring the
word interleaves the levels within \(A_1\). The contribution
thus differs from \((k_l-\theta)\) times the cell mean by
at most \(2A_1L^{-5}\). The means average to zero on each
age bin by restriction to prefixes.

For the lower bound intersect before grading. In
\(J'=g(F_0+B_1X-B_1)\), replacing \(X[x\cdot\sigma]\)
by \(I_r\) costs \(o(cT)\) on average, by the displacement
bound for \(f_{\psi_r}+(2/L)X\), the rounding error and the
exceptional orbit estimate. For the small set of repairs
one uses \cite[Corollary~14.4]{II}. Give \(B/I_r\) the
bottom active score \(-2A_1\). At this score the first
rectangle inclusion above lifts into the desired intersection,
since the error strictly increases the vertical score. Above
this score the second inclusion compensates any change of
active score, as \(cTL^5\ge4A_1\). Hence the lower bound is
\(-2\epsilon'H_*-2A_1L^{-5}-o(cT)\), the centred depth and
inactive scores cancelling. This is the comparison of
\cite[source lines 60407--60516]{II}. The band average of
\(\epsilon'H_*\) is at most \(c\). Weighting by
\(\nu\le2/c\) bounds the difference of rate pairings divided
by \(m\) by \(6+8T/L^2+o(T)=o(T)\). Since
\(|V'|\ge m\theta\) and \(r(V')\le2m/c\),
\eqref{mk:lift} gives
\[
  a_P\le O_{E,F,b_*}(T^{-1})+o(1)+4/(P^2T)+1/(b_*P)
\]
as a permissible common bound in \eqref{mk:uniform}.
In particular the error has not been summed over the list.

\emph{A single signed word.}
We apply the abstract collision lemma \cite[Lemma~14.9]{II},
which uses the packing theorem of \cite[Theorem~4.4]{Sha} stated in
\cite[source lines 60700--60724]{II}. We specify the sector
space and the comparison inputs to this lemma. For
\(v'\in\{0,1\}^n\) act on \(x\) by \(x\mapsto x+zv'\bmod M\)
with \(z\) a fresh uniform letter in \([P^2]\).
The sectors for the lemma are the uniformly weighted
\(r\in\Lambda_*^n\). They are measured by generic ranks
independently of the places above \(p\).
Divide the clipped reading flags of \(z\) and \(x\cdot r\)
(the latter repaired as above) by the norm
\(N_1\sim\sqrt{2L}\) of the first. The root is their sum.
Its displacement and the diameter of each class with fixed
\(v'\cdot r\) are at most \(P^{-12000}\). Indeed, after
subtracting \(z(v'\cdot r)\) from the first output of the joint
reading, the error probability is at most
\(2e^{-n/100}+nP^2/M\le P^{-39000}\).
Each conditional entropy is at most \(P^{-38000}\), including
the bit indicating an error and the output on that event.
Use \cite[Proposition~4.23]{I} and the Gaussian tail bound
for clipping. On an exceptional orbit the root is fixed.
There are at most \(D_*^2\le e^{P/2}\) classes in each sector.

For each weight array the comparison flag in the lemma is
\(\lambda/N_1\). The construction commutes with permutations
and with addition of the split flag on the fresh letters.
Monotonicity bounds the join of the output flags by the
output on the join. Adjoining the translated root and
subtracting its mean proves the positive part comparison
\cite[(14.25)]{II}. The mean square displacement of the
root is bounded by the sector average by the same comparison
for two flags. On each sector the terms from the active
positions are independent and centred. The bound is thus
\(P^{-24000}\sum_{j\ {\rm active}}(c_j')^2\).
To obtain the norm bound \(P^{1/4}\|(c_j')\|_2\), first
compare with the zero input. Their distance is
\(O(\|(c_j')\|_2)\) by contraction. The zero input gives a
centred flag on the auxiliary register alone, so average
over independent copies of that register, keeping the words
fixed. Successive midpoints preserve both comparisons.
These are precisely the hypotheses of the collision lemma,
including multiplication of ranks on disjoint factors.

It gives two different vertices with difference
\(e'\in\{-1,0,1\}^n\) and a finite geodesic mixture on a
distinguished word. Multiplication by
\(N_1P\alpha/b_*\le P^2\) gives a neutral flag \(F'\)
displaced by at most \(P^{-2}\) in \(d_2\) under
\(x\mapsto x+ze'\bmod M\). Its terms are the flags
\(P\alpha\lambda/(b_*c_i')\) of \eqref{mk:uniform}, with
permutations away from the distinguished word.
The convexity and tensor assertions of \cite[Lemma~14.2]{II}
apply to \eqref{mk:liftcost}. Indeed the rank loss on sorting
two lifts by intersection and sum is twice the excess
length of the local intersection, and the decrease in twice
their costs absorbs it, summed over all places of \(p\).
Tensoring by a neutral register leaves the normalized positive
slope integral of the modified lattice unchanged. We conclude
\[
             \mathcal C_T(S(x\cdot\sigma)(F'+X))=o(1).
\]
On each component of \(Z\), translating \(u\) by a function
of \(x\) and the fresh words fixes \(F'\). After extension
to those variables the permutation preserves every input
reading. Equivariance transfers this to the output, and
permutations of the remaining words and geodesic interpolation
preserve the invariance \cite[source lines 60994--61000]{II}.
For any fixed integer \(k\), conjugate the translation of \(x\)
by \(z\mapsto z+bk\bmod P^2\) and compose with its inverse
before conjugation. The new displacement of \(F'\) is at most
\(2P^{-2}\). The change in the torsion shift is
\(bk(e'\cdot\sigma)\) except for a set of probability at most
\(2^s|k|/P^2+nP^2/M\). The cost is Lipschitz in \(d_1\) and
the negligible shift error is covered by
\cite[Corollary~14.4]{II}. Adjoin \((L/2)f_x\), a neutral
flag fixed by this controlled shift. Convexity and homogeneity
bound the new cost by the preceding one plus the zero cost of
that fixed flag. Taking the product of the two-flag grid for
\(F',f_x\) with the grid for \(X\) identifies
\((F'+(L/2)f_x)+X\) with \(F'+((L/2)f_x+X)\).
The separation estimate
removes the term \(x\cdot\sigma\) at \(d_1\) cost \(o(1)\).
The remaining shift acts away from \(F'+(L/2)f_x\), so
neutral tensor invariance removes this independent summand,
as in \cite[source lines 60979--61039]{II}. Therefore
\begin{equation}\label{mk:oneword}
      \mathcal C_T(X[bk(e'\cdot\sigma)])=o(1).
\end{equation}
The same \(e'\ne0\) works for every fixed \(k\) and on the
entire \(p\)-interval. The lifts may depend on \(k\).

\emph{Detection of a jet.}
Put \(l_*=\lceil f_0/h_0\rceil\), \(m_*=(2l_*)!{}\), and
\(X_t=X[bt]\) on the extended register \(\mathcal B\).
Denote by \(V_*\) the literal factor of width \(f_0\) and
\(Q=(V_*\otimes\mathcal B)/L_X\), with the saturated
quotient.  Each \(V_*\otimes X_t\) has the same image rank
by simultaneous translation. The separating translate and
\eqref{mk:smalljoin} give a lower bound of
\((0.001/4)|V_*\otimes\mathcal B|\) for this rank.
For a sufficiently large fixed rational \(w\) let
\(Y,Y'\) be literal factors of widths \(m_*^2w,w\).
Dual pullback by \([m_*]\) gives an integral map
\(\pi:Y\to Y'\) carrying \(J_t(h_0)\) onto
\(J_{m_*t}(h_0)\) generically.
For a list \(\mathcal A\subset\Lambda_*\) put
\[
 A_t=\bigcap_{1\le|k|\le l_*}
         \sum_{\tau\in\mathcal A} J_\tau(h_0)\otimes X_{k(t+\tau)}.
\]
Write \(D_t\subset Y'\otimes Q\) for the projected image of
\(V_*\otimes A_t\) under \(\pi\). By adjoining a point whenever
some sum grows by more than \(0.001h_0|\mathcal B|/(16l_*)\),
we use at most \(32l_*^2m_*^2w/(0.001h_0)\) points. The list
can be selected at \(t=0\), since each sum for fixed \(k\)
changes by a register permutation. Adjoining \(-t\) would
add at most \(0.001h_0|\mathcal B|/8\) to the intersection
and would include \(J_{-t}(h_0)\otimes X\).
Consequently for the original list
\begin{equation}\label{mk:detected}
 |D_t|\ge (0.001h_0/8)|V_*\otimes\mathcal B|,\qquad
 D_t\subset J_{-m_*t}(r_*)\otimes Q
\end{equation}
with \(r_*\) fixed independently of \(w\) and the torsion order.

For the inclusion, translate to \(t=0\) and use the interpolation
in \cite[Lemma~14.11]{II}. We give the field and degree checks.
At inner scale \(K_{\rm in}\) put \(m=K_{\rm in}h_0\).
On a short equation with coordinates \(x_0,y_0\) over \(F\)
the monomials \(x_0^a y_0^b\), \(b=0,1\),
\(2a+3b\le K_{\rm in}f_0\), give a basis on the primal
\(V_*\). Over the function field of \(y\in E\), restrict to
the jets of order \(m\) at \([k]y\), \(1\le |k|\le l_*\).
Reduction by the cubic equation and division by
\(\prod_{k=1}^{l_*}(x_0-x_0([k]y))^m\) give a left inverse
by retaining the basis monomials of the remainders. Insert
the projectors to the individual jets. For simple points use
Lagrange interpolation on abscissas followed by
\((1+y_0/y_0([k]y))/2\) for the sign. For multiplicity \(m\)
replace the resulting function \(x'\) by
\(\sum_{i=m}^{2m}\binom{2m}{i}(x')^i(1-x')^{2m-i}\).
The complementary sum vanishes to order at least \(m\) at one.
The resulting endomorphisms sum to the identity.
Their entries are polynomials of degree \(O(K_{\rm in})\)
with coefficient sums \(\exp(O(K_{\rm in}))\) in finitely
many rational functions, regular away from \(E[m_*]\).
Indeed collisions or zero ordinates imply \([j]y=O\) for
some \(1\le j\le2l_*\). In monic division the reciprocal
expansion at infinity has at most exponentially many terms,
counted by weak compositions. Thus a fixed \(r_*\ge h_0\)
clears every pole by \(\theta_O([m_*]y)^{K_{\rm in}r_*}\),
where \(\theta_O\) cuts out the origin. The resulting sections
have finite normalized logarithmic bounds at all conjugates,
and the fixed denominators are supported on finitely many
places.

Each cleared operator kills the kernel of the relative jet
map at \([k]y\) everywhere, since that kernel is locally free
by positive residual degree. Over a jet of order \(m\) at
\(\tau\), the point ideal of \([k]\tau\) is contained in
the sum of the base ideal and the graph ideal, each killed
by its \(m\)-th power. Dualizing sends
\(J_\tau(h_0)\otimes V_*\) into the shortened factor times
\(J_{k\tau}(2h_0)\). On \(A_0\) the sum of the maps thus
lands over \(L_X\). After pushforward by \(\pi\) and passage
to \(Q\), shortening at \(O\) to depth \(r_*\) kills \(D_0\).
Translation gives \eqref{mk:detected}.

\emph{Returning to the origin.}
Use \eqref{mk:oneword} for \(1\le|k|\le l_*\) and choose
one global lift for each \(k\). For fixed \(\tau\) apply
\(S(bk\tau)\) to this lift, retaining \(Z_*\) as a whole
factor. On its summand \(\sigma\) this realizes
\(X_{k(t+\tau)}\) for \(t=e'\cdot\sigma\). Form the finite
sums and intersections defining \(A_t\) in this way, then
the integral pushforward, sum with the full factor over \(L_X\)
and quotient by that factor.  The number of operations is
bounded independently of \(D_*\). The interpolation matrices
were used only for the generic inclusion \eqref{mk:detected}.

Write \(\mathscr M=|Z_*\otimes Y'\otimes V_*\otimes\mathcal B|\).
Sums and intersections inside the neutral bundles preserve small
cost by submodularity, and the excess length on specialization
is at most the sum of the costs. For an integral map the same
bound on the saturation gain follows from nonpositivity of the
degrees of the kernel and the saturated image. Tensor products
use the degree product formula. Thus the resulting cut \(D'\)
over \(Z_*\otimes Y'\otimes Q\) has degree at least
\(-o(T)\mathscr M\). Its reduction differs by length
\(o(T)\mathscr M\) from the direct sum of
\(\bar Z_\sigma\otimes\bar D_{e'\cdot\sigma}\).
Indeed on replacing the inputs by the exact decompositions,
the errors of the bounded expression on the remaining factors
are averaged with weights \(n_{\mathfrak p}D_*^{-2n}\)
by \eqref{mk:weights}. The original lift errors are measured
once on the whole bundle. In particular
\[
       |D'|\ge(0.001h_0/(8w)-o(1))\mathscr M.
\]
Modify \(Z_*\otimes Y'\) at \(p\) by subtracting the length
outside the direct sum of the packets
\(\bar Z_\sigma\otimes\bar J_{-m_*(e'\cdot\sigma)}(r_*)\)
on duration \(T\). By \eqref{mk:detected} the additional loss
on \(D'\) is \(o(T)\mathscr M\). If \(s_*\le0\) is the
supremal modified slope of the first factor, convolution and
nonnegativity of the slopes of \(Q\) give
\[
 -o(T)\mathscr M
  \le \deg_{\rm mod}D'\le
        s_*|D'|+|Z_*\otimes Y'|\deg Q.
\]
Here \(\deg Q=-\deg L_X=o(T)|V_*\otimes\mathcal B|\).
The positive rank fraction gives \(s_*\ge-o(T)\).

Let \(y_j,z\) be the markers of \(Z_*,Y'\), with repeated
first marks \(\mu_j\) and a fresh copy \(\mu_*\).
Put
\[
 \begin{aligned}
 I_*&=\sum_j(y_j-b_j\mu_j)^2,&
 \zeta&=z+m_*\sum_j e'_j y_j,\\
 b'&=m_*\sum_j e'_j b_j,&
 E_*&=m_*\sum_j e'_j b_j\mu_j-b'\mu_*.
 \end{aligned}
\]
The square \(E_*^2\) has zero energy by
Proposition~\ref{mk:families}. Compare
\(Q_0=A_* I_*+wz^2\) and
\(Q_1=(A_*/2)I_*+(w/4)(\zeta-b'\mu_*)^2\).
Cauchy--Schwarz gives
\[
 Q_0-(Q_1-wE_*^2)\succeq
 \tfrac w4(z^2+E_*^2)
       +\left(\tfrac{A_*}{2}-\tfrac{3w}{4}m_*^2 n\right)I_*
       \succeq0
\]
for large \(P\). Take the jointly injective integral
shortenings for this difference and undo the zero energy
term by \cite[\S\,9.3]{I}. They preserve the origin packet
along \(\zeta\) of depth \(\delta w/4\), since both marker
blocks remain positive after shortening to this depth.
On each rectangle of the modification the value of \(\zeta\)
at the centre is zero, and the total depth
\(r_*+nA_*/D_*^2<\delta w/4\) once \(w\) is fixed sufficiently
large and then \(P\) is large. The pullback of the point ideal
lies in the sum of the coordinate ideals. Its power of the
indicated depth therefore vanishes on each rectangle.
This gives integral maps on the modified bundles, as in
\cite[source lines 61187--61207]{II}.

By the unimodular marker change to \((y_j,\zeta)\) and
convolution with neutral factors, the modified \(L_{w/4}(b')\)
has supremal slope at least \(-o(T)\). A positive rank cut
within one of the supremum has original cost plus leakage
at most \(o(T)\) times its own rank. Both terms are nonnegative.
Take \(b_j=P2^j\) on each axis. The largest selected power
exceeds the sum of all smaller ones, so \(|b'|\ge P\).
Taking \(W=w/4\), \(R=T/W\) and \(c_i=b'\) on the respective
axes gives \(\min_i c_i^2/R\ge WP^{17/10}\). The finitely
many axes admit one choice of \(w\) and one subsequence on
which all the error bounds hold. This proves the proposition.
\end{proof}

\subsection{Alignment at arbitrarily large widths}

The returned cut can occupy a very small fraction of the bundle.
We now show that the distribution of slopes in a modification
at \(p\) supplies a definite fraction at every large width.
For cuts on two copies of one axis, alignment at depth \(e\)
means that their tensor product lies in \(J_\Delta(e)\), the
kernel of dual multiplication by the diagonal section of
multiplicity \(eK_{\rm in}\).

\begin{proposition}\label{mk:alignment}
Fix \(\epsilon=10^{-300}\), \(\beta=10^{-40}\) and use
Proposition~\ref{mk:return} at \(\delta=\epsilon\).
Choose a sufficiently late member of the sequence, so that
\(c_i^2>200A R\) on every axis. On each axis at every sufficiently
large integer width \(b\) there is a saturated \(T_b\subset L_b(c_i)\)
with
\begin{equation}\label{mk:cut}
 \frac{|T_b|}{|L_b(c_i)|}\ge\beta/2,\qquad
 \operatorname{slope}(T_b)\ge-\beta R b,\qquad
 \operatorname{gap}_p(T_b,J_O(10^{-8}b))\le10^{-27}
\end{equation}
on duration \(10^{-13}Rb\).
For every sufficiently large integer \(N\) there is
\(N<m(N)\le2N\) and a nonzero saturated cut \(B_N\)
of width \(m(N)\) with slope at least
\(-R(\beta m(N)+0.01)\). For each fixed sufficiently large
\(b\), all sufficiently large \(N\) give alignment of \(B_N\)
with \(T_b\) at depth \(e_b=\lfloor10^{-5}b\rfloor\).
\end{proposition}

\begin{proof}
Suppress the axis and write \(L_w=L_w(c_i)\).
Set \(\eta=\epsilon\min(1,W)\). At every rational \(w>0\)
fix a partition of \([0,w]\) with rational endpoints \(i_j\),
mesh at most \(\eta\), including \(\epsilon w,10^{-8}w\).
Modify at the entire rational interval of \(p\) by the flag
of origin jets with score \(-Ri_j\) on the step ending at
\(i_j\). Explicitly, the new lattice is the sum of the
prefixes shifted down by \(Ri_j\). Let \(H_w(s)\) be the
generic slope prefix for modified slopes at least \(-Rs\).
Use saturated representatives in each lattice. The slope
parameter \(u=-\operatorname{slope}/R\) lies in \([0,w]\),
since the lattice is between shifts by \(-Rw\) and zero of
the neutral original. Its mean, with rank weights, is
\[
 \frac1w\sum_j i_j(i_j-i_{j-1})
  =\frac w2+\frac1{2w}\sum_j(i_j-i_{j-1})^2
       \in[w/2,w/2+\eta].
\]
The return cut at \(W\) can be chosen with slope at least
\(-\epsilon RW\) and gap at most \(\epsilon\). Its slope
loss on imposing the origin prefix on the interval of duration
\(RW\) is at most \(\epsilon RW\). The resulting lattice
lies in the modification shifted up by \(\epsilon RW\).
Thus \(Y=H_W(4\epsilon W)\ne0\).
For a nonzero prefix \(H_w(\beta w)\), the loss in passing
from its original to its modified representative is at most
\(\beta Rw\) per rank, since the original slope is nonpositive.
Through duration \(10^{-13}Rw\) all steps after \(10^{-8}w\)
have been shifted out. Therefore the relative gap to
\(J_O(10^{-8}w)\) is at most \(\beta10^{13}=10^{-27}\).
These uses of the change of lattice formula are on a place of
weight one, by summing over all its components.

\emph{Decrease of the slope parameter.}
Take widths \(w_1,w_2\), decrements \(0<b_i<w_i\) and
\(e>0\) rational with \(e/b_1+e/b_2<1\). There are finitely
many maps to the product at the decreased widths whose common
kernel is \(J_\Delta(e)\), taking a modified tensor prefix at
\(s\) into the prefix at
\begin{equation}\label{mk:drop}
                 s-(1-C_{E,F}/R)e+2\eta.
\end{equation}
They preserve torsion packets in the first variable of depth
less than its new width. To see this, start with the diagonal
shortening, of archimedean cost at most \(C_{E,F} e\) by
using the fixed origin section on all conjugates. For the two
copies of the translation \(\mathcal A_1,\mathcal A_2\),
choose rational \(M>0\) with \(e/b_1+e/b_2+e/M\le1\).
Then the form
\[
 b_1(Z_1-\mathcal A_1)^2+b_2(Z_2-\mathcal A_2)^2
 -e(Z_1-Z_2)^2+M(\mathcal A_1-\mathcal A_2)^2
\]
is positive semidefinite. Follow by its jointly injective
shortenings and remove the last square by the isomorphism
for zero energy.  Commutation with marker multiplication gives
the torsion packet assertion.

To compute the target flag, test a source rectangle with
right endpoints \(i,j\) against a target cell with left
endpoints \(r,s'\). When \(r+s'+e>i+j\) the resulting
ordinary multiplier vanishes on the rectangle. Indeed, in parameters
\(x,y\) at \((O,O)\) every term of total order at least
\((r+s'+e)K_{\rm in}\) belongs to
\((x^{iK_{\rm in}},y^{jK_{\rm in}})\). If \(i=w_1\)
then \(r\le w_1-b_1\) forces \(s'>j\), which suffices by
the second test alone. The other full endpoint is treated
by interchanging the coordinates. The tests outside a
downward closed set cut out exactly the sum of its prefix
rectangles, by ordering the cells and testing successive
quotients. This sum is saturated by the grid rule. The
allowed target right endpoints have sum at most
\(i+j-e+2\eta\). The improvement in the tensor score at \(p\)
is at least \(R(e-2\eta)\), giving \eqref{mk:drop} after
the archimedean allowance. This proves the version of
\cite[Lemma~15.4]{II} needed here.

\emph{Propagation of rank.}
Set \(\tau=10^{-130}\), choosing \(R\) so large that
\(C_{E,F}/R<\tau\). Use \(w>W\), \(e=\tau W\),
\(b_1=(1+5\tau)e=:b'\), \(b_2=W/2\), and take
\(H_w(s)\otimes Y\). The condition on the decrements holds,
and
\[
           (1-\tau)e-6\epsilon W\ge(1-10\tau)b'.
\]
All parameters in the second output are nonnegative. By
convolution the first output must lie in
\(H_{w-b'}(s-(1-10\tau)b')\), as seen by taking the
quotient by this prefix in the first coordinate.

Choose \(P_0\) among the origin and one nonzero point of
order two with \(Y\not\subset J_{P_0}(2e)\). This is possible
by disjointness of the two packets. If \(0<r<w-W\) and
\(H_w(s)\cap J_{P_0}(r)\) contains a nonzero cut \(C\),
the new prefix still intersects \(J_{P_0}(r)\) nontrivially.
Otherwise the maps would all kill \(C\otimes Y\).
To see the contradiction, subdivide \([0,r]\) into steps
of size at most \(e\), and take the first endpoint whose
packet contains \(C\). Shortening at the preceding endpoint
gives a nonzero image supported to depth at most \(e\),
still of width greater than \(W\) and aligned with \(Y\).
The point test of \cite[Lemma~15.3, (15.2)]{II} then gives
\(Y\subset J_{P_0}(2e)\). In fact the second point ideal
on the intersection of the first jet and the thick diagonal
is contained in the sum of their two underlying ideals,
so its \(2eK_{\rm in}\)-th power vanishes. Subtracting both
divisors leaves an ample line since the widths exceed \(10e\).
The Koszul sequence and vanishing on this line give the jet
inclusion by duality. This uses the ordinary multiplier rule
of Lemma~\ref{mk:input}(ii).

Iteration until the width is at most \(r+W\) yields
\[
 H_w(s)\cap J_{P_0}(r)\ne0
               \quad\Longrightarrow\quad
 s\ge(1-10\tau)(w-r-W).
\]
Write \(F_w(u)=|H_w(uw)|/|L_w|\). When \(F_w(u)+r/w>1\)
the intersection is nonzero. Let \(r/w\) decrease to
\(1-F_w(u)\), using the trivial bound when \(r\ge w-W\).
For all sufficiently large widths,
\[
      F_w(u)\le u/(1-10\tau)+W/w\le u+12\tau.
\]
The mean computation gives \(\int_0^1F_w(u)\,du\ge1/2-\eta/w\).
If \(F_w(\beta)<\beta/2\), the deficit from the upper bound
on \([\beta/2,\beta]\) is at least \(\beta^2/8\),
larger than \(12\tau+\eta/w\) for large \(w\).
Thus \(T_w=H_w(\beta w)\) satisfies \eqref{mk:cut}.

\emph{The same sequence for all fixed widths.}
Let \(t(j)\) be the infimum of the support of the modified
parameter at integer width \(j\). Take \(m=m(N)\) the least
minimizer of \(t(j)-0.01j\) for \(1\le j\le2N\).
The value at \(2N\) is at most \(2N(\beta-0.01)<-0.01N\),
so \(m>N\). Take \(B_N=H_m(t(m)+0.01)\). It is nonzero and
has the required slope by \(t(m)\le\beta m\). For a fixed
large \(b\) let \(e=e_b\). Once \(m>3e\), minimality gives
\(t(m)-t(m-3e)\le0.03e\). Use both decrements equal to
\(3e\). The input threshold for \(B_N\otimes T_b\) exceeds
the lower bound \(t(m-3e)\) for the output by at most
\(0.01+0.03e+\beta b<0.9e\). By \eqref{mk:drop} every map
kills this tensor, proving the asserted alignment.
The choices of \(T_b\) and of the whole sequence \(B_N\)
precede the choice of any second prime.
\end{proof}

\section{Extraction and descent of the points}\label{sec:descent}

The second prime in the construction has two uses.  An accumulation
of local kernels forces support at an algebraic point.  Once the point
is fixed, the very same kernels count the places of degree one in its
field of definition.  We measure their lengths relative to the entire
interval at a rational prime.  This convention keeps track of the
factor $1/d$ for a field $F$ of degree $d$, including when $F/\Q$ is
not normal.

\subsection{The data used in the extraction}

Propositions~\ref{mk:families},~\ref{mk:bands},~\ref{mk:return}
and~\ref{mk:alignment} supply, respectively, the joint families,
the comparison on bands, the first return and the aligned cuts.
We first record the properties of these data used below.  The construction over $\Q$ in
\cite[\S\S\,14.9--15.8]{II} provides the model for this argument.
In particular, the comparison at the second prime for $E/F$ will be
proved here from the local data, with both coordinate pencils tested
on one common set of places.

Write $A=Z_V(\{0\})$.  We can assume $A>0$.  There are $A$ translation
directions with vectors $\mu_i=c_i\xi_i$, where the $\xi_i$ are
orthonormal over $\R$.  The rates $R_i$ can be taken sufficiently
large, with $c_i^2>200A R_i$ simultaneously.  We work on one axis
until the proof of independence, suppressing its index.  Write $p$
for the first prime, $R$ for its rate and $\mathcal A$ for the
translation, with value $\mu$.  We use the dual convention for the
bundles
\[
 L_b=\mathcal L[b(Z-\mathcal A)^2],\qquad
 Z=[D]z,\qquad K_{\mathrm{in}}=D^2.
\]
The integer $D$ becomes divisible by every fixed positive integer.
We write $k=K_{\mathrm{in}}$ in this section.  All ordinary section
calculations are made after the outer parameters have been fixed.

We recall two rules for these calculations.
\begin{enumerate}
\item Shortening by a section of class $kQ_0$ means dual
multiplication, which subtracts $Q_0$ from the marker block of a
form.  For a finite diagram with the mixed and auxiliary blocks
fixed, ranks of images, kernels and projections of systems of linear
equations are computed on the ordinary marker variables with the
common auxiliary multiplier.  The same rule computes lengths on a
local interval or sector when the budgets at that place are trivial
\cite[\S\,9.3, (9.18)--(9.20)]{I}.  We apply this rule to a diagram of
full bundles before restricting to cuts.  A saturated subbundle
embeds on reduction and an integral map to a bundle which vanishes
generically vanishes on reduction.
\item The joint semistability assertion of Proposition~\ref{mk:families} gives
slope $-\min_Z Q(Z,\mu)$ for a mixed bundle $\mathcal L[Q]$ with
positive definite marker block.  Here $Z$ ranges over Euclidean
vectors and the minimum uses the joint real Gram matrix, including
repeated axes.  For a saturated bundle $C$ write $|C|$ for its rank
and $f(C)=-\deg C$.  On an interval at $q$ of duration $a$, reduction
of $C$ has length $a|C|$.  A sector over a place $v$ of a fixed
number field $M$ has fraction $[M_v:\Q_q]/[M:\Q]$ of this length.
The projectors onto disjoint sectors are central, and tensoring
with a reduced bundle multiplies lengths by its rank
\cite[Chapter~5, in particular (5.7) and Corollary~5.55]{I}.
\end{enumerate}

For example, after shortening $L_b$ by $j$ units in its marker
the form is $b(Z-\mathcal A)^2-jZ^2$.  The coefficient of $Z^2$
is now $b-j$, while the mixed and auxiliary terms still carry
the coefficient $b$.  This keeps the blocks in the first rule
fixed throughout a sequence of shortenings.

We fix integral representatives for the local tests.  Scale both
sections of each Weierstrass pencil by the same nonzero integer,
and scale the origin section once, so that their supremum norms at
all finite places are at most one.  This takes only finitely many
denominators.  Pull the origin section back by subtraction for the
diagonal.  Exclude the finitely many primes of bad reduction and
those where these scaled sections fail to give the prescribed
divisors or pencils.  Proposition~\ref{mk:return} allows us to
choose the first prime outside this set.  Products, powers and
integral polynomial combinations then have zero local budget
by the ultrametric
inequality.  In particular a later choice of an integral polynomial
need not be primitive at a prime where we use a congruence.

Let $J_P(r)$ denote the packet of dual jets of depth $r$ at an
algebraic point $P$.  In ordinary coordinates it is the image of the
dual of restriction to the divisor $rk[P]$.  Write $J_\Delta(e)$ for the kernel of shortening by the
diagonal of multiplicity $ek$.  Cuts on different copies of the same
axis are \emph{aligned at depth $e$} if their product lies in
$J_\Delta(e)$.  Shortenings in either variable preserve this
inclusion while the residual forms stay in the positive marker
domain, by commutation of multiplication maps.

Put $\beta=10^{-40}$ and $e_b=\lfloor10^{-5}b\rfloor$.  For every
sufficiently large integer $b$, the saturated cut $T_b$ of
Proposition~\ref{mk:alignment} satisfies
\begin{equation}\label{ds:admissible}
 \frac{|T_b|}{|L_b|}\ge 10^{-41},\qquad
 \operatorname{slope}(T_b)\ge-\beta Rb,\qquad
 \operatorname{gap}_p\bigl(T_b,J_O(10^{-8}b)\bigr)\le10^{-27}.
\end{equation}
The gap is the fraction of the first reduction outside the second,
on the interval of duration $10^{-13}Rb$.  The same construction
gives nonzero $B_N$ of widths $N<m(N)\le2N$, of slope at least
$-R(\beta m(N)+0.01)$, aligned with $T_b$ at depth $e_b$ for fixed
$b$ and all sufficiently large $N$.

\begin{lemma}\label{ds:pair}
For all sufficiently large $N,M$, including $N=M$ on two copies,
$B_N\otimes B_M\subset J_\Delta(1)$.
\end{lemma}

\begin{proof}
Write $t(j)$ for the least point of the support of the modified
slope parameter $-\operatorname{slope}/R$ at width $j$.
For $m=m(N)$ the choice minimizing $t(j)-0.01j$ on $1\le j\le2N$
gives $t(m)-t(m-3)\le0.03$.  The cut $B_N$ is the prefix through
$t(m)+0.01$.  Put $m'=m(M)$.  The two input thresholds together
exceed the lower bound $t(m-3)+t(m'-3)$ on the output by at most
$0.02+2\cdot0.03=0.08$.  Use the diagonal maps of
Proposition~\ref{mk:alignment} with depth one and both width decrements equal
to three.  The condition on the decrements is $2/3<1$.
The threshold falls by at least $1-C_{E,F}/R-2\eta>0.9$, with
$\eta=10^{-300}\min(1,W)$ for return width $W$
\cite[\S\,15.3, (15.4)--(15.5)]{II}.  All these maps therefore kill
the product.  Their common kernel is $J_\Delta(1)$.
\end{proof}

\subsection{Replacing the vertical packets on a set of places}

Choose $0<\ell<10^{-800}$ in the allowed bandwidth before fixing the
large rates in the first return.  Put
\[
 D_1=10^{-13}R,\qquad w=0.9999D_1,\qquad
 0<h'<\ell,\quad h'\log p<10^{-6},\qquad 0<\rho<10^{-4}h'.
\]
For $b\ge1$ let $Y_b$ be the dual slot over the stabilizer $U$ in
the frequency interval $(b,be^\ell)$, of vertical width one and
restriction width $w$.  Its physical thickness $a$ is either $h'$
or $0.9999h'$.  Its mass in multiplier units is $m_a=a\ell/d$.
Use the same center on $Y_b$ and $L_b$, and the same choice of
vertical pencils across boxes, with tolerance one.  A fractional
depth $s$ means physical depth $\nu s$ on $Y_b$ at frequency $\nu$
and $bs$ on $L_b$.  In the matched cone at threshold $\theta b$ we
pair each label with itself.  At age $u$ the two physical depths
must have sum at most $\theta b-2bu$.

We use the packet ranks, specialization, and translated cone
estimates of Proposition~\ref{mk:bands} in the range of
\cite[\S\,13.1, (13.1)--(13.3)]{II}.  In particular, the normal
depth for one pair is uniform up to $(1/\nu+1/b)^{-1}$.
This is at least $b/2$, and the permitted upper bound for the
threshold in the cost estimate is $b/8$.  Set
\[
 s_0=3\cdot2^{-40},\qquad u_0=0.00100005,\qquad s_1=0.00100001.
\]

\begin{lemma}[Replacement on a sector]\label{ds:replacement}
Let $\mathcal D$ be a union of sectors of weight $a_{\mathcal D}$
on a good interval.  In the product of $Y_b$ with a spectator
bundle take a finite expression in sums and intersections, using
at most $10^{40}$ inputs counted with repetitions.  The inputs are
packets of fractional depth $s_0$ or $u_0$ at points of
$E[2^\infty]$ on $Y_b$, and arbitrary local subobjects of the
spectator.  In each case the other factor is unrestricted.
Replace $Y_b$ by a fresh $L_b$ and use the same labels, depth
fractions and spectator conditions.  The two lengths on
$\mathcal D$, each divided by its full ambient interval length,
differ by at most $10^{-180}a_{\mathcal D}$.
\end{lemma}

\begin{proof}
Assume $a_{\mathcal D}>0$ and for now normalize within $\mathcal D$.
We give the sector argument because the cost bound for translated
cones is guaranteed at almost every threshold.  Follow
\cite[\S\,14.9, (14.33)]{II} with $t=10^{-300}$ and $r=t-t^2$.
In $Y_b\otimes L_b$ use the local auxiliary cone $\Delta$ at
threshold $tb$.  Its fraction is at most $2t$.  Its intersection
with a rectangle on a single matched label of common fractional
depth $s$ has fraction at least
\begin{equation}\label{ds:area}
 e^{-\ell}\bigl((s-2a)(t-2a)-(t-2a)^2/2\bigr)\ge st-t^2
\end{equation}
for $s=s_0,u_0,(1-r)/20$.

Here are details justifying these estimates in the projection.
Take regular thresholds $t_jb$ with $t/2<t_j\uparrow t$ at which
the translated cone has finite cost.  For each $j$ the cone has a
saturated representative.  Every generating rectangle on a subbox
specializes into its reduction by the packet and subbox
compatibilities.  The resulting inclusion of the local cone in the
reduction is an equality by the full interval formula for normal
depths \cite[\S\,9.1, (9.6)]{I}.  Thus on the projection its fraction
is still the generic fraction, at most $2t_j$.  Specializing the
saturated generic intersection with the rectangle gives a lower
bound for the local intersection on the projection.  In units of
$b$, integrate $s-2a-x$ over $0<x<t_j-2a$ and use $b/\nu\ge
e^{-\ell}$, as in \cite[\S\,9.1, (9.9a)]{I}.  The triangle through
threshold $sb$ fits inside the rectangle and $s<1/10$.
The increasing cones converge in length on the whole interval by
the normal depth formula, hence also on the projection.  This proves
\eqref{ds:area}, since the loss from $\ell$ and $a$ is at most
$10\ell<t^2/2$.

Choose twenty further distinct labels outside the expression, each
of fractional depth $(1-r)/20$.  Quotient each factor by the sum of
its twenty packets to obtain $Y_0,L_0$.  The sums are direct and
specialize exactly by the packet ranks, so these are reductions of
bundles.  Both maps
\[
 Y_b\otimes L_0\ \longleftarrow\ \Delta\
                   \longrightarrow\ Y_0\otimes L_b
\]
are onto.  Indeed a further label at depth $r$ fills the quotient
on one side, and the rectangle with depth $t^2/2$ on the other
side lies in $\Delta$, since $2a+e^\ell(r+t^2/2)<t$.  Enough such
labels span the other factor.  Each target has fraction $r$.

For a packet at a test label, the two inverse images have fraction
$\operatorname{frac}(\Delta)-r(1-s)$.  Their intersection contains
the contributions in \eqref{ds:area} from that label and the twenty
auxiliary labels.  These contributions are direct.  Indeed, project
a vector in the intersection of the test rectangle with the sum
of the auxiliary rectangles to each auxiliary packet in the first
factor, using a packet completion.  In the second factor the two
corresponding packets are disjoint, so every projection vanishes.
The intersection fraction is therefore at least
$(1-r+s)t-21t^2$.  The length of the sum modulo the intersection
of the two inverse images, in ambient units, is at most
\[
 2\bigl(2t-r(1-s)-(1-r+s)t+21t^2\bigr)\le 46t^2.
\]
Using just the twenty labels gives the same bound for the two
kernels.  This bound persists on tensoring with the spectator
bundle.  For a spectator subobject each inverse image is the sum
of the respective kernel and the common image obtained by tensoring
the cone with that subobject, by right exactness.  No flatness of
the subobject is required.

Inverse image under a surjection commutes with sums and
intersections, each of which contracts this length distance in
each variable.  Subtract the equal kernel lengths and divide by
$r$ to get an error at most $10^{40}\cdot100t^2/r<10^{-180}$.
Returning to the full interval multiplies this by $a_{\mathcal D}$.
\end{proof}

\subsection{Two comparisons through a common quotient}

Let $\Delta_b$ be a cone as above with
\[
 0.001\le\theta\le0.001000001.
\]
It contains the origin rectangle of fractional depths
$0.0009999,10^{-8}$, since
$2a+0.0009999e^\ell+10^{-8}<0.001$.  It is contained in the sum
of matched rectangles over $E[2^{20}]$ of depths $s_0,s_1$.
Indeed their total vertical depth is $3\nu\ge\nu+b$,
the largest vertical depth is less than $10^{-10}b$ and the
normal width is at least $b/2$.  These are the grid conditions in
\cite[\S\,9.1, source lines 44328--44333]{I}, with the horizontal
depth rounded up to $s_1b$.  We refer to this sum as the grid.

\begin{lemma}[The two local tests]\label{ds:tests}
The following bounds are fractions of the full ambient interval
lengths.
\begin{enumerate}
\item At $p$ on duration $D_1b$, the part of $\Delta_b$ in the
horizontal origin packet of fraction $10^{-8}$ and outside the
vertical origin packet of fraction $u_0$ has length fraction at
most $10^{-170}$.
\item Take $b=n$ and adjoin a horizontal factor of width $qn$.
At a good prime $q\ne p$ let $\mathcal D$ be a union of sectors
over places of $F$ of degree one.  In the grid for the high factor
match a horizontal label $P$ to the vertical label
$\Frob_q P$ in the given sector, using arithmetic Frobenius.
On duration $\rho\log q$, the intersection of this grid with
$\Delta_n$ has fraction at most $10^{-170}a_{\mathcal D}$ on
$\mathcal D$ outside the common kernel of the two shortenings
\begin{equation}\label{ds:brackets}
  [\varpi(u),\varpi(v)^q]^{0.03nk},\qquad \varpi=x,y,\qquad
  [X,Y]=X_0Y_1-X_1Y_0.
\end{equation}
Here $u,v$ are the two ordinary horizontal variables, $x,y$ are
the Weierstrass pencils of degrees two and three over $F$, and the
power on a pair acts coordinatewise.
\end{enumerate}
\end{lemma}

\begin{proof}
In each case enlarge the low cone to its grid.  For subobjects
$C,D$ the length outside $D$ is $|C|-|C\cap D|$ in local length
notation.  Apply Lemma~\ref{ds:replacement} to both terms.  In the
second test, for each pair of grid labels insert on the spectator
the projection to the sectors giving that match.  The two
shortening kernels are spectator conditions as well.  Even
enumerating all pairs of $2^{40}$ labels and repeating the grid
expressions uses fewer than $10^{40}$ inputs.  It remains to prove
the inclusions after replacement.  We use ordinary jets on the
truncated local model, as in \cite[\S\,14.9]{II}.

At $p$ the matched jets have the same center.  The ideal of the
diagonal is locally contained in the sum of the two point ideals.
Since $s_0+s_1<0.00100002$, the grid lies in the diagonal packet
of depth $0.00100002b$.  Imposing the horizontal origin condition
then places the intersection in the vertical origin packet of
depth $u_0b$, since $0.00100002+10^{-8}<u_0$.  To pass from these
ideal inclusions to sections, the diagonal and the horizontal
origin are parameters in difference and point coordinates.  In
the Koszul sequence the line after subtracting both divisors
remains ample on the special fiber, by
$(Z_1-Z_2)^2\le2Z_1^2+2Z_2^2$.  Its higher cohomology vanishes,
and filtration by powers of the uniformizer gives the required
surjectivity over the truncated ring.  Dualizing proves the first
inclusion.

At $q$ we may exclude the ramified primes of $F$ and the primes
of bad reduction of the pencils.  On every retained sector
$F_v=\Q_q$.  Write $G,U',H'$ for one of the two pencils on the
replacement, low horizontal and high horizontal factors.  On each
low rectangle $[G,U']^{0.005nk}$ kills the jets.  On a high
rectangle the torsion centers extend over an unramified extension
of $\Q_q$, since $q$ is odd and their orders are powers of two.
The coordinates of the pencil reduce over $\F_q$.  The indicated
Frobenius match thus puts $[G,(H')^q]$ in the sum of the vertical
point ideal, the $q$th power of the high point ideal, and $(q)$.
Its power $0.005nk$ kills the jets, since
\[
 s_0+s_1+\frac{\lceil\rho k\rceil}{nk}<0.005
\]
for all sufficiently divisible $D$.  The factor $q$ in the high
jet depth $s_1 qnk$ is cancelled by the power on its ideal.
These inclusions persist after extension of the truncated base.

For $j=0,1$ use
\[
 G_j[U',(H')^q]=U'_j[G,(H')^q]-(H'_j)^q[G,U'].
\]
After raising to $0.03nk$, each monomial contains enough copies of
one of the two brackets to kill the intersection.  The maps commute
and the remaining widths are positive, since
$2\cdot0.03\cdot3<1$.  The two powers of $G_j$ define jointly
injective shortenings on the replacement factor by the pencil
sequence and the same positive degree vanishing.  This removes the
$G_j$ factors.  Both pencil calculations hold on the same projected
intersection.  Transferring the finite diagrams and allowing for
the replacement errors gives the asserted bounds.
\end{proof}

We next isolate a cut of small rank which works at every width.
Give the vertical origin packet of fraction $u_0$ score
$s=1.00001D_1$ and the remainder score zero.  The packet is stable
under the two width changes and fixed by crossing.  Its cost tends
to zero as the band moves to frequency zero at fixed thickness and
center.  Thus the common neutral cut of Proposition~\ref{mk:bands} applies.
Write $\mathscr T_w$ for the neutral bundle, $B^\circ$ for this
cut at width $w$, and $l_0$ for the prefix ranks in multiplier
units.  Let $J_b$ be the saturated representative of the generic kernel of
$Y_b\to\mathscr T_w/B^\circ$.  The identity for adding a slot
\cite[(14.11), (14.34)]{II}, concavity and the eventual rank $su_0$
give
\begin{equation}\label{ds:small}
 \frac{|J_b|}{|Y_b|}
 =\frac{l_0(w)-l_0(w-m_a)}{m_a}
 \le\frac{l_0(w)}w\le\frac{su_0}w<0.001001.
\end{equation}
At $p$ the cut receives the entire origin packet through duration
$D_1b$, because $s-a\log p>D_1$.

\begin{lemma}\label{ds:common}
For each $Y_b$ we can choose the threshold before choosing any
$T_b$ satisfying \eqref{ds:admissible}, so that
\[
 |\Delta_b\cap(J_b\otimes T_b)|\ge0.000999\,|Y_b|\,|T_b|.
\]
The lower bound on $R$ depends only on the fixed system, $E,F,\ell$.
\end{lemma}

\begin{proof}
Here we check the normalization in the common subspace argument
of \cite[\S\,14.10, (14.35)]{II}.  Set $M_b=|Y_b||T_b|$ and write
$e(C)=f(C)-bw|C|$ for the excess of a cut.  The change of width
from $w$ down to $m_a$ decreases cost by at least
$b(w-m_a-a\log p)|C|$.  At $m_a$ the injection into the neutral
bundle gives nonnegative cost, also after tensoring with the
horizontal factor.  Thus $e(C)\ge-b|C|$ since $m_a+a\log p<1$.

At $m_a$ the slot costs $O_{E,F,\ell}(b)$ per ambient rank.
The averaged cost of the untranslated cone satisfies the same
bound by the single pair estimate of Proposition~\ref{mk:bands}
and \cite[(9.14)]{I}.  Here the interval of thresholds has length
$10^{-9}b$, the age coefficient is $2b$, and $a/\ell<1$.
Translation at equal centers increases the bound by at most
$be^\ell$ at almost every threshold.  Choose a regular threshold
realizing this bound up to a fixed factor.  Returning to width $w$
adds at most $be^\ell(w-m_a+a\log p)$ per cut rank.
Since $e^\ell-1<2\cdot10^{-800}$, the excesses of $Y_b$ and
$\Delta_b$ are at most $10^{-90}D_1b$ per respective ambient rank
for large $R$.

Put $C=\Delta_b\cap(Y_b\otimes T_b)$.  By \eqref{ds:admissible}
the ambient product rank is at most $10^{41}M_b$, and
$-\operatorname{slope}(T_b)\le10^{-27}D_1b$.  The sum of the two
input excesses is therefore at most $10^{-25}D_1bM_b$.  By
submodularity of cost and the intersection loss inequality
\cite[Lemma~5.24]{I}, the sum of the excesses of the generic
intersection and sum, plus the extra length of the intersection
on reduction, is bounded by this same quantity.  The lower bound
$e(C')\ge-b|C'|$ absorbs the negative contributions after
increasing $R$.  With bars denoting reduction at $p$ and lengths
divided by $D_1b$, this gives
\[
 e(C)\le10^{-24}D_1b M_b,\qquad
 |\bar\Delta_b\cap\overline{Y_b\otimes T_b}|-|\bar C|
 \le10^{-24}M_b.
\]
The origin rectangle and the horizontal gap bound give at least
$(0.0009999-10^{-27})M_b$ for the first length in the difference.

Map $C$ to $(\mathscr T_w/B^\circ)\otimes L_b$ and write $g$ for
the generic image rank.  The reduced image has length at most
$10^{-25}M_b$ in these units by the first test in
Lemma~\ref{ds:tests}, the reception of the origin packet, and the
horizontal gap bound.  The test error is multiplied by at most
$10^{41}$.  The isogeny from $C$ modulo its kernel to the saturated
image consequently satisfies
\[
 D_1b(g-10^{-25}M_b)\le bwg+10^{-23}D_1bM_b.
\]
Indeed the loss on the left before normalization is bounded by
$f(C)$ minus the cost of its kernel, since the target is neutral.
The excess of the kernel is at least $-bM_b$.  As
$1-w/D_1=10^{-4}$, we get $g\le2\cdot10^{-19}M_b$.  Subtracting
$g$ from $|C|$ gives the required kernel rank.
\end{proof}

\subsection{The common kernel at the second prime}

For a number field $M$ let $g_q(M)$ count its prime ideals of norm
$q$.  Write $\mathcal D_q$ for the union of sectors above the
degree one places of $F$ at $q$, of weight $a_q^*=g_q(F)/d$.
Choose a sufficiently large integer $n$ with $e_n\ge2$, and fix
$T_n$.  At each sufficiently large $q$ let $\kappa_q$ be the length
on $\mathcal D_q$ of the common kernel of \eqref{ds:brackets} on
$T_n\otimes T_{qn}$, divided by $\rho\log q\,|T_n||T_{qn}|$.
For just one pencil use $\kappa_q(\varpi)$.  Thus
$0\le\kappa_q\le\kappa_q(\varpi)\le a_q^*$.

\begin{proposition}\label{ds:comparison}
With the first prime, rate, $n$, and $\rho$ fixed, we have
\begin{equation}\label{ds:kappa}
 \kappa_q\ge0.995\,a_q^*-O(1/\log q).
\end{equation}
\end{proposition}

\begin{proof}
Use physical thicknesses $h'$ and $0.9999h'$ at $n$ and $qn$.
The crossing on $\mathcal D_q$ is injective from the high slot
to the low one through duration $10^{-4}h'n\log q$, so we can
restrict to $\rho\log q$.  It commutes with the maps to the same
neutral quotient.  The low arrow has been fixed before $q$.
Its isogeny loss from $Y_n/J_n$ to the saturated image is at most
\[
 f(Y_n)-f(J_n)
 \le n(w+10^{-90}D_1)|Y_n|-n(w-1)|J_n|
 \le2D_1n|Y_n|
\]
by the excess estimates just proved.  The fraction of the low
ambient length lost in passing from the reduced kernel to the
reduction of $J_n$ is thus at most
$\epsilon_q=2D_1n/(\rho\log q)$, even when the entire loss
occurs on $\mathcal D_q$.

Measure lengths in units of $\rho\log q\,|Y_n||T_n||T_{qn}|$.
On $\mathcal D_q$ the reduction of $J_n\otimes T_n\otimes T_{qn}$
has length $\alpha a_q^*$ with $\alpha=|J_n|/|Y_n|\le0.001001$.
Its intersection with the low cone has length at least
$0.000999a_q^*$ by Lemma~\ref{ds:common}, using the saturated
generic intersection.  The corresponding high intersection
crosses into the high grid.  The ratio of the two slot masses
is $0.9999$, so imposing the reduced $J_n$ leaves at least
$0.9999\cdot0.000999a_q^*-\epsilon_q$.  Intersect the two
subobjects inside the object of length $\alpha a_q^*$.
The second test in Lemma~\ref{ds:tests} costs at most
$10^{-170}10^{82}a_q^*$ in these units by \eqref{ds:admissible}.
The surviving length is at most $\alpha\kappa_q$.  Indeed, tensoring the
joint horizontal kernel by the reduction of $J_n$ multiplies its
length by $|J_n|$, with the sector projection imposed once.  Hence
\[
 \alpha\kappa_q\ge
 (0.000999+0.9999\cdot0.000999-0.001001-10^{-88})a_q^*
 -\epsilon_q.
\]
Replacing $\alpha$ on the left by its upper bound gives
\eqref{ds:kappa}.
\end{proof}

\subsection{Forcing support in characteristic zero}

We will use the elementary estimate
\begin{equation}\label{ds:prime-average}
 \sum_q g_q(M)q^{-1-z}=\log(1/z)+O_M(1)\qquad (z\downarrow0)
\end{equation}
for any fixed number field $M$.  Indeed the number of integral
ideals of norm at most $X$ is $\asymp_M X$.  For the upper bound,
in integral basis coordinates two elements of the box with side
$\lfloor(\mathrm N I)^{1/[M:\Q]}\rfloor$ and endpoints included
coincide modulo $I$.  Their nonzero difference $u$ has
$|\mathrm N_{M/\Q}u|\ll_M\mathrm N I$, so $(u)I^{-1}$ has bounded
norm.  There are $O_M(X)$ choices for $u$ and boundedly many for
this latter ideal.  Conversely, lattice points in Minkowski space
with all archimedean moduli between $Y$ and $2Y$ number
$\gg_M Y^{[M:\Q]}$.  The ratios of generators of the same ideal
in this region are units with all conjugates bounded by two, of
which there are finitely many.  Take $2Y=X^{1/[M:\Q]}$.
Partial summation gives $\zeta_M(1+z)\asymp_M z^{-1}$.
On taking the logarithm of the Euler product, prime powers of
exponent at least two and places of larger residue degree contribute
$O_M(1)$, proving \eqref{ds:prime-average}.

Whenever $g_q(F)>0$ we have $a_q^*\ge1/d$.  Consequently for every
sufficiently large such prime \eqref{ds:kappa} gives
$\kappa_q\ge0.99/d$.  The sum of $1/q$ over these primes diverges
by \eqref{ds:prime-average}.  In particular, for either pencil,
\begin{equation}\label{ds:divergence}
 \sum_q \kappa_q(\varpi)^2\frac{\log q}{q}=\infty.
\end{equation}

\begin{lemma}\label{ds:scalar}
Fix one pencil $\varpi$ and a sufficiently large $q$.  For all
sufficiently large $N$, let $J$ be the saturated representative of
any nonzero generic image of $B_N$ under successive ordinary
shortenings in its marker alone, of remaining width at least
$m(N)/2$.  On the interval of duration $\rho\log q$, shortening on
$J$ by
\[
 \Phi_q(\varpi(z))^{0.05nk},\qquad \Phi_q(X)=[X,X^q],
\]
has kernel fraction at least $\kappa_q(\varpi)$.
\end{lemma}

\begin{proof}
Take $N$ large enough for alignment with both $T_n$ and $T_{qn}$.
Let $I_{uz},I_{vz}$ denote the two diagonal ideals on the ordinary
product with coordinates $u,v,z$.  Put $f_q=[\varpi(u),\varpi(v)^q]$.
Modulo $q^{\lceil\rho k\rceil}$, in local frames, we have
\begin{equation}\label{ds:jets}
 \Phi_q(\varpi(z))^{0.05nk}\in
 (f_q^{0.03nk})+I_{uz}^{e_n k}+I_{vz}^{e_{qn}k}.
\end{equation}
Indeed near a common zero use a coordinate $X$ on the target of
the pencil.  Modulo $q$ the identity
\[
 X(z)^q-X(z)=X(v)^q-X(u)+X(u)-X(z)+(X(z)-X(v))^q
\]
puts the unpowered scalar in $(f_q)+I_{uz}+I_{vz}^q+(q)$.
The other chart interchanges the coordinates.  The total number
of factors in a surviving monomial outside the right hand side of
\eqref{ds:jets} is less than
\[
 0.03nk+e_n k+e_{qn}k/q+\lceil\rho k\rceil<0.05nk.
\]

To pass to a global multiplier inclusion, the three equations on
the special fiber form a regular sequence at every common zero.
On the common diagonal the remaining equation cuts out the finite
inverse image of $\mathbb P^1(\F_q)$ under a nonconstant pencil.
Exactness of the Koszul complex in positive degrees lifts by the
uniformizer filtration.  In the twisted complex the first two
widths decrease by at most $0.09n+2e_n$ and $0.09qn+2e_{qn}$,
using the bound by twice the sum of the two coordinate squares
for a diagonal.  Take
\[
 m(N)/2>\max\{2(e_n+e_{qn}),\,0.15n(q+1)\}.
\]
All residual lines are ample on the special fiber and the scalar
shortening also has positive residual width.  Higher cohomology
vanishes on the special fiber of this abelian variety and hence on
the thickening by filtration.  The Koszul resolution thus expresses
the required sections as sums of global multiples of the three
equations, as in \cite[\S\,15.5, (15.8)]{II}.

On the full product let $K_0$ be the common kernel of the bracket and
the two diagonal shortenings, and $K_1$ the scalar kernel.  Dualizing
the preceding inclusion gives $K_0\subseteq K_1$ on the ordinary model.
Apply the first rule of this section to $K_0$ and $K_0\cap K_1$ on each
sector of $\mathcal D_q$.  Both lengths acquire the same auxiliary
factor, so $K_0/(K_0\cap K_1)$ has length zero on that sector
in the mixed product.
The alignments persist through shortening and reduction.
Tensor the bracket kernel on $\mathcal D_q$ with the reduction of
$J$.  The two diagonal conditions hold on this product.  Its
length is the bracket kernel length times $|J|$, and it lies in
the scalar kernel on the third factor tensored with the reductions
of the first two.  Cancelling their ranks proves the claim.
\end{proof}

\begin{proposition}\label{ds:support}
On each axis there is a unique point $P_*\in E(\Qbar)$ such that
\[
 B_M\subset J_{P_*}(2)\quad(M\gg1),\qquad
 T_b\subset J_{P_*}(2e_b)\quad(b\gg1).
\]
\end{proposition}

\begin{proof}
Fix one pencil $\varpi$ of degree $\delta_\varpi\in\{2,3\}$.
For a finite nonempty set $\mathcal P$ of sufficiently large primes
with $\kappa_q(\varpi)>0$ put
\[
 b_q=\left\lceil\frac{4n}{\rho\kappa_q(\varpi)}\right\rceil,\quad
 H_*=\prod_{q\in\mathcal P}(b_q q),\quad
 r_q=\frac{H_*}{b_q q},\quad
 J_*=\sum_{q\in\mathcal P}\frac{\log q}{b_q^2q}.
\]
We vary the congruence order with $q$.  There is a nonzero
homogeneous binary form $G$ of degree $H_*$ with integer
coefficients satisfying
\begin{equation}\label{ds:form}
 G\in(\Phi_q^{r_q},q^{r_q})\quad(q\in\mathcal P),\qquad
 \log\|G\|_{\mathrm{coeff}}\le2H_*J_*.
\end{equation}
Here the norm is the maximum absolute coefficient.  Modulo
$q^{r_q}$, multiplication by $\Phi_q^{r_q}$ from degree
$H_*-(q+1)r_q\ge0$ is injective because a leading coefficient is a
unit.  The congruence lattice at $q$ has index $q^{(q+1)r_q^2}$,
so the logarithm of the index of their intersection is at most
$2H_*^2J_*$.  The integral vectors in
$[0,\exp(2H_*J_*)]^{H_*+1}$ outnumber its cosets.  Take the
difference of two in the same coset.

Only now take $N$ sufficiently large for Lemma~\ref{ds:scalar}
at every prime of $\mathcal P$.  Write $m=m(N)$, $l=\lfloor m/2\rfloor$.
Starting with $B_N$, shorten repeatedly by
\[
 G(\varpi(z))^{k/(\delta_\varpi H_*)}.
\]
One step removes one unit of width.  Use the fixed integral pencil.
At infinity bound the norms of its sections by the largest bound
over the finitely many conjugates.  The coefficient estimate
\eqref{ds:form} and the $H_*+1$ monomials give a cost per step at
most $C_{E,F}+2J_*/\delta_\varpi\le C_{E,F}+J_*$, independently of the
chosen set.  For fixed $\mathcal P$ the exponent is integral at
all sufficiently divisible levels.

Suppose all of the first $l$ steps are generically injective on
the preceding images.  Take the saturated representatives $C_j$
of these images, including $C_0=B_N$.  At $q$ let $\lambda_{j,q}$
be the relative kernel length of $C_j\to C_{j+1}$ on the interval
of duration $\rho\log q$.  The two ranks agree, so this is also
the relative cokernel length.  The loss of degree inequality
\cite[(5.7)]{I} gives
\[
 \operatorname{slope}(C_{j+1})\ge
 \operatorname{slope}(C_j)-C_{E,F}-J_*
       +\rho\sum_{q\in\mathcal P}\lambda_{j,q}\log q.
\]
For any block of $b_qnq$ steps the sum of the $\lambda_{j,q}$ in
the block is at least $\kappa_q(\varpi)$.  Indeed, in the expansion
using \eqref{ds:form}, the exponents contributed by $\Phi_q$ and
$q$ add to at least
\[
 r_q\,\frac{b_q n q k}{\delta_\varpi H_*}=\frac{nk}{\delta_\varpi}.
\]
Every term surviving modulo $q^{\lceil\rho k\rceil}$ contains the
scalar power of Lemma~\ref{ds:scalar}.  The composite therefore
kills at least the stated fraction, as its final saturated image
still embeds on reduction.  The kernel length of a composite is
bounded above by the sum of the individual kernel lengths by
successively mapping to the kernel of the last arrow.

The initial slope is at least $-Rm$.  At the last step the minimum
of the form $m(Z-\mathcal A)^2-lZ^2$ is
$-ml\|\mu\|^2/(m-l)$, so the final slope is at most $m\|\mu\|^2$.
Count the complete blocks separately for each $q$.  If the
injectivity assumption held for arbitrarily large $N$, summing,
dividing by $l$ and letting $N$ tend to infinity would give
\begin{align}
 2(R+\|\mu\|^2)+C_{E,F}
 &\ge \sum_{q\in\mathcal P}
  \left(\frac{\rho\kappa_q(\varpi)}{nb_q}-\frac{1}{b_q^2}\right)
  \frac{\log q}{q} \notag\\
 &\ge 3J_*
 \ge\frac{3\rho^2}{25n^2}\sum_{q\in\mathcal P}
                \kappa_q(\varpi)^2\frac{\log q}{q}.
 \label{ds:loss}
\end{align}
Here $4n/(\rho\kappa_q(\varpi))\le b_q\le5n/(\rho\kappa_q(\varpi))$.
By \eqref{ds:divergence}, choose one finite $\mathcal P$ violating
\eqref{ds:loss} and then a large $N$ for which a first failure of
injectivity occurs.

Let $C\ne0$ be the generic kernel at that step on the preceding
image.  For the distinct geometric zeros $P_j$ of $G(\varpi)$ put
$r_j'=\ord_{P_j}(G(\varpi))/(\delta_\varpi H_*)$.  The sum of these depths
is one.  The ordinary restriction sequence for their divisor,
with positive residual degree, gives
$C\subset\bigoplus_j J_{P_j}(r_j')$ after transfer.  Indeed the
packet of depth $r$ at $P$ can be tested using two sections of
$3[O]$ with common divisor $[P]$, raised to the power $rk$.
After removing $rk[P]$ the pencil has no base point.  The
Koszul kernel has degree $(b-5r)k>0$ at width $b>5r$, proving
the packet description.  The restriction to any union of jets
of total depth less than the width is onto.  This gives directness
and permits the full diagram test \cite[\S\,15.2]{II}.

By Lemma~\ref{ds:pair}, $C\otimes B_M\subset J_\Delta(1)$ for
every sufficiently large $M$, since the earlier shortenings of
$B_N$ preserve alignment.  The point test of
\cite[\S\,15.2, (15.2)]{II} gives
\[
 \left(\bigoplus_j J_{P_j}(r_j')\otimes L_{m(M)}\right)
 \cap J_\Delta(1)
 \ \subseteq\ \bigoplus_j J_{P_j}(r_j')\otimes J_{P_j}(2).
\]
The test at depth $e$ uses a first jet divisor of
total depth at most $e$ and the diagonal of depth $e$.
Their intersection lies in the union of products of each first
jet with the second jet of depth $2e$ at the same point, by
addition of the first point ideal and the diagonal ideal.
When both widths exceed $10e$, subtracting both divisors leaves
an ample line, so the Koszul sequence and interpolation on these
products give the inclusion by duality.

Choose a fixed nonzero projection of $C$ to one summand, say at
$P_*$.  After projecting the second variable to its quotient by
$J_{P_*}(2)$ the product map vanishes.  Since ranks of tensor
images multiply, $B_M\subset J_{P_*}(2)$ for every sufficiently
large $M$.  Distinct packets of depth two are disjoint at width
greater than four.  Thus any other choice of the finite set,
pencil or auxiliary width leads to the same point by using a
common large $M$.  Finally fix any admissible $b$ with $e_b\ge2$
and then take $M=M(b)$ large enough for the preceding inclusion,
alignment with $T_b$ and $m(M)>10e_b$. Apply the point test
with the nonzero $B_M$ in the first position and $T_b$ in the
second, at depth $e_b$. This proves the assertion at that $b$.
In particular the original $n$ can be used, followed by $qn$
with its own choice of $M$. The projection of $C$ and its
point $P_*$ were fixed before either choice.
\end{proof}

\subsection{The field of the fixed point}

\begin{proposition}\label{ds:field}
For all sufficiently large $q$ the joint length satisfies
\begin{equation}\label{ds:exact}
 \kappa_q=\frac{g_q(F(P_*))}{[F(P_*):\Q]}.
\end{equation}
In particular $P_*\in E(F)$.
\end{proposition}

\begin{proof}
Fix a finite normal extension of $\Q$ containing the coordinates
of $P_*$, $F$, and the sections for the packet test.  Discard the
ramified primes, primes of bad reduction and primes at which the
pencils or the packet test degenerate.  This is a fixed finite
exceptional set.  Indeed the same two sections through $P_*$ of
$3[O]$ work at every width $b=n,qn$, raised to the power $2e_b k$.
After clearing denominators once, their residual pencil obtained
by removing $[P_*]$ is free of base points outside finitely many
places, by properness.  All these powers have zero budget there.
The primes in $\mathcal P$ used to produce $P_*$ need not avoid
this additional exceptional set.
The remaining Koszul degree is $(b-10e_b)k>0$.  Thus
Proposition~\ref{ds:support} places both reductions in the packets
at this single point, even as $q$ varies.

Work in a sector above a place of $F$ of degree one.  For one
pencil let $\alpha=\varpi(P_*)\in\mathbb P^1(\Qbar)$.  If
$\bar\alpha\in\mathbb P^1(\F_q)$, take a chart containing the
reduced value.  On the product of the two jets the bracket belongs
to $I_u+I_v^q+(q)$, where $I_u,I_v$ are the point ideals in
the low and high variables. In the chosen chart it is a unit
times $a(v)^q-a(u)$, up to sign. Write $c=a(P_*)$. Then
$c^q-c$ is divisible by $q$ at an unramified returning place,
and $a(v)^q-c^q\equiv(a(v)-c)^q\bmod q$. Thus it is the high
variable that gains a factor of $q$ in its order of vanishing.
The section in \eqref{ds:brackets} vanishes there because
\[
 2e_n k+2e_{qn} k/q+\lceil\rho k\rceil <0.03nk.
\]
If $\bar\alpha\notin\mathbb P^1(\F_q)$, the bracket is a unit on
this product of jets.  Multiplication is then an isomorphism on
the restricted lines.  Before and after shortening, the two
widths are at least $0.91n$ and $0.91qn$, respectively, so both
restriction maps onto the jets are surjective. Dualizing gives
injectivity on the packets. To transfer these assertions form
the common kernel $J$ of the two jet tests on each of the two
factors, four tests in all. Write $J'$ for its intersection
with both bracket kernels. This intersection has length $|J|$ or zero
on the ordinary diagram according as both values return or at
least one fails to return. These are lengths of kernels of
finite integral diagrams, so the comparison transfers by
\cite[\S\,9.3, source lines 44596--44621]{I}. Let $T^{\rm red}\subseteq J$
be the reduction of the saturated product $T_n\otimes T_{qn}$.
If both values return, $T^{\rm red}/(T^{\rm red}\cap J')$ embeds in $J/J'$
and hence has length zero. Otherwise $T^{\rm red}\cap J'$ has length zero as a
subobject of $J'$. Thus in the given
sector the common kernel has full length if both coordinates
return to $\mathbb P^1(\F_q)$, and zero length otherwise.

If $P_*=O$, both coordinates are already rational over $F$ and
every sector under consideration contributes.  Otherwise set
$M=F(P_*)$.  Outside finitely many more primes,
\[
 (\mathcal O_F\otimes\Z_q)[x(P_*),y(P_*)]
       =\mathcal O_M\otimes\Z_q.
\]
To see this, choose monomials in the two coordinates giving an
$F$-basis and exclude the denominators and the index of the
resulting full lattice.  Consequently the two coordinates reduce
to $\F_q$ together exactly at places of $M$ of degree one over
$q$.  Each such place lies above a degree one place of $F$.
Its sectors together have weight $1/[M:\Q]$ by the local degree
formula.  Summing these weights proves \eqref{ds:exact}.

Now multiply \eqref{ds:kappa} by $q^{-1-z}$, sum, and divide by
$\log(1/z)$.  The error tends to zero after this division, since
$1/\log q\to0$ and \eqref{ds:prime-average} applies to $\Q$.
By \eqref{ds:prime-average} for $F$ and $F(P_*)$ we obtain
\[
 \frac{1}{[F(P_*):\Q]}\ge\frac{0.995}{d}.
\]
The positive integer $[F(P_*):F]$ is less than two.  In applying
the average, the point was fixed before the primes were varied.
\end{proof}

\subsection{A uniform cost for integer relations}

Restore the indices and write $P_i$ for the point on axis $i$.
Suppose $\sum_i v_iP_i=O$ with $0\ne v\in\Z^A$.
For each axis choose $B_i=B_{i,N_i}$ of width $m_i=m_i(N_i)$
with $m_i>10$ and $B_i\subset J_{P_i}(2)$.  Put
\[
 B=\bigotimes_i B_i,\quad
 Q=\sum_i m_i(Z_i-\mathcal A_i)^2,\quad
 s=\sum_i v_i z_i,\quad S_h=h\Bigl(\sum_i v_i Z_i\Bigr)^2.
\]
Here $h$ is an integer with $h>2A$ and
$h\sum_i v_i^2/m_i\le1/4$.  The marker block of $Q-3S_h$
dominates one quarter of that of $Q$ by weighted Cauchy--Schwarz.
We use the two columns of \cite[\S\,15.8, (15.13)--(15.15)]{II}
and check the bound over $F$ uniformly in the coefficients.

\begin{lemma}\label{ds:columns}
There is an integral arrow, injective on the generic fiber,
\[
 B\longrightarrow\mathcal L[Q+S_h](C_{E,F}h)
\]
with the twist at infinity and $C_{E,F}$ independent of $v,h$ and
the widths.
\end{lemma}

\begin{proof}
Use a separate auxiliary copy for each axis of $B$.
The natural tensor identification on split forms
\cite[source lines 44580--44594]{I} identifies the product
with the diagonal data for $Q$. When passing to the mixed
forms we use joint semistability for these copies with their
actual real Gram matrix, including repetitions of an axis
\cite[source lines 44596--44602]{I}.
Use the degree two pencil $(X_0:X_1)$ over $F$ for the quotient
by negation, with $\operatorname{div}X_0=2[O]$.  Scale the sections
together to have norm at most one at finite places.  Shortening by
\[
 U_0=X_0(s)^{hk/2},\qquad U_1=X_1(s)^{hk/2}
\]
gives a column $C:\mathcal L[Q+S_h]\to\mathcal L[Q]^{\oplus2}$
on generic fibers.  Its image contains $(0,B)$.  Indeed on the
product of jets of depths $2k$ in ordinary coordinates the first
section vanishes, since $s$ maps the centers to $O$ and $hk>2Ak$.
The second section trivializes its restricted line.  To lift a
functional on the jets, restrict a section of the larger line and
divide by $U_1$ there before applying the functional.  This proves
the image inclusion for the full product of packets.  Test the
packets by the two sections at each point.  More precisely, let
$J$ be the full product of packets and consider the projection
\[
 \{(x,y):x\in J,\ Cy=(0,x)\}\longrightarrow J,\qquad (x,y)\mapsto x.
\]
The ordinary calculation gives the same rank for this projection
and for $J$.  The mixed rank rule preserves the equality, since
both ranks acquire the same auxiliary factor.  Thus the projection
is onto at the generic point, and we can restrict to $B\subseteq J$.

The column $M$ given by $X_j([D]s)^h$, $j=0,1$, is an integral
embedding
\[
 M:\mathcal L[Q+S_h]\longrightarrow
                   \mathcal L[Q-S_h]^{\oplus2}
\]
with bundle cokernel.  These are fixed sections in the
marker variables for fixed $h,v$.  The pencil has no common zero,
and the marker blocks of $Q+S_h,Q-S_h,Q-3S_h$ are positive
definite.  The exact section functor applied to the pencil
sequence gives the assertion \cite[Theorem~8.7 and \S\,9.3]{I},
\cite[source lines 61866--61871]{II}.
We next factor a scalar multiple of $M$ through $C$.

First work on a single copy of $E$.  At a place $\lambda$ of $F$
take $0<b_\lambda\le M_\lambda$ such that
\[
 b_\lambda\le\max_j\|X_j(y)\|_\lambda\le M_\lambda
              \qquad(y\in E^{\mathrm{an}}_\lambda).
\]
These bounds follow from compactness and the absence of common
zeros, with $M_\lambda\le1$ at finite places and
$b_\lambda=M_\lambda=1$ off a fixed finite set by good integral
models.  They hold after extension to a completed algebraic
closure.  Multiplication by $D$ descends to a map of degree $k$
on the quotient by negation.  Thus there are homogeneous
polynomials $G_{j,D}$ over $F$ of degree $hk$ with
\[
 X_j([D]y)^h=G_{j,D}(X_0(y),X_1(y)).
\]
The polynomials include the common scalar needed for the
rigidified identification of the two line bundles.  For
$\max(|u_0|_\lambda,|u_1|_\lambda)=1$ choose $y$ mapping to
$(u_0:u_1)$.  The rigidified multiplication isomorphism preserves
the canonical metric, so homogeneity gives
\[
 |G_{j,D}(u_0,u_1)|_\lambda\le
                M_\lambda^h b_\lambda^{-hk}.
\]
This bounds every coefficient by the Cauchy estimate at infinity
and the Gauss norm at finite places.  Normalize absolute values
to extend those of $\Q$.  Put
$C_\lambda=\log^+ M_\lambda+\log^+(1/b_\lambda)$ and take
\[
 c_D=\prod_l l^{\,\lceil hk\max_{\lambda\mid l}C_\lambda/\log l\rceil}
\]
over the fixed exceptional rational primes.  Then both
$c_DG_{j,D}$ have integral coefficients at every finite place,
$\log c_D=O_{E,F}(hk)$, and $c_D$ and its inverse have bounded
normalized budgets for fixed $h$.  The associated scalar is
invertible on generic fibers \cite[\S\,5.8]{I}.

In each monomial of $c_DG_{j,D}$ remove a power $hk/2$ of one
variable whose exponent is at least $hk/2$, assigning a tie to
the first variable.  After substitution this yields
\[
 c_D X_j([D]s)^h=H_{j0}U_0+H_{j1}U_1.
\]
The four remaining polynomials have degree $hk/2$, finite norms
at most one after evaluation, and archimedean logarithmic norms
$O_{E,F}(hk)$, including the number of terms.  These bounds were
obtained on one curve.  Pullback along $s:E^A\to E$ with the
pullback metric preserves them for every $v$.

Dual multiplication gives a matrix
$H:\mathcal L[Q]^{\oplus2}\to
\mathcal L[Q-S_h]^{\oplus2}(C_{E,F}h)$ satisfying
$HC=M(c_D\,\id)$ generically, by naturality of the mixed maps.
Hence $H$ is injective on the generic image of $C$.  Apply $H$
to $(0,B)$ and then pass to the twisted cokernel of $M$.
This composite vanishes generically and therefore integrally
since that cokernel is a bundle.  The resulting factorization
through the twisted source of $M$ gives the required arrow.
\end{proof}

\begin{theorem}\label{ds:lower}
Under the hypotheses of
Propositions~\ref{mk:families},~\ref{mk:bands},~\ref{mk:return}
and~\ref{mk:alignment}, one has
\[
                         A\le\rank E(F).
\]
\end{theorem}

\begin{proof}
For $A>0$, Propositions~\ref{ds:support} and~\ref{ds:field} give
$P_1,\ldots,P_A\in E(F)$.  A nonzero integral relation modulo
torsion would give a nonzero relation $\sum_i v_iP_i=O$ after
multiplication by the order of the torsion point.  Fix this $v$,
put $V_R=\sum_i R_i v_i^2$ and take
\[
 N_i=\lceil L/R_i\rceil,\qquad
 m_i=m_i(N_i),\qquad h=\lfloor L/(4V_R)\rfloor.
\]
For all sufficiently large $L$ these choices satisfy the
conditions of Lemma~\ref{ds:columns}, since $m_i>N_i$ and the
packets have fixed depth two.  Write $T=\sum_i v_i\mu_i$ and
$u=\sum_i v_i^2/m_i$.  At prescribed displacement
$Y=\sum_i v_i(Z_i-\mu_i)$ the minimum of $Q$ is $\|Y\|^2/u$,
attained at $Z_i-\mu_i=v_iY/(m_i u)$.  Thus
\[
 \min_Z(Q+S_h)(Z,\mu)
   =\min_Y\bigl(\|Y\|^2/u+h\|Y+T\|^2\bigr)
   =\frac{h\|T\|^2}{1+hu}\ge\frac45 h\|T\|^2.
\]
The slope lower bounds on the factors of $B$, the integral arrow
and joint semistability give
\[
 -2A\beta L-O(1)\le\operatorname{slope}(B)
                      \le-\tfrac45 h\|T\|^2+C_{E,F}h.
\]
Divide by $h$ and let $L$ tend to infinity, so $L/h\to4V_R$.
This yields $\|T\|^2\le10A\beta V_R+5C_{E,F}/4$.  Apply the
same argument for each positive integer multiple of $v$, choosing
the widths anew.  The points and the constant remain fixed.
Divide by the square of the multiplier and let it grow to get
\[
 \left\|\sum_i v_i\mu_i\right\|^2\le 10A\beta V_R.
\]
The joint real Gram matrix gives $\sum_i c_i^2v_i^2>200A V_R$
for the left hand side, a contradiction.  The points are
independent modulo torsion.  The case $A=0$ is immediate.
\end{proof}

\section{A criterion using only residue field point counts}\label{sec:consequences}

There is a way to test the passage to the centre independently of
the constructions with arithmetic degrees. The test uses good
reductions over their own residue fields. The rate in the test is
essential. Existence of a limit on the real axis would give less
information.

Let $S_F$ be a finite set of finite places containing every place
of bad reduction. For a place outside $S_F$ put $q_v=Nv$ and
$b_v=\#E_v(\kappa(v))-q_v-1$. For $n\ge1$ define the finite sum
\begin{equation}\label{ct:sum}
 R_n=\frac1{n!}
   \sum_{\substack{v\notin S_F\\ n/4\le\log q_v\le 8n}}
   (\log q_v)^{n+1}
   \left(\frac{b_v}{q_v^2}+2^n\frac{2q_v-b_v^2}{q_v^4}\right).
\end{equation}
Places with equal norm are counted separately.

\begin{theorem}\label{ct:criterion}
Suppose the Euler product of $E/F$ has a holomorphic continuation
without zeros to $\Re s>1$. Let $m$ be a nonnegative integer.
The following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item The continuation extends holomorphically to a neighbourhood
 of $1$, with order $m$ there.
 \item For some $0<\rho<1$ one has $R_n=m+O(\rho^n)$.
\end{enumerate}
In particular, under the hypotheses of Theorem~\ref{thm:rank},
$R_n$ tends exponentially to $\rank E(F)$.
\end{theorem}

\begin{proof}
Write $L_*$ for the Euler product with $S_F$ removed and set
$D(z)=L_*'(1+z)/L_*(1+z)$. The removed factors are holomorphic
and nonzero near the real segment $[1,2]$. Put
\[
 b_{v,j}=\frac{q_v^j+1-\#E_v(\F_{q_v^j})}{q_v^{j/2}},
 \qquad |b_{v,j}|\le2.
\]
Absolute convergence for $|u|<1/2$ gives
\begin{equation}\label{ct:full}
 \begin{aligned}
 D(1-u)&=\sum_{n\ge0}Z_n^*u^n,\\
 Z_n^*&=-\frac1{n!}
  \sum_{v\notin S_F,\, j\ge1}
     (\log q_v)b_{v,j}\,q_v^{-3j/2}(j\log q_v)^n .
 \end{aligned}
\end{equation}
The $j=1$ and $j=2$ terms are exactly the two summands of
\eqref{ct:sum} before truncation, because
$b_{v,1}=-b_v/\sqrt{q_v}$ and $b_{v,2}=b_v^2/q_v-2$.
We claim the uniform estimate
\begin{equation}\label{ct:error}
             Z_n^*=R_n+O_F((9/10)^n).
\end{equation}

On $|u|\le9/8$ the terms with $j\ge3$ have absolute sum at most
\[
 2\sum_{v\notin S_F}\sum_{j\ge3}(\log q_v)q_v^{-3j/8}<\infty .
\]
Cauchy's estimate bounds their $n$th coefficient by $O_F((8/9)^n)$.
For $j=1,2$ put
$t=j\log q_v$. If $t>8n$, write
$q_v^{-3j/2}=q_v^{-17j/16}e^{-7t/16}$. The function
$t^ne^{-7t/16}$ is decreasing there, and $n!\ge(n/e)^n$.
The upper tails in question are bounded by
\[
 2(8e^{-5/2})^n\sum_v\sum_{j=1}^2(\log q_v)q_v^{-17j/16}.
\]
This also bounds the tail $t>16n$ needed for $j=2$.
For $j=1$ and $t<n/4$ use $(e/4)^n$ times
$2\sum_v(\log q_v)q_v^{-3/2}$. For $j=2$ and $t<n/2$, write
$q_v^{-3}=q_v^{-5/4}e^{-7t/8}$. Now $t^ne^{-7t/8}$ is increasing,
so this tail is bounded by
\[
 2(e^{9/16}/2)^n\sum_v(\log q_v)q_v^{-5/4}.
\]
All the geometric bases are less than $9/10$ and the displayed
prime sums converge by grouping above rational primes.
This proves \eqref{ct:error}.

The series with coefficients $Z_n^*-m$ is the Taylor expansion of
\[
             D(1-u)-\frac m{1-u}
\]
By hypothesis this function is holomorphic in the open half-plane
$\Re u<1$. The closed unit disc touches the boundary
only at $u=1$. Thus regularity there gives a neighbourhood of the
whole closed disc and hence a Taylor radius greater than one.
Conversely, a radius greater than one supplies the required germ
at $u=1$. The root test and \eqref{ct:error} make this radius
condition equivalent to (ii). Regularity of $D(z)-m/z$ at zero
is equivalent to (i): integrate the regular part and fix the
multiplicative constant on the right. This last implication uses
$m\in\Z_{\ge0}$.
\end{proof}

\begin{remark}
The implication from (ii) to a continuation along the real segment
from $2$ to $1$ uses only absolute convergence at the starting end.
The Taylor series itself supplies the required path. The constant
$9/10$ in \eqref{ct:error} controls truncation and omission of higher
powers. The radius after subtracting the pole can depend on $E/F$,
so the argument gives no uniform index at which rounding recovers
the rank.
\end{remark}

There is also an exact identity for the analytic leading coefficient.
With the hypotheses of Theorem~\ref{ct:criterion} and either of its
equivalent conclusions,
\begin{equation}\label{ct:leading}
 \log\!\left(\lim_{x\downarrow0}x^{-m}L_*(1+x)\right)
    =\log L_*(2)-\sum_{n\ge0}\frac{Z_n^*-m}{n+1}.
\end{equation}
The Euler product is positive on the initial real half-line and
the continuation has no zeros on $(1,\infty)$, so the real logarithm
is unambiguous. Integrate the Taylor series on $0\le u\le1$,
where the regular remainder converges absolutely and uniformly.
The full coefficients in \eqref{ct:full} are essential in this
identity. To recover the leading coefficient of the full $L$-function,
restore the omitted local values at $1$. Equation~\eqref{ct:leading}
does not evaluate this coefficient in terms of periods, the regulator
and the Tate--Shafarevich group.

\subsection{A finite sum for the leading coefficient}\label{ct:finite}

One can truncate at a common height after integrating. This avoids
a separate correction for each Taylor coefficient. Put
\[
 H_N=\sum_{k=1}^N\frac1k,\qquad e_N(t)=\sum_{k=0}^N\frac{t^k}{k!},
 \qquad
 B_N=\sum_{\substack{v\notin S_F,\ j\ge1\\ j\log q_v\le8N}}
       \frac{b_{v,j}\,e_N(j\log q_v)}{j q_v^{3j/2}} .
\]
The recurrence $b_{v,0}=2$, $b_{v,1}=-b_v/\sqrt{q_v}$,
$b_{v,j+1}=b_{v,1}b_{v,j}-b_{v,j-1}$ computes every term from
the point count over $\kappa(v)$.

\begin{corollary}\label{ct:finite-criterion}
Assume the continuation without zeros in Theorem~\ref{ct:criterion}.
For an integer $m\ge0$ and a real number $c>0$, the expansion
\[
                    L_*(1+z)=c z^m+O(z^{m+1})
\]
as a holomorphic germ is equivalent to
\begin{equation}\label{ct:finite-order}
                B_N+mH_N=\log c+O(\theta^N)
                \quad\text{for some }0<\theta<1 .
\end{equation}
When the germ exists, one also has, for some $0<\theta'<1$,
\[
              \exp(B_N+R_NH_N)=c\big(1+O((\theta')^N)\big).
\]
In particular the expression on the left requires no prior value
for $m$.
\end{corollary}

\begin{proof}
Let $B_N^\infty$ denote the same sum without the upper cutoff.
Expanding $e_N$ at each place and using \eqref{ct:full} gives
\begin{equation}\label{ct:finite-Taylor}
 B_N^\infty+mH_N
    =\log L_*(2)-\sum_{n=0}^{N-1}\frac{Z_n^*-m}{n+1}.
\end{equation}
All the series at fixed $N$ converge absolutely. For $t>8N$,
successive terms in $e_N(t)$ read backwards have ratio at most
$1/8$. Hence
\[
 e_N(t)e^{-7t/16}
 \le \frac87\frac{t^N}{N!}e^{-7t/16}
 \le \frac87(8e^{-5/2})^N .
\]
The last inequality uses monotonicity for $t\ge8N$. It follows that
\[
 |B_N^\infty-B_N|
 \le \frac{16}7(8e^{-5/2})^N
          \sum_{v\notin S_F}\sum_{j\ge1}\frac{q_v^{-17j/16}}{j}.
\]
The sum is bounded in terms of $F$. If the germ exists,
\eqref{ct:leading} and the exponential decay of $Z_n^*-m$ now
give \eqref{ct:finite-order}. Theorem~\ref{ct:criterion} permits
the replacement of $m$ by $R_N$, increasing the geometric base
slightly to absorb $H_N$.

Conversely, \eqref{ct:finite-order} holds with $B_N^\infty$ in
place of $B_N$ after increasing the base if necessary. Subtract
\eqref{ct:finite-Taylor} at $N$ from its value at $N+1$.
The difference is $-(Z_N^*-m)/(N+1)$, so $Z_N^*-m$ decays
exponentially. By \eqref{ct:error} and Theorem~\ref{ct:criterion}
there is a holomorphic germ of order $m$. Its leading coefficient
is $c$ by \eqref{ct:leading}.
\end{proof}

One can also test for a regular logarithmic derivative without
guessing the residue. Put $U_N=B_N+H_NR_N$.

\begin{corollary}\label{ct:real-residue}
Assume $L(E/F,s)$ is holomorphic without zeros on $\Re s>1$.
The sequence $U_N$ converges exponentially to a real number $u_0$
if and only if, on the right half of a disc about zero,
\begin{equation}\label{ct:real-germ}
 L_*(1+z)=z^a\exp G(z),\qquad
       a\in\R,\quad G\text{ holomorphic on the disc},\quad G(0)=u_0,
\end{equation}
where $\log z$ is real on the positive axis.
In this case $R_N$ converges exponentially to $a$. The germ
extends holomorphically across zero if and only if
$\operatorname{dist}(R_N,\Z_{\ge0})\to0$.
\end{corollary}

\begin{proof}
For the untruncated expression \eqref{ct:finite-Taylor} gives
$B_{N+1}^\infty-B_N^\infty=-Z_N^*/(N+1)$. Thus \eqref{ct:error}
and the cutoff estimate imply
\[
       U_{N+1}-U_N
       =H_{N+1}(R_{N+1}-R_N)+O_F((9/10)^N).
\]
If $U_N$ converges exponentially, the increments of $R_N$ decay
exponentially, giving the asserted real limit $a$ with the same
type of error. Now the power series with coefficients $Z_n^*-a$
has radius greater than one. Integration as in
\eqref{ct:leading}, using the real logarithm on the positive axis,
gives \eqref{ct:real-germ} since $H_N(R_N-a)\to0$.
Conversely \eqref{ct:real-germ} makes $D(z)-a/z$ regular at zero.
The closed disc argument in Theorem~\ref{ct:criterion} gives
exponential decay of $Z_n^*-a$, hence also of $R_n-a$.
Equation~\eqref{ct:finite-Taylor} with $a$ in place of $m$ then
gives the claimed limit of $U_N$. Finally the residue at zero
of the logarithmic derivative of a nonzero holomorphic germ
is its order. Thus holomorphy is equivalent to $a\in\Z_{\ge0}$,
which is equivalent to the distance condition.
\end{proof}

\begin{example}\label{ct:local-five}
Consider the change in the last two sums on restoring the
two places over $5$ in Example~\ref{loc:example}. Their contribution
to $R_N$ is exactly zero for $N\ge13$, since $4\log25<13$.
Their contribution to $B_N$ tends to
\[
 -\log\big((1-2/5+1/5)(1+6/25+1/25)\big)=\log(125/128).
\]
Indeed, for either pair $(q,a)=(5,2),(25,-6)$ take $t_0=2$,
$t_1=a$ and $t_{j+1}=a t_j-q t_{j-1}$. Its contribution is
\[
         \sum_{j\log q\le8N}\frac{t_j}{j q^{2j}}e_N(j\log q).
\]
As $N\to\infty$, the summands tend to $t_j/(j q^j)$ and are
bounded in absolute value by $2q^{-j/2}/j$. Summing gives
the logarithm of the local factor at the centre. Thus the
same finite change of places that disappears from the order
calculation persists in the leading coefficient.
\end{example}

\appendix
\section{A second convolution estimate by logarithmic averaging}\label{la:sub}

We give an alternative way of obtaining
Theorem~\ref{den:germ}. It uses the width identities
\eqref{cv:loss}--\eqref{cv:hom}, the inner approximation
\eqref{cv:inner} and the column arguments from
Section~\ref{cv:project} through \eqref{cv:early}. In particular
one can pass directly from the two width identities to the
column projection, without the triangle comparison of
Lemma~\ref{cv:secant}. We use the same projection twice, first
to bound its rank at finite widths and then to bound its degree.
In both calculations we keep the product of the two widths
fixed during an average. The conclusion here concerns the
logarithmic derivative. The determinant argument in
Section~\ref{sec:integrality} still uses Lemma~\ref{cv:secant}.

Keep the profile class of Proposition~\ref{cv:bounds}. For a bounded
continuous function set $\mathsf A_T f=T^{-1}\int_0^T f(u)\,du$ and put
\[
 j_P(D)=\limsup_{T\to\infty}\mathsf A_T
       \ell_P(e^u,De^{-u}),\qquad
 \mathcal J(P)=\sup_{D>0} j_P(D).
\]
The average of $\ell_P(ae^u,be^{-u})$ for $a,b>0$ has upper limit $j_P(ab)$.
Indeed a shift by $\log a$ costs at most $2H(P)|\log a|/T$.
Thus $0\le\mathcal J(P)\le H(P)$, and \eqref{cv:hom} gives
$\mathcal J(cP)=c^2\mathcal J(P)$ for $c>0$.

\begin{proposition}\label{la:bounds}
For the profiles of Proposition~\ref{cv:bounds}, $v>0$, $c_i\ge0$
and $\sum_i c_i=1$, we have
\begin{equation}\label{la:three}
 \begin{aligned}
 \mathcal J\Big(\sum_i c_i P_i\Big)&\le\sum_i c_i\mathcal J(P_i),\\
 \mathcal J(P\star Q)&\le\mathcal J(P)H(Q),\\
 H(P\star Q)&\le M(q+v)\mathcal J(\check P)
                +H(P)\big[H(Q)-E(\check Q,v)\big].
 \end{aligned}
\end{equation}
\end{proposition}

We prove these estimates using the rank and the degree of
\eqref{cv:image}. We may suppose $P,Q$ are nonzero. The proof uses
ordinary sections, with the degree comparison and rank estimates of
Subsections~\ref{cv:project}--\ref{cv:finish} up to \eqref{cv:early}.

\paragraph{The rank at a finite row width.}
Use $b=M+\delta$, $N_s$, $a$, $c_s$, $Y$ as in
Sections~\ref{cv:project} and~\ref{cv:occupancy}. Let $s>a$ and set
\[
 f=\ell_P(s,b),\qquad \Delta=\ell_P(s,b)-\ell_P(s,\delta).
\]
We claim that for $x>f,\ y>0$,
\begin{equation}\label{la:finite}
                     \ell_C(x,y)\le xY+y\Delta .
\end{equation}
For $y\ge Y$ set $t=p+x/M$ and $\beta=(y-Y)/M$. The proof of
Lemma~\ref{cv:upper} gives
\begin{equation}\label{la:weight}
 \limsup_n\frac{\deg I_n+n\beta|I_n|}{n^2 M^{n-2}}
                         \le \mathcal V(C,x,y).
\end{equation}
In \eqref{cv:strip} and the estimate following \eqref{cv:keyinc}
the two discarded terms increase by at most
$n\beta w(|E_n^-|+|B_n|)=o(n^2 M^n)$. In the remaining capacity
replace $S_n$ by $S_n+n\beta$, hence $a_U$ by $a_U+\beta$.
The second effective width becomes $Y+M\beta$.

For the lower bound on rank translate $\mathcal B$ towards frequency
zero, leaving $\mathcal A$ fixed. Denote the clear limit in a strong
extension by $\mathcal B^0$. At each fixed $n$ this preserves the
rank of the projection of $D_n$, since $D_n$ is clear and the
projection kernel is the sum of the translated cylinders.
Put $L=\mathcal A\cap\mathcal B^0$ and
$D=N_s/(N_s\cap\mathcal B^0)$ with its actual quotient structure.
By \cite[(10.8)]{I} translating either member gives the same infimum
of intersection ranks, by inversion of the translating element.
Thus Lemma~\ref{cv:full} gives $|D|=M$.
As in the proof of that lemma, preservation of intersections by
sections and deletion of mass $M$ give
$\mathcal H(L,p+s)=\mathcal V(P,s,\delta)$.
Subtract the value of the objective $\deg+(p+s)|\cdot|$ on
$L\cap N_s$ from its maximum on $\mathcal A$, attained on $N_s$.
It follows that
\begin{equation}\label{la:actual}
 \deg D+(p+s)M\ge
  \mathcal V(P,s,b)-\mathcal V(P,s,\delta)=sM-\Delta .
\end{equation}

Choose $0=s_0<s_1<\cdots<s_l=s$. For $i\ge1$ write
$A_i=N_{s_i}$, let $D_i$ be its actual image in $D$ and set
$A_0=D_0=0$. Define a random variable $Z$ supported on
$s_1,\ldots,s_l$ by the tail probabilities, for $0\le i\le l$,
\[
 \Pr(Z>s_i)=\min(1,(|A_l|-|A_i|)/M).
\]
Indeed $D/D_i$ is a quotient of the bundle $A_l/A_i$.
By \eqref{cv:cfunction}, as the mesh tends to zero,
\[
 M\E Z\longrightarrow\int_0^s\min(M,c_u-c_s)\,du
       \le \ell_P(s,b)-s c_s.
\]
Fix a finite list and $\tau_0$ with $\E Z<\tau_0<x/M$.

\paragraph{Controlling the integral images.}
At budget $z$ take the sum of rectangles of total price at most $z$
in each of three filtrations, using $A_i$, $D_i$, and the saturations
$S_i$ of $D_i$ in $D$, respectively. Denote the sums at length $n$
by $W_n(z),V_n(z),E_n(z)$. At length zero all three are the unit for
$z\ge0$ and zero otherwise. The product grid makes the first and
third sums saturated. The middle one is the actual image of the first
and has the generic fibre of the third. Write
\[
 R_i=S_i/S_{i-1},\quad r_i=|R_i|,\quad
 B_i=\operatorname{im}(D_i\to R_i),\quad T_i=R_i/B_i,\quad
 C_0=\sum_i\deg T_i .
\]
Here $\deg$ on torsion is its length. The probability law assigning
mass $r_i/M$ to $s_i$ is dominated in its upper tails by the law of
$Z$, since $M-|S_i|\le |A_l|-|A_i|$.

For independent copies $Z_i$ put $p_k(z)=\Pr(\sum_{i=1}^k Z_i>z)$.
For every torsion object $T'$,
\[
 \deg\operatorname{coker}\big(T'\otimes V_k(z)\to
             T'\otimes D^{\otimes k}\big)
          \le (\deg T')M^k p_k(z).
\]
To see this, filter $T'\otimes D$ by the images of $T'\otimes D_i$.
The remaining length after step $i$ is at most
$(\deg T')(|A_l|-|A_i|)$ by right exactness and \cite[(5.1)]{I}.
Tensor this filtration first with the bundle
$D^{\otimes(k-1)}$, which preserves exactness. Right exactness
then gives a surjection onto the corresponding quotient after
passing from $T'\otimes D_i$ to its grade $U_i$.
In that grade the image contains the image of
$U_i\otimes V_{k-1}(z-s_i)$ in $U_i\otimes D^{\otimes(k-1)}$.
Induct on $k$ and use the same tail domination with the normalized
grade lengths as probabilities.

Set $f_n(z)=\deg(E_n(z)/V_n(z))$. In the first position the grade
$R_i\otimes E_{n-1}(z-s_i)$ of $E_n(z)$ receives both
\[
 B_i\otimes V_{n-1}(z-s_i),\qquad
 R_i\otimes V_{n-1}(z-s_l)
\]
from $V_n(z)$, the latter using $S_i\subseteq D_l=D$.
Inside $B_i\otimes E_{n-1}(z-s_i)$ the loss is at most
$r_i f_{n-1}(z-s_i)$. Outside, apply the torsion estimate to $T_i$.
Indeed $T_i\otimes E_{n-1}(z-s_i)$ embeds in
$T_i\otimes D^{\otimes(n-1)}$ by saturation and
\cite[\S5.1, line 31290]{I}. Consequently
\[
 \begin{aligned}
 f_n(z)&\le\sum_i r_i f_{n-1}(z-s_i)+C_0M^{n-1}p_{n-1}(z-s_l)\\
       &\le n C_0M^{n-1}p_{n-1}(z-s_l).
 \end{aligned}
\]
The second inequality follows by induction and tail domination.
At $z=n\tau_0$ the excluded grid cells have total rank $o(M^n)$ by the
law of large numbers. Each has absolute degree bounded by a constant
times $n$ times its rank, by finiteness of the list. Hence, suppressing
the budget,
\begin{equation}\label{la:grid}
 |V_n|=M^n-o(M^n),\qquad
 \deg V_n=nM^{n-1}\deg D+o(nM^n).
\end{equation}

Let $J_n=\ker(W_n\to V_n)$ and $L_i=A_i\cap\mathcal B^0$.
The minimum slope of $W_n$ is at least $-n(p+\tau_0)$ by the rectangle
bounds and the surjection from their direct sum. For $v>0$ write
$k_i(v)=\sigma_{L_i}((-\infty,-v))$ and $k=\sum_i k_i$.
In every admissible rectangle replace one factor $A_i$ by
$(L_i)_{\ge-v}$. The saturated sum of all such rectangles is inside
$J_n$ and has slopes at least $-n(p+\tau_0)-v$. Modulo that sum, adjoin
the original rectangles in an order respecting the product order.
At a position of index $i$, the preceding step and the replacement
kill $A_{i-1}+(L_i)_{\ge-v}$, leaving rank at most $r_i+k_i(v)$
since $|A_i/(A_{i-1}+L_i)|=r_i$ generically.
Subtracting the grid ranks of $V_n$ word by word and extending the
nonnegative differences to all words bounds the remaining kernel
rank by $(M+k(v))^n-M^n$. For $\epsilon=t-p-\tau_0>0$ this gives
\[
 \mathcal N(J_n,nt)\le n(M+k(n\epsilon))^{n-1}
          \int_{n\epsilon}^{\infty} k(v)\,dv=o(nM^n),
\]
since $k$ is integrable and decreasing.
The kernel of the tensor projection with $\mathcal B^0$ is clear,
so on $\Gamma_{nt}(W_n)$ its kernel is $\Gamma_{nt}(J_n)$. Thus
\[
 |I_n|\ge\mathcal H(W_n,nt)-\mathcal H(J_n,nt)
        =nt|V_n|+\deg V_n-\mathcal N(J_n,nt).
\]
Equations \eqref{la:actual} and \eqref{la:grid} give
$\liminf_n |I_n|/(n M^{n-1})\ge x-\Delta$.
The original $I_n$ receives a generically surjective integral map
from a clear source, so $\deg I_n\ge0$. By \eqref{la:weight},
$\mathcal V(C,x,y)\ge (x-\Delta)(y-Y)$ for $y\ge Y$.
For $y<Y$ use $\ell_C(x,y)\le xy$. This proves \eqref{la:finite}.

\paragraph{Averaging the rank estimate.}
Fix $r,\gamma,D>0$ and $h$ with $hr>H(P)$. Put $\lambda=e^{u/2}$.
In \eqref{la:finite} use
\[
 P'=\lambda P,\quad Q'=Q/\lambda,\quad
 \delta'=r/\lambda,\quad s'=h\lambda^3 .
\]
Then $C'=C$ and $s'\delta'>H(P')$, so the required volume is positive.
With $b_+(h,u)=\ell_P(he^u,(M+r)e^{-u})$ and
$b_-(h,u)=\ell_P(he^u,re^{-u})$, one has
\[
 f'=\lambda^2 b_+,\quad \Delta'=\lambda^2(b_+-b_-),\quad
 Y'=\lambda^{-2}\{rq+E(Q,\lambda^2m+r)\}.
\]
Increase the first width from $\gamma e^u$ to
$(\gamma+b_+)e^u>f'$ and retain the second width. By monotonicity,
\[
 \ell_C(\gamma e^u,D e^{-u}/\gamma)
 \le (\gamma+b_+)(rq+H(Q))+(D/\gamma)(b_+-b_-).
\]
To control the difference before taking upper limits, average this
inequality over $h_j=h((M+r)/r)^j$, $0\le j<N$. The functions
$b_+(h_j,\cdot)$ and $b_-(h_{j+1},\cdot)$ differ by a fixed shift.
Their averages over $[0,T]$ differ by $O(1/T)$. Thus the mean of
the differences is at most $H(P)/N+O(1/T)$ after telescoping.
For fixed $N$, letting $T\to\infty$ yields
\[
 j_C(D)\le(\gamma+\mathcal J(P))(rq+H(Q))
                      +D H(P)/(\gamma N).
\]
Let $N\to\infty$, then $\gamma,r\downarrow0$, and take the supremum
over $D$. This proves the second inequality of \eqref{la:three}.

\paragraph{Averaging the degree estimate.}
For $L>H(P)$, $Ma<L<x$ and $0<y\le Y$, we first obtain
\begin{equation}\label{la:degree}
 \begin{aligned}
 \ell_C(x,y)\le{}& x(Y-V)+M(q+v)\ell_P(L/M,b)\\
                 &+MH(P)H(Q)/\delta
                      +L\big[E(Q,\delta)-\ell_Q(v,\delta)\big].
 \end{aligned}
\end{equation}
Indeed $L_*\le E(P,b)<L$. Set $t=p+x/M$, $\rho=n\epsilon$.
By \eqref{cv:upperformula}, \eqref{cv:reverseformula} and Fatou's
lemma, using $|I_n|\le nt M^n$,
\[
 \mathcal V(C,x,Y)\ge
    \int_0^x\liminf_n\frac{r_n(z)}{nM^{n-1}}\,dz-\epsilon tM^2 .
\]
Use \eqref{cv:early} on $(Ma,L)$ and \eqref{cv:late} on $(L,x)$,
then send $\epsilon\downarrow0$. Subtract from $xY$ and use
$\ell_C(x,y)\le\ell_C(x,Y)$. The terms involving $a$ satisfy
\[
 Ma\delta q+(q+v)\int_{Ma}^L c_{z/M}\,dz
 \le M(q+v)\ell_P(L/M,b),\qquad
 Ma E(Q,\delta)\le MH(P)H(Q)/\delta ,
\]
since $\ell_P(a,b)\ge a\delta$ and $a\delta\le H(P)$.
This proves \eqref{la:degree}.

Fix $x,y,v>0$, $L>H(P)$ and $\delta$ large enough that
$MH(P)/\delta<L$. In \eqref{la:degree} take $\lambda=e^{-u/2}$,
$P'=\lambda P,\ Q'=Q/\lambda,\ \delta'=\delta/\lambda$,
$v'=v/\lambda,\ L'=\lambda^2 L$. For large $u$,
$M'a'\le\lambda^2 MH(P)/\delta<L'<x$ and $Y'\ge y$.
Concavity and nonnegativity give
\[
 Y'-V'=\frac{E(Q,\delta+\lambda^2m)-E(Q,\delta)}{\lambda^2}
                  \le mH(Q)/\delta .
\]
The second term on the right of \eqref{la:degree} becomes
$M(q+v)\ell_{\check P}((M+\delta)e^u,(L/M)e^{-u})$.
The other two terms are invariant. Take the upper limit of the
averages first. The omitted bounded initial interval contributes zero
in the limit. Then let $\delta\to\infty$ at fixed $x,y,L,v$, using
$\ell_Q(v,\delta)\to E(\check Q,v)$. Let $L\downarrow H(P)$ and take
the supremum in $x,y$ to obtain the third inequality of
\eqref{la:three}.

\paragraph{Different profiles on the same row.}
Write $\bar P=\sum c_iP_i$, $m_i=\mu P_i$, $p_i=\nu P_i$ and
$\bar m=\mu\bar P$, $\bar p=\nu\bar P$. By homogeneity we can omit
zero profiles and renormalize the positive coefficients. At fixed
$v>0$ set
\[
 a_i=\sup\{s\ge0:\mathcal V(P_i,s,v)=0\},\qquad
 \bar a=\sum_i c_i a_i .
\]
We will show that for $x>\bar a$,
\begin{equation}\label{la:mix}
 \ell_{\bar P}(x,v)\le
                 \sum_i c_i\ell_{P_i}(x+a_i-\bar a,v).
\end{equation}

Take a regular focus near the identity from Section~\ref{sec:sections},
rescaled in height to a profile $Q_0$ of mass one. Write $q_0=\nu Q_0$.
It is supported in a short band, so $H(Q_0)<\infty$ by
Proposition~\ref{sec:loss}. Only a nonnegative regular focus of
compact support is required. By \eqref{cv:star} differentiation
in time falls on $\bar P$ and the angular coefficients stay in
the fixed finite dimensional space. Positivity of $Q_0$ preserves
the bound by half the angular mean on the deviation from that
mean. Thus $\bar P\star Q_0$ admits the inner approximations of
\eqref{cv:inner} used in Lemma~\ref{cv:upper}.
In the projection \eqref{cv:image} use
$n_i$ columns of type $i$ with $\sum n_i=n$ and $n_i/n\to c_i>0$.
For a fixed $\lambda>0$ take row width $nt=n\lambda(\bar p+x)$.
The edge in type $i$ is $\lambda P_i$, the column width is
$\lambda(m_i+v)+1$ and the quotient $\mathcal U_i$ by the kernel of
$Q_0$ has rank one. The upper bound is
\begin{equation}\label{la:mixedupper}
 \limsup_n\frac{\deg I_n}{n^2}\le
 \lambda^2\mathcal V\left(\bar P\star Q_0,x,
         q_0v+\lambda^{-1}\sum_i c_i E(Q_0,\lambda(m_i+v))\right).
\end{equation}
Here are the changes to Lemma~\ref{cv:upper}. Use the same column
cells for $Q_0$ in all types, approximating from below by regular
profiles. Uniform continuity is needed only for the finitely many
functions $R(z)\lambda P_i(zu^{-1})$ on the product cells. For a
shrink of $\lambda\check{(\bar P\star Q_0)}$, choose the margin in
\eqref{cv:margin} for the weighted means of the type scores. A
strict margin persists for frequencies $n_i/n$. In the input and
output thresholds use sums of the individual means with error
$n\eta$. The two discarded ranks are $o(1)$ by the law of large
numbers within each type. The same argument in $L^1$ gives an
$o(n)$ error in the sum of slopes. In \eqref{cv:onecolumn} use the
profile of the position in question. The grid argument and
Lemma~\ref{cv:durations} add the score differences over all
positions in the same quotient. Thus the final capacity uses
the row profile $\lambda\check{(\bar P\star Q_0)}$ and the parameter
$\sum_i c_i\deg\mathcal U_i
=\lambda q_0(\bar m+v)+\sum_i c_i E(Q_0,\lambda(m_i+v))$.
Reversal and scaling give \eqref{la:mixedupper}.

For $\bar a<z<x$ choose $a_i<s_i<a_i+z-\bar a$. In type $i$ use the
strict prefix at $-\lambda(p_i+s_i)$. Its clear translate in the
extension maps onto the generic quotient by Lemma~\ref{cv:full}.
Write $g_i$ for the degree of its actual image. Its kernel is inside
the kernel of $Q_0$, with slopes at most $-q_0$. Hence
\[
 g_i\ge q_0\big[\lambda\,\partial_1^-
        \mathcal V(P_i,s_i,v+1/\lambda)-1\big],\qquad
 \liminf_{\lambda\to\infty}g_i/\lambda\ge
             q_0\,\partial_1^-\mathcal V(P_i,s_i,v).
\]
For the last step bound the left derivative below by each fixed
left secant, pass to the limit in the second width and then shrink
the secant.

For all large $n$, $\sum n_i(p_i+s_i)<n(\bar p+z)$, so the tensor
rectangle is admissible for \eqref{cv:reverseformula} at
$\lambda(\bar p+z)$. With $\rho=n\epsilon$ its projected rank is
at least $\rho+\sum_i n_i g_i-o(n)$ by the argument of
\eqref{cv:totalrank}. Indeed, the product of the actual quotients has
rank one, and we may use the maximum of the finitely many integrable
kernel tails in that estimate. Use a fixed partition of $(\bar a,x)$,
omit the first interval and choose the $s_i$ at each remaining left
endpoint. Monotonicity permits that rectangle throughout its interval.
Divide \eqref{cv:reverseformula} by $n^2$ and change variables to
$\lambda(\bar p+z)$. Let $n\to\infty$, then $\epsilon\downarrow0$
(the error is at most $\epsilon t$). Thus each such interval of
length $h$ contributes at least $\lambda h\sum_i c_i g_i$ to the
lower bound on $\liminf_n\deg I_n/n^2$. Compare with
\eqref{la:mixedupper}, divide by $\lambda^2$, then let
$\lambda\to\infty$. Let $s_i\uparrow a_i+z-\bar a$ and refine the
partition. Left continuity and integration of the left derivatives
give
\[
 \mathcal V(\bar P\star Q_0,x,q_0v)
       \ge q_0\sum_i c_i\mathcal V(P_i,x+a_i-\bar a,v).
\]
As the supports of the probes shrink to the identity, $q_0\to1$ and
$\bar P\star Q_0\to\bar P$ uniformly on a common compact support.
Every regular shrink of $\bar P$ is eventually below these profiles.
At fixed actual widths, diagonal inclusion followed by continuity
in the widths and exhaustion bounds the upper limit on the left
by $\mathcal V(\bar P,x,v)$. Subtracting from $xv$ proves
\eqref{la:mix}. Incidentally, sending $x\to\infty$ in this
inequality gives convexity of $E(\,\cdot\,,v)$, and then
$v\downarrow0$ gives convexity of $E_0$.

Finally take $x=e^u$, $v=De^{-u}$ for $D>\max_i H(P_i)$.
Then $a_i v\le H(P_i)$, so $x>\bar a$ and
$x+a_i-\bar a\le(1+H(P_i)/D)e^u$. By monotonicity and subadditivity
of the upper limit of finite sums, averaging \eqref{la:mix} gives
$j_{\bar P}(D)\le\sum_i c_i\mathcal J(P_i)$. Let $D\to\infty$,
using monotonicity in $D$, to complete the proof of
Proposition~\ref{la:bounds}.

\clearpage
\section*{Note added on 27 December 2026}
\label{sec:later}

In a preprint released while this version was being prepared,
OpenAI gives the full Birch and Swinnerton-Dyer formula for abelian
varieties over number fields \cite[Theorem~1.1]{LaterVII}. In dimension one
it includes the continuation and rank equality considered here.
The argument in Sections~\ref{sec:phases}--\ref{sec:descent}
compares the two ranks via the common phase of the conjugate
curves and the arithmetic hypotheses of Theorem~\ref{thm:rank}.

We give the precise relation between Section~\ref{sec:consequences}
and the weighted products in that release. The Taylor argument
for \eqref{ct:finite-order} is also obtained from
\cite[Lemma~23.3]{LaterV} by taking \(a=1\) and the Dirichlet
series of \(-\log L_*(1+z)\). In that lemma the value at zero
after adding \(m\log z\) is \(-\log c\). Here the assumed
continuation without zeros on \(\Re s>1\) allows us to use this
one value of \(a\) to test regularity at the centre.

For the comparison with \cite[Definition~18.2 and Theorem~18.3]{LaterVIII},
omit the same set \(S_F\) of places as in \eqref{ct:sum}. Put
\[
  W_N(t)=\one_{\{t\le8N\}}e^{-t}e_N(t),\qquad
  d_v(j)=q_v^{-j}\#E_v(\F_{q_v^j}),\qquad t_v=\log q_v .
\]
The second product there, at scale one with these omissions, is
\[
 \widetilde P_N=\prod_{v\notin S_F}
     d_v(1)^{W_N(t_v)}
     d_v(2)^{(W_N(2t_v)-W_N(t_v))/2}.
\]
The connection with the sums in this paper is
\begin{align*}
 B_N &=-\log\widetilde P_N+O_F((8/9)^N),\\
 R_N &=(N+1)\log\big(\widetilde P_{N+1}/\widetilde P_N\big)
                                      +O_F((9/10)^N).
\end{align*}
Indeed, for the roots \(\alpha_v,\beta_v\) of \(X^2-a_vX+q_v\),
\(d_v(j)=(1-\alpha_v^j/q_v^j)(1-\beta_v^j/q_v^j)\).
Expanding the logarithms, the coefficient \(b_{v,j}/(j q_v^{j/2})\)
in \(-\log\widetilde P_N\) is weighted by \(W_N(t_v)\) for odd
\(j\) and by \(W_N(2t_v)\) for even \(j\). In \(B_N\) it is
weighted by \(W_N(jt_v)\). The first two powers agree exactly.

For \(0\le t\le8N\), bounding the tail of the exponential series
after multiplying its \(k\)-th term by \((9/8)^{k-N}\) gives
\(1-W_N(t)\le(8/9)^N e^{t/8}\). For \(t>8N\) the right side
exceeds one. Thus the difference for \(j\ge3\) is at most
\[
  4(8/9)^N\sum_{v\notin S_F}\sum_{j\ge3} q_v^{-3j/8}/j,
\]
which proves the first estimate. By \eqref{ct:finite-Taylor},
\((N+1)(B_N^\infty-B_{N+1}^\infty)=Z_N^*\). The bound for
\(B_N^\infty-B_N\), the first estimate and \eqref{ct:error} give
the second, since \(N(8/9)^N=O((9/10)^N)\).

\medskip
\noindent\textbf{Earlier draft and timestamps.}
On 26 December 2026, Sectigo issued RFC~3161 timestamps for the
manifest listing the source archive of an earlier draft
(10:25:47~UTC) and for the archive itself (10:28:40~UTC).
Both precede the creation of
\href{https://github.com/openai/math/pull/11}{\texttt{openai/math}
pull request \#11} at 07:08:38~UTC on 27 December 2026.
The manuscripts in that release are dated 25 December 2026.

The earlier draft gave the conditional rank argument of
Theorem~\ref{thm:rank}, including the common phase construction,
the volume argument for integrality and both rank inequalities.
It also contained the point count criterion of Theorem~12.1 and
the approximation to the analytic leading coefficient in
Corollary~12.3. The present version revises the arguments and
adds the comparison above. The source package includes the
signed archive timestamp in \texttt{anc/version-record.json} and a
verification script, \texttt{anc/verify\_timestamp.py}.
\par\smallskip
\noindent\begin{tabular}{@{}l@{\quad}l@{}}
\small File & \small SHA-256 digest\\[2pt]
\small Manifest & \small\texttt{b6200d3d46889fc5a94fe8280efefefe731d8c5edfa924a2d36b45c572691d6d}\\
\small Source ZIP & \small\texttt{552d8512480ca2a82373492b6029c66516cbdfce6ef3625cdb2760625127a495}
\end{tabular}


\clearpage
\begin{thebibliography}{99}

\bibitem{BSD}
B.~J.~Birch and H.~P.~F. Swinnerton-Dyer,
\href{https://doi.org/10.1515/crll.1965.218.79}{\emph{Notes on elliptic curves. II}},
J. Reine Angew. Math. \textbf{218} (1965), 79--108.

\bibitem{Joint}
W.~Chen,
\href{https://hexagonmath.org/pdf/2612.04779v1}{\emph{Joint
Sato--Tate for elliptic curves over arbitrary number fields}},
Hexagon preprint 2612.04779v1, 20 December 2026.

\bibitem{RH}
OpenAI,
\href{\sourceRH/paper.pdf}{\emph{The extended Riemann hypothesis
for Dedekind zeta functions}},
11 December 2026. \href{\sourceRH/build/main.tex}{Source}.

\bibitem{I}
OpenAI,
\href{\sourceI/paper.pdf}{\emph{The Riemann hypothesis for elliptic
curves over $\Q$ and their symmetric powers}},
19 December 2026. \href{\sourceI/build/main.tex}{Source}.

\bibitem{II}
OpenAI,
\href{\sourceII/paper.pdf}{\emph{On the Birch and Swinnerton-Dyer
Conjecture for elliptic curves over $\Q$}},
19 December 2026. \href{\sourceII/build/main.tex}{Source}.

\bibitem{Sha}
OpenAI,
\href{\sourceSha/paper.pdf}{\emph{Finiteness of Tate--Shafarevich
groups of abelian varieties over number fields}},
19 December 2026. \href{\sourceSha/build/main.tex}{Source}.
\href{\newsha/README.md\#correction-december-25-2026}{Correction to Proposition~18.3}.

\bibitem{Tate}
J.~Tate,
\emph{On the conjectures of Birch and Swinnerton-Dyer and a
geometric analog}, S\'eminaire Bourbaki, Exp.~306 (1965/66),
\href{https://www.numdam.org/item/SB_1964-1966__9__415_0/}{415--440}.

\bibitem{Waldschmidt}
M.~Waldschmidt,
\href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/SurveyTrdceEllipt2006.pdf}{\emph{Elliptic functions and transcendence}},
in \emph{Surveys in Number Theory}, Dev. Math. \textbf{17},
Springer, New York, 2008, 143--188.

\bibitem{Wiles}
A.~Wiles,
\href{https://www.claymath.org/wp-content/uploads/2022/05/birchswin.pdf}{\emph{The Birch and Swinnerton-Dyer conjecture}},
in \emph{The Millennium Prize Problems}, Clay Mathematics Institute
and American Mathematical Society, 2006, 31--41.

\bibitem{LaterV}
OpenAI,
\href{\decemberrelease/The-strong-Birch-and-Swinnerton-Dyer-conjecture-for-elliptic-curves-over-Q-December-25-2026/paper.pdf}{\emph{The strong Birch and Swinnerton-Dyer conjecture for elliptic curves over \(\Q\)}},
25 December 2026, paper V.

\bibitem{LaterVII}
OpenAI,
\href{\decemberrelease/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/paper.pdf}{\emph{The Birch and Swinnerton-Dyer conjecture for abelian varieties over number fields}},
25 December 2026, paper VII.

\bibitem{LaterVIII}
OpenAI,
\href{\decemberrelease/Artin-twists-and-the-equivariant-Birch-and-Swinnerton-Dyer-conjecture-December-25-2026/paper.pdf}{\emph{Artin twists and the equivariant Birch and Swinnerton-Dyer conjecture}},
25 December 2026, paper VIII.

\bibitem{Lean}
W.~Chen,
\href{https://github.com/mengxing2514/bsd-number-fields-lean/tree/5340c534e9e7912573f1e866969a83880287603c}{\emph{Rank comparisons for elliptic curves over number fields}},
Lean~4 source code, revision
\href{https://github.com/mengxing2514/bsd-number-fields-lean/commit/5340c534e9e7912573f1e866969a83880287603c}{\texttt{5340c534e9e7}}.
\url{https://github.com/mengxing2514/bsd-number-fields-lean}.

\end{thebibliography}
\end{document}